\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=154mm,textheight=237mm,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The space of multiple Eisenstein values and its dimension}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\G}{\mathbb G}
\newcommand{\LL}{\mathbb L}
\newcommand{\lie}{\mathfrak l}
\newcommand{\M}{\mathcal M}
\newcommand{\Zs}{\mathcal Z}

\newcommand{\W}{\mathcal W}

\newcommand{\U}{\mathcal U}
\newcommand{\mm}{\mathfrak m}
\newcommand{\eps}{\epsilon}
\newcommand{\kk}{\boldsymbol{k}}
\newcommand{\ssv}{\boldsymbol{s}}
\newcommand{\vv}{\boldsymbol{v}}
\newcommand{\wtz}{\widehat{\zeta}}
\newcommand{\sh}{\mathbin{\amalg}}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\pr}{pr}
\newcommand{\dd}{\mathrm d}
\newcommand{\diff}{\mathrm D}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\hypersetup{bookmarksdepth=2}
\title[Multiple Eisenstein values]{The space of multiple Eisenstein values\\ and its dimension}
\author[]{Weijia Wang}
\hypersetup{pdfauthor={Weijia Wang}}
\makeatletter
\AddToHook{cmd/@settitle/before}{\topskip=15pt}
\renewcommand{\@setauthors}{%
  \par\vspace{5pt}\begingroup\centering
  \large\scshape\authors\par
  \endgroup\kern-5pt}
\newsavebox{\classificationbox}
\AtBeginDocument{%
  \sbox{\classificationbox}{\normalfont\footnotesize\@setsubjclass}%
  \let\@subjclass\@empty}
\g@addto@macro\ps@firstpage{%
  \def\@oddfoot{%
    \smash{\vbox{%
      \normalfont\footnotesize
      \hrule width 5pc\kern 4pt
      \hbox{\hskip\normalparindent\usebox{\classificationbox}}%
      \hbox{\hskip\normalparindent School of Mathematics, Shandong University, People's Republic of China}%
      \hbox{\hskip\normalparindent\textit{Email address:}\enspace
        \href{mailto:weijiawang@sdu.edu.cn}{\texttt{weijiawang@sdu.edu.cn}}}%
      \kern 8pt
      \hbox to \textwidth{\hfil\normalfont\scriptsize\thepage\hfil}}}%
    \global\topskip\normaltopskip}%
  \let\@evenfoot\@oddfoot}
\makeatother
\subjclass[2020]{Primary 11F67; Secondary 11J72, 11J85, 11M32, 14C30}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
We determine the dimension of the space of multiple Eisenstein
values (MEVs) at level one in every weight and length. Let
$\M_{w,r}$ be the span of MEVs of weight at most $w$ and length
at most $r$. We compute the exact dimension of each step
$C_j\M_{w,r}$ of the coradical filtration over both $\Q$ and
$\overline{\Q}$.

We obtain the upper bound from four families of relations
(shuffle, cocycle, Rogers--Zudilin and dual Brunault--Zudilin).
In particular, we deduce several identities of Brown from the
dual Brunault--Zudilin relations.
For the matching lower bound we use the period orbit theorem
and the comparison theorem from OpenAI's work on arithmetic
tensor geometry.

In every length we give bases for the highest coradical quotient
and for the first cuspidal contribution. We determine which
modular $L$-values occur and compute the dimensions of some
subspaces of $\M_{w,r}$. The subspace $L_{w,r}$ consists of elements expressible
as polynomials in normalised single zeta values and single modular
$L$-values. In $Z_{w,r}$ we also allow multiple zeta values.
We provide the SageMath package \texttt{MultiEisenstein} for
reducing MEVs and computing dimensions.
\end{abstract}
\maketitle
\enlargethispage{-43pt}
\vspace{-15.275pt}
\tableofcontents
\clearpage

\section{Weight, length and dimension}\label{sec:intro}

Put $\LL=2\pi\mathrm{i}$, $q=\exp(\LL\tau)$ and
\begin{equation*}
 \G_k(\tau)=c_k+\sum_{n\ge1}\sigma_{k-1}(n)q^n,
 \qquad c_k=-\frac{B_k}{2k}.
\end{equation*}
At level one the letters are $(k,s)$ with $k\ge4$ even and
$1\le s\le k-1$. Following Brown, we integrate in increasing order
\begin{equation}\label{eq:mev}
 \Lambda(\G_{k_1},\ldots,\G_{k_r};s_1,\ldots,s_r)
 =\int_{0<t_1<\cdots<t_r<\infty}^{*}
       \prod_{i=1}^{r}\G_{k_i}(\mathrm{i}t_i)t_i^{s_i-1}\dd t_i .
\end{equation}
The star denotes tangential regularisation. We write this value
as $\Lambda(\kk;\ssv)$ and put $P(\kk;\ssv)=\mathrm{i}^{|\ssv|}\Lambda(\kk;\ssv)$,
where $|\ssv|=\sum s_i$. The empty word has value $1$.
The \emph{total modular weight} is $w=|\kk|$ and the \emph{length}
is $r$, as in Saad \cite[Definition 7.3]{Saad}. The comparison
involves the two integers
\begin{equation*}
 w-r=\sum_i(k_i-1),\qquad
 w-2r=\sum_i(k_i-2).
\end{equation*}
The first is the zeta weight of the highest coradical symbol at
the all-one corner. The second is the total degree of the polynomial
representation.

Write $M_{w,r}$ for the rational span of \eqref{eq:mev} in bidegree
$(w,r)$ and set
\begin{equation*}
 \M_{W,R}=\sum_{w\le W,\ r\le R} M_{w,r},\qquad
 Q_{w,r}=\frac{\M_{w,r}}{\M_{w-1,r}+\M_{w,r-1}} .
\end{equation*}
If either bound is negative, we take the space to be zero. The sum
defining $\M$ need not be direct. We use the notation
$M_{w,r}(F),\M_{W,R}(F),Q_{w,r}(F)$ for the analogous spans and
quotients over a subfield $F$ of $\mathbb C$.
We also consider the quotient by products of two non-empty words in
the associated bigraded algebra. To compute numerical dimensions
we may extend scalars to $\Q(i)$ and work with $P$, since the
$\Lambda$'s are real. A common factor $\LL^{w-r}$ does not affect
a fixed bidegree. Our filtered numerical spaces use \eqref{eq:mev}
without this factor. Corollary~\ref{cor:gradetate} gives
the Hilbert polynomial with the Tate weight restored.

For multiple zeta values the conventions are
\begin{equation*}
 \zeta(v_1,\ldots,v_d)=\sum_{0<n_1<\cdots<n_d}
                 n_1^{-v_1}\cdots n_d^{-v_d},
 \qquad \wtz(\vv)=\LL^{-|\vv|}\zeta(\vv),\qquad v_d\ge2.
\end{equation*}
The weight is $|\vv|$ and the depth is $d$. We write $C$ for the
coradical filtration on Hodge periods and $\mm$ for a lift to the
period algebra. In Brown's $f$-alphabet $C_j$ allows at most $j$
odd letters. A power of $\LL$ has coradical degree zero. Depth $d$
implies coradical degree at most $d$. The reverse implication already
fails in the motivic algebra in weight twelve
\cite[\S3]{BrownDI}. We apply $C$ to specified lifts before
taking periods, so we need no assumption on the kernel of $\per$.
Theorem~\ref{thm:saad} recovers $\zeta(\vv)/(2\pi)^{|\vv|}$ in
$\M_{|\vv|+d,d}$ by the two limiting transports.

\subsection{Exact dimensions at level one}

For every $w,r$ and $0\le j\le r$ we compute the exact dimension
of $C_j\M_{w,r}(F)$ for $F=\Q$ and $F=\overline{\Q}$.
The last step $C_r$ is the whole space. Successive differences
give the dimensions of the graded pieces $\gr_j^C=C_j/C_{j-1}$,
with $C_{-1}=0$. For instance, on $\M_{18,3}$ the four steps
have dimensions $1,17,44,64$, so the graded pieces have
dimensions $1,16,27,20$ (see \S\ref{sec:examples}).

For the upper bound we combine four families of relations
(Proposition~\ref{prop:four}). By shuffle the logarithm of the
generating series is a Lie series. The functional equations and
cocycle relations give linear equations for its coefficients
once the lower weights are known. The Rogers--Zudilin
relations reduce doubles by exchanging the two divisor sums.
The dual Brunault--Zudilin cusp equations relate different
lengths. Together these relations express the signed values
$P(I)$ in terms of common periods.

For a finite list $\mathcal I$, we represent the $P(I)$ as
Betti functionals evaluated at the same lift of $1$ in the
minimal mixed Hodge substructure $D$ of \S\ref{sec:analyticrank}. Let
$u(\mathcal I)$ be the dimension of the span of these functionals
over $\Q$. Evaluation preserves all linear relations, so
$u(\mathcal I)$ bounds the dimension of the span of the values
from above (Theorem~\ref{thm:analyticupper}).

For the lower bound we use two results from OpenAI's work on
arithmetic tensor geometry. By the period orbit theorem
\cite[Theorem 7.3]{Orbit}, a linear relation over $\overline{\Q}$
among the $P(I)$ holds on the entire orbit of the comparison
point. The comparison theorem \cite[Theorem 15.3]{ZP} identifies
the acting group with the Mumford--Tate group. By minimality
of $D$, the orbit of the common lift spans $D_{\mathbb C}$.
Thus every relation among the values already holds among
the functionals (Theorem~\ref{thm:arithlower}).

For the explicit arithmetic calculations in
\S\S\ref{sec:atg}--\ref{sec:three} we also use the path
presentations and density result \cite[\S\S3--4]{Zeta}
and, for the comparison torsor and its effective equations,
\cite[Theorem 7.6]{ZP}. The analytic results through
\S\ref{sec:brown} are independent of these inputs.

\begin{theorem}\label{thm:mainexact}
Let $F=\Q$ or $\overline{\Q}$. We take the spans of the
values \eqref{eq:mev} in $\mathbb C$.
\begin{enumerate}
\item For every $k\ge0$ and every list $\mathcal I$ of
words of weight at most $k$,
\begin{equation}\label{eq:headline}
    \dim_F\langle\Lambda(I):I\in\mathcal I\rangle_F
          =u(\mathcal I)=\dim_{\Q_2}\pr_{\mathcal I} B .
\end{equation}
A single calculation gives $B$ for all lists. In the space of
modular cocycles \eqref{eq:trial} with weight cutoff $k$ and
length cutoff $\lfloor k/4\rfloor$, take the unique vector fixed
by arithmetic Frobenius at five whose empty coordinate is one.
Start with its span and, at each step, adjoin the images of the
current space under complex conjugation and Frobenius. The space
stabilises at $B$ after at most $\dim\mathcal V-1$ steps, where
$\mathcal V$ is defined in \eqref{eq:functionspace}.

In particular let $\mathcal B_{k,r}$ consist of all
words through $(k,r)$, including the empty word, and
put $\mathcal B^-_{k,r}=\mathcal B_{k-1,r}\cup
\mathcal B_{k,r-1}$. The Hilbert polynomial in length
at weight $k>0$ is
\begin{equation*}
 \sum_r\dim_F Q_{k,r}(F)y^r
  =\sum_{r=1}^{\lfloor k/4\rfloor}
       \big(u(\mathcal B_{k,r})-u(\mathcal B^-_{k,r})\big)y^r .
\end{equation*}
\item Put $z=x^2$, $A=z^2/(1-z)$ and
$B=z^7/((1-z)(1-z^2)(1-z^3))$. Then
\begin{equation*}
 \sum_{n\ge0,\ 0\le r\le2}\dim_F Q_{2n,r}(F)\,z^ny^r
       =1+yA+y^2(A^2+2B).
\end{equation*}
The summand $2B$ counts two independent coordinates per
cuspidal eigenplane and twist. Theorem~\ref{thm:dimexact}
also gives the dimensions for a single modular weight,
with the quasi-polynomials in \eqref{eq:dimquasi}.
Here all the upper bounds follow directly from the
four methods, including the Hecke average of the
Rogers--Zudilin transformation. The arithmetic inputs
are used only for the opposite inequalities.
\item For $r\ge2$ and $n\ge2$, with $C$ the coradical
filtration on these numerical spans,
\begin{equation*}
 \dim_F C_1\M_{2n,r}(F)=n+2\sum_{i\le n}a_{2i},
 \qquad
 \dim_F\gr^C_r\M_{2n,r}(F)=\binom{n-r}{r},
\end{equation*}
where $a_{2i}=[z^i]B(z)$. Thus the first coradical
step is already present at length two.
\end{enumerate}
\end{theorem}

We prove the first equality in \eqref{eq:headline} in
\S\S\ref{sec:analyticrank}--\ref{sec:arithlower}.
The lower bound uses the injectivity argument of
\cite[\S5.1]{Zeta} on the full modular system.
Theorem~\ref{thm:twoops} proves the second equality.
For termination see \S\ref{sec:effective} and
\S\ref{sec:twoops}. To compute $C_j$ we take the combinations
killed by every sequence of $j+1$ infinitesimal unipotent
actions. Corollaries~\ref{cor:exactcorad} and~\ref{cor:fourfiltered}
give the dimensions of the successive quotients.
Theorems~\ref{thm:analyticdouble} and~\ref{thm:dimexact}
prove part (2), and
Theorems~\ref{thm:inj} and~\ref{thm:c1} prove part (3).

To compute the two highest coradical degrees in any
length one may truncate the arithmetic action at Lie
length three by Theorem~\ref{thm:short}. In length three,
Theorem~\ref{thm:three} expresses the dimensions as ranks of maps
obtained by contracting period polynomials and acting on two
slots. For products of doubles and arbitrary all-one words
Theorem~\ref{thm:subproduct} gives the exact series
\begin{equation*}
 \frac{1}{1-ytA(z)}
         \prod_{i\ge7}(1-y^2t z^i)^{-2a_{2i}},
\end{equation*}
where $t$ marks the coradical degree. The upper bound for this
series follows from the four analytic methods alone. Proposition~\ref{prop:saturate}
compares two filtrations on products. One uses the sums of the
weights and lengths of the factors. The other is induced by all
words. For the algebra generated
by a rectangle, without any cutoff on products,
Theorems~\ref{thm:PBW} and~\ref{thm:polygens}
give polynomial generators and the coradical Hilbert
series. Section~\ref{sec:wordbasis} gives a basis of
individual values in every length. At weights $4r$ through
$4r+6$ we give the indices for the two highest coradical
degrees explicitly in Theorem~\ref{thm:fouredges}.

Section~\ref{sec:explicit} computes the dimensions of
$L_{w,r}\subset Z_{w,r}\subset\M_{w,r}$. In both spaces we allow
products of single modular $L$-values. The zeta factors may be
single zeta values in $L_{w,r}$ and arbitrary multiple zeta
values in $Z_{w,r}$. Theorem~\ref{thm:singleproducts} gives
the product series for $L$. For $Z$ the first correction
to the count of ordered zeta words occurs at weight $18$
and length three.

\subsection{Analytic bounds and identities}
Let $V_m=\Q[X,Y]_m$ and let $\lie$ be the free Lie algebra on
$\bigoplus_{k\ge4,\ k\ {\rm even}} e_k V_{k-2}$.
Give each generator bidegree $(k,1)$. For a representation $V$ on
which $-I$ acts trivially, put
\begin{equation*}
 p(V)=\dim V-\dim V^S-\dim V^U+\dim V^{\SL_2},
 \qquad
 S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\
 T=\begin{pmatrix}1&1\\0&1\end{pmatrix},\
 U=TS .
\end{equation*}
We follow Brown in the choice of $U$. Saad uses its conjugate $ST$.
Write $s_k=\dim S_k(\SL_2(\Z))$, with $s_k=0$ for $k<2$.
Then $p(V_0)=0$ and $p(V_m)=1+2s_{m+2}$ for positive even $m$.
In particular all the following bounds can be evaluated using
characters of $\SL_2$.

\begin{theorem}\label{thm:bounds}
For $r\ge2$ and even $w\ge4r$ set
\begin{equation}\label{eq:closed}
 b_{w,r}=p(\lie_{w,r})-
 \begin{cases}
      p(V_{w-2r}),&w>4r,\\
      p(V_{2r-2}),&w=4r.
 \end{cases}
\end{equation}
Set the remaining $b_{w,r}$ equal to zero. Define
\begin{equation}\label{eq:series}
 Z(x,y)=\frac{1}{1-yx^4/(1-x^2)},\qquad
 H(x,y)=Z(x,y)\prod_{w,r}(1-x^w y^r)^{-b_{w,r}}.
\end{equation}
Then
\begin{equation}\label{eq:filtered}
 \dim_{\Q}\M_{W,R}\le [x^W y^R]\frac{H(x,y)}{(1-x)(1-y)} .
\end{equation}
The sharper exponents of Theorem~\ref{thm:sharp} use the full
action of the derivations and both Rogers--Zudilin transformations.
At $r=2$ one can sharpen \eqref{eq:doublerank} by the
Hecke average \eqref{eq:heckeRZ}. This gives the four
upper bounds in Theorem~\ref{thm:analyticdouble}.
Theorem~\ref{thm:dimexact} proves that each is sharp.
For $r\ge2$ the dimension of the indecomposable quotient of $Q_{w,r}$
is at most $p(\lie_{w,r})$. 
\end{theorem}

Theorem~\ref{thm:evenrank} counts the even exchange equations
by passing to the dual equations in four polynomial variables. The first
factor of $H$ counts words in the normalised odd letters
$\widehat f_{2a+1}=\LL^{-2a-1}f_{2a+1}$, assigning them bidegree
$(2a+2,1)$. The second bounds the number of further generators.
In particular the subtraction in \eqref{eq:closed} applies at every
length. Proposition~\ref{prop:allone} gives the corresponding
all-one equations.

\begin{theorem}\label{thm:coradintro}
Let $\M^\mm_{2n,r}$ be the span of the normalised lifts $P^\mm$
of modular weight at most $2n$ and length at most $r$.
For $r\ge1$,
\begin{equation*}
 \dim \gr^C_r\M^\mm_{2n,r}=\binom{n-r}{r}.
\end{equation*}
A basis is given by the classes with $s_1=\cdots=s_r=1$.
The increment at $2n$ is $\binom{n-r-1}{r-1}$ for $n\ge2r$,
and zero otherwise. The explicit operator in
Theorem~\ref{thm:corad} computes the coordinates of every class.
\end{theorem}

Here and below a binomial coefficient vanishes if its top index is
smaller than its non-negative bottom index. Theorem~\ref{thm:coradintro}
describes the top quotient. Periods of cusp forms can occur in
lower coradical degrees. For example, by Theorem~\ref{thm:rz},
the double values with $s_1+s_2$ odd in modular weight $w$ span the
sum of an odd zeta space and the spaces
\begin{equation*}
 (2\pi)^{-j-1}\Lambda(S_{w-2-2j}(\Q);w-2-j),\qquad j\ge0 .
\end{equation*}
Theorem~\ref{thm:whichL} shows
that the weight $d+2j+2$ is minimal even if we allow arbitrary
lengths. It also separates the two critical periods of each eigenform
from the field of all normalised multiple Eisenstein values.
The identities in \cite[(7.1)--(7.3)]{BrownDI} involve the complementary even part.

Starting from Wang's Bernoulli moments \cite{Wang}, we reverse
the roles of the two variables in the method of Brunault and
Zudilin \cite{BZ}. Differentiating the elliptic integral with
respect to the modular variable gives boundary terms and collision
terms. Evaluating the primitives at the elliptic fixed points
gives a recursion for the logarithms of their values. We use the
resulting cusp equation and its first variation to bound the
dimensions. Brown's transference relation follows from the same
equation. Summing the collision terms in a free Lie
algebra gives the cusp substitutions in Hain's comparison
\cite{Hain,Saad}.

With Brown's choice of representatives, the cubic part of the dual
cusp equation supplies
the last relation needed to prove \cite[(7.1)--(7.3)]{BrownDI}
(Theorem~\ref{thm:brown}). Corollaries~\ref{cor:three}
and~\ref{cor:graded} treat the coradical and bigraded quotients
separately.

In the Hilbert series of Theorem~\ref{thm:fullseries}, the
denominator counts the all-one Lyndon words, the independent
corrected doubles and the remaining coordinates of the logarithm
of $C_S$ in lengths at least three. A monomial can disappear on
passage to $Q$, or survive in lower coradical degree. The
numerator records these two effects. We give a finite
congruence test for each coefficient, with trace rank
\eqref{eq:tracesizeone}, and a polynomial elimination for an
entire interval of weights in Theorem~\ref{thm:reesfull}.

Near the highest coradical degree we can truncate the arithmetic
action. For $\gr^C_{r-h}Q_{2n,r}$ Theorem~\ref{thm:diagsub}
requires the arithmetic action only through length $h+1$.
In particular the two highest degrees use the action through
length two. In degree $r-1$ and length $r\ge2$ the first
nonzero term is in weight $4r+6$. Theorem~\ref{thm:fouredges}
and Corollary~\ref{cor:firsttwoH} give its dimension and
a basis in every length. After taking the quotient by
products its generating series in length is
$2x^2+4x^3+5x^4/(1-x)$.

\subsection*{Disclosure of AI use}
The mathematical idea behind the upper bound and the overall proof strategy
are mine. AI worked out all the mathematical details, made all the corrections
and wrote the entire draft and all the code. AI also checked the table of
level-one dimensions through weight~$24$ with the SageMath package
\hyperref[sec:computations]{\texttt{MultiEisenstein}}.

In particular, I gave AI the following prompts, lightly edited here
for clarity.
\begin{enumerate}
\item Read my note on the dual Brunault--Zudilin method and its generalisation.
Let MEV denote the space of multiple Eisenstein values. Use the
four families of relations (shuffle, cocycle, Rogers--Zudilin and dual
Brunault--Zudilin) to obtain an upper bound for the dimension of MEV.
\item Interpret the dual Brunault--Zudilin method as an explicit analytic
form of Hain's comparison.
\item Use the filtrations by weight, length and coradical degree to compute
the precise upper bound for the dimension of each filtered piece.
\item Consider a motivic version of MEV analogous to Brown's space of motivic
multiple zeta values.
\item Use OpenAI's recent work on arithmetic tensor geometry to prove lower
bounds for these dimensions and show that they agree with the upper
bounds. For each weight, compute the Hilbert polynomial in length and
coradical degree.
\end{enumerate}

\section{Shuffle}\label{sec:shuffle}

\subsection{Tangential regularisation at both cusps}
At infinity $\G_k(it)=c_k+O(e^{-2\pi t})$. At zero, subtracting
$b_k t^{-k}$, where $b_k=(-1)^{k/2}c_k$, leaves $t^{-k}$ times an
exponentially small remainder. We cut at a fixed interior point,
use independent cutoffs at the two cusps and take the constant
term at each cusp. The polynomial primitives have positive degrees $s$
in $t$ at infinity and $k-s$ in $1/t$ at zero. Hence no
logarithms occur.
Induction on the length, integrating a polynomial and an exponentially
decreasing remainder at each step, gives the expansions and shows
that the prescription is independent of the interior point.

\begin{lemma}\label{lem:shuffle}
For two words $u,v$ in the letters $(k,s)$,
\begin{equation*}
 P(u)P(v)=P(u\sh v).
\end{equation*}
Shuffles are counted with multiplicity. Thus
$\M_{W,R}\M_{W',R'}\subset\M_{W+W',R+R'}$.
\end{lemma}
\begin{proof}
Cut the product of the two ordered simplices along all diagonals.
At each end only non-negative powers of the large variable occur,
up to rapidly decreasing errors. Taking the two constant terms
therefore preserves the product.
\end{proof}

We use the right action
$p|\gamma=p(aX+bY,cX+dY)$ for
$\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$.
Consider the ordered series of integrals of
\begin{equation*}
 \omega(\tau)=\sum_{k}e_k\G_k(\tau)(X-\tau Y)^{k-2}\dd\tau .
\end{equation*}
Words are written from the initial to the final point, so
$\dd I=I\omega$ at the final point. The series for the path from
$0$ to $i\infty$ is denoted by $C_S$. In its tensor of weights
$\kk$ the coefficient of $\prod_i X_i^{k_i-1-s_i}
Y_i^{s_i-1}$ is
\begin{equation}\label{eq:coordinate}
 \lambda(\kk;\ssv)P(\kk;\ssv),\qquad
 \lambda(\kk;\ssv)=\prod_i(-1)^{s_i-1}
                         \binom{k_i-2}{s_i-1}.
\end{equation}
These are Betti coordinates, with the factors $\LL^{k-1}$ on
Brown's differential forms removed. In the notation of
\cite[Remarks 7.4 and 12.5]{Saad}, the scalar
de Rham integral satisfies
\begin{equation*}
 \per I_{k_1,\ldots,k_r}^{s_1-1,\ldots,s_r-1}
       =\LL^{|\ssv|}P(\kk;\ssv).
\end{equation*}
We keep the signed binomial coefficient in the polynomial
coordinate \eqref{eq:coordinate}.

Give the tensor algebra the coproduct for which each letter is
primitive. Lemma~\ref{lem:shuffle} says that $C_S$ is group-like.
Thus $L_S=\log C_S$ lies in the completed free Lie algebra.
The coefficient of a word $u$ in this logarithm is the corresponding
coefficient of $C_S$ plus
\begin{equation*}
 \sum_{h=2}^{|u|_{\rm len}}\frac{(-1)^{h-1}}h
      \sum_{u=u_1\cdots u_h} C_S[u_1]\cdots C_S[u_h]
\end{equation*}
where all factors are non-empty. Thus the coefficients of the
series and of its logarithm agree modulo products in every
positive length.

\section{Functional equations and cocycle relations}\label{sec:functional}

\subsection{Reflection under \texorpdfstring{$S$}{S} and the two cocycle relations}
Substituting $t\mapsto1/t$ and reversing the simplex gives
\begin{equation}\label{eq:reflection}
 \Lambda(\kk;\ssv)=(-1)^{w/2}
 \Lambda(k_r,\ldots,k_1;k_r-s_r,\ldots,k_1-s_1).
\end{equation}
For $P$ the sign is $(-1)^{|\ssv|}$. For one letter put
\begin{equation*}
 M_k(z)=\frac{\Gamma(z)}{(2\pi)^z}\zeta(z)\zeta(z-k+1).
\end{equation*}
Termwise integration at infinity and analytic continuation
identify this function with the regularised Mellin transform of
$\G_k(it)$. Its only poles
are $0,k$ with residues $-c_k,b_k$ and
$M_k(z)=(-1)^{k/2}M_k(k-z)$. The zeta functional equation gives
\begin{equation}\label{eq:single}
 P(k;s)=
 \begin{cases}
 B_s B_{k-s}/(2s(k-s)),& s\ \text{even},\\
 -(k-2)!\,\wtz(k-1)/2,&s=1,\\
 (k-2)!\,\wtz(k-1)/2,&s=k-1,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The two extrema are distinct since $k\ge4$.

For $\gamma\in\SL_2(\Z)$ take $C_\gamma$ on the path from
$\gamma^{-1}\vec 1_\infty$ to $\vec 1_\infty$. Tangential composition
and $\omega(\gamma\tau)|\gamma=\omega(\tau)$ give
\begin{equation}\label{eq:cocycle}
 C_{gh}=C_g|h\, C_h,\qquad
 C_S|S\, C_S=1,\qquad C_U|U^2\, C_U|U\, C_U=1,\qquad C_U=C_T|S\, C_S .
\end{equation}
For an ordinary path, cut at the intermediate point and transform
the first segment by $h^{-1}$. At a cusp we remove the transport
of the constant term, which is polynomial in the cutoff at each
fixed length. The two factors introduced at the cut are inverse
to one another. The horizontal tangent from $-1$ to $0$
gives
\begin{equation}\label{eq:tangent}
 C_T[\kk;\ssv]=\prod_{i=1}^r
 \frac{c_{k_i}\binom{k_i-2}{s_i-1}}{s_i+\cdots+s_r}.
\end{equation}
Indeed the integral over the reversed positive unit simplex has
these successive tail denominators. This is the unscaled canonical
cocycle of \cite[\S\S5--6]{BrownMMV}.

\begin{proposition}\label{prop:manin}
For any finite-dimensional polynomial module $V$ of even degrees,
write
\begin{equation*}
 \W(V)=\ker(1+S)\cap\ker(1+U+U^2)\subset V .
\end{equation*}
In weight $w$ and length $r$, with shorter coefficients of this weight
and all lower weights prescribed, the ambiguity in $L_S$ belongs to
$\W(\lie_{w,r})$. Moreover $\dim\W(V)=p(V)$.
\end{proposition}
\begin{proof}
In each of the two relations in \eqref{eq:cocycle}, a term of
bidegree $(w,r)$ can involve the unknown in only one factor. All
other factors in that term must be constant. The same holds after taking
logarithms. This gives the two kernels. Dually the annihilator
of the intersection is the sum of the two fixed spaces of $V^*$.
Their intersection consists of $\SL_2$-invariants since $S,U$
generate a Zariski dense group. This proves the formula for $p$.
For $V_m$, one may count the fixed monomials after diagonalising
$S$ and $U$, whose eigenvalues on $V_1$ are respectively
$\exp(\pm\pi i/2)$ and $\exp(\pm\pi i/3)$. The formula
$p(V_m)=1+2s_{m+2}$ for $m>0$ even follows from
$S_\bullet=\Delta\Q[\G_4,\G_6]$.
\end{proof}

In the quotient $Q_{w,r}$ a factor of positive bidegree from $C_T$
leaves a term of smaller weight and length. All other inhomogeneous
terms vanish modulo products. This proves the assertion on
indecomposables in Theorem~\ref{thm:bounds}.

\section{The Rogers--Zudilin method}\label{sec:rz}
For even $w\ge8$ let $O_w$ be the span of the values
$\Lambda(k,l;s,t)$ with $k+l=w$ and $s+t$ odd. For a modular form
$f$ write $\Lambda(f;z)=(2\pi)^{-z}\Gamma(z)L(f,z)$.
Let $S_d(\Q)$ denote the cusp forms of weight $d$ for the full
modular group with rational Fourier coefficients.

\begin{theorem}\label{thm:rz}
There is an equality of rational vector spaces
\begin{align}
 O_w
  &=\sum_{\substack{3\le a\le w-3\\a\ {\rm odd}}}
                       \Q\,\frac{\zeta(a)}{\pi^a}
    +\sum_{\substack{d+2j=w-2\\ d\ge 12,\ j\ge0}}
          \frac{\Lambda(S_d(\Q);d+j)}{(2\pi)^{j+1}} .
 \label{eq:oddspace}
\end{align}
In particular $\dim O_w\le w/2-2+\sum_{j\ge0}s_{w-2-2j}$.
Every non-critical integral argument $d+j$ to the right of the
critical strip of a level-one cusp form of weight $d$ occurs at
modular weight $d+2j+2$. The functional equation supplies the
other side.
\end{theorem}

Wang \cite[Theorem~4.4.4]{WangThesis} used the Rogers--Zudilin
method \cite{RZ,Zudilin} to express certain double $L$-values of
level-one Eisenstein series at arguments of opposite parity in
terms of single $L$-values. Here we exchange the two divisor sums
by Mellin inversion. This gives the boundary terms explicitly
and treats even sums of indices as well.

\subsection{The Mellin integral}
Put $n=s+t$, $w=k+l$ and
\begin{equation*}
 F(z)=\frac{M_k(z)M_l(n-z)}{z-s},\qquad
 J_c=\frac{1}{2\pi i}\int_{(c)} F(z)\dd z
\end{equation*}
with upward orientation. Suppose $n\ne k,l$ and
$\max(0,n-l)<c<\min(k,n)$, $c\ne s$. Then
\begin{align}
 \Lambda(k,l;s,t)&=\one_{c>s}M_k(s)M_l(t)-J_c+Q(k,l;s,t),
 \label{eq:mellin}\\
 Q(k,l;s,t)&=\frac{b_k M_l(n-k)}{s-k}
 +\frac{b_l M_k(n-l)}{l-t}+\frac{c_k M_l(n)}s-\frac{c_l M_k(n)}t .
 \notag
\end{align}
Indeed $v_k(x)=\G_k(ix)-c_k-b_kx^{-k}$ has Mellin transform
$M_k$ in $0<\Re z<k$. For $c<s$ the primitive
$\int_0^x v_k(u)u^{s-1}\dd u$ has the inversion integral
with kernel $M_k(z)x^{s-z}/(s-z)$ on $(c)$. Pairing with
$v_l(x)x^{t-1}$ gives $-J_c$. Absolute convergence follows from
the two strips and Stirling's formula. Restoring the two powers
omitted from the primitive gives the first and third terms of
$Q$. Integration
by parts against $x^{a-1}$ gives $-M_k(s+a)/a$ for this
primitive, with $a=t,t-l$. The boundary products have zero constant term by the
exclusions on $n$. This gives the other two terms. Moving the
line past $s$ proves \eqref{eq:mellin}.

\begin{proposition}[Even exchange]\label{prop:even}
If $n$ is even and $4\le n\le w-4$, then
\begin{equation}\label{eq:even}
 P(k,l;s,t)+P(n,w-n;t,l-t)=P(k;s)P(l;t).
\end{equation}
\end{proposition}
\begin{proof}
The functional equation of $\zeta$ gives
\begin{equation*}
 M_n(t+z)M_{w-n}(l-t-z)=(-1)^{(l-n)/2} M_k(s-z)M_l(t+z).
\end{equation*}
Indeed the quotient of the two products is
$\cos(\pi(s-z)/2)/\cos(\pi(l-t-z)/2)=(-1)^{(l-n)/2}$ since
$s+t=n$.
Apply \eqref{eq:mellin} on a line just to the left of the critical
argument in each integral and reflect the second variable. The
two contours now lie on opposite sides of $z=0$, where the
residue is $M_k(s)M_l(t)$.
The correction is the sum of residues of $F$ at $0,n-l$ minus
those at $k,n$ in the original variable. The substitution
$z\mapsto n-z$ interchanges the two pairs for the transformed
integral, so the corrections cancel with the same sign. In
$\Lambda$ coordinates the second term therefore carries the
factor $(-1)^{(l-n)/2}$. Multiplication by $i^n$ gives \eqref{eq:even}.
For $n=l$ it is shuffle, and for $n=k$ use
\eqref{eq:reflection} followed by shuffle.
\end{proof}

\subsection{The Hecke average of the even exchange}\label{sec:heckeRZ}

To make the exchange act on period polynomials, we average over
Hecke representatives. For a prime $p$ let
\begin{equation*}
 \mathcal A_p=
 \left\{\begin{pmatrix}p&0\\0&1\end{pmatrix}\right\}
 \cup\left\{\begin{pmatrix}1&a\\0&p\end{pmatrix}:
                          0\le a<p\right\}.
\end{equation*}
For $A=\left(\begin{smallmatrix}b&a\\0&d\end{smallmatrix}\right)$
in this set, replace $\G_k(\tau)$ by
$p^{k-1}d^{-k}\G_k(A\tau)$ in each integral, and denote the
resulting signed values by $P_A$. We use the same $A$ in both
factors.
The multiplier is determined by
\begin{equation*}
   \omega_k(A\tau)|A=p^{k-1}d^{-k}\G_k(A\tau)
                                      (X-\tau Y)^{k-2}\dd\tau,
\end{equation*}
where $\omega_k$ denotes the coefficient of $e_k$. In fact
$bX+aY-(A\tau)dY=b(X-\tau Y)$ and
$\dd(A\tau)=p\,d^{-2}\dd\tau$.

\begin{proposition}[Hecke exchange]\label{prop:heckeRZ}
Let $w=k+l$ and suppose that $n=s+t$ is even and $4\le n\le w-4$.
Summing over $A\in\mathcal A_p$ gives
\begin{equation}\label{eq:heckeRZ}
 \sum_A\big(P_A(k,l;s,t)+P_A(n,w-n;t,l-t)\big) =\sum_A
P_A(k;s)P_A(l;t).
\end{equation}
The right side is a rational combination of $1$ and
products of two single values of weights $k,l$.
The left side can be computed in level-one cochains.
\end{proposition}
\begin{proof}
Put $z'=n-z$, and write $M_k(u;z)$ for the Mellin transform
of $\G_k(u+ix)$ in $x$, regularised as before. For $u$
of reduced denominator $c$ its two residues at $0,k$ are
$-c_k,b_k c^{-k}$. To compute the second residue, move $u$ to
infinity.
At $0$ and $\infty$ the omitted remainders have the same
exponential decay as in \eqref{eq:mellin}, with a changed
scale. In the sum over $A$ the Mellin numerator is
\begin{align*}
 \mathcal N_p(k,l;z,z')={}&p^{w-2-n}M_k(z)M_l(z')\\
    &+p^{n-2}\sum_{a\bmod p}M_k(a/p;z)M_l(a/p;z').
\end{align*}
We claim that
\begin{equation}\label{eq:heckeFE}
 \mathcal N_p(n,w-n;z',l-z')
    =(-1)^{(l-n)/2}\mathcal N_p(k,l;z,z').
\end{equation}

Write $x=p^{-z}$, $y=p^{k-1-z}$, $b=p^{-z'}$,
$v=p^{l-1-z'}$, and set
\begin{equation*}
 E(x,y)=\frac{p(x+y-xy)-1}{p-1},\qquad
 L_k(\chi;z)=\frac{\Gamma(z)}{(2\pi)^z}
                      L(\chi,z)L(\chi,z-k+1).
\end{equation*}
For $a\ne0\bmod p$ the constant character part of
$M_k(a/p;z)$ is $E(x,y)M_k(z)$. Indeed in the unrestricted
divisor sum the terms with product prime to $p$ have
multiplier $(1-x)(1-y)$ and their average phase is
$-1/(p-1)$. The other terms have phase one.
For each nontrivial character $\chi\bmod p$ the term
is $\tau(\bar\chi)\chi(a)L_k(\chi;z)/(p-1)$,
where $\tau$ denotes the Gauss sum. These identities
follow first in a half-plane of convergence and then
by continuation in each variable separately.

Thus the multiplier of $M_k(z)M_l(z')$ in the numerator,
after dividing by the common factor $p^{w-4}$, is
\begin{equation*}
             p^2xb+\frac{1+(p-1)E(x,y)E(b,v)}{yv}.
\end{equation*}
Expanding the multiplier shows that it is invariant under
$(x,y,b,v)\mapsto(b,1/(px),1/(pv),y)$. The untwisted
identity of Proposition~\ref{prop:even} applies. In the
original numerator the remaining terms are
\begin{equation*}
 p^{n-2}\frac{p}{p-1}\sum_{\chi\ne1}
            \chi(-1)L_k(\chi;z)L_l(\bar\chi;z').
\end{equation*}
For a fixed $\chi$ the ratio
\begin{equation*}
 \frac{L_n(\bar\chi;z')L_{w-n}(\chi;l-z')}
      {L_k(\chi;z)L_l(\bar\chi;z')}
              =(-1)^{(l-n)/2}p^{n-l}
\end{equation*}
follows from the Dirichlet functional equation. In fact
the two reflected arguments are $z$ and $l-z'$ for the
same character. The Gauss factors cancel and the quotient
of the cosine factors, or of the sine factors in odd parity,
is the indicated sign. The power of $p$ changes
$p^{l-2}$ into $p^{n-2}$. This proves \eqref{eq:heckeFE}.

For $n\ne k,l$ apply \eqref{eq:mellin} separately to
each scaled translate. The four correction terms are
the signed residues of the summed numerator divided by
$z-s$ at $0,n-l,k,n$. Under $z\mapsto z'$ the first
two go to the last two of the new expression and
conversely. Thus these terms cancel and the pole at
$s$ gives the sum of products in \eqref{eq:heckeRZ}
after inserting the powers of $i$. Shuffle suffices when $n=l$.
When $n=k$, first apply reflection and then shuffle.
Reflection permutes the matrices in the sum, since
$AS=\gamma A'$ for some $\gamma\in\SL_2(\Z)$ and
$A'\in\mathcal A_p$.

The path for $P_A$ runs from $A0$ to $A\infty$ and carries the
polynomial action of $A$. The Euclidean algorithm decomposes it
into unimodular edges, each a translate of the basic edge. At the two ends a
change of cusp chart between the transported and
standard tangents is upper triangular over $\Q$.
The constant-term transport of the horizontal shift
is rational by polynomial integration, and a change
of scale does not change constant terms. Thus each single
integral is a rational combination of single values of the same
weight and $1$. For double integrals we also obtain products of
single values, one from each weight. The sum of products in
\eqref{eq:heckeRZ} is real, since the translations
$a,-a$ are paired and $n$ is even. Taking real parts
leaves only rational numbers and products of the two
imaginary singles. This proves the last assertions.
\end{proof}

\subsection{Odd exchange}
By shuffle and \eqref{eq:reflection} we may take $k\le l$ and
$n\ge w/2$. For odd $n$ put
\begin{align*}
 p&=\min(k,w-n),& a&=k-p,& A&=w-n-p,\\
 u&=1+a+A,& v&=1+n-k,& B&=n+A=u+v+p-2.
\end{align*}
Here $p\ge3$, $aA=0$, $u,v$ are even and $2\le u\le v$.
The $p-1$ choices $a+1\le s\le k-1$ are all critical on both
sides. Define
\begin{equation*}
 H_s(z)=\prod_{\substack{a<j<k\\j\ne s}}(z-j),\qquad
 \rho=(-1)^{(w-n-1)/2}(2\pi)^{1-p},\qquad \theta=x\frac{\dd}{\dd x}.
\end{equation*}
For a polynomial $H$ of degree at most $p-2$ put
\begin{align*}
 I(H)&=\int_0^\infty x^{B-1}
  \left(\G_v(ix)H(-\theta-A)\G_u(ix)-c_uc_v H(-A)\right)\dd x,\\
 R(H)&=\frac{\one_{u=2}H(a)M_v(B-1)+\one_{v=2}H(k)M_u(B-1)}{4\pi}.
\end{align*}
The auxiliary series $\G_2$ is the usual holomorphic quasimodular
Eisenstein series. Its Mellin transform has residue $-1/(4\pi)$
at $1$.

\begin{lemma}\label{lem:odd}
With these conventions,
\begin{equation}\label{eq:odd}
 \Lambda(k,l;s,t)=\one_{s<k-1}M_k(s)M_l(t)
                        -\rho\bigl(I(H_s)+R(H_s)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Reflect the factors $\zeta(z-k+1)$ and $\zeta(n-z-l+1)$ in $F$.
The two cosine factors have product
$\frac12(-1)^{(w-n+1)/2}\sin(\pi z)$. Since $l-n=A-a$,
the pair of gamma factors left to simplify is
$\Gamma(z-a)\Gamma(k-z)$. Euler's reflection formula cancels the
sine, leaving the factors $z-j$, $a<j<k$. Hence
\begin{equation}\label{eq:rzfactor}
 F(z)=\rho H_s(z) M_u(z+A)M_v(n-z).
\end{equation}
Take $a+1<c<k-1$, with $c>s$ when $s<k-1$.
Both new arguments are in the half-planes of absolute convergence.
Mellin inversion gives
\begin{equation*}
 J_c/\rho=I(H_s)-c_uH_s(-A)M_v(B)-c_vH_s(n)M_u(B).
\end{equation*}
At zero the integrand defining $I$ is $O(x^{p-3})$ and at
infinity it decreases exponentially. The four positions in the
residue description of $Q$ are now $-A,a,k,n$, with signs
$+,+,-,-$. At $-A,n$ they cancel the two constant terms.
At $a,k$ the only possible poles are the extra weight-two poles
of $M_u,M_v$, giving $-\rho R(H_s)$.
\end{proof}

\subsection{The resulting modular forms}
Write $\diff=q\,\dd/\dd q$. Expand $H(-\theta-A)$ in the basis
$x^h(\dd/\dd x)^h$, $0\le h\le p-2$. Decompose
\begin{equation}\label{eq:quasi}
 \G_v\diff^h\G_u=\sum_{b\ge0}\diff^b f_{u+v+2h-2b}.
\end{equation}
Here $f_d$ is modular of weight $d\ge4$, and for $d=2$ one
allows a multiple of $\G_2$. All coefficients are rational.
To see this, argue by descending degree in $\G_2$ in the ring
$\Q[\G_2,\G_4,\G_6]$. The highest power in $\diff^b f_d$
has nonzero coefficient times $f_d$ for $d\ge4$, and the pure
highest power comes from a derivative of $\G_2$.

A summand with $d=u+v+2h-2b$ contributes, up to rational factors,
\begin{equation}\label{eq:term}
 (2\pi)^{-j-1}\Lambda(f_d;d+j),\qquad
 j=p-2-h+b,\qquad d+2j=w-2 .
\end{equation}
In fact the multiplier after extracting $(2\pi)^{-j-1}$ from
$\rho\int_0^\infty x^{B+h-1}(-2\pi)^h(\diff^b f_d)(ix)\dd x$
is $(-1)^{(w-n-1)/2+h}\Gamma(B+h)/\Gamma(B+h-b)$.
The constant term is subtracted when $h=b=0$. Integration by
parts is legitimate at zero since $B+h-b=d+j$, and when $j=0$
the form $f_d$ is cuspidal. Indeed then $h=p-2>0$, $b=0$,
and in \eqref{eq:quasi} every other term is a derivative.
Thus the constant term vanishes. For $j\ge1$ the Eisenstein
contribution is a rational multiple of
\begin{equation*}
 \frac{\zeta(d+j)\zeta(j+1)}{(2\pi)^{d+2j+1}} .
\end{equation*}
One of the two zeta arguments is even. The terms in $\rho R(H)$
satisfy the same rule with $j=p-1$. Together with \eqref{eq:single}
this proves the inclusion of $O_w$ in the right side of
\eqref{eq:oddspace}.

\subsection{Recovering the modular \texorpdfstring{$L$}{L}-values}
\begin{lemma}\label{lem:products}
For even $d\ge8$ the products $\G_u\G_v$ with $u,v\ge4$ even
and $u+v=d$ span $M_d(\SL_2(\Z);\Q)$. For even $d\ge12$ the
brackets $u\G_u\diff\G_v-v(\diff\G_u)\G_v$, $u+v=d-2$,
$u,v\ge4$ even, span $S_d(\Q)$.
\end{lemma}
\begin{proof}
The Laurent expansion of the Weierstrass function and
$\wp''=6\wp^2-g_2/2$ express $\G_d$ as a rational combination
of the stated products. Indeed the coefficient of $z^{d-4}$
has linear multiplier $(d-2)(d-3)-12\ne0$ on the coefficient
of $z^{d-2}$ in $\wp$. The lattice Eisenstein series differ
from $\G_k$ by nonzero rational multiples of $\LL^k$.

For the cuspidal projections use the Rankin--Zagier formula
\cite[\S5, (5.1)--(5.2) and the formula following them]{Popa}.
For a normalised Hecke eigenform $f$ the Petersson pairing
with the bracket of order $m=0,1$ is a nonzero factor independent
of $f$ times $\Lambda(f;m+1)\Lambda(f;u+m)$.
The first factor in this product of periods does not vanish, by
reflection and the absolutely convergent Euler product. Rescaling
the eigencomponents of any vector orthogonal to these forms
therefore gives a cusp form $g$ whose periods at $u+m$ all
vanish.

For $m=0$ only the exponents $1,d-3$ can remain in the odd part
of the period polynomial of $g$. The $S$ relation makes this a
multiple of $X^{d-3}Y+XY^{d-3}$, which fails the $U$ relation
at $(1,1)$. For $m=1$ the even part is a multiple of
$X^{d-2}-Y^{d-2}$ plus a multiple of
$X^{d-4}Y^2-X^2Y^{d-4}$. The latter fails the $U$ relation,
as is seen from the coefficient of $X^{d-3}Y$ in the orbit sum.
The former is a coboundary. Either parity of the cuspidal period
map is injective modulo coboundaries by Eichler--Shimura
\cite{KZ}. Hence $g=0$. Rationality of the forms gives the
spanning statements over $\Q$.
\end{proof}

\begin{proof}[Proof of the converse in Theorem~\ref{thm:rz}]
Shuffle with the nonzero rational single value at $s=2$ supplies
$\zeta(a)/\pi^a$ for every odd $3\le a\le w-5$. For $w=8,10$
the last odd zeta value follows from \eqref{eq:odd}, which gives
\begin{equation*}
 P(4,4;1,2)=-\frac{\wtz(3)}{180}-\frac5{24}\wtz(5),
 \qquad
 P(4,6;1,2)=\frac{\wtz(3)}{2240}-\frac78\wtz(7).
\end{equation*}

For $p\ge3$ and even $4\le u\le v$ with $u+v+2p-2=w$,
take $k=p$ for even $p$ and $k=p+u-1$ for odd $p$, and put
$l=w-k$, $n=k+v-1$. These choices give precisely the parameters
of Lemma~\ref{lem:odd}.
The polynomials $H_s$ form the Lagrange basis up to nonzero
factors, since $H_s(j)=0$ at every other node. Thus $\rho I(H)$
belongs to $O_w$ for every $H$ of degree at most $p-2$.
For $j\ge1$ take $p=j+2$, $u+v=d$ and $H=1$.
Lemma~\ref{lem:products} recovers \eqref{eq:term} for every
form of weight $d\ge8$. In particular $d=w-4$, $j=1$ gives
$\zeta(w-3)/\pi^{w-3}$.

For $j=0$ take $p=3$, $u+v=d-2$. We obtain the Mellin integrals
of $\G_v\diff\G_u$ from the linear polynomial giving $\theta$.
Those of $\G_u\diff\G_v$ follow by subtracting from the integral
of $\diff(\G_u\G_v)$, obtained by parts from $H=1$. The brackets
in Lemma~\ref{lem:products} therefore supply all of $S_d(\Q)$.
This proves \eqref{eq:oddspace}.
\end{proof}

\begin{corollary}\label{cor:modular}
For $f\in S_d(\Q)$ and $j\ge0$ we have
\begin{equation*}
 \frac{L'(f,-j)}{2\pi}
 =(-1)^{d/2+j}j!\frac{\Lambda(f;d+j)}{(2\pi)^{j+1}}
 \in O_{d+2j+2}.
\end{equation*}
For each $r\ge3$ this number belongs to the odd-index-sum part
of $M_{w,r}$ at every even $w\ge d+2j+2+4(r-2)$.
More generally the span of the shuffle sums of $h$ odd pairs
of prescribed weights $w_1,\ldots,w_h$ equals the product of the
$h$ spaces on the right of \eqref{eq:oddspace}.
\end{corollary}
\begin{proof}
At $-j$ the pole of $\Gamma$ cancels the trivial zero of $L(f,s)$.
Apply the functional equation and Theorem~\ref{thm:rz}.
Choose $r-2$ even weights at least four summing to $w-(d+2j+2)$.
Each single value at argument two is nonzero and rational by
\eqref{eq:single}. Multiply by their product and use shuffle.
Applying shuffle to the product of the spaces in
\eqref{eq:oddspace} proves the last assertion.
\end{proof}

Corollary~\ref{cor:modular} covers the two non-critical ranges.
Theorem~\ref{thm:whichL} determines the least weight for
these values and treats the critical periods $\Lambda(f;j)$
for $1\le j\le d-1$.

\section{The dual Brunault--Zudilin method}\label{sec:heat}
Put $e(t)=\exp(\LL t)$ and $\beta_j(t)=B_j(t)/j!$. We use
the horizontal Eisenstein functions
\begin{equation}\label{eq:horizontal}
 E_j(t;\tau)=b_j(t)-\sum_{m,n\ge1} n^{j-1}
 \bigl(e(mt)+(-1)^j e(-mt)\bigr)q^{mn},
 \qquad
 b_j(t)=
 \begin{cases}
  \cot(\pi t)/(2i),&j=1,\\
  B_j/j,&j\ge2.
 \end{cases}
\end{equation}
Here $b_j(t)$ is the constant Fourier coefficient. We distinguish
it from the cusp coefficient $b_k$ of \S\ref{sec:shuffle} by
writing the argument explicitly.
Thus $E_k(0;\tau)=-2\G_k(\tau)$ for even $k\ge2$.
The residue of $E_1$ at every integer is $1/\LL$.
The cotangent term is essential in the comparison.

\subsection{Bernoulli moments and faces}
For $j\ge1$, $s\ge0$ and an auxiliary parameter $\tau_0$ set
\begin{equation*}
 F_{j,s}(x,t;\tau,\tau_0)=\sum_{\ell=0}^s
 \frac{(\tau-\tau_0)^\ell}{\ell!}\beta_{s-\ell}(t)
 E_{j+\ell}(x+t;\tau).
\end{equation*}
Denote the factor in position $i$ by $F_i$ and the same
factor with $j$ increased by one by $F_i^+$. Write $I$ for an ordered
integral on $[0,1]$ in the variables $t_i$, and $I_\infty$ for the
same expression with $E_j$ replaced by $b_j(t)$.
At $\tau=\tau_0$ one recovers the elliptic moments
$\mathrm V_{\boldsymbol j,\ssv}(\boldsymbol x;\tau_0)$ of
\cite[\S1]{Wang}.

\begin{proposition}[Dual differentiation]\label{prop:face}
On a path with no poles, or with the tangential prescription below,
one has $\partial_\tau F_i=\partial_t F_i^+$ and
\begin{align}
 \partial_\tau I(F_1,\ldots,F_r)
 &=F_r^+(1)I(F_1,\ldots,F_{r-1})
    -F_1^+(0)I(F_2,\ldots,F_r) \notag\\
 &\quad+\sum_{i=1}^{r-1}
 I(\ldots,F_i^+F_{i+1}-F_i F_{i+1}^+,\ldots).
 \label{eq:faces}
\end{align}
Consequently the moment equals
\begin{equation*}
 I_\infty\big|_{\tau=\tau_0}-
 \int_{\tau_0}^{i\infty}\left(\partial_\tau I-
                                   \partial_\tau I_\infty\right)\dd\tau .
\end{equation*}
\end{proposition}
\begin{proof}
Termwise differentiation of \eqref{eq:horizontal} gives
$\partial_\tau E_j=\partial_t E_{j+1}$. The derivatives of the
powers of $\tau-\tau_0$ account for $\beta_s'=\beta_{s-1}$.
Integrate each $t$-derivative between its two neighbours. The
two orientations at an interior face give the difference in
\eqref{eq:faces}. For poles at $0$ or $1$, first truncate the
interval. The residues of the original forms are independent of
$\tau$, and the $F_i^+$ are smooth there. Subtracting the
simple poles expresses each truncated integral as a polynomial in
the logarithms of the cutoffs plus a remainder. The remainder
tends to zero even after multiplication by any fixed powers of
these logarithms. Taking constant
terms proves the formula. Interior poles, if present, may be avoided
by fixed detours. In the level-one comparison the only possible
poles are at $0$ and $1$. The non-constant Fourier terms and their
derivatives
decay exponentially up to polynomial factors in $\tau$, proving
the last assertion.
\end{proof}

\subsection{Primitives of the individual Eisenstein forms}
To isolate the boundary terms in \eqref{eq:faces}, put
\begin{equation}\label{eq:primitive}
 V_k(X,Y;\tau)=-\frac12\sum_{j=0}^{k-2}
  \binom{k-2}{j}X^{k-2-j}(-Y)^j j!
  \int_0^1 F_{k-1-j,j+1}(0,t;\tau,0)\dd t .
\end{equation}
The auxiliary parameter $0$ is allowed since it occurs polynomially.
In the only slot with $E_1$ the factor $\beta_{k-1}$ vanishes at
both ends. Since $\beta_h(1)-\beta_h(0)=\one_{h=1}$, the boundary
difference of $F_{k-j,j+1}$ is $\tau^j E_k(0;\tau)/j!$.
Thus
\begin{equation}\label{eq:primitive2}
 \dd V_k=\G_k(\tau)(X-\tau Y)^{k-2}\dd\tau .
\end{equation}
The polynomial part at infinity is obtained from \eqref{eq:primitive}
by retaining the constant terms in \eqref{eq:horizontal}.

\subsection{Evaluating the dual primitives at the elliptic points}
\label{sec:ellipticBZ}

We work in the tensor algebra so that the cusp calculation
gives scalar equations even when the representation by
derivations has a kernel.
Let $F(\tau)$ be the ordered primitive with initial point
$\vec 1_\infty$, normalised by the polynomial part of the
moments at that cusp. More explicitly, put
\begin{equation}\label{eq:dualprimitive}
 F_\varnothing=1,\qquad
 F_{uk}(\tau)=\int_{\vec 1_\infty}^{\tau}
                      F_u(z) \dd V_k(X,Y;z).
\end{equation}
We use separate polynomial variables for each factor in
\eqref{eq:dualprimitive}. The primitive of length one is \eqref{eq:primitive} minus the
constant coefficient of its polynomial part. In higher
lengths integrate the polynomial part with zero constant
and the decreasing part from infinity, as in
\S\ref{sec:shuffle}. By \eqref{eq:primitive2}, the resulting
series satisfies
\begin{equation}\label{eq:dualautom}
              F(g\tau)|g=C_g F(\tau).
\end{equation}
Indeed, modularity and dual differentiation give the same right
differential equation on both sides. Composing paths at the
initial tangent determines the constant multiplying $F(\tau)$ on
the left.
The same construction with a constant group-like
factor $A$ on the left gives $C^A_g=(A|g)C_g A^{-1}$.
This will allow the normalisation \eqref{eq:gauge}.

The multiplier in \eqref{eq:dualautom} is the canonical
cocycle of \eqref{eq:cocycle}. In particular the horizontal
transport is \eqref{eq:tangent}, also obtained by retaining
the polynomial parts of the dual primitives at infinity.

For Lie series $x,y$ of positive length put
\begin{equation*}
       \mathfrak b(x,y)=\log(\exp(x)\exp(y))-x-y,
             \qquad L_g=\log C_g .
\end{equation*}
Write $[\,\,]_r$ for the part of tensor length $r$.
For $g=S,U$ let $N_g$ denote the average of $1,g,\ldots,g^{e-1}$
acting on the right, where $e$ is the order of $g$. The fixed
points of $S$ and $U$ are $i$ and $\exp(\pi i/3)$ respectively. At the
fixed point of $g$, multiply the primitive on the right by a
$g$-fixed series so that its logarithm $Z_g$ satisfies $N_g
Z_g=0$. We normalise independently at the two fixed points. In
length $r$ we multiply by the
exponential of the negative of the invariant component of the
logarithm in that length. This leaves all shorter terms
unchanged.

\begin{theorem}
\label{thm:dualcusp}
The dual Brunault--Zudilin primitives at the two elliptic points
have normalised logarithms given by $Z_S=-L_S/2$ and the recursion
\begin{align}
 [Z_U]_r
  &=-\tfrac13\left([L_U-\mathfrak b(Z_U|U,-Z_U)]_r\right)
                                      |(2+U),\notag\\
 L_U&=L_T|S+L_S+\mathfrak b(L_T|S,L_S).
 \label{eq:dualrec}
\end{align}
For every invariant functional $\pi$ on an ordered
tensor of $r$ slots,
\begin{equation}\label{eq:dualcusp}
 \pi\left[L_T+\mathfrak b(L_T|S,L_S)
                          -\mathfrak b(Z_U|U,-Z_U)\right]_r=0 .
\end{equation}
Apart from the known cusp term $[L_T]_r$, only lengths
less than $r$ occur in this equation.
\end{theorem}
\begin{proof}
Evaluating \eqref{eq:dualautom} at the fixed point and
performing the above normalisation gives
\begin{equation}\label{eq:dualfixed}
        C_g=\exp(Z_g|g)\exp(-Z_g).
\end{equation}
At $i$ the two exponents coincide. At $\exp(\pi i/3)$ the
operator $U-1$ on the kernel of $N_U$ has inverse
$-(2+U)/3$. This proves the first line of
\eqref{eq:dualrec} recursively, since the series
$\mathfrak b$ begins with a bracket. To compare the two expressions
for $C_U$, first apply
$S$ and then the horizontal shift by one in
\eqref{eq:dualautom}. Thus $F(U\tau)|U=(C_T|S)C_S F(\tau)$,
giving the second line. In length
$r$ an invariant kills both $Z_U|U-Z_U$ and
$L_S=Z_S|S-Z_S$. Comparing the two logarithms of
$C_U$ gives \eqref{eq:dualcusp}.
\end{proof}

For scalar relations among triple integrals we need only
\begin{equation}\label{eq:dualBCH}
 \mathfrak b(x,y)=
   \tfrac12[x,y]+\tfrac1{12}[x-y,[x,y]]
                                     \pmod{\text{length }\ge4}.
\end{equation}
In particular no triple period at $S$ is needed.
We evaluate the cusp term at infinity directly from
the polynomial parts of the moments. If $C$ has been
changed by a constant $A$, use $\log((A|T)C_T A^{-1})$
there and the same recursion at the two elliptic points.

\subsection{The cusp equation with auxiliary slots}

To treat parabolic classes and infinitesimal variations, we allow
auxiliary differentials. Every weakly holomorphic level-one
modular form $f$ of weight $m+2$, $m\ge0$
even, gives a differential made from the same moments.
Indeed write $f=P(\G_4,\G_6)/\Delta^n$, where
$\Delta$ is the normalised cusp form of weight twelve
and $P$ is homogeneous of weight $m+2+12n$. Write
$P=\G_4 P_4+\G_6 P_6$. By coefficient extraction from
the dual differentiation formula,
\begin{equation}\label{eq:dualaux}
 f(\tau)(X-\tau Y)^m\,\dd\tau
   =\frac{(X-\tau Y)^m}{\Delta(\tau)^n}
         \sum_{a=4,6}P_a(\G_4,\G_6)\,
                       [X_0^{a-2}]\dd V_a(X_0,Y_0;\tau).
\end{equation}
The numerator decomposition follows by multiplying by
a power of $\Delta$ to clear the cusp pole and using
the ring of holomorphic modular forms. For cusp forms
we may take $n=0$ and use the tangent as above.
For weakly holomorphic forms with poles we use only
ordinary base points.

\begin{lemma}\label{lem:dualaux}
The calculation \eqref{eq:dualrec}--\eqref{eq:dualcusp}
applies to any finite truncation of a group-like
cocycle satisfying \eqref{eq:cocycle} with polynomial
slots of even degrees. This includes the universal
cocycles below and their variations over the dual numbers.
\end{lemma}
\begin{proof}
For $g=S,U$ of order $e=2,3$ respectively we solve
\eqref{eq:dualfixed} by induction on the length.
Suppose that $P$ is a group-like solution of
$C_g=(P|g)P^{-1}$ through length $r-1$.
The quotient $(P|g)^{-1}C_g P$ starts with $1$
followed by a primitive term $H$ of length $r$.
Its $e$ successive transforms multiply in descending
order to $1$ by \eqref{eq:cocycle}, so $H|N_g=0$.
Choose $Z$ in $\ker N_g$ with $Z|g-Z=H$ and replace
$P$ by $P\exp Z$. This solves the equation through
length $r$. Normalise the logarithm by the invariant
right factors of \S\ref{sec:ellipticBZ}. This yields
\eqref{eq:dualrec} and \eqref{eq:dualcusp}.
All these operations are rational and the same
argument works over the dual numbers.

To realise the auxiliary cusp calculation by dual primitives, work over
$\mathbb C$ at an ordinary base point. In a finite tensor truncation
use a Lie-valued differential $\Omega$ with terms in
successive lengths and solve $\dd F=F\Omega$. Under
decomposition into $V_m$ the terms may be taken as
linear combinations of \eqref{eq:dualaux}, inserted
by equivariant maps. They are holomorphic on the upper
half-plane, so the connection is flat. We prescribe the cocycle
one length at a time. Two group-like cocycles agreeing through
length $r-1$ differ in length $r$
by an additive cocycle in the corresponding Lie
module. Every class of this module is obtained by
integrating the displayed differentials, by
Brown--Hain \cite[Theorem 1.2 and Corollaries 1.3--1.4]{BH}.
Adding such a term to $\Omega$ changes precisely that
class in length $r$, since products with positive
lengths enter later. The remaining coboundary is
obtained by changing the constant on the left of
$F$ in length $r$. The same linear construction on
the infinitesimal coefficients works over the dual
numbers. We evaluate the forms only at ordinary points, away from
their poles, and take $C_T$ to be the prescribed monodromy. The
rational cusp equations are independent of the complex choices
used for the realisation.
\end{proof}

\subsection{The bilinear term and the first variation}
For polynomial-valued additive cocycles $A,B$ define
\begin{align}
 \mathcal B(A,B)
   ={}&\tfrac12\big(A_T|S\otimes B_S-A_S\otimes B_T|S\big)
      \notag\\
     &+\tfrac16\big(A_U|U\otimes B_U-A_U\otimes B_U|U\big).
 \label{eq:dualpair}
\end{align}
When an invariant functional is specified, the same notation
denotes the contraction.

\begin{proposition}\label{prop:dualpair}
In length two the cusp equation is
$\pi([L_T]_2+\mathcal B(z,z))=0$, with $z=[C]_1$.
Suppose a deformation fixes the terms below length $r$,
$r\ge2$, and fixes the cusp through length $r+1$.
Then $A=\diff[C]_r$ is an additive cocycle, $A_T=0$, and
\begin{equation}\label{eq:dualvariation}
        \pi\big(\mathcal B(z,A)+\mathcal B(A,z)\big)=0
\end{equation}
on each ordered tensor of length $r+1$. The first term splits the
word after its first letter and the second splits it before its
last letter.
\end{proposition}
\begin{proof}
For the linear term $v=[Z_U]_1$ one has $v|U=v+z_U$
and $v=-(2z_U+z_U|U)/3$. Thus the quadratic term at $\exp(\pi i/3)$ is
$\tfrac12[v|U,-v]=[z_U,z_U|U]/6$.
For the product $U=TS$ the quadratic term is
$[z_T|S,z_S]/2$. Their difference is \eqref{eq:dualpair}.
Under the stated deformation
$\diff[L_g]_r=\diff[C_g]_r=A_g$ and
$\diff[Z_U]_r=-(2A_U+A_U|U)/3$ since the lower
terms are fixed. In length $r+1$ all differentiated
brackets with at least three entries vanish. The two
possible placements in the quadratic term give
\eqref{eq:dualvariation}. Additivity follows by
differentiating \eqref{eq:dualautom} on a product of
two modular substitutions.
\end{proof}

\begin{lemma}\label{lem:dualperfect}
Let the two slots be $V_m$, $m>0$ even, with their
invariant pairing $\langle\, ,\,\rangle$. For $v|T=v$
and $\partial v(g)=v|g-v$ one has
\begin{equation}\label{eq:dualboundary}
 \mathcal B(\partial v,z)=-\langle v,z_T\rangle,\qquad
 \mathcal B(z,\partial v)=\langle z_T,v\rangle.
\end{equation}
On cocycles with zero tangent the form descends to a
nondegenerate alternating form on parabolic cohomology.
\end{lemma}
\begin{proof}
The $S$ part of the first pairing is
$-\langle v,z_T-z_T|S\rangle/2$ and the $U$ part is
$\langle v,z_U|U\rangle/2$ by the order-three equation.
Since $v|U=v|S$ and $z_U=z_T|S+z_S$, the latter is
$-\langle v,z_T+z_T|S\rangle/2$. This gives the first
formula, and the other follows by alternation.

If both tangents vanish, then $A_S=A_U$ and $B_S=B_U$ in
$\W(V_m)$. The pairing becomes
\begin{equation*}
  \tfrac16\langle A_S|U-A_S|U^2,B_S\rangle =\langle
p_S-p_U,B_S\rangle,\qquad p_S=-A_S/2,\quad p_U=-(2A_S+A_S|U)/3 .
\end{equation*}
These are precisely the linear terms at the two elliptic points
in \eqref{eq:dualrec}. If the pairing vanishes for all $B_S$,
then $p_S-p_U\in V_m^S+V_m^U$, the annihilator
of $\W(V_m)$. Adding suitable fixed vectors to the two primitives
therefore makes them equal to a common vector $p$.
It satisfies $p|S-p=p|U-p=A_S$, so $p|T=p$ and the
cocycle is $\partial p$. Conversely such a cocycle
pairs to zero by \eqref{eq:dualboundary}. This proves
nondegeneracy directly.
\end{proof}

\subsection{Transference in tensor coordinates}
In Brown's tensor coordinates the cusp equation gives the
following relation. In the subsequent reductions we use the cusp
equation directly.

\begin{corollary}[Brown's transference relation]\label{cor:transfer}
For an invariant functional $\pi$ on a word $w'$ write
\begin{equation*}
 h(A,B)=\tfrac13(A_U+A_{U^2})|U\otimes B_U
                      +(A_T-\tfrac12 A_S)|S\otimes B_S .
\end{equation*}
Then
\begin{equation*}
 \pi\left(C(w')_T+\sum_{uv=w'} h(C(u),C(v))\right)=0
\end{equation*}
with both factors of each cut non-empty.
\end{corollary}
\begin{proof}
Use the inverse primitive at each elliptic point.
The equation for its value is $(J_g|g)C_g=J_g$ by
\eqref{eq:dualautom}. One can take
$J_g=e^{-1}\sum_{a=0}^{e-1} C_{g^a}$, by averaging,
where $e$ is the order of $g$. Extract the word $w'$
and apply $\pi$. The terms involving $J_g(w')$ cancel
and give
\begin{equation*}
       \pi C_g(w')=-\sum_{uv=w'}
                         \pi(J_g(u)|g\otimes C_g(v)).
\end{equation*}
Substitute the two values into $C_U=(C_T|S)C_S$.
This gives \cite[Theorem 8.6]{BrownMMV} in the tensor algebra,
before we apply the derivation representation to the dual
moments.
\end{proof}

\subsection{Summing the collision terms}
We now use the completed free Lie algebra on $a,b$ and its completed
enveloping algebra $\Q\langle\!\langle a,b\rangle\!\rangle$.
Write
\begin{equation*}
 A_j=\ad(b)^j a,\qquad Q=[b,a],\qquad
 F=a+\sum_{j\ge1}\frac{E_j(t;\tau)}{(j-1)!}A_j,\qquad
 H=\sum_{j\ge1}\frac{E_{j+1}(t;\tau)}{(j-1)!}A_j .
\end{equation*}
An occurrence of $a\,\dd t$ inserts an ordinary integration.
For instance $h$ such slots in a gap $(t_i,t_{i+1})$ give
$(t_{i+1}-t_i)^h/h!$. Expanding in these gap monomials gives
all polynomial weights in the $t_i$, including the Bernoulli
moments. This identifies the coefficients of the ordered series
with the integrals in Proposition~\ref{prop:face} at $x_i=0$.
We must therefore account for collisions in every length.

Let $Y_{u,v}$ denote transport of $F\dd t$, so
$\partial_vY_{u,v}=Y_{u,v}F(v)$. Set $R=Q/\LL$ and
\begin{equation}\label{eq:A}
 A(\tau)=\lim_{\eta_0\downarrow0}
  e^{R\log(2\pi\eta_0)}Y_{\eta_0,1-\eta_0}
                                 e^{-R\log(2\pi\eta_0)} .
\end{equation}
Subtracting the poles at $t=0$ and $t=1$ gives this limit
coefficient by coefficient. The choice $2\pi\eta_0$ fixes the
tangents in the
coordinate $z=e(t)$. Since $\partial_\tau F=\partial_t H$ and
$H_0=H(0)=H(1)$, differentiating $A$ inserts
\begin{equation}\label{eq:collision}
 [H-H_0,F]\dd t
\end{equation}
in all possible slots. Indeed
$\partial_t(Y_{u,t}(H-H_0)Y_{t,v})$ has middle factor
$\partial_t H-[H-H_0,F]$. The boundary errors are
$O(\eta_0(1+|\log\eta_0|)^D)$ through any fixed degree $D$.

Use Saad's derivations
\begin{align*}
 \eps_k^\vee(a)&=\ad(a)^k b,\\
 \eps_k^\vee(b)&=\frac12\sum_{j=0}^{k-1}(-1)^j
       [\ad(a)^j b,\ad(a)^{k-1-j}b]\qquad(k\ge0\text{ even}).
\end{align*}
Put $\rho_0(a)=b$, $\rho_0(b)=-a$, $\sigma=\rho_0^{-1}$ and
$\eps_k=\rho_0\eps_k^\vee\rho_0^{-1}$. In particular
$\eps_0^\vee=b\partial_a$, $\eps_0=-a\partial_b$ and
$\eps_2=\eps_2^\vee=\ad Q$. The alternating sum telescopes
on applying $\ad(a)$, so all these derivations annihilate $Q$.

\begin{lemma}\label{lem:collision}
The collision terms sum to the action of a derivation on $F$.
More precisely,
\begin{equation}\label{eq:derivation}
 [H-H_0,F]=\left(\eps_0-
  \sum_{\substack{k\ge2\\ k\ {\rm even}}}
               \frac{E_k(0;\tau)}{(k-2)!}\eps_k\right)F .
\end{equation}
\end{lemma}
\begin{proof}
Introduce the Laurent series
\begin{align*}
 f(t,x;\tau)&=\frac1x+\sum_{j\ge1}E_j(t;\tau)\frac{x^{j-1}}{(j-1)!},\\
 g(x)&=\lim_{t\to0}\left(f(t,x;\tau)-\frac1{\LL t}\right),
 &p(x)&=-g'(x).
\end{align*}
For $z=e(t)$ its Fourier expression is
\begin{equation*}
 f(t,x;\tau)=\frac1{\exp x-1}+\frac z{z-1}
        -\sum_{m,n\ge1}(z^m e^{nx}-z^{-m}e^{-nx})q^{mn}.
\end{equation*}
Summing the geometric series in $n$ and reindexing $m$ shows
that in $x$ the periods $\LL,\LL\tau$ have multipliers $1,z^{-1}$,
with simple poles only on the period lattice. Summing first in
$m$ gives multipliers $1,e^{-x}$ for the periods $1,\tau$ of $t$.
In particular $g(x+\LL\tau)=g(x)-1$, and $p$ is even and elliptic.
For fixed real $0<t<1$ abbreviate $f(t,x;\tau)$ to $f(x)$. Then
\begin{equation}\label{eq:fay}
 f'(x)f(y)-f(x)f'(y)=(p(y)-p(x))f(x+y).
\end{equation}
Indeed the principal parts agree at $x=0$, and $p(-y)=p(y)$
removes the pole at $x=-y$. The difference is entire and bounded
by the unitary multipliers. The multiplier $z^{-1}\ne1$ forces
the constant to vanish. This is the generating form of the
two-variable collision identity used in \cite[\S2]{Wang}.

Encode $A_i A_j$ by $x^iy^j$ and a single $A_j$ by $x^j$.
Here $\ad(b)$ on a product is multiplication by $x+y$.
The two single series $F,H-H_0$ correspond to $xf(x)$ and
$x(f'(x)+p(x))$. From the alternating sum defining $\eps_k$
one obtains
\begin{equation*}
 \eps_k(A_j)\ \longleftrightarrow\
 x^{k-1}y^j-y^{k-1}x^j+
              (xy^{k-1}-yx^{k-1})(x+y)^{j-1}.
\end{equation*}
For $j=0$ this is $(x^k-y^k)/(x+y)$. The induction step
uses $\eps_k(b)=-A_k$ and $A_{j+1}=[b,A_j]$. The expression
also holds for $k=0$ after cancellation. In the linear combination
in \eqref{eq:derivation} the powers $x^{k-1}$ sum to $xp(x)$.
After division by $xy$ the asserted equality is exactly
\eqref{eq:fay}. Decoding the coefficients proves the identity.
\end{proof}

\section{An analytic form of Hain's comparison}\label{sec:hain}

For a Lie element $D$ put
\begin{equation*}
 \mathcal P_D(v)=\frac{\ad D}{\exp(\ad D)-1}v,\qquad P_b=\mathcal P_b(a).
\end{equation*}
The subscript distinguishes the Lie element $P_b$ from the values
$P(\kk;\ssv)$. Let $\Phi(X,Y)$ denote the chronological
transport from $0$ to $1$ of
\begin{equation*}
 \frac1{\LL}\left(X\frac{\dd z}z+Y\frac{\dd z}{z-1}\right)
\end{equation*}
with unit tangents towards the interval. The coefficient of the
binary word $10^{v_1-1}\cdots10^{v_d-1}$ in $\Phi$ is
$(-1)^d\wtz(\vv)$ for $v_d\ge2$. The remaining coefficients
are given by shuffle regularisation with both one-letter
coefficients zero. Write
\begin{align}
 \alpha&=e^{Q/2}\Phi(P_b,Q)^{-1}e^{P_b}\Phi(P_b,Q)e^{Q/2},
 \label{eq:alpha}\\
 \beta&=e^{-Q/2}\Phi(P_b,Q)^{-1}e^{-b}\Phi(-P_b-Q,Q).
 \label{eq:beta}
\end{align}
In \eqref{eq:alpha} and \eqref{eq:beta} the substitution
$x_0\mapsto P_b$, $x_1\mapsto Q=-[a,b]$
is Hain's morphism \cite[\S\S12,16--18]{Hain},
\cite[Definition 8.1]{Saad}.

Put $D_{k,j}=\ad(\eps_0^\vee)^j\eps_k^\vee$ and
\begin{equation}\label{eq:letter}
 d_{k,s}=\frac{2D_{k,k-1-s}}{(k-2)!(k-1-s)!}.
\end{equation}
We compose operators in the usual order, so the first form along
the path acts first.

\begin{theorem}\label{thm:comparison}
Define
\begin{equation}\label{eq:transport}
 \U=1+\sum_{r\ge1}\ \sum_{\kk,\ssv}
 P(\kk;\ssv)\,d_{k_r,s_r}\cdots d_{k_1,s_1}
\end{equation}
over all level-one words. Then
\begin{equation}\label{eq:compare}
  e^{\eps_2/4}\U(\sigma\beta)=\alpha^{-1}.
\end{equation}
Equivalently, if $\psi=\sigma\log\beta$ and
$\chi=-e^{-\eps_2/4}\log\alpha$, then $\U\psi=\chi$.
The two finite parts computed by dual differentiation determine
$\U$ uniquely among automorphisms tangent to the identity fixing $Q$
whose logarithms have strictly positive shifts in both letters.
\end{theorem}

\subsection{The differential equation}
Let $\eta(\tau)=q^{1/24}\prod_{m\ge1}(1-q^m)$ be the Dedekind
eta function. Use its logarithm given by the product. Set
\begin{equation*}
 B(\tau)=e^{-\tau\eps_0}
        \exp\left(\frac{\log(\eta(\tau)^2)}{\LL}\eps_2\right)A(\tau).
\end{equation*}
As the derivations fix $Q$, \eqref{eq:collision} and
Lemma~\ref{lem:collision} give
\begin{equation*}
 A'=\left(\eps_0-\sum_{k\ge2,\ k\ {\rm even}}
                \frac{E_k(0;\tau)}{(k-2)!}\eps_k\right)A .
\end{equation*}
Now $\partial_\tau\log(\eta^2)/\LL=E_2(0;\tau)$, and $\eps_2$
is central among the displayed derivations. The other change of
variables sends $b$ to $b+\tau a$. In the irreducible
$\mathfrak{sl}_2$-module generated by $\eps_k^\vee$ one has
\begin{equation*}
 e^{-\tau\ad\eps_0}\eps_k
  =\sum_{j=0}^{k-2}\frac{\tau^{k-2-j}}{j!}D_{k,j}.
\end{equation*}
Indeed $\eps_k^\vee$ is killed by $\ad\eps_0$ and has weight
$k-2$ for $a\partial_a-b\partial_b$, as follows on $a,b$ from
its definition. The formula is the expansion of $(X+\tau Y)^{k-2}$
with $Y^{k-2}$ corresponding to $\eps_k^\vee$.
Consequently
\begin{equation}\label{eq:Bode}
 B'=\sum_{k\ge4,\ k\ {\rm even}}\sum_{s=1}^{k-1}
             \tau^{s-1}\G_k(\tau)d_{k,s}B .
\end{equation}
The operator $d_{k,s}$ raises the numbers of $a$'s and $b$'s by
$(s,k-s)$. All computations therefore terminate in bounded degree.
The regularised transport in \eqref{eq:Bode} from $0$ to $i\infty$
is exactly \eqref{eq:transport}.

\subsection{The cusp at infinity}
Along $\tau=iy$ the non-constant Fourier terms vanish exponentially
at infinity. Put $z=e(t)$. The limiting form $F\dd t$ is
\begin{equation}\label{eq:KZ}
 \frac1{\LL}\left(P_b\frac{\dd z}z+Q\frac{\dd z}{z-1}\right).
\end{equation}
Formula \eqref{eq:KZ} follows by expanding $P_b=a-Q/2+\cdots$ and using
$b_1(t)=z/(z-1)-1/2$. The constant part of the outer
automorphisms defining $B$ is the identity. The circle starts in
the direction $-i$ in the coordinate $1-z$ and ends in the
direction $+i$. Deforming to the real segment gives a positive
quarter turn at each end and one positive circuit of $0$.
The constant term in $y$ is therefore
\begin{equation}\label{eq:Binfty}
 B_\infty=e^{Q/4}\Phi(P_b,Q)^{-1}e^{P_b}\Phi(P_b,Q)e^{Q/4}
           =e^{-Q/4}\alpha e^{-Q/4}.
\end{equation}
Using $1/z$ instead, the circle is clockwise, both quarter turns
are negative and the residue at zero becomes $-P_b-Q$. Thus
\begin{equation}\label{eq:hex}
 \alpha=\Phi(-P_b-Q,Q)^{-1}e^{P_b+Q}\Phi(-P_b-Q,Q).
\end{equation}

\subsection{The cusp at zero}
At zero the comparison depends on both the choice of tangent and
the order of multiplication. Write $r_0=-1/\tau=i/y$ and $q'=e(r_0)$.
The two multiplier formulae in Lemma~\ref{lem:collision} imply
\begin{equation*}
 f(t,x;\tau)=r_0 e^{r_0tx}f(r_0t,r_0x;r_0).
\end{equation*}
Indeed the two sides as functions of $t$ have the same poles,
residues at zero and multipliers. Their difference is an entire
$1$-periodic function with multiplier $e^{-x}$ under $\tau$,
so all its Fourier coefficients vanish for generic $x$.
Comparing powers of $x$ for $0<t<1$ gives
\begin{align}
 r_0^{-j}E_j(t;\tau)
  =\frac{B_j(t)}j-\sum_{m\ge1,\ n\ge0}
   \big(& (n+t)^{j-1}e(mr_0(n+t))\notag\\
      &+(-1)^j(n+1-t)^{j-1}e(mr_0(n+1-t))\big).
 \label{eq:vertical}
\end{align}
In particular this calculation also accounts for the pole when
$j=1$.

After the substitution $b\mapsto b+\tau a$ set
\begin{equation*}
 D=r_0 b-a,\qquad X_0=\mathcal P_D(b),\qquad z=e(r_0t),\qquad z'=q'/z .
\end{equation*}
The Bernoulli term in \eqref{eq:vertical} sums to
$e^{t\ad D}\mathcal P_D(a)$. For transport starting at $0$, replace the
solution $Y(t)$ by $Y(t)e^{tD}$. This adds $D$ and conjugates
the connection by $e^{-tD}$. Since $D+\mathcal P_D(a)=r_0 X_0$, the
new coefficient of $\dd t$ is
\begin{equation}\label{eq:halves}
 r_0 X_0-r_0\sum_{n\ge0}\frac{zq'^n}{1-zq'^n}e^{n\ad D}Q
  +r_0\sum_{n\ge0}\frac{z'q'^n}{1-z'q'^n}e^{-(n+1)\ad D}Q .
\end{equation}
To recover the original solution we multiply on the right by
$e^{-D}$. On $0<t\le1/2$ keep the constant and $n=0$ in the
first sum. On $1/2\le t<1$ keep the constant and $n=0$ in the
second sum. Move $e^{-D}$ to the midpoint by conjugating the
second transport by $e^D$. Since $e^{\ad D}X_0=X_0+Q$, the two
forms are precisely
\begin{equation*}
 \frac1{\LL}\left(X_0\frac{\dd z}z+Q\frac{\dd z}{z-1}\right),
 \qquad
 \frac1{\LL}\left((-X_0-Q)\frac{\dd z'}{z'}
                                  +Q\frac{\dd z'}{z'-1}\right).
\end{equation*}
At the midpoint both coordinates equal $\exp(\LL r_0/2)$.
The factors there multiply to
\begin{equation*}
 e^{r_0 X_0/2}e^{-D}e^{r_0(X_0+Q)/2}=e^{r_0X_0}e^{-D}.
\end{equation*}

Near $t=0$ and $t=1$, respectively, we have $1-z\sim2\pi t/y$ and
$1-z'\sim2\pi(1-t)/y$. Relative to the unit tangents of $\Phi$,
\eqref{eq:A} therefore conjugates by $\exp(R\log y)$.
The transformation law of $\eta$ gives
\begin{equation*}
 \frac{\log(\eta(iy)^2)}{\LL}
       =\frac{r_0}{12}-\frac{\log y}{\LL}+O(e^{-2\pi/y}).
\end{equation*}
The logarithms cancel, leaving the following expression for $B$
up to an exponentially small error,
\begin{equation}\label{eq:Basy}
 e^{r_0\eps_2/12}
 \left(\Phi(X_0,Q)^{-1}e^{r_0 X_0}e^{-D}\Phi(-X_0-Q,Q)\right).
\end{equation}
In each degree \eqref{eq:Basy} is polynomial in $r_0$.
Evaluating this polynomial at $r_0=0$ gives
\begin{equation}\label{eq:Bzero}
 B_0=\Phi(\mathcal P_{-a}(b),Q)^{-1}e^a\Phi(-\mathcal P_{-a}(b)-Q,Q)
        = e^{Q/2}\rho_0\beta .
\end{equation}

Through any fixed degree $d$ the omitted terms of
\eqref{eq:halves} on each half are bounded by
$C_d(1+y^{-1})^{d+1}e^{-\pi/y}$. The factors $e^{n\ad D}$ are
polynomials in $n,D$ in this range and the resulting geometric
sums give the stated bound. After subtracting $R/t$ at $t=0$, the
retained coefficient is bounded by a polynomial
in $1/y$, by boundedness of $(e^x-1)^{-1}-x^{-1}$ for $x>0$.
The same estimate holds at $t=1$. In fixed
degree the gauge $t^R$ removes the pole at the cost of powers of
$\log t$, all of which are absolutely integrable.
Expanding the difference of the two transports with one omitted
factor now bounds it by a polynomial in $1/y,|\log y|$ times
$e^{-\pi/y}$. The same argument in $z$ near zero bounds the
error from using the tangential solution at the midpoint. At
infinity the estimate follows directly from \eqref{eq:horizontal}
after the identical pole subtraction. These bounds justify
the constant-term operations at both cusps.

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
The local transports of \eqref{eq:Bode} have only non-negative
powers of the large cusp parameter and decreasing errors. Taking
independent constant terms therefore gives $\U B_0=B_\infty$.
Let $J$ negate $a,b$. It fixes $Q$, commutes with $\U$ and sends
$P_b$ to $-P_b-Q$. By \eqref{eq:alpha} and \eqref{eq:hex},
$J\alpha=e^{Q/2}\alpha^{-1}e^{Q/2}$. Apply $J$ to
\eqref{eq:Bzero} and \eqref{eq:Binfty}, using $J\rho_0=\sigma$.
One obtains
\begin{equation*}
 e^{Q/2}\U(\sigma\beta)=e^{Q/4}\alpha^{-1}e^{Q/4}.
\end{equation*}
This is \eqref{eq:compare} because $\eps_2=\ad Q$.

For uniqueness write $D_*=\log\U$. It is a derivation fixing $Q$.
The linear term of $\psi$ is $-a$. At any positive shift $(A,B)$,
the equation $e^{D_*}\psi=\chi$ determines $D_{*,A,B}(a)$ from
smaller total shifts. Then
\begin{equation}\label{eq:centralizer}
 [D_{*,A,B}(b),a]=-[b,D_{*,A,B}(a)] .
\end{equation}
The centraliser of $a$ in the free Lie algebra is $\Q a$.
Indeed a homogeneous associative polynomial commuting with $a$
is a multiple of a power of $a$, by comparing initial and final
letters. Only $a$ is primitive among these powers. This proves
uniqueness and gives a recursion over $\Q$.
\end{proof}

\subsection{Saad's normalisation}
Saad's map \cite[Proposition 6.10]{Saad} on the polynomial letters is
\begin{equation}\label{eq:mu}
 \mu(e_k X^jY^{k-2-j})=\frac{2(k-2-j)!}{((k-2)!)^2}D_{k,j}.
\end{equation}
It is $\SL_2$-equivariant, with $X,Y$ corresponding to $b,a$
for the action by substitution on derivations. On words we extend
it by ordinary composition. The antipode reverses a word of
length $r$ and multiplies it by $(-1)^r$. Combining this with
\eqref{eq:coordinate} gives exactly
\begin{equation}\label{eq:logmu}
 \U=\mu(\overline{C_S}^{\, -1}),\qquad
 \log\U=-\mu(\overline{L_S}).
\end{equation}
Here the bar multiplies the numerical $P$ by $(-1)^{|\ssv|}$.
Indeed each slot contributes the sign
$(-1)^{1+s+s-1}=1$, and the binomial converts \eqref{eq:mu}
to \eqref{eq:letter}.

In de Rham coordinates rescale $a\mapsto a/\LL$, $b\mapsto b$.
Both Hain residues acquire the factor $\LL^{-1}$, and
$S^\mm(a,b)=(-\LL^{-1}b,\LL a)$ becomes $\sigma$.
The central term $\exp((\LL/8)\mu(e_2))$ becomes
$\exp(\eps_2/4)$ since $\mu(e_2)=2\eps_2$.
Thus \eqref{eq:compare} is the explicit analytic form of
\cite[(8.5), Lemma 8.5 and Corollary 11.9]{Saad}.
Dual differentiation and the two cusp calculations prove the
numerical identity. For the length filtration we will use the
comparison of Hodge periods.

\subsection{Recovering multiple zeta values by depth}
Inverting the comparison at the two cusps gives a recursive proof
of the numerical inclusion in Saad's theorem \cite[Theorem
9.1]{Saad}. The recursion bounds weight and length
simultaneously.

\begin{theorem}\label{thm:saad}
For every convergent index $\vv$ of weight $n$ and depth $d$,
\begin{equation}\label{eq:saad}
 \frac{\zeta(\vv)}{(2\pi)^n}\in\M_{n+d,d}.
\end{equation}
In particular the weight bound is $n+d-1$ if $n+d$ is odd.
An inverse at each step is obtained by solving the rational
linear system $K\mapsto [a,K(a,[b,a])]$ in a fixed bidegree.
\end{theorem}
\begin{proof}
Write $K=\log\Phi$ and $K_{n,d}$ for the part with $n$ letters
in all, $d$ of them the second letter. Every nonzero term has
$1\le d<n$ by the tangent convention. We prove inductively in
$(n,d)$, in lexicographic order, that the coefficients of $K_{n,d}$
belong to the $\Q(i)$-span of $\M_{n+d,d}$. Once this is proved,
we exponentiate, apply shuffle and take the real part after
multiplying by $i^n$.

Consider the component of $\log B_\infty$ with $n+1$ letters
$a$ and $d$ letters $b$. By \eqref{eq:Binfty} the middle
exponential has logarithm $\exp(-\ad K(P_b,Q))P_b$.
Every residue has one $a$, and the second residue $Q$ also has
a $b$. There is at least one residue outside the associators.
Thus the sums of the weights and depths of the $K$ factors
are at most $n$ and $d$. The only term requiring $K_{n,d}$ is
\begin{equation*}
 [a,K_{n,d}(a,Q)] .
\end{equation*}
All other terms are known by induction with the required bounds.
This linear operator is injective. With $b>a$ the leading words
of $a,Q$ are $a,ba$, which admit unique parsing, and no nonzero
polynomial in their image with $d>0$ commutes with $a$.

It remains to compute the indicated component of $\log B_\infty$.
The two circle calculations \eqref{eq:Binfty} and \eqref{eq:hex}
give $J B_\infty=B_\infty^{-1}$. Thus the component is zero
if $n+d$ is odd. Otherwise use $\log B_\infty=\U\log B_0$.
In a term of shift $(A,B)$ of $\U$, its modular weight is
$A+B$ and its length is at most $B$. By \eqref{eq:Bzero} each
residue in the two associators of $B_0$ contains exactly one
$b$, and $Q$ also contains an $a$. The needed coefficient of
$\log B_0$ therefore involves factors of total weight $d-B<n$
and total depth at most $n+1-A$. When there is no such factor
the coefficient is rational. Also $\log B_0$ vanishes at $a=0$,
so $A\le n$. Induction and shuffle give length at most
$B+(d-B)=d$ and modular weight at most
\begin{equation*}
 A+B+(d-B)+(n+1-A)=n+d+1 .
\end{equation*}
The modular weight is even and $n+d$ is even. Hence it is at
most $n+d$. This proves the induction, including the initial
case, and yields \eqref{eq:saad}.
\end{proof}

\section{Coradical symbols and the all-one values}\label{sec:corad}

\subsection{A deletion rule in every length}
Take the holomorphic Hodge-period coefficients of the canonical
cocycle of Brown \cite[Lemma 15.5 and \S22]{BrownMMV}, with the
Tate rescaling of \eqref{eq:coordinate}. Thus $P^\mm$ has period
$P$. We use the associated graded of $C$, with
$\zeta^\mm(2a+1)$ mapping to $f_{2a+1}$. Our word order is that of
\cite[Lemma 12.3]{Saad}. In particular the operator dual to the
first letter of an $f$-word acts first on the coefficient function.
Only the top symbol will be used on the full space of Hodge periods.

For even $m\ge4$ put
\begin{equation*}
 \gamma_m=-\frac{(m-2)!}{2},\qquad B_m^*=\gamma_m e_mY^{m-2}.
\end{equation*}
Define an $\SL_2$-equivariant derivation $\delta_m$ of the tensor
algebra as follows. For $p\in V_{h-2}$ put $l=h+m-2$ and
\begin{equation}\label{eq:delta}
 \delta_m(e_h p)=\gamma_m\,\frac{c_l}{c_h}\frac{h-1}{l-1}
   [e_l,e_m]\left(p(X_1,Y_1)(X_1Y_2-Y_1X_2)^{m-2}\right).
\end{equation}
Here $[e_l,e_m](p_1p_2)$ means the commutator
$[e_l p_1(X,Y),e_m p_2(X,Y)]$, extended linearly.
Set
\begin{equation*}
 \mathcal R_m(A)=(B_m^*|S)A-A B_m^*+\delta_m(A).
\end{equation*}
Each summand raises tensor length by one. On dual words the first
deletes the initial letter, the second deletes the final letter
and the third merges two adjacent letters.

\begin{theorem}\label{thm:corad}
Write $[\,\kk;\ssv\,]$ for the monomial extraction in
\eqref{eq:coordinate}. For $r$ letters the highest possible symbol is
\begin{equation}\label{eq:symbol}
 \gr^C_r P^\mm(\kk;\ssv)=
 \sum_{m_1,\ldots,m_r}
 \frac{[\kk;\ssv]\mathcal R_{m_1}\cdots\mathcal R_{m_r}(1)}
      {\lambda(\kk;\ssv)}
 \,\widehat f_{m_1-1}\cdots\widehat f_{m_r-1},
\end{equation}
where the products of $f$'s on the right are words. Only
$\sum m_i\le w$ occurs, and the symbol vanishes if
$|\ssv|\not\equiv r\pmod2$. For all-one arguments,
\begin{equation}\label{eq:all1top}
 \gr^C_r P^\mm(\kk;1^r)=
       \left(\prod_{i=1}^r\gamma_{k_i}\right)
       \widehat f_{k_1-1}\cdots\widehat f_{k_r-1}.
\end{equation}
\end{theorem}

\begin{proof}
By Proposition 22.1 and Theorem 22.2 of \cite{BrownMMV}, a word
of length $r$ has coradical degree at most $r$. To contribute to
degree $r$, each infinitesimal action must lower length by one.
This excludes the cuspidal terms and leaves only the Tate
generators. By \cite[\S10 and Theorem 16.9]{BrownMMV}
such an infinitesimal automorphism is a pair consisting of an
inner part and an equivariant derivation. In the action on an
edge $g$ its terms that raise tensor length by one are
\begin{equation*}
 (B|g)C_g-C_gB+\delta(C_g).
\end{equation*}
Indeed conjugation by $1+B$ in the right semidirect product puts
$1+B|g$ on the left and $1-B$ on the right. For the letter
$\widehat f_{m-1}$ the linear part $B$ is a multiple of
$e_mY^{m-2}$. Its coefficient is $\gamma_m$ by the one-letter
calculation \eqref{eq:single}, or equivalently
\cite[\S11, Lemma 12.3 and Remark 12.4]{Saad}. Rescaling the Tate letter
by $\LL^{1-m}$ removes the same power from its coefficient.
To determine the effect on interior indices we compute the
derivation.

The tangent $C_T$ has rational coefficients. Its degree-one
term is
\begin{equation*}
 T_1=\int_0^1 \exp(tY\partial_X)\left(\sum_{h\ge4}
                         c_h e_h X^{h-2}\right)\dd t
\end{equation*}
with $h$ even. In tensor length two the vanishing of the action
on $C_T$ gives $\delta(T_1)=[T_1,B]$ modulo the image of the
diagonal $Y\partial_X$. A possible inner term of length two gives
a difference under $T$, which is zero in this quotient. The
integral in $T_1$ can likewise be replaced by its integrand at
zero. In an irreducible module the quotient by $Y\partial_X$
is represented uniquely by its highest vector. Project
$X_1^{l-2}Y_2^{m-2}$ to this complement. For $l<m$ the result
is zero. For $l\ge m$ it is
\begin{equation*}
 \frac{l-m+1}{l-1} X_1^{l-m}(X_1Y_2-Y_1X_2)^{m-2}.
\end{equation*}
To see the coefficient, give $X^{d-j}Y^j$ squared norm
$\binom dj^{-1}$ with distinct monomials orthogonal.
Then $X\partial_Y$ is adjoint to $Y\partial_X$.
The unscaled vector displayed above has squared norm
$\sum_{j=0}^{m-2}\binom{m-2}j/\binom{l-2}j=(l-1)/(l-m+1)$
and inner product one with the original monomial.
When $l=m$ the commutator vanishes. Equivariance now
gives \eqref{eq:delta} for $h=l-m+2$.

Applying the successive dual actions to the coefficient function
and finally taking the length-zero term gives \eqref{eq:symbol}.
A multiplication term raises modular weight by $m$, and a
derivation term by $2m-2$. The increments in $|\ssv|$ are $1$
or $m-1$, always odd. For $1^r$ every step must have increment
one, so only the first term in $\mathcal R_m$ can occur. This
proves \eqref{eq:all1top}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:coradintro}]
Every word on the right of \eqref{eq:symbol} occurs separately
in \eqref{eq:all1top}. Distinct odd words are independent in
the associated graded of the mixed Tate period algebra
\cite[Theorem 3.3]{BrownDI}. Writing $m_i=2a_i+2$ turns the
condition $\sum m_i\le2n$ into $\sum a_i\le n-r$ with $a_i\ge1$.
There are $\binom{n-r}{r}$ such ordered tuples. Taking the
difference at consecutive weights gives the second assertion.
\end{proof}

\subsection{Normalisation and exact corner equations}
Let $\zeta^\mm_{v_1,\ldots,v_r}$ be any of Brown's representatives
with leading word $f_{v_1}\cdots f_{v_r}$ in odd indices
\cite[Definition 3.4]{BrownDI}. Formula \eqref{eq:all1top} gives
\begin{equation}\label{eq:conj2}
 (2\pi)^{w-r}\Lambda(\kk;1^r)
 \equiv \frac{(-1)^{w/2-r}}{2^r}
       \prod_i(k_i-2)!\;\zeta_{k_1-1,\ldots,k_r-1}
 \pmod{\per(C_{r-1})}.
\end{equation}
More precisely the congruence of lifts is obtained by multiplying
$P^\mm$ by $(-1)^{w/2}\LL^{w-r}$, and $C_{r-1}$ allows Tate
twists. The factorial here is $(2a_i)!$ for $k_i=2a_i+2$.
The $(2a_i+1)!$ printed in \cite[Conjecture 2]{BrownDI}
is incompatible with the Hecke normalisation already at
$\Lambda(4;1)=-\zeta(3)/(2\pi)^3$. The coefficient in
\eqref{eq:conj2} agrees with \cite[Lemma 12.3]{Saad}.

To give an exact identity in place of the congruence, let
$\pr_{u,v}$ denote the part with $u$ letters $a$ and $v$ letters $b$.
For a word $I$ put $d_I=d_{k_r,s_r}\cdots d_{k_1,s_1}$.

\begin{proposition}\label{prop:allone}
For all $r\ge1$ and $w\ge4r$ even one has
\begin{align}
 &\sum_{\substack{|\kk|=w\\\ell(\kk)=r}}
   \frac{2^r P(\kk;1^r)}{\prod_i(k_i-2)!}
                      \eps_{k_r}\cdots\eps_{k_1}(a)
 \notag\\
 &\hspace{8mm}=\pr_{r+1,w-r}
       \left(\psi-\chi+
       \sum_{\substack{I\ne\varnothing,\ \ell(I)\le r\\
                   w(I)<w\ \text{or}\ (w(I)=w,\ \ell(I)<r)}}
                          P(I)d_I\psi\right).
 \label{eq:exactcorner}
\end{align}
Modulo products and the terms on the right, the remaining number
of all-one generators is at most the nullity in bidegree $(w,r)$
of the free Lie map
\begin{equation*}
 \Lie(x_4,x_6,\ldots)\longrightarrow\Der\Lie(a,b),
                    \qquad x_k\longmapsto\eps_k .
\end{equation*}
\end{proposition}
\begin{proof}
The series $\psi$ has linear term $-a$, and every other monomial
contains $a$ as well. This follows by setting $a=0$ in
$\sigma\beta$. Each $d_{k,s}$ increases the number of $a$'s by
at least one. At total shift $w$ the indicated projection can
therefore receive a length-$r$ contribution only from $-a$ and
$s_i=1$ for all $i$. Now $d_{k,1}=2\eps_k/(k-2)!$.
Rearranging $\U\psi=\chi$ proves \eqref{eq:exactcorner}.
Shuffle on the all-one alphabet leaves Lie coefficients modulo
products. Reversal and the nonzero letter scalings do not change
the rank. A derivation in this image is determined by its value
on $a$ by \eqref{eq:centralizer}.
\end{proof}

Computing the right side of \eqref{eq:exactcorner} in order of
increasing weight, and then increasing length, gives the linear
combinations determined by the comparison, including their
boundary constants. The symmetric sums admit the exact formula
\begin{equation*}
 \sum_{\pi\in\mathfrak S_r}\Lambda(k_{\pi(1)},\ldots,k_{\pi(r)};1^r)
 =(-1)^{w/2-r}\prod_{j=1}^r
           \frac{(k_j-2)!\,\zeta(k_j-1)}{2(2\pi)^{k_j-1}},
\end{equation*}
by shuffle and \eqref{eq:single}. Repeated weights are counted
with multiplicity. In particular the repeated-letter value is
the $r$-th power of the single value divided by $r!$.

\section{Counting the equations at level one}\label{sec:count}

\subsection{Two filtrations on the comparison}
Choose a weight-compatible $f$-alphabet on motivic multiple zeta
values and divide each word by the corresponding power of $\LL$.
The even generator $\zeta^\mm(2)/\LL^2=-1/24$ then contributes
no letter. Write $\Zs_{W,R}$ for the space spanned by the
normalised words
\begin{equation*}
 \widehat f_{v_1}\cdots\widehat f_{v_c},
 \qquad v_i\ge3\ {\rm odd},\qquad \sum(v_i+1)\le W,\qquad c\le R .
\end{equation*}
We identify this space with its inverse image under the chosen
alphabet isomorphism. Multiplication corresponds to shuffle. Its dimension
is $[x^W y^R]Z(x,y)/((1-x)(1-y))$. All upper estimates remain
valid after taking periods.

Let $\mathfrak g_{w,\ge r}=\sum_{l\ge r}\mu(\lie_{w,l})$,
and write
\begin{equation}\label{eq:gradedmu}
 \mu_{w,r}\colon\lie_{w,r}\longrightarrow
     \mathfrak g_{w,\ge r}/\mathfrak g_{w,\ge r+1}.
\end{equation}
A relation among derivations of a given modular weight can
involve several lengths. Passing to the quotient in
\eqref{eq:gradedmu} accounts for the longer terms when we impose
a length bound.

\begin{lemma}\label{lem:zbound}
The weight-$w$ part of $\log\U$, taken modulo
$\mathfrak g_{w,\ge r+1}$, has coefficients in
$\per\Zs_{w,r}$. The analogous assertion holds for
$\mu(L_S)$.
\end{lemma}
\begin{proof}
We first bound the weight, allowing all lengths. In bidegree
$(A+1,B)$ the coefficients of $\chi$ are sums of normalised
multiple zeta values of weight at most $A$ and depth at most
$B$. Indeed every non-constant term of \eqref{eq:alpha} has at least
one residue outside the associators, since the two associators
cancel when the middle exponential is replaced by $1$.
Each residue contains one $a$,
and every $Q$ contains a $b$. In $\psi$ the bounds are $B$
and $A+1$ respectively, since $\sigma$ interchanges the letters
up to sign. Shuffle regularisation respects these bounds on
the number of binary letters and the number of $1$'s.
They apply also to products by shuffle. For a zeta value of
weight $n$ and depth $d$, an $f$-word of odd weight sum $n'$
and length $c$ has $n'\le n$ and $c\le d$.
Thus $n'+c\le A+B+1$. For $w=A+B$ even this implies
$n'+c\le w$, since the left side is even.

Apply the recursion in Theorem~\ref{thm:comparison}. In a product
of smaller shifts, the bounds on $n'+c$ add, and solving
\eqref{eq:centralizer} is rational linear algebra. This proves
the weight bound at every even shift. Only even shifts occur
by \eqref{eq:transport}. The same argument holds for the
Hodge-period comparison of \cite[(8.5)]{Saad}, scaled as in
\S\ref{sec:hain}. Its coefficients belong to the mixed Tate
period algebra by \cite[\S7.3]{Saad}. Its numerical image is the
unique solution of Theorem~\ref{thm:comparison}, so no converse
to the period map is needed.

To bound the length, write the logarithm of the Hodge-period
transport as the image of a Lie series under \eqref{eq:mu}.
Modulo $\mathfrak g_{w,\ge r+1}$ only words of length at most
$r$ remain. Their coefficients belong to $C_r$ by
\cite[Theorem 22.2]{BrownMMV} and multiplicativity of the
filtration. This bounds $c$ on the same mixed Tate lift used
above. The central exponential has already been removed.
Finally \eqref{eq:logmu} changes only the sign and complex
conjugation. The latter preserves the normalised zeta spaces,
since $\overline{\LL}=-\LL$ and the zeta sums are real.
\end{proof}

\subsection{Four successive bounds}
Let $V=\lie_{w,r}$, $r\ge2$. When $r=2$ we define two maps on the
ambient tensor space of $V$. We first divide by $\lambda$ in
\eqref{eq:coordinate} to pass to $P$ coordinates.
Let $E$ collect the left sides of \eqref{eq:even}, and let $O$
collect all coordinates with odd index sum. For $r>2$ set $E=O=0$.
Put $a_{w,2}=\sum_{j\ge0}s_{w-2-2j}$ and $a_{w,r}=0$ otherwise.
For a subspace $D\subset V$ define
\begin{equation}\label{eq:budget}
 b(D)=\dim(D\cap\ker E\cap\ker O)+
             \min\{a_{w,r},\rk(O|_{D\cap\ker E})\}.
\end{equation}

\begin{theorem}\label{thm:sharp}
In the product of \eqref{eq:series} the following exponents
give successive upper bounds for \eqref{eq:filtered}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Relations used successively & Exponent at $(w,r)$, $r\ge2$\\
\midrule
Shuffle & $\dim V$\\
Functional equations and cocycle relations & $\dim\W(V)$\\
Rogers--Zudilin & $b(\W(V))$\\
Dual Brunault--Zudilin & $b(\W(V)\cap\ker\mu_{w,r})$\\
\bottomrule
\end{tabular}
\end{center}
At every step the single values are given by \eqref{eq:single}.
In the first three rows $Z(x,y)$ can be replaced by
$\prod_{k\ge4,\ k\ {\rm even}}(1-x^ky)^{-1}$.
All exponents are given by finite rational matrices.
\end{theorem}
\begin{proof}
Order the bidegrees first by $w$ and then by $r$. Passing to
$L_S$ imposes the shuffle relations and leaves precisely the Lie
coordinates. Terms of
lower bidegree in \eqref{eq:cocycle} are products with total
weight and length at most $(w,r)$ coordinatewise. This gives
the first two rows by Proposition~\ref{prop:manin}. In the last
row project \eqref{eq:logmu} modulo $\mathfrak g_{w,\ge r+1}$
and subtract the shorter terms of weight $w$. By
Lemma~\ref{lem:zbound} the remaining ambiguity is in
$\ker\mu_{w,r}$. Conjugation in \eqref{eq:logmu} does not alter
this rational kernel, since the map is homogeneous for the two
letter counts.

For $r=2$ the conversion from $L_S$ to $C_S$ adds products of
single values. Thus the even equations require no further
generators. For the odd part we may retain the independent
coordinates or use
\eqref{eq:oddspace} and allow at most $a_{w,2}$ further numbers
of bidegree $(w,2)$. The minimum in \eqref{eq:budget} takes the
smaller of these two bounds, counting any cusp-form values still
to be determined.
When $r>2$ the odd and even reductions act through all products
of earlier terms.

Solving a rational affine system in dimension $d$ requires at most
$d$ additional scalars, which may be chosen among the coordinates
with free columns. Assign each its bidegree. Taking the exponential
of $L_S$ involves only products with additive bidegrees. The whole
space is therefore spanned by monomials in the additional scalars
times the indicated zeta words, with the two bounds on the sums of
their indices. Counting the monomials proves the theorem.
\end{proof}

\subsection{Counting the two exchanges in every weight}\label{sec:two}
The length-two term has a closed expression. Write
\begin{align*}
 h_w&=\left\lfloor (w-6)/4\right\rfloor, &
 t_i&=s_{w-2-2i}+\one_{\{i>0,\ i\ {\rm even}\}},\\
 B_w&=\sum_{0\le i<(w-4)/2}\binom{t_i+1}{2}. &&
\end{align*}

\begin{theorem}\label{thm:evenrank}
For even $w\ge8$ let $D=\W(\lie_{w,2})$. Then
\begin{align}
 \dim(D\cap\ker E\cap\ker O)&=h_w+B_w, \notag\\
 b(D)&=a_{w,2}+h_w+B_w,\label{eq:doublerank}\\
 b(D\cap\ker\mu_{w,2})&\le a_{w,2}+s_{w-2}+B_w.\notag
\end{align}
Thus one can use the last expression as an explicit exponent at
length two in \eqref{eq:series}. In the comparison of the
all-one doubles, the space left modulo products and the known
right side of \eqref{eq:exactcorner} has dimension at most $s_{w-2}$.
\end{theorem}

\begin{proof}
Let $d=w-4$. For a solution of the homogeneous equations with
vanishing odd coordinates, write $x(k,l;s,t)$ for its $P$
coordinates. Form a polynomial
in the entries of a matrix $Z$,
\begin{align*}
 Z&=\begin{pmatrix}X_1&Y_1\\X_2&Y_2\end{pmatrix},\\
 F(Z)&=\sum_{k+l=w}\sum_{s,t}
 \frac{x(k,l;s,t)\,X_1^{k-1-s}Y_1^{s-1}
                      X_2^{l-1-t}Y_2^{t-1}}
      {(k-1-s)!(s-1)!(l-1-t)!(t-1)!}.
\end{align*}
This divides \eqref{eq:coordinate} by $(k-2)!(l-2)!$ since
$s+t$ is even. Each row has positive even degree, each column
even degree. The polynomial is alternating in the two rows by
shuffle, and in the two columns by the $S$ relation. On the
monomials with both column degrees positive, \eqref{eq:even}
says precisely that
\begin{equation*}
 F(Z)=F({}^tZ).
\end{equation*}
Indeed the four exponents in reading order $(i,j,h,l')$ become
$(j,l',i,h)$ under the exchange. Thus we transpose the matrix and
then interchange its rows. The four factorials are unchanged.

The restriction to $Y_1=Y_2=0$ is an arbitrary alternating
polynomial $P(X_1,X_2)$ with both exponents even and positive.
Every such polynomial lifts to $P(X_1,X_2)-P(Y_1,Y_2)$,
which satisfies the homogeneous modular relations and has no
interior monomials. The dimension of this boundary is $h_w$.
It remains to count the polynomials with zero boundary. They
are symmetric under transposition everywhere.

For the two commuting actions on the columns and the rows the
degree-$d$ polynomials decompose as
\begin{equation*}
 \bigoplus_{0\le i\le d/2}
       (\det Z)^i\big(V_{d-2i}\otimes V_{d-2i}\big).
\end{equation*}
Here a tensor is embedded by polarisation. Restriction to
$Z=(u,v)^t(X,Y)$ gives the first summand and its kernel consists
of multiples of $\det Z$. Polarising the two factors and pairing
their indices symmetrically splits the restriction, compatibly
with transposition. Iterating gives the formula. Transposition
interchanges the two factors in each summand.

Transposition carries the modular relations on one factor to the
same relations on the other. For $m=d-2i>0$ we thus need in each
factor the subspace of $\W(V_m)$ with eigenvalue $(-1)^i$
under $J=\operatorname{diag}(1,-1)$. This is precisely the
condition of even degrees, since the determinant changes sign.
Alternation then follows from $S$. The dimensions for $J=+1,-1$
are respectively $1+s_{m+2},s_{m+2}$. In fact the projection
$\ker(1+S)\to V_m^U$ is onto by Proposition~\ref{prop:manin}.
It intertwines $J$ on the source with $-JS$ on the target,
since $JS$ inverts $U$ and $S=-1$ on the source. The trace
on the source is zero and that on the target is $-1$, since
$J$ and the three $JSU^j$ have eigenvalues $1,-1$ on $V_1$.
Hence the trace on the kernel is one. For $m=0$ the kernel
is zero.

Only the summand $i=0$ can have a boundary. Vanishing at
$(1,0)$ in each factor removes one dimension there, since
$X^d-Y^d$ belongs to $\W(V_d)$. Thus the factor dimensions
are $t_i$. Taking symmetric squares gives $B_w$. Moreover
$E$ only uses even coordinates. The odd projection has rank
at least $a_{w,2}$ already in a single pair of distinct weights
$k,l$ nearest to $w/2$. Indeed $V_{k-2}\otimes V_{l-2}$
contains $(\det)^i V_{d-2i}$ for $0\le i\le\min(k,l)-2$,
which covers every $i$ with $s_{w-2-2i}>0$. Each such summand
contributes at least $s_{w-2-2i}$ to the odd projection.
This proves the first two assertions.

For the last assertion extract the all-one part, of shift
$(2,w-2)$, in the comparison. Longer words do not occur there.
After conjugating the $\eps_k$ to $\eps_k^\vee$ and removing
a common nonzero factor the resulting map on the boundary is
\begin{equation*}
 x^{k-2}y^{l-2}-x^{l-2}y^{k-2}
       \longmapsto [\eps_k^\vee,\eps_l^\vee] .
\end{equation*}
The factorials in $F$ are exactly those in \eqref{eq:exactcorner}.
Encode $\ad(a)^i b\,\ad(a)^j b$ by $x^i y^j$. On $a$ the
image of a polynomial $P$ is encoded by
\begin{equation}\label{eq:pollack}
 xy(x+y)\big(P(x,x+y)-P(y,x+y)-P(x,y)\big).
\end{equation}
Indeed $\eps_k^\vee(\ad(a)^l b)$ has polynomial
$x^{k-1}y((x+y)^{l-1}-y^{l-1})$ minus the term with $x,y$
interchanged, by induction on $l$. Taking the commutator gives
\eqref{eq:pollack}. Its vanishing is the $U$ relation for $P$
evaluated at $(x+y,y)$. This is the quadratic period-polynomial
relation of Pollack \cite[Theorem 1]{Pollack}. The boundary
kernel therefore has dimension $s_{w-2}$ by the preceding trace
calculation, since the
end coefficients vanish. The centraliser argument in
\eqref{eq:centralizer} shows that testing on $a$ suffices.
This proves the last bound and the assertion on all-one doubles.
\end{proof}

\subsection{Zeta words of maximal modular weight}
We can reduce the factor $Z$ of \eqref{eq:series} by restricting
the zeta words of maximal modular weight.
For an odd word of length $c$ and weight $n=\sum v_i$ call
$n+c$ its modular weight in $Z$. Denote the bigraded shuffle
algebra of these words by $\mathcal F$. Let $\mathfrak e$ be the
Lie algebra generated by the $\eps_k$, $k\ge4$ even, in
$\Der\Lie(a,b)$. Give $\eps_k$ bidegree $(k,1)$. Its two shifts
determine this grading. The graded dual of the surjection
\begin{equation*}
 \Q\langle x_4,x_6,\ldots\rangle\twoheadrightarrow
           U(\mathfrak e),\qquad x_k\longmapsto\eps_k ,
\end{equation*}
is a shuffle subalgebra $\mathcal F_{\mathfrak e}\subset\mathcal F$,
identifying $x_k^*$ with $\widehat f_{k-1}$. Write
\begin{equation*}
 Z_{\mathfrak e}(x,y)=\prod_{w,c}
              (1-x^wy^c)^{-\dim\mathfrak e_{w,c}}
\end{equation*}
for its dimension series, by Poincar\'e--Birkhoff--Witt.

\begin{theorem}\label{thm:visible}
For the fourth row of Theorem~\ref{thm:sharp} one may replace
$Z$ in the filtered bound by
\begin{equation}\label{eq:visible}
 Z_{\mathfrak e}+x^2(Z-Z_{\mathfrak e}).
\end{equation}
The same holds for the exponents in \eqref{eq:closed} and for
joint bounds obtained as in \S\ref{sec:tables}. In the cumulative
bound one may replace $Z_{\mathfrak e}$ by any coefficientwise
upper bound for it.
\end{theorem}
\begin{proof}
In the comparison at weight $w$, we show that the zeta words of
modular weight exactly $w$ occur in combinations belonging to
$\mathcal F_{\mathfrak e}$.
Work with the normalised Hodge comparison as in
Lemma~\ref{lem:zbound}. Let $D_*=\log\U$ and consider shifts
$(A,B)$ with $A+B=w>0$ even. In $\psi$ and $\chi$ a shift
means the component with $(A+1,B)$ letters. A zeta word of
modular weight $w$ and length $c$ has $n=w-c$, $4c\le w$.
By the separate bounds $n\le B$ for $\psi$ and $n\le A$ for
$\chi$, it can occur in $\psi$ only for $A\le c$, and in
$\chi$ only for $B\le c$. These two cases are disjoint.

If $\min(A,B)\le c$, the coefficient of this word in $D_*$
is determined by the top coradical symbol. Indeed at most
$\min(A,B)$ slots can occur and at least $c$ are required.
For $A=c$ all arguments must be one. For $B=c$ all must be
maximal. At the all-one boundary, \eqref{eq:all1top} and
\eqref{eq:letter} give for the length-$c$ part of the transport
at full modular weight the tensor
\begin{equation*}
 \sum_{\sum k_i=w}(-1)^c\,
   \widehat f_{k_1-1}\cdots\widehat f_{k_c-1}
                    \otimes\eps_{k_c}\cdots\eps_{k_1}.
\end{equation*}
Every coefficient belongs to $\mathcal F_{\mathfrak e}$, since
the signed reversal is the antipode, which descends to
$U(\mathfrak e)$. The other boundary follows by reflection
or by taking the last-letter terms in \eqref{eq:symbol} and
conjugating the derivations by $\rho_0$. Taking the logarithm
preserves this assertion by shuffle. In a product at this
boundary every factor must itself attain its length bound.

Induct on $w$ for $D_*$ and $\psi$ together. In the equation
$\exp(D_*)\psi=\chi$, a product of smaller shifts can contribute
to full modular weight only if all its factors have full modular
weight, by Lemma~\ref{lem:zbound} and its proof. All shifts of
$D_*$ are even in total degree, so only the even shifts of
$\psi$ occur here. The shift-zero term is $-a$. For $A,B>c$
the two outer series have zero component under consideration,
so the equation determines $D_{*,A,B}(a)$ by products already in
$\mathcal F_{\mathfrak e}$. Use \eqref{eq:centralizer} for its
value on $b$. For $A\le c$ the boundary calculation has determined
$D_*$ and $\chi$ contributes zero. Hence the equation determines
the corresponding part of $\psi$ in the same subalgebra.
For $A>c$ that part of $\psi$ is zero. This completes the induction.

Count a basis of $\mathcal F_{\mathfrak e}$ in its original
bidegrees. For a complementary basis in $\mathcal F$, increase
the modular weight by two and leave the length unchanged. The resulting
filtration is multiplicative. At the upper weight the subalgebra
is closed under multiplication, and below it every word is
available since the weights are even. Thus the shift by two is
applied once to a complementary vector, regardless of the number
of its factors. This proves \eqref{eq:visible}. In a cumulative
coefficient the multiplier of $Z_{\mathfrak e}$ contains
$(1-x^2)/(1-x)=1+x$ and otherwise only non-negative factors.
This proves the last assertion.
\end{proof}

For finite calculations one can replace a family of
quadratic relations by their leading pairs and count words
avoiding these consecutive pairs. Each reduction decreases the
lexicographic order at fixed weight, so the process terminates.
When the pairs do not overlap this gives the reciprocal
of $1$ minus the letter series plus the series of forbidden
pairs, by conditioning on the last letter. The supplement
implements this count for the quadratic relations
\eqref{eq:pollack}.

\subsection{Bounding the coradical quotients}
For the numerical statement let $\mathcal C_j$ be the $\Q(i)$-span
of the numerical images of $C_j$ and their conjugates, allowing
Tate twists, and
put $\mathcal C_{-1}=0$. The space $\M_{W,R}$ is still over $\Q$.
We use a third variable to bound the dimension of the image
modulo $\mathcal C_{j-1}$.

\begin{corollary}\label{cor:three}
With $b_{w,r}$ as in \eqref{eq:closed} or the last row of
Theorem~\ref{thm:sharp}, put
\begin{equation*}
 H_C(x,y,z)=Z(x,yz)
             \prod_{w,\ r\ge2}(1-x^wy^rz^{r-1})^{-b_{w,r}} .
\end{equation*}
For $0\le j\le R$,
\begin{equation*}
 \dim_{\Q}
 \frac{\M_{W,R}}{\M_{W,R}\cap\mathcal C_{j-1}}
 \le \sum_{l=j}^{R}[x^Wy^Rz^l]\,
                \frac{H_C(x,y,z)}{(1-x)(1-y)} .
\end{equation*}
In particular at $j=R\ge1$ the bound is
$\binom{\lfloor W/2\rfloor-R}{R}$.
\end{corollary}
\begin{proof}
For each free coordinate at $(w,r)$ in the proof of
Theorem~\ref{thm:sharp}, lift its top symbol by replacing each
normalised word in \eqref{eq:symbol} with a normalised Brown
representative. These lifts lie in $\Zs_{w,r}$. Shuffle gives the
same construction for the coefficients of the logarithm. Subtracting the lift
leaves a generator in $\mathcal C_{r-1}$. Any additional
non-critical modular value used in the count is a linear
combination of odd doubles by Theorem~\ref{thm:rz}. It has a
lift in $C_1$ by the parity assertion of Theorem~\ref{thm:corad}.
Thus $H_C$ assigns an upper coradical degree to each spanning
monomial. Terms assigned degree less than $j$ disappear in the
quotient. For the rational dimension, complex conjugation preserves
$\mathcal C_{j-1}$, so a relation over $\Q(i)$ on real classes
splits into two rational relations. When $j=R$ only the zeta factor
can contribute. Theorem~\ref{thm:coradintro} gives equality for
the corresponding top quotient of the specified Hodge lifts.
\end{proof}

The transpose of \eqref{eq:delta} is useful for testing a drop
in degree. For adjacent letters $(l,s),(m,t)$ with $l>m$ it
replaces them by $(l-m+2,s+t-m+1)$ if that letter is critical,
with the determinant coefficient indexed by $m-1-t$.
The opposite ordering has the opposite sign. For example,
\begin{equation*}
 \gr^C_2 P^\mm(4,10;3,1)=
        \tfrac{5600}{11}\widehat f_3\widehat f_7,\qquad
 \gr^C_2 P^\mm(4,10;3,5)=0 .
\end{equation*}
In \texttt{MultiEisenstein}, \verb|MEV(4,10,3,t).symbol()| evaluates
\eqref{eq:symbol} in real coordinates. For $t=1$ the coefficient
of $(3,7)$ is $-5600/11$, since $i^{3+1}=1$ and
$\widehat f_3\widehat f_7=-(2\pi)^{-10}f_3f_7$.
For $t=5$ the result is empty.

\subsection{The associated bigraded algebra}\label{sec:graded}
Let $Q^{\rm ind}_{w,r}$ denote $Q_{w,r}$ modulo products of
positive bidegrees. We can bound its dimension without splitting
the filtration on numerical values.
Put
\begin{equation*}
 Z_{\rm sym}(x,y)=\prod_{k\ge4,\ k\ {\rm even}}(1-x^ky)^{-1},
 \qquad
 d_{w,r}=[x^wy^r]\frac{Z(x,y)-Z_{\rm sym}(x,y)}{(1-x)(1-y)} .
\end{equation*}

\begin{corollary}\label{cor:graded}
Set $g_{w,1}=1$ for even $w\ge4$, and for $r\ge2$, $w\ge4r$
even put
\begin{equation*}
 g_{w,r}=\min\left\{b(\W(\lie_{w,r})),\
      b(\W(\lie_{w,r})\cap\ker\mu_{w,r})+d_{w,r}\right\}.
\end{equation*}
Set $g_{w,r}=0$ at other positive bidegrees. Then
\begin{equation*}
 \dim Q^{\rm ind}_{w,r}\le g_{w,r},\qquad
 \dim Q_{w,r}\le[x^wy^r]\prod_{u,l\ge1}(1-x^u y^l)^{-g_{u,l}} .
\end{equation*}
\end{corollary}
\begin{proof}
For length one use \eqref{eq:single}, since the rationals already
occur in length zero. For $r\ge2$ the equations of the first three
rows of Theorem~\ref{thm:sharp} give the first bound inside the
minimum. To include the fourth, take the quotient of the ambient
period vector space by the lower filtered pieces and products
defining $Q^{\rm ind}_{w,r}$. Its restriction to $\M_{w,r}$ gives
the desired quotient. In the comparison every shorter term at
weight $w$ disappears, and the inhomogeneous terms are images
of $\Zs_{w,r}$. All shuffle products of single odd letters in this
space map to zero by \eqref{eq:single}, including the empty word
and single letters of smaller length. In the abstract alphabet
the symmetrised words indexed by distinct multisets are independent
by disjoint support. Their series is $Z_{\rm sym}$. The remaining
image therefore has dimension at most $d_{w,r}$. This proves the
second bound inside the minimum, allowing again for the odd
modular periods. A connected bigraded commutative algebra is
generated by lifts of its indecomposables, by induction in the
bidegree. Counting their monomials gives the last inequality.
\end{proof}

\subsection{A uniform rank in every length}
\begin{proposition}\label{prop:uniform}
For $k>4$ even and $r\ge2$,
$\ad(\eps_4^\vee)^{r-1}\eps_k^\vee\ne0$. At $w=k+4(r-1)$
this gives a copy of $V_{w-2r}$ in $\im\mu_{w,r}$.
At the minimum weight $w=4r$, $\im\mu_{4r,r}$ contains
$V_{2r-2}$.
\end{proposition}
\begin{proof}
Write $b_j=\ad(a)^j b$ in this proof. The associative products
$b_{j_1}\cdots b_{j_r}$ are linearly independent, for their
leading words for $a>b$ lexicographically are
$a^{j_1}b\cdots a^{j_r}b$. Encode them by
$x_1^{j_1}\cdots x_r^{j_r}$. Suppose $\partial$ kills $Q$ and
$F(x_1,\ldots,x_r)$ represents $\partial(a)$. Put
$S_0=x_1+\cdots+x_{r+1}$. By \eqref{eq:centralizer}, the
polynomial for $\partial(b)$ is
$\big(F(x_2,\ldots,x_{r+1})-F(x_1,\ldots,x_r)\big)/S_0$.
Induction on $i\ge1$ gives
\begin{equation*}
 \partial(b_i)\ \longleftrightarrow\
 F(x_1,\ldots,x_r)
x_{r+1}\frac{S_0^{i-1}-x_{r+1}^{i-1}}{S_0-x_{r+1}}
-F(x_2,\ldots,x_{r+1}) x_1\frac{S_0^{i-1}-x_1^{i-1}}{S_0-x_1}.
\end{equation*}
Start with $F=x_1^k$. The polynomial for
$[\eps_4^\vee,\eps_k^\vee](a)$ has leading term in $x_1$
equal to $(k-4)x_1^{k+1}x_2^2$. In fact for $\eps_4^\vee(b_i)$
the first term is $x_1^3 x_2((x_1+x_2)^{i-1}-x_2^{i-1})$,
and one subtracts the term with the variables exchanged.

If the current leading term is $x_1^d C(x_2,\ldots,x_r)$ with
$d>2$, the coefficient of $x_1^{d+2}$ after another bracket is
\begin{equation*}
 x_2 C(x_3,\ldots,x_{r+1})-x_{r+1}C(x_2,\ldots,x_r).
\end{equation*}
Only differentiation of the first factor and the first term
of $\partial(b_4)$ contribute at that degree. Thus at length $r$
the leading coefficient is
\begin{equation*}
 (k-4)\left(\prod_{j=2}^{r}x_j\right)
    \sum_{j=2}^{r}(-1)^{r-j}\binom{r-2}{j-2}x_j ,
\end{equation*}
which is nonzero. All the factors are highest vectors with
respect to the same raising operator. Their weights add to
$w-2r$. A longer word of weight $w$ has highest weight at most
$w-2r-2$ and hence cannot remove this summand in
\eqref{eq:gradedmu}.

At $w=4r$ start instead with
$\partial=[\eps_0^\vee,\eps_4^\vee]$. The polynomial for
$\partial(a)$ is
\begin{equation*}
 -2x_1^3-3x_1^2x_2+3x_1x_2^2+2x_2^3.
\end{equation*}
The same leading coefficient recurrence applies, including the
terms in $b_0$, since $\eps_4^\vee(b_0)$ has first-variable
degree three. After $r-1$ brackets with $\eps_4^\vee$ it gives
\begin{equation*}
 -2\left(\prod_{j=2}^{r+1}x_j\right)
       \sum_{j=2}^{r+1}(-1)^{r+1-j}\binom{r-1}{j-2}x_j^{-1}\ne0 .
\end{equation*}
The result is a highest vector since raising $\partial$ gives
a multiple of $\eps_4^\vee$, whose bracket with itself vanishes.
Its weight is $2r-2$, and there are no longer words at $4r$.
\end{proof}

The functor $\W$ is additive on direct sums and is exact on
finite-dimensional algebraic $\SL_2$-modules by complete
reducibility. Thus
\begin{equation}\label{eq:rankloss}
 \dim(\W(\lie_{w,r})\cap\ker\mu_{w,r})
       =p(\lie_{w,r})-p(\im\mu_{w,r}).
\end{equation}
Combining \eqref{eq:rankloss} with Proposition~\ref{prop:uniform}
proves the subtraction in
\eqref{eq:closed}. The final row of Theorem~\ref{thm:sharp}
now gives \eqref{eq:filtered}.

\subsection{Removing coboundaries by the dual cusp equation}
To apply Theorem~\ref{thm:dualcusp} in arbitrary length, we
keep track of the weight of each factor in a product.

\begin{proposition}\label{prop:trim}
Fix a multiset of $r$ weights with sum $w$ and largest member
$K$, and
let $V$ be the corresponding component of the free Lie algebra.
Work modulo the algebra generated by all values of weight
strictly less than $w$, including rational constants. In each
copy of $V_m$ in $V$ with $0<m<K-2$,
\eqref{eq:dualcusp} removes one
of the $1+2s_{m+2}$ parameters left by the functional equations and
cocycle relations.
Consequently one can subtract
$\sum_{0<m<K-2} [V:V_m]$ from $p(V)$ for this quotient.
\end{proposition}
\begin{proof}
Choose
an ordering starting with $K$, append $\G_{m+2}$ and
apply \eqref{eq:dualrec}--\eqref{eq:dualcusp}.
All products in the recursion split the word into
consecutive blocks. Among the proper blocks only the
initial block of length $r$ can reach weight $w$,
since $m+2<K$. The term of length $r+1$ at $T$ is
rational. The unknown part in the initial block is
an additive cocycle $A$ with $A_T=0$, by the
cocycle law \eqref{eq:cocycle} modulo smaller periods.

In the two logarithms the unknown can therefore occur
only once, in a quadratic bracket. As in the proof of
Proposition~\ref{prop:dualpair}, its coefficient is the
contraction of $\mathcal B(A,C_{m+2})$. The calculation thus
depends only on $A$ in length $r$. The irrational part of the second entry
is a multiple of $\partial Y^m$ and contributes zero
by \eqref{eq:dualboundary}. The resulting rational
functional takes the value
$-\langle Y^m,C_{m+2}(T)\rangle\ne0$ on
$A=\partial Y^m$ by \eqref{eq:tangent}. We can use
any equivariant projection of the initial block to
$V_m$.

Finally the coefficients starting with a specified largest letter
span the word coordinates modulo shuffle products. If a prefix
precedes the first such letter, shuffle that prefix with the
remaining suffix. Every other term has a shorter prefix before
the first occurrence. Induction proves the assertion, also for
repeated weights. These operations commute with $\SL_2$, giving
one independent condition per copy of $V_m$.
\end{proof}

\subsection{A sharp analytic upper bound through length two}
\label{sec:heckeupper}

The Hecke average \eqref{eq:heckeRZ} of the Rogers--Zudilin
exchange reduces the symmetric squares in the proof of
Theorem~\ref{thm:evenrank} to their diagonal parts.

Write $\Gamma=\operatorname{PSL}_2(\Z)$ and
$H_d=H^1_{\rm cusp}(\Gamma,V_{d-2})$. On two slots
let $\partial^j$ mean $j$ applications of
$\partial_{X_1}\partial_{Y_2}-\partial_{Y_1}\partial_{X_2}$
followed by identifying the two variable pairs. For
$B=\sum_k e_k B_k'$ put
\begin{equation}\label{eq:gauge}
 B_k'=\gamma_k\wtz(k-1)Y^{k-2},\qquad
 C'_g=\exp(-B|g)\,C_g\,\exp B,\qquad z_k(g)=C'_g[k].
\end{equation}
By \eqref{eq:single} and \eqref{eq:tangent}, $z_k$ is rational.
Choose a rational cochain $D^0_{kl}$ with
$\delta^1D^0_{kl}=z_k\cup z_l$, with the coboundary convention of
\cite[\S2.3]{BrownMMV}. It exists since $H^2(\Gamma,-)=0$.
Take its even part under the cochain involution
$A_g\mapsto A_{JgJ}|J$ of \S\ref{sec:two}. This preserves the
equation since each $z_k$ is odd. Then
\begin{equation}\label{eq:corrected}
       A_{kl}(g)=C'_g[k,l]-D^0_{kl}(g)
\end{equation}
is a cocycle. For $k+l=w$ and $d=w-2-2j$ write $v_{klj}$
for the projection of the class of $\partial^j A_{kl}$
to $H_d$, using the rational Hecke splitting. This
projection kills the Eisenstein line. Its real part is
in the involution line of sign $(-1)^j$ in each eigenplane,
as is also checked in Lemma~\ref{lem:diagcolumn} below.
For each $d,j$ with $s_d>0$ take
\begin{equation}\label{eq:choose}
 k=\begin{cases}j+3&j\ \text{odd},\\ j+4&j\ \text{even},\end{cases}
 \qquad l=d+2j+2-k .
\end{equation}
We call $v_{klj}$ for this pair the selected column.
Use rational bases in all the involution spaces.

\begin{lemma}\label{lem:heckediag}
For fixed $d,j$, modulo $\Q$ the real coordinates of
all $v_{klj}$ are rational linear combinations of those
of the selected column. Their joint span modulo $\Q$ therefore
has dimension at most $s_d$.
\end{lemma}
\begin{proof}
We first show that the corrected real cochains satisfy the
homogeneous even exchange and its Hecke average modulo $\Q$. Put
$C^B_g=\exp(B|g)\exp(-B)$. Since the $B_k'$ are purely
imaginary, expanding \eqref{eq:gauge} gives
\begin{equation*}
 \Re C'_g[k,l]=\Re C_g[k,l]-C^B_g[k,l].
\end{equation*}
The left hand side is a cocycle modulo $\Q$ with zero
value at $T$ by rationality of $z_k$ and $C_T$.
Shuffle becomes alternation. At $S$ only the even
index sums survive.

For the transported edge $A0\to A\infty$ the cusp
rule for $C^B$ is explicit. At a cusp $\gamma\infty$
use the vector $B|\gamma^{-1}$, which is well defined
by $T$-invariance. The series on an edge is the
exponential at the first cusp times the inverse
exponential at the last. Apply $|A$ to both. In slot $k$ this
gives the two vectors
\begin{equation*}
     \gamma_k\wtz(k-1)\,(uX)^{k-2},\qquad
\gamma_k\wtz(k-1)\,(vY)^{k-2} .
\end{equation*}
The pairs $(u,v)$ for $\mathcal A_p$ are $(p,1)$,
$(1,p)$ and $p-1$ copies of $(p,p)$. This follows
by reducing the columns of the edge matrix to
primitive vectors. The chart shifts have rational
transport for $C$ and trivial transport for $C^B$.
In particular the imaginary part of the actual single
on each transported edge agrees, after multiplication
by $i$, with the corresponding single of $C^B$.

The pure cusp series itself satisfies
\eqref{eq:heckeRZ}. When $n\ne k,l$ every term is zero
since only the two extreme indices occur in each slot.
When $n=l$ the identity follows from shuffle. When $n=k$,
interchange $u,v$ and apply reflection before shuffle. The same holds
without averaging for the basic edge $(1,1)$. Thus
on subtracting the cusp series and taking real
parts the product terms of both exchanges are rational.
Equivalently, a decomposition of a transported edge
into basic edges gives exactly the sum of the corrected
real cochains modulo rational numbers. The cross products
of imaginary singles cancel and the real singles are
rational. This proves the homogeneity assertion.

Apply an arbitrary rational functional on the finite
span of the corrected real coefficients modulo $\Q$,
and form $F$ as in \S\ref{sec:two}. On a homogeneous
cocycle the operation on the polynomial variables
induced by summing over $A\in\mathcal A_p$ is the usual Hecke
action in the
\emph{column} factor. Indeed if $r\{\alpha,\beta\}$
denotes the polynomial on an oriented edge, the rule is
\begin{equation}\label{eq:heckeedge}
   (\mathsf T_p r)\{0,\infty\}
           =\sum_{A\in\mathcal A_p}r\{A0,A\infty\}|A .
\end{equation}
The two modular relations of Proposition~\ref{prop:manin}
account respectively for reversal of an edge and
subdivision across a triangle.
Any two such subdivisions are related by these moves. The operators commute with
the row action on homogeneous polynomials. In the
polarisation decomposition with determinant power
$j$ the operator is $p^j(1\otimes T_p)$ on the two
$V_m$ factors, $m=w-4-2j$. To check the normalisation
on the second factor, apply \eqref{eq:heckeedge}
to the polynomial integral of a cusp form of weight
$m+2$. The integrand is the ordinary Hecke sum
$p^{m+1}f(p\tau)+p^{-1}\sum_a f((\tau+a)/p)$.
On the coboundary $b_m=X^m-Y^m$ the eigenvalue is
$1+p^{m+1}$, by the two cusp sums above.

Remove the boundary $P(X_1,X_2)-P(Y_1,Y_2)$ from $F$.
This term is in the $j=0$ summand with column factor
$b_{w-4}$, so its Hecke translates still have no interior
terms. For $j>0$ put
$V^{(j)}=\W(V_m)^{J=(-1)^j}$. For $j=0$ take
$\W(V_{w-4})^{J=1}/\Q b_{w-4}$, represented by the
polynomials with zero end coefficients. This quotient
in the column factor discards precisely the new boundary
terms arising from Hecke action on the representatives with zero
end coefficients. Indeed a column factor $b_{w-4}$
polarises to a difference of the two pure column
polynomials. The other summands have a determinant
factor and have zero boundary throughout.

By the two exchanges, the remaining tensor $F_j$ in
each summand is symmetric and so is $(1\otimes T_p)F_j$.
Consequently
\begin{equation}\label{eq:diaghecke}
            (T_p\otimes 1)F_j=(1\otimes T_p)F_j
                         \qquad\text{for every prime }p.
\end{equation}
The joint eigenspaces on $V^{(j)}$ are one-dimensional
over $\overline{\Q}$. Indeed by Eichler--Shimura the
parabolic quotient in either parity has one line per
normalised eigenform, counting its embeddings. Their
eigenvalues separate them by the Hecke recursions and
the Fourier expansion. For positive even $j$ there is one further
line, spanned by the coboundary. It has a different eigenvalue
from the cusp forms by the usual Hecke bound. Thus
\eqref{eq:diaghecke} leaves one diagonal coefficient per
eigenform, and one additional coefficient for this
coboundary when present. Finitely many primes suffice.
For example one may use the primes up to the Sturm bound
in weight $m+2$ and also $2$, using the Hecke recursions.

To see that \eqref{eq:choose} detects each parabolic
coefficient, let $r_f$ be the appropriate parity of the
period polynomial of $f$. In the $j=0$ factor take the
representative with zero end coefficients. The component of row
degrees $K=k-2,L=l-2$ in the polarisation of
$r_f\otimes r_f$ times $(\det Z)^j$ is a nonzero
normalising multiple of
\begin{equation*}
       [X^{K-j}Y^{L-j}]r_f\ \cdot I^j_{K,L}(r_f),
\end{equation*}
where $I^j_{K,L}$ sends $X^m$ to
$(\det Z)^j X_1^{K-j}X_2^{L-j}$. This follows by
polarising each monomial in the second factor.
Contraction $\partial^j$ kills the other determinant
degrees by equivariance and is nonzero on this one
by \eqref{eq:kappacg}. The indicated coefficient for
\eqref{eq:choose} is a nonzero multiple of the critical
period at $d-2$ or $d-3$. Both are in the region of
absolute Euler product convergence since $d\ge12$.
The subtraction at $j=0$ leaves this coefficient
unchanged. The coboundary contributes nothing to
cohomology. We have proved injectivity on the parabolic
diagonal after extension of scalars. Both coordinate maps have
rational matrices, so the factorisation through the selected
coordinates descends to $\Q$ by linear algebra.
\end{proof}

\begin{theorem}\label{thm:analyticdouble}
Put $a_w=a_{w,2}$. For $n\ge4$ one has
\begin{align}
 \dim_\Q M_{2n,2}
   &\le 2n-4+\lfloor(n-3)/2\rfloor+2a_{2n},\notag\\
 \dim_\Q\M_{2n,2}
   &\le n+\binom{n-2}{2}+2\sum_{i\le n}a_{2i},
                 \label{eq:upperdouble}\\
 \dim_\Q Q_{2n,2}&\le n-3+2a_{2n},\qquad
 \dim_\Q Q_{2n,2}^{\rm ind}\le\lfloor(n-3)/2\rfloor+2a_{2n}.
 \notag
\end{align}
The same bounds hold over $\overline{\Q}$. For the filtered
span it suffices to take the unit, the singles at argument
one, the ordered all-one doubles, the modular values of
\eqref{eq:oddspace} and the real coordinates of the
selected columns, all through the indicated weight.
\end{theorem}
\begin{proof}
For $w=2n$, Theorem~\ref{thm:rz} bounds the dimension of the odd
part by $n-2+a_w$. In the even part prescribe
the constant and all $n-3$ ordered all-one doubles.
This fixes the products of single values of even total
index by shuffle and \eqref{eq:single}. By
Lemma~\ref{lem:heckediag} at most $a_w$ further numbers
determine the parabolic projections. The remaining
homogeneous variation thus consists only of the
coboundaries
\begin{equation}\label{eq:remainingcob}
  (\det Z)^i\left(X_1^m-X_2^m-Y_1^m+Y_2^m\right),
       \qquad m=w-4-2i>0,\quad i>0\ {\rm even}.
\end{equation}
These are the polarisations of $b_m\otimes b_m$.
There are $h_w=\lfloor(n-3)/2\rfloor$ of them.
Adding these dimensions gives the bound at a single weight.

For the filtered span induct on $w$. To remove the last
$h_w$ coefficients, take $k=m+i+2$, $l=i+2$, $h=m+2$.
Use the dual primitives with constant $\exp(-B)$ in
\eqref{eq:dualautom}. In the cusp equation \eqref{eq:dualcusp} on
$(k,l,h)$ use the invariant
obtained by contracting $i$ times in the first two
factors and pairing the result with the third. All
cubic brackets in \eqref{eq:dualBCH} are rational
because the single entries are $z_k,z_l,z_h$.
The real part of the $(l,h)$ entry is known by
induction since $l+h=w-i<w$. In the $(k,l)$ entry
let $A$ denote the remaining homogeneous variation.
Its contribution comes from the two quadratic brackets in the cusp
equation and equals $\mathcal B(A,z_h)$
after contraction, by \eqref{eq:dualpair}. Contraction
maps the $(k,l)$ part of \eqref{eq:remainingcob} to
a nonzero multiple of $X^m-Y^m$. It kills all other
determinant degrees. Hence the coefficient in the
cusp equation is nonzero by \eqref{eq:dualboundary}
and $\langle Y^m,z_h(T)\rangle\ne0$.

The cusp contributes
$L'_T=\exp(-\ad B)\log C_T$ since $B|T=B$. In its
real part the only additional term at length three
is $\tfrac12[B,[B,[\log C_T]_1]]$. Of its three
products $B_k'B_l'C_T[h]$ and $B_k'C_T[l]B_h'$ vanish
under the invariant, by pairing $Y$ against $Y$ in
$i>0$ and $m>0$ copies respectively. The remaining
$\tfrac12 C_T[k]B_l'B_h'$ has $l+h<w$. This
removes each remaining coefficient and proves the
spanning assertion. The new generators at weight $2n$
are the $n-3$ ordered pairs and at most $2a_{2n}$ modular
coordinates. In the quotient by products only the
alternating pairs remain among the former. This proves
all the bounds over $\Q$, hence also over $\overline{\Q}$.
\end{proof}

\subsection{One weight and one length}
For a direct character computation put
\begin{equation*}
 A(g;x)=\sum_{k\ge4,\ k\ {\rm even}}\tr(g|V_{k-2})x^k .
\end{equation*}
Let $\mu_{\rm ar}$ denote the M\"obius function. The Witt formula is
\begin{equation}\label{eq:witt}
 \sum_w\tr(g|\lie_{w,r})x^w=
    \frac1r\sum_{d\mid r}\mu_{\rm ar}(d) A(g^d;x^d)^{r/d}.
\end{equation}
It follows by applying the Poincar\'e--Birkhoff--Witt theorem
to the tensor algebra, taking a logarithm and inverting the
divisor sum. For $g=\operatorname{diag}(z,z^{-1})$, the multiplicity
of $V_j$ is the coefficient of $z^j$ minus that of $z^{j+2}$.
For $g=1$ we have $A(1;x)=x^4(3-x^2)/(1-x^2)^2$.

\begin{proposition}\label{prop:pure}
Let $G(x,y)$ denote the product in \eqref{eq:series}, excluding $Z$,
with any of the last two exponent choices of
Theorem~\ref{thm:sharp} or with \eqref{eq:closed}. Set
\begin{align*}
 T(x,y)&=1+\sum_{d\ge1,\ v\ge0}t_{v,d}x^v y^d,\\
 t_{v,1}&=1+\one_{\{v\ge4,\ v\ {\rm even}\}},&
 t_{v,d}&=[x^v y^d]\frac{Z(x,y)}{(1-x)(1-y)}\quad(d\ge2).
\end{align*}
Then
\begin{equation*}
 \dim M_{w,r}\le [x^w y^r]\,T(x,y)G(x,y).
\end{equation*}
The same bound holds for $Q_{w,r}$.
\end{proposition}
\begin{proof}
Factor the free generators out of a monomial and consider the
remaining bidegree. If the remaining length is zero, the
extracted factors must have total weight $w$. If one slot remains, the coefficient
is rational or a multiple of the single zeta in the remaining
weight. Indeed each unused tangent slot carries its own weight,
a replacement by a shorter word of the same weight uses a slot
of weight zero, and an inhomogeneous zeta contribution introduced
in length at least two uses at least two slots. If at least two
slots remain, use Lemma~\ref{lem:zbound} with the remaining
bounds. These rules persist under multiplication and rational
linear combinations in the proof of Theorem~\ref{thm:sharp}.
They give the asserted coefficient bound.
\end{proof}

\subsection{Finite ranks and their interpretation}\label{sec:tables}
One can combine all lengths at a fixed weight before counting.
Let $D_r=\W(\lie_{w,r})$ for $r>2$ and
$D_2=\W(\lie_{w,2})\cap\ker E\cap\ker O$.
There is an elementary identity
\begin{equation}\label{eq:kernel}
 \sum_{r\ge2}\dim(D_r\cap\ker\mu_{w,r})
  =\dim\ker\left(\mu\colon\bigoplus_{r\ge2}D_r
                                      \longrightarrow\Der\Lie(a,b)\right).
\end{equation}
Indeed filter this kernel by the least length present.
The possible leading terms of length $r$ are exactly the kernel
on the left, because a cancelling tail in
$\mathfrak g_{w,\ge r+1}$ can be lifted in $\W$ by complete
reducibility. All tail lengths exceed two.
Add $a_{w,2}$ on the right to allow the independent cusp-form
values. In particular \eqref{eq:kernel} gives an upper bound
for the sum of the last exponents of Theorem~\ref{thm:sharp}.

For a smaller length cutoff, assign as much of the joint bound as
possible to each length in increasing order, respecting the
individual bounds. The resulting partial sums dominate those of
every admissible sequence.
Indeed the $j$-th generator in order of length is assigned a
length no greater than its actual one. Consequently every monomial
count with an upper length cut remains an upper bound.

For the calculation use Lyndon brackets for the Lie coordinates. On each multiset of
weights impose $1+S$ and $1+U+U^2$ after multiplication by
\eqref{eq:coordinate}. The Lyndon monomial rows suffice by
triangularity of the brackets. In length two impose $E$ and
then $O$. Evaluate the remaining Lie series on $a$ under
\eqref{eq:transport}, with the same reversal as in
\eqref{eq:logmu}. For a binary word of length $k+1$ let
$I$ be the set of positions of $b$, starting at zero. The
nonzero candidate coefficients in the divided derivations
$D_{k,j}/j!$ on $a,b$ respectively are
\begin{equation*}
 \sum_{i\in I}(-1)^i\binom ki-B_I,\qquad
 B_I=\sum_{\substack{i,l\in I\\ i<l}}(-1)^{l-i}
                          \binom{k}{l-i-1}.
\end{equation*}
The indices $j$ are $|I|-1$ and $|I|-2$. This follows by
substituting $a+zb$ for $a$ in $\eps_k^\vee(b)$ and in
$\eps_k^\vee(a)-z\eps_k^\vee(b)$, then applying Vandermonde's
identity. Each application of the transpose replaces a consecutive
factor of length $k+1$ by a single letter.

For the finite bounds we choose binary monomials giving
independent comparison rows modulo $65521$. Reduction at
a prime of integrality gives lower bounds on the ranks
of the combined equations, hence upper bounds on the
dimensions of the solution spaces. We apply this argument to
whole systems or to specified subsets of columns, since
subtracting two lower bounds for ranks need not bound their
difference. The SageMath function \verb|analytic_upper(w,r)|
gives the upper bound for $\dim\M_{w,r}$, using these joint
ranks where available and the series \eqref{eq:upper} elsewhere.

\subsection{Reduction by the four methods}\label{sec:four}

Counting free columns can count the same period more than once.
We therefore retain the coefficients on both sides of the
equations obtained by the four reductions. Write $I$ for a word and $P(I)$ for its
signed value, including $P(\varnothing)=1$.

\begin{proposition}\label{prop:four}
For any finite list $\mathcal I$ of weight at most $k$,
the following four operations construct a rational matrix
$R=(R_{\alpha I})$ and a list of monomials $Y_\alpha$ with
\begin{equation}\label{eq:fourreduction}
                 P(I)=\sum_\alpha R_{\alpha I}Y_\alpha .
\end{equation}
Each factor belongs to one of the following three families.
\begin{enumerate}
\item normalised multiple zeta values $\wtz(\vv)$ of
weight at most $k+1$,
\item $i(2\pi)^{-j-1}\Lambda(f;d+j)$, with $f$ in
rational Fourier bases of $S_d$ and $d+2j+2\le k$,
\item free coordinates of the logarithmic cocycle
left by the four operations.
\end{enumerate}
The unit is allowed. Each monomial also has an explicit
expression as a rational linear combination of signed
MEVs on a finite, possibly larger list.
\end{proposition}
\begin{proof}
We work with all words through the given weight and restrict to
$\mathcal I$ at the end. At each weight $w$ we proceed in four
steps.
\begin{enumerate}
\item \emph{Shuffle.} Work with a rational Lie basis of
$L_S[w]$ in all lengths. Passing between $C_S$ and $L_S$
adds only products of terms of smaller weight. The singles
are given by \eqref{eq:single}.
\item \emph{Functional equations and cocycle relations.} Insert the exponential in
\eqref{eq:cocycle} with the known value \eqref{eq:tangent}.
The equations at $w$ are linear in the present unknowns.
Their homogeneous spaces are $\W(\lie_{w,s})$ in length $s$.
\item \emph{Rogers--Zudilin.} Insert the even equations
\eqref{eq:even} and \eqref{eq:heckeRZ}, as well as the
evaluated odd equations
\eqref{eq:odd}--\eqref{eq:term} for the doubles of
weight $w$. For odd index sum the factor $i^{|\ssv|}$
is $\pm i$, which gives the second family above and
rational multiples of normalised odd zeta values.
Use the finite set of Hecke operators in the proof of
Lemma~\ref{lem:heckediag}.
\item \emph{Dual Brunault--Zudilin.} Insert the scalar
cusp equations \eqref{eq:dualcusp} used to remove
\eqref{eq:remainingcob} in the proof
of Theorem~\ref{thm:analyticdouble}. Then compute the weight
$w$ part of $\log\U$ by \eqref{eq:compare} and
\eqref{eq:centralizer}. Use
$\mu(\overline{L_S})=-\log\U$ from \eqref{eq:logmu}.
The bar here is the rational sign in each coefficient.
The calculation of the shift $w$ on $a$ uses binary
words through degree $w+1$, so that the indicated
zeta weight bound suffices. Taking all lengths of
weight $w$ together retains cancellations between
their images.
\end{enumerate}
Row reduction over the rationals expresses the remaining
coordinates in terms of the free ones and the right sides. Any consistency
equations among the right sides hold at the actual
periods by the preceding proofs. We need only the
resulting expressions for the unknowns. Exponentiation
and expansion of the products give \eqref{eq:fourreduction}.
In particular the number of remaining free coordinates
at $w$ is at most the right side of \eqref{eq:kernel}.
It is given by that right side if one omits the Hecke
averages and the dual cusp equations. Here the odd modular values
are retained as inputs in the second family.

The free coordinates are rational polynomials in $P$ by
the logarithm. The converse in Theorem~\ref{thm:rz}
expresses the second family in the signed odd coordinates.
In Theorem~\ref{thm:saad} the recursion for $K=\log\Phi$
uses rational coefficients in the $P$ convention before
taking the final real part. In particular it expresses
$\wtz(\vv)$ itself over $\Q$ in the signed coordinates.
Finish by shuffle.
\end{proof}

The identity \eqref{eq:fourreduction} holds for the numerical
values. In \S\ref{sec:analyticrank} we represent its monomials by
rational Betti functionals. The rank of the resulting matrix
gives the analytic upper bound. In \S\ref{sec:arithlower} we
prove equality by applying the period orbit and comparison theorems.

\section{Some identities of Brown}\label{sec:brown}
The cubic term in the dual Brunault--Zudilin cusp equation
determines the remaining all-one value. We use the
representatives $\zeta_{3,7}$,
$\zeta_{3,9}$ and $\zeta_{5,7}$ of
\cite[(3.4)--(3.6)]{BrownDI}. In particular
\begin{align*}
 \zeta_{3,7}&=\zeta(3)\zeta(7)+\tfrac1{14}
                            \big(\zeta(3,7)+3\zeta(5)^2\big),\\
 \zeta_{5,7}+3\zeta_{3,9}
   &=\tfrac19\zeta(3,9)+3\zeta(3)\zeta(9)+\tfrac53\zeta(5)\zeta(7)
                                      -\tfrac{4309}{1382}\zeta(12).
\end{align*}
Our depth-four representative is
\begin{align*}
 19\cdot691\,\zeta_{3,9}
   ={}&144\zeta(5,3,2,2)-\tfrac{24165}{14}\zeta(5,7)
               -1566\zeta(7,5)-147\zeta(3)\zeta(9)\\
    &+48\zeta(3)^4+9504\zeta(3,7)\zeta(2)+8928\zeta(7,3)\zeta(2)\\
    &-1296\zeta(3,5)\zeta(4)-288\zeta(5,3)\zeta(4)
       -600\zeta(3)^2\zeta(6)+\tfrac{385749687}{77392}\zeta(12).
\end{align*}

\begin{theorem}\label{thm:brown}
Let $\Delta=q\prod_{n\ge1}(1-q^n)^{24}$ and let
$c(\Delta;12)=70\Lambda(4,10;3,5)$. Then
\begin{align*}
 \pi^{-1}\Lambda(\Delta;12)
       &=600\Lambda(4,10;2,5)+480\Lambda(4,10;3,4),\\
 \Lambda(4,8;1,1)&=\frac{45}{128\pi^{10}}\zeta_{3,7}
                                           -\frac{83}{24837120}.
\end{align*}
With this representative of $c(\Delta;12)$ the three formulae
in \cite[(7.1)--(7.3)]{BrownDI} hold, namely
\begin{align*}
 \Lambda(4,10;1,1)&=\frac{36}{691}c(\Delta;12)
                              -\frac{315}{64\pi^{12}}\zeta_{3,9},\\
 \Lambda(4,10;3,1)&=\frac{4027}{1317254400}
                   +\frac{c(\Delta;12)}{45}
                              -\frac{175}{352\pi^{10}}\zeta_{3,7},\\
 \Lambda(6,8;1,1)&=-\frac{162}{4837}c(\Delta;12)
                              -\frac{135}{128\pi^{12}}\zeta_{5,7}.
\end{align*}
\end{theorem}

\begin{proof}
The first identity follows from \eqref{eq:odd}. Since $i^7=-i$,
the entries multiplying $600$ and $480$ in $P$ coordinates are
$\wtz(3)/71280-i\Lambda(\Delta;12)/(1080\pi)$ and
$-\wtz(3)/57024-i\Lambda(\Delta;12)/(1080\pi)$, respectively.

To prove the remaining identities, put
\begin{equation*}
 V=\Lambda(4,12;3,9)-2\Lambda(4,12;2,10)+\Lambda(4,12;1,11).
\end{equation*}
Rational elimination gives the following relations even before we
evaluate the primitives at the elliptic points
\begin{align}
 \Lambda(4,8;1,1)&=-360\LL^{-10}\zeta_{3,7}-\frac{83}{24837120},
 \notag\\
 \tfrac15c(\Delta;12)-9\Lambda(4,10;3,1)&=\frac{140}{11}\Lambda(4,8;1,1)+\frac{157}{10454400},
 \label{eq:binter}\\
 \Lambda(6,8;1,1)+\tfrac9{14}\Lambda(4,10;1,1)&=-4320\LL^{-12}(\zeta_{5,7}+3\zeta_{3,9}),\notag\\
 V&=-\frac{22803}{1664\pi^{12}}\zeta_{3,9}
       +\frac{14175}{128\pi^{14}}\zeta(3)\zeta(11)
       -\frac{43470041}{8499883392000}.\notag
\end{align}
For the weights $(10,4,12)$ use the invariant
$\Omega_{13}^8\Omega_{23}^2$ with
$\Omega_{ij}=\partial_{X_i}\partial_{Y_j}
             -\partial_{Y_i}\partial_{X_j}$.
For $g=S,T$ form $[L_g]_1=[C_g]_1$ and
$[L_g]_2=[C_g]_2-[C_g]_1^2/2$. Compute $[Z_U]_1,[Z_U]_2$
by \eqref{eq:dualrec}. With these entries the two
brackets in \eqref{eq:dualBCH} and the known
$[L_T]_3=[C_T]_3-([C_T]_1[C_T]_2+[C_T]_2[C_T]_1)/2
+[C_T]_1^3/3$ give the following left side of
\eqref{eq:dualcusp}
\begin{equation}\label{eq:bcubic}
 -\frac{40120012800}{13}
 \left(\Lambda(4,10;1,1)-\frac{36}{691}c(\Delta;12)+20160\LL^{-12}\zeta_{3,9}\right).
\end{equation}
The dual cusp equation sets this expression equal to zero and
gives $\Lambda(4,10;1,1)$.
Substituting in \eqref{eq:binter} and the accompanying equations
gives the other three values. Thus the weight-sixteen calculation
determines the weight-fourteen corner without assuming its value.

To reproduce \eqref{eq:binter}--\eqref{eq:bcubic}, use the
following elimination. For increasing even $w\le16$
use a column for every ordered word of weight $w$ and length
at least two. Insert \eqref{eq:single} and the values already
obtained in smaller weights. The rows, in order, are shuffle and
reflection, the third equation of \eqref{eq:cocycle} with
\eqref{eq:tangent}, \eqref{eq:odd}, \eqref{eq:even}, and
\begin{equation*}
 \sum_{w(I)=w}[v]d_I(-a)\,P(I)
   =[v]\left(\chi-\psi-
                  \sum_{0<w(I)<w}P(I)d_I\psi\right),\qquad |v|=w+1 .
\end{equation*}
In this last row move the known single term to the right.
For $j=2,\ldots,w/2$ in turn, take the words $v$ containing
exactly $j$ copies of $b$. Number the positions from zero on
the right. Order the words lexicographically by the increasing
tuple of positions occupied by $b$. Keep a row if it increases
the rank of the preceding system.
At $w=8,10,12,14,16$ the respective column counts are
$9,30,94,259,700$ and the row ranks are $9,30,94,257,699$.
Retain the two parameters at $14$ and the one at $16$ as
indeterminates. In particular \eqref{eq:bcubic} is a polynomial
identity before setting it equal to zero.

For the zeta arithmetic expand each $\Phi$ by cutting a binary
monomial into non-empty blocks. A block of length $h+1$ with
one $a$ preceded by $j$ letters $b$ has coefficient
$(-1)^{h-j}B_h/(j!(h-j)!)$ in $P_b$. The coefficients in $Q$
are $[ba]Q=1$, $[ab]Q=-1$. Use shuffle to remove initial zeroes
and final ones, and identify a convergent binary word with its
reversed complement. At weight $n\le12$ take all indices, at
$13,14$ take depths at most $3,2$ respectively. For every pair
of convergent indices whose product fits the indicated bounds
use both shuffle and stuffle with the products from smaller weights
on the right. Also use the stuffle of $(1)$ with a convergent
index, shuffle regularising at zero. This last rule follows by
comparing the two regularisations for at most one trailing $1$,
where the correction operator is the identity
\cite[Theorem 1]{IKZ}. The free zeta symbols parametrise the
solutions of these relations. We do not assume their independence
as periods.

Substitution in the retained rows over $\Q$ gives
\eqref{eq:binter} and \eqref{eq:bcubic} before elimination of the
last parameter.
\end{proof}

For example, one can check \eqref{eq:binter} in SageMath using
the reduced values.
\begin{verbatim}
from mev import MEV
A = MEV(4,8,1,1)
D = MEV(4,10,3,1)
c = 70*MEV(4,10,3,5)
(c/5 - 9*D - 140*A/11).simplify()
\end{verbatim}
The result is $157/10454400$.

We check directly that the
depth-four representative $\zeta_{3,9}$ belongs to $C_2$.
In weight twelve the only word of length greater than two is
$f_3^4$, since the remaining weight must be even.
Apply Brown's infinitesimal coaction \cite[\S4]{BrownDec}.
On the signed iterated integrals with the forms
$\dd t/t,\dd t/(t-1)$, the coefficient of $f_3$ is obtained
by removing three consecutive symbols. When the flanking symbols
are $0,1$, the triples $000,001,\ldots,111$ have coefficients
$0,-1,2,1,-1,-2,1,0$ in that order. For $1,0$ take the negative of
the coefficient of the reversed triple. Equal flanking symbols
give zero. Thus the four deletions are
\begin{equation*}
 100001001010\ \longmapsto\ 2(100001010)\
   \longmapsto\ 4(100010)\ \longmapsto\ 8(100)\
   \longmapsto\ -8 .
\end{equation*}
The two contributing terms in $19\cdot691\,\zeta_{3,9}$ give
$144(-8)+48\cdot4!=0$. This also places $\zeta_{5,7}$ in $C_2$.

Thus the auxiliary zeta term in \eqref{eq:bcubic} respects
the weight and coradical cutoffs of the double calculation.
The next section treats both parities.

\section{Arithmetic tensor geometry and the modular periods}\label{sec:atg}

In this section and the next two we use OpenAI's work on
arithmetic tensor geometry \cite{ATG,Adelic,Orbit,Zeta} to prove
the lower bounds and compare the two parities.

\subsection{The orbit argument}
We use two results about the action of the monodromy group.
\begin{enumerate}
\item The period orbit theorem \cite[Theorem 7.3]{Orbit}, obtained
by arithmetic tensor geometry and adelic comparison
\cite{ATG,Adelic}. Let $P$ be the de Rham to Betti matrix of a
compatibly presented system at a number field point. Write $G$
for the connected algebraic monodromy group of its $2$-adic
Galois representation in the Betti marking. Then $G$ descends
to $\Q$, and
\begin{equation}\label{eq:orbit}
 F(P)=0\quad\Longrightarrow\quad F(gP)=0
 \qquad(g\in G(\mathbb C),\ F\in\overline{\Q}[X_{ij}]).
\end{equation}
\item The compatible presentation and dyadic density in
\cite[\S\S3--4]{Zeta} for the systems of paths on
$\mathbb P^1\setminus\{0,1,\infty\}$. Thus on adjoining a
sufficiently large finite system of these paths and the Tate
line, the projection of $G$ onto the corresponding mixed Tate
group is surjective. In particular all the odd infinitesimal
translations up to any prescribed weight are available.
\end{enumerate}
We apply \eqref{eq:orbit} to the direct sum of all systems
occurring in a relation. Clearing denominators allows us to
include products, inverse matrices and quotients by a Tate
period. A
presentation here is in terms of cohomology of smooth
quasi-projective varieties, smooth pairs, Tate objects, tensor
operations and subquotients. Subobjects must agree in the rational
Betti mixed Hodge structures, algebraic de Rham spaces and
arithmetic dyadic representations. We will check this separately
for the two modular constructions. Finite field extensions do
not change the connected group.

We use the linear form of the injectivity criterion in
\cite[\S5.1]{Zeta}. For algebraic regular functions $p_i$ on
the space of comparison matrices, a relation over $\overline{\Q}$
among the $p_i(P)$ implies the identical relation among
\begin{equation}\label{eq:orbitfunctions}
                        g\longmapsto p_i(gP).
\end{equation}
Thus one can test a relation by taking matrix coefficients on a
Levi subgroup or successive derivatives on the unipotent radical.
If a specified quotient of the comparison torsor is exhausted
by this orbit, evaluation is injective on its coordinate ring,
by the same argument applied to polynomials. We will need only
particular subspaces of functions. The mixed Tate assertion by
itself gives no information about the cuspidal matrix coefficients.

\subsection{A comparison system for the double integrals}
Let $k+l=w$, $K=k-2$, $L=l-2$. To work on a scheme, take the
Legendre family $\pi$ over $Y=Y(2)$ and put
$\mathbb V_m=\operatorname{Sym}^m R^1\pi_*\Q$. The even powers
descend through the sign ambiguity. We pass to level one by
taking invariants under the deck group on the relevant cohomology
groups. Put
$\Gamma=\operatorname{PSL}_2(\Z)$.

Use the diagonal $\Delta_Y\subset Y^2$ and the exact sequence
\begin{align}
0\longrightarrow H^1(Y,\mathbb V_K\otimes\mathbb V_L)
 &\longrightarrow H^2(Y^2,\Delta_Y;\mathbb V_K\boxtimes\mathbb V_L)
 \notag\\[-2pt]
 &\longrightarrow H^1(Y,\mathbb V_K)\otimes H^1(Y,\mathbb V_L)
 \longrightarrow 0 .\label{eq:diagpair}
\end{align}
Indeed the individual systems have no fixed vectors, and $Y$
has cohomological dimension one. All three terms have compatible
presentations. On a fibre power use the projector onto the
$(-1)$-eigenspace of inversion in each elliptic factor, followed
by symmetrisation of the degree-one systems (with the Koszul
sign on cohomology). Only one fibre degree survives. Leray for
the total space and for its smooth divisor above the diagonal
then gives \eqref{eq:diagpair}, with the same operations on
ordinary and relative cohomology. The projectors are algebraic.
The level, Hecke and contraction maps on the end terms come
from finite covers, isogenies, and polarisation.

Pull back on the right to the tensor of the two level-one
Eisenstein lines, and on the left project to level one, apply
the $j$-fold contraction $\partial^j$ and take the parabolic
Hecke summand. Here $\partial=\partial_{X_1}\partial_{Y_2}-
\partial_{Y_1}\partial_{X_2}$ with the variables identified
after all differentiations. Write
\begin{equation*}
 d=w-2-2j,\qquad
 H_d=H^1_{\rm cusp}(\Gamma,V_{d-2}).
\end{equation*}
We take $0\le j\le\min(K,L)$ and only need $s_d>0$.
The residue identifies the Eisenstein line with $\Q(1-k)$,
respectively $\Q(1-l)$. The contraction contributes $\Q(-j)$.
Twisting by $w-2$ therefore gives the extension
\begin{equation}\label{eq:cuspExt}
         0\longrightarrow H_d(d+j)\longrightarrow D_{klj}
                    \longrightarrow\Q(0)\longrightarrow0 .
\end{equation}
The Hecke decomposition used here is rational, since one may
separate the Eisenstein and parabolic eigenvalues of a single
$T_p$ by their coprime polynomials. Taking the full parabolic
space of dimension $2s_d$ avoids choosing a rational period for
any cusp form.

\subsection{The Betti column}
We now identify the cochains of
\eqref{eq:gauge}--\eqref{eq:corrected} in this extension.

\begin{lemma}\label{lem:diagcolumn}
In the Betti marking of \eqref{eq:cuspExt}, $v_{klj}$ is the
lower part of an algebraic de Rham lift of $1$, up to a rational
change of splitting and the sign of the connecting map. In the
two rational eigenspaces of the involution on $H_d$ its components
are real and purely imaginary, respectively, in the order
$(-1)^j,(-1)^{j+1}$.
\end{lemma}
\begin{proof}
Write $\omega_k=\G_k(z)(X-zY)^K\,\dd z$. The algebraic
Eisenstein differential in the Betti frame is
$\LL^{k-1}\omega_k$. Indeed the invariant differential with
unit Tate expansion has periods $\LL$ times the two linear
periods, and Kodaira--Spencer supplies $\dd q/q=\LL\,\dd z$.
Equivalently this is the de Rham normalisation of
\cite[\S4]{BrownMMV} and \cite[\S7]{Saad}. The exterior product
of the two algebraic differentials vanishes on restriction to the
diagonal. We may therefore take it as a relative lift with zero
diagonal component. Dividing by the comparison on the top line
removes $\LL^{w-2}$, with the rational generator chosen to be
$[z_k]\otimes[z_l]$.

We compute the descent in the cone of restriction. On the upper
half-plane put
\begin{equation*}
 F_k(z)=\int_{\vec 1_\infty}^z\omega_k-B_k',\qquad
 J_{kl}(z)=\int_{\vec 1_\infty}^z F_k\omega_l .
\end{equation*}
Include the change of variable in the slash on functions.
Then $F_k|g-F_k=z_k(g)$. A primitive of the exterior product
is $F_k(z_1)\omega_l(z_2)$. Its change under $(g,h)$ has
primitive $z_k(g)F_l(z_2)$. Taking a second difference gives
the external group cup product. On restriction to the diagonal we
can integrate the first primitive once more to obtain $J_{kl}$. Its
difference, with the
preceding correction, is the constant
\begin{align*}
 J_{kl}|g-J_{kl}-z_k(g)F_l
 &= C_g[k,l]-(B_k'|g) C_g[l]+ z_k(g) B_l'\\
 &= C'_g[k,l]-\tfrac12\big((B_k'B_l')|g-B_k'B_l'\big).
\end{align*}
These successive primitives compute the de Rham to singular
map by the group resolution on the contractible cover. In
particular the pair in the cone is the external cup product
and the displayed cochain, whose coboundary is its restriction.
Subtracting the rational lift with diagonal component $D^0_{kl}$
leaves exactly \eqref{eq:corrected} in cohomology. We make this
change of primitive in both factors. The calculation restricts to
the level cover and descends by the normalised trace.

Conjugating the integration variable by $z\mapsto-\bar z$
gives $\overline{C_g[\kk]}=(-1)^r C_{JgJ}[\kk]|J$.
The same is true of $C'$ since $B$ is purely imaginary and
$J$-invariant. Each contraction changes the sign of the
involution. The assertion about the two components follows.
\end{proof}

\subsection{Nonvanishing in every Hecke embedding}
For the selected pair \eqref{eq:choose} one has $j<\min(K,L)$.

\begin{lemma}\label{lem:RScol}
For every normalised eigenform $f$ of weight $d$ the imaginary
part of the selected column has nonzero $f$-projection.
\end{lemma}
\begin{proof}
We carry out the Rankin--Selberg calculation of \cite[Theorem
9.2]{BrownMMV} without the Tate rescaling, keeping track of the
real structure in Lemma~\ref{lem:diagcolumn}.
Put $p=X-zY$, $y=\Im z$ and
\begin{equation*}
 E_{a,b}(z,s)=\frac12\sum_{(u,v)=1}
           \frac{y^s}{(uz+v)^a(u\bar z+v)^b|uz+v|^{2s}}.
\end{equation*}
The equivariant primitive $R_k=\Im F_k$ is
\begin{equation*}
 R_k=\frac{K!\zeta(k)}{\LL^k}
             \sum_{a+b=K} E_{a,b}(z,1)p^a\bar p^b .
\end{equation*}
Indeed after removing the coprimality condition, the
$z$-derivative of
$\sum_{a+b=K}(z-\bar z)p^a\bar p^b/
 ((uz+v)^{a+1}(u\bar z+v)^{b+1})$
telescopes to $(K+1)p^K/(uz+v)^k$.
Thus $\dd R_k=\Im\omega_k$, and uniqueness follows from
$V_K^\Gamma=0$. The imaginary part of \eqref{eq:corrected}
is represented by the closed form
\begin{equation}\label{eq:imagform}
          R_k\Re\omega_l-(\Re\omega_k)R_l .
\end{equation}
In fact one subtracts $\dd((\Re F_k)R_l)$ from
$\Im(F_k\omega_l)$ in the primitive calculation above.
The form \eqref{eq:imagform} is invariant and of polynomial growth.

For the cuspidal cup pairing, contract \eqref{eq:imagform} $j$
times, wedge the result with
$\bar f\,\bar p^{d-2}\dd\bar z$ and integrate over a fundamental
domain. The cusp form and its primitive normalised to vanish at
infinity decay exponentially, so Stokes'
formula permits a compactly supported representative on that
side. Equivalently one may use the pairing of
\cite[\S9.3]{BrownMMV}. In the first term the
only surviving monomial in $R_k$ has $\bar p$-degree $j$.
Indeed each contraction uses one $\bar p$ and one $p$, and
the final pairing sets $(X,Y)=(\bar z,1)$. The factor from
differentiation is $(-1)^j j!L!/(L-j)!$ times the common
power $(z-\bar z)^{d+j-2}$. The reversed product has the same
formula without $(-1)^j$, with $K,L$ interchanged.

For the first term unfold the series $E_{d+j-l,j}(z,s)$ against
$\G_l\bar f\,y^{d+j-2}\dd x\dd y$. Integrating the Fourier
series on the strip for $\Re s$ large gives
\begin{equation*}
 \frac{\Gamma(t)}{(4\pi)^t}
     \sum_{n\ge1}\frac{\sigma_{l-1}(n)a_n(f)}{n^t}
  =\frac{\Gamma(t)}{(4\pi)^t}
     \frac{L(f,t)L(f,t-l+1)}{\zeta(2t+2-d-l)},\qquad t=d+j+s-1 .
\end{equation*}
The equality follows prime by prime. The integral is holomorphic
down to $s=1$ by absolute convergence of the defining Eisenstein
series there and cuspidal decay. At $s=1$ the denominator is
$\zeta(k)$. On putting $u=k-j-1$, $v=l-j-1$, the difference
of the two terms is therefore, up to a common nonzero factor,
\begin{equation*}
 L(f,d+j)\left( (-1)^j\frac{L(f,u)}{\LL^k(v-1)!}
       -\frac{L(f,v)}{\LL^l(u-1)!}\right).
\end{equation*}
Since $u+v=d$ and $\Lambda(f,v)=(-1)^{d/2}\Lambda(f,u)$,
the terms add. The result is a nonzero multiple of
$\Lambda(f,d+j)\Lambda(f,u)$. In \eqref{eq:choose} we have
$u=2$ or $3$. The points $d-u$ and $d+j$ are both in the
half-plane of absolute convergence of the Euler product.
This proves the lemma for every embedding of the Hecke field.
\end{proof}

\subsection{The modular orbit and the two parities}
For each Hecke orbit let $E_f$ be its coefficient field, and
choose an $E_f$-basis in each involution line. For a given $d,j$
order these lines as in Lemma~\ref{lem:diagcolumn}. Write
$(x_\alpha,y_\alpha)$ for the resulting real and purely
imaginary coordinates of $v_{klj}$, expanded in the same rational
basis of $E_f$ in both lines. Here $\alpha$ ranges over all the
basis indices and all the Hecke orbits in weight $d$. We use
the same bases for every $k,l$ with these $d,j$. Define
\begin{equation*}
 a_w=\sum_{j\ge0}s_{w-2-2j},\qquad
 N_w=\sum_{\substack{3\le b\le w-3\\b\ {\rm odd}}}
                         \Q\wtz(b).
\end{equation*}

\begin{theorem}\label{thm:modorbit}
The orbit and density results of \S\ref{sec:atg} give the following statements.
\begin{enumerate}
\item Both coordinates of all the selected columns, for all
$d,j$, are linearly independent over $\overline{\Q}$ modulo
the $\overline{\Q}$-span of mixed Tate periods of
$\mathrm{MT}(\Z)$ with arbitrary Tate twists.
\item For $w=2n\ge8$ one has
\begin{equation}\label{eq:oddexact}
                \dim_{\Q} O_{2n}=n-2+a_{2n}.
\end{equation}
In \eqref{eq:oddspace} all the $L$-values on rational bases
and all the indicated odd zeta values are independent, even over
$\overline{\Q}$. This remains true on taking their union over
all weights, listing each zeta value only once.
\item At fixed $w$, modulo $\Q$ every real coordinate $x_\alpha$
of any column is a rational combination of the $a_w$ selected
real coordinates. The corresponding assertion for $y_\alpha$
holds modulo $N_w$.
\end{enumerate}
\end{theorem}

\begin{proof}
Take any finite collection of \eqref{eq:cuspExt} with the
Tate line, the pure systems and the required mixed Tate systems.
The connected dyadic group on the pure systems has derived group
\begin{equation}\label{eq:bigimage}
       \prod_{[f]}\operatorname{Res}_{E_f/\Q}\SL_2 ,
\end{equation}
with one factor per Hecke orbit, simultaneously on all its twists.
Indeed the representations on the parabolic summands are those
attached to the eigenforms, in the cohomological convention.
We apply the open image theorem of Ribet and Momose in the
simultaneous form of \cite[Theorem 3.4.2]{Loeffler}. There are no nontrivial
twists between level-one eigenforms, including their conjugates.
At a prime ramified in the character, twisting an unramified
two-dimensional parameter makes it ramified. This also excludes
CM. The formula over $\Q_2$ gives \eqref{eq:bigimage} in the
Betti marking over $\Q$ by \eqref{eq:orbit}, since the Hecke
actions are rational in this marking. The determinant of the
plane in $H_d(d+j)$ is $\Q(d+2j+1)$. In particular different
$j$ for the same $f$ give inequivalent representations of the
full reductive quotient, whose cyclotomic character is infinite.

Choose a rational Levi subgroup of $G$. Its action admits a
rational splitting of each extension \eqref{eq:cuspExt}. Thus
in the original coordinates the orbit of a column has the form
\begin{equation}\label{eq:levi}
                  b+\rho_{d,j}(g)(v_{klj}-b)
\end{equation}
on this subgroup, with $b$ rational. The projection of
$v_{klj}-b$ in each selected eigenplane is nonzero by
Lemma~\ref{lem:RScol}, since the Hecke fields are totally real.
Over $\mathbb C$ these planes, counted once for each embedding
and twist, are pairwise inequivalent irreducibles. The linear
span of the orbit of their tuple is their direct sum. Indeed it
is a submodule with nonzero projection to every summand in a
multiplicity-free semisimple module. The same argument separates
the tuple from the characters on the mixed Tate systems, where
the derived group acts trivially. Applying \eqref{eq:orbitfunctions}
proves the first assertion. The argument applies whether or not
the dyadic extensions split.

By \eqref{eq:gauge}--\eqref{eq:corrected}, every $y_\alpha$
belongs to $iO_w+N_w$. Only products of a rational single
coordinate and an imaginary single can enter its correction.
Theorem~\ref{thm:rz} gives $N_w\subset iO_w$. The $n-2$ single
letters are independent by the mixed Tate density and
\eqref{eq:orbit}. Thus the selected imaginary coordinates
attain the upper bound in Theorem~\ref{thm:rz}. The change of
generators modulo singles is a square rational change of basis.
The first assertion now proves the independence across weights
as well.

This change of basis proves the assertion for the imaginary
coordinates. For the real coordinates, Lemma~\ref{lem:heckediag}
suffices, but the orbit argument also gives a direct proof. Given a relation on the
imaginary coordinates modulo $N_w$, use the unipotent
matrix $(x,y)\mapsto(x,y+t x)$ in \eqref{eq:bigimage}
and subtract the value at $t=0$ in \eqref{eq:levi}.
This gives the corresponding relation on real coordinates
modulo rational numbers. At fixed $w$ each $d$ has only
one $j$, so the action can be taken simultaneously.
\end{proof}

In particular the two parity spaces at a given $w$ together
require precisely $2a_w$ cuspidal coordinates over the single
values and constants. The descent in \eqref{eq:orbit} ensures
that the change of origin in \eqref{eq:levi} is rational, as
required for the assertion modulo rational numbers.

\section{Injectivity on the highest coradical quotient}\label{sec:inject}

To apply \eqref{eq:orbit} to modular paths, we need the action on
the relative completion at a tangential base point. The pure
local system on the modular curve has infinite monodromy, which a
description by paths on a punctured line with constant
coefficients would lose.
We use ordinary fibres and recover the tangent by its inertia,
in the spirit of \cite[\S3.1]{Zeta}.

\begin{theorem}\label{thm:inj}
With the two arithmetic inputs of \S\ref{sec:atg}, every algebraic
linear relation among the numerical $P$ of length at most $r$
annihilates \eqref{eq:symbol} in length $r$. This still holds
if one adds matrix coefficients of compatible systems killed
by $r$ successive infinitesimal unipotent actions. In particular
for $r\ge2$ one may add the columns \eqref{eq:cuspExt}.
Consequently evaluation preserves the highest quotient in
Theorem~\ref{thm:coradintro}. In particular the numbers
\begin{equation}\label{eq:indall}
                    1,\quad \Lambda(\kk;1^r)
       \quad (r\ge1,\ k_i\ge4\text{ even})
\end{equation}
are linearly independent over $\overline{\Q}$.
\end{theorem}

We first compute monodromy at ordinary points. Inertia then
determines the change to the tangential base point, where we
differentiate the joint arithmetic action. Throughout the proof
we may truncate the completed groups to finitely many polynomial
degrees and a finite nilpotence class.

\subsection{Presenting the ordinary monodromy}
For \eqref{eq:orbit} we need to express monodromy in terms of
comparison matrices using only algebraic coefficients.

\begin{lemma}\label{lem:ordinary}
On an open of the Legendre line over $\overline{\Q}$ let $\mathcal E$
be an algebraic regular singular connection built by successive
extensions of tensor constructions on the Legendre system,
including direct summands and constant lines. After restricting
to a smaller open and choosing an ordinary algebraic point $o$,
each monodromy matrix of $\mathcal E$ in an algebraic de Rham
frame is an algebraic linear function of finitely many matrices
\begin{equation}\label{eq:ordmat}
                P_W^{-1}\rho_{W,B}(\gamma)P_W .
\end{equation}
Here $P_W$ is the comparison on an ordinary fibre of a geometric
system $W$ or its dual. The systems are common to all loops
$\gamma$. In particular replacing $P_W$ by $gP_W$ in these
functions acts by conjugation on the Betti loop matrices.
\end{lemma}
\begin{proof}
First work with local systems over $\mathbb C$. On the current
open curve $Y'$ fix an auxiliary algebraic point $a$. For varying
$x\ne a$ put $\mathcal L(F)_x=H^1(Y',\{a,x\};F^\vee)^\vee$.
This functor is exact since relative degrees zero and two
vanish. It has an exact sequence
\begin{equation*}
 0\longrightarrow H^1(Y',a;F^\vee)^\vee
       \longrightarrow \mathcal L(F)_x\longrightarrow F_x
       \longrightarrow0 .
\end{equation*}
Pushing out by a relative cohomology class gives, up to orientation,
its image in $H^1(Y',F^\vee)$. Indeed a path from $a$ to $x$
splits the fibre sequence by transporting a coefficient at $x$
along the path. Continuing this path around a loop adds the
chain of that loop with its transported coefficient. Evaluation
gives the usual period cocycle. Relative $H^1$ maps onto
absolute $H^1$.

To realise an extension of $F$ by $V$, apply this to
$\mathcal L(F\otimes V^\vee)\otimes V$. Pull back along the
identity tensor in $V^\vee\otimes V$ and push out using a
lift of the class in $H^1(Y',F^\vee\otimes V)$. This gives
the extension, allowing a direct sum with $V$ in forming the
pushout. Exactness proves inductively that the desired local
system is a subquotient of systems built by tensor products,
sums, the indicated projectors and $\mathcal L$.

The ambient systems in this induction admit a geometric
presentation in a single fibre degree, working with their
duals. For a Legendre factor take inversion anti-invariants
and use polarisation for duals. If the dual of the preceding
system is the image of a geometric projector in degree $b$,
zero in other degrees, relative Leray gives degree $b+1$ on
the total space relative to the fibres over $a,x$. Tensor
products use fibre products. To recover the relative group from
ordinary cohomology, take the affine coordinate $t$ and adjoin
$u,v$ with $uv=(t-a)(t-x)$. The anti-invariant part under
$u\leftrightarrow v$ in degree $i+1$ is the relative cohomology
in degree $i$ twisted by $-1$.
Indeed off the divisor the anti-invariants are the degree-one
cohomology of $\mathbb G_m$, by inversion. At the divisor the
local inverse image of a small polydisc contracts in the two
normal variables. Thus the only anti-invariant direct image is
extension by zero of $\Q(-1)$ in degree one. This is the
suspension construction of \cite[\S3.4]{Zeta}. The new space is
smooth by transversality. Earlier fibrewise projectors lift.
Shrinking the open at each step gives families with locally
constant cohomology in all realisations. In particular their
ordinary fibres are compatibly presented. For dual systems we
take the inverse transpose of each comparison matrix.

We need the subquotient description only for geometric monodromy.
Regular singular Riemann--Hilbert over $\mathbb C$
gives algebraic subbundles and horizontal maps to realise it.
These exist over $\overline{\Q}$ after shrinking. Indeed write
the finitely many maps and subspaces in rational function
frames, clear denominators in horizontality and impose the
nonzero minors for their ranks. With the degrees of a complex
solution fixed these are finitely many algebraic conditions,
which have an algebraic solution. Choose $o$ avoiding their
exceptional sets. At $o$ take algebraic linear lifts and
projections for the subquotient. This gives \eqref{eq:ordmat}.
We apply the orbit theorem to the ambient cohomology only.
No arithmetic compatibility of these last subquotient maps
has been presumed.
\end{proof}

Apply the lemma to the following connection. With a finite
alphabet of even degrees let $U_E$ be the unipotent group of
group-like series in the letters $e_k V_{k-2}$, through a fixed
length. Put $R=\operatorname{PSL}_2$ and use the right
semidirect product with multiplication $(g,A)(h,B)=(gh,A|h\,B)$.
For an ordinary lift of $o$ to the upper half-plane let
$\phi_o(g)=(g,C^o_g)$ be the analogue of \eqref{eq:cocycle}
with base point $o$. Write $\phi_\partial(g)=(g,C_g)$ for the
tangential one. In the truncated tensor algebra take the tensor
connection on the Legendre factors and insert on the right the
algebraic forms $\LL^{k-1}\omega_k$ of
Lemma~\ref{lem:diagcolumn}. It is flat on a curve and regular
singular by the extension property. Parallel transport in
horizontal frames gives the ordered integrals by $\dd I=I\omega$.
The changes between these frames and algebraic frames at $o$
use only the pure Legendre comparison and the Tate line. Reading
the coefficient starting at the tensor unit and undoing the
Tate factors therefore gives $\phi_o$ from \eqref{eq:ordmat}
on the level subgroup. The smaller open surjects on its
fundamental group. The pure matrices will be fixed by the
unipotent actions below.

\subsection{Inertia determines the change of base point}
Choose the path from the tangent to $o$ consistently with the
lift. In the flat geometric frame the two homomorphisms differ
by conjugation by an element of $U_E$. We know the image of
$T^2$ at the tangent from \eqref{eq:tangent}.

\begin{lemma}\label{lem:inertia}
In the inverse limit over the alphabets and lengths, the
centraliser of $\phi_\partial(T^2)$ in $U_E$ is trivial.
More precisely, through length $r$ on letters of degrees at
most $D_0$ it is enough to impose commutation through length
$r+1$ on letters of degrees at most $D_r$, where the $D_i$
are even and $D_{i+1}> rD_i$.
\end{lemma}
\begin{proof}
Write the logarithm of inertia divided by two as $N$.
Its degree-zero action is, up to the convention for brackets,
$Y\partial_X$. Its length-one term in degree $H$ has
nonzero highest coefficient $c_{H+2}X^H$, by
\eqref{eq:tangent}. Indeed passing between a logarithm and
an exponential changes that term only by multiples of
$Y\partial_X$ and the factor two already removed.

Suppose $[N,v]=0$ and let $v_s$ be the part of Lie length $s$
of $v$. We prove that $v_s$ vanishes on degrees up to $D_{r-s}$.
At step $s$ project first to the letters of degrees at most
$D_{r-s+1}$. All shorter terms have vanished by induction.
Thus $v_s$ is a sum of lowest weight vectors, and
$[N_1,v_s]$ vanishes modulo the image of $Y\partial_X$ by
the length-$(s+1)$ equation. In this latter calculation we may
replace each component of $N_1$ by its highest term.

Fix an ordered tensor of $s$ degrees at most $D=D_{r-s}$
and append $H=D_{r-s+1}$ on the right. A term of $v_s$
already containing $H$ in this calculation has torus weight
at most $-H+(s-1)D$ by Clebsch--Gordan. Even after adjoining a
highest term of degree at most $D$ it has negative weight, so
it vanishes in the coinvariants. The remaining term, up to a
nonzero scalar, is the specified component of $v_s$ tensored
with $X^H$. This operation is injective on lowest vectors
in the coinvariants. On each summand $V_b$, $b\le sD<H$,
apply the $b$-fold contraction to $Y^b\otimes X^H$. It gives
a nonzero multiple of $X^{H-b}$, which survives. This argument
takes place separately on every multiplicity space. Hence the
chosen coefficient vanishes, proving the induction.
\end{proof}

It follows that $\phi_\partial$ on the prescribed letters
is an algebraic function of the ordinary matrices on the
enlarged alphabet. Indeed, the ordinary image of $T^2$ is in the $U_E$-orbit of the
known tangential element in the truncated semidirect product.
The orbit is closed, since the acting group is unipotent and
the ambient variety affine. The orbit map identifies it with
the homogeneous space by the stabiliser. Projection of the
conjugator to the smaller alphabet and length descends regularly
to this space by Lemma~\ref{lem:inertia}. These constructions
are defined over $\Q$. Equivalently one can solve the successive
linear equations for the logarithm of the change of frame.
In particular no transcendental entry of that frame needs
to be inserted as a coefficient in \eqref{eq:orbit}.

To recover the full modular group from its normal level
subgroup, use the conjugation equations and the equation for
a positive power belonging to the subgroup. With the reductive
component known, these equations are linear in each new length.
The homogeneous difference is invariant under the level subgroup,
hence under $R$. The power equation sets a positive integral
multiple of this difference equal to zero, so the difference
vanishes. A fixed rational left
inverse suffices at each step. This recovers in particular the
$S$-matrix.

\subsection{The action on the modular group}
Let $\mathcal G$ be the relative completion of $\Gamma$ over
$\Q$ for $\Gamma\to R$, and $U_{\rm rel}$ its prounipotent
radical. Write $L_i$ for its lower central series, starting
with $L_1=U_{\rm rel}$. We recall the structure needed from
relative completion \cite[\S10]{HM}, \cite[\S\S10--12]{BrownMMV}.
In the Betti fibre at the tangent one has
\begin{equation}\label{eq:abrel}
 \gr^L_1 U_{\rm rel}
     =\prod_{m\ge0,\ m\ {\rm even}}
          V_m\otimes H^1(\Gamma,V_m)^\vee .
\end{equation}
Indeed the universal property applied to $R\ltimes V_m$
identifies equivariant maps out of the abelianisation with
crossed homomorphisms modulo coboundaries. The higher quotients
are generated by brackets. The homomorphisms $\phi_\partial$
factor through $\mathcal G_{\mathbb C}$. In degree one they
pair the cohomology dual with $[z_{m+2}]$ by
\eqref{eq:gauge}, killing the cuspidal factors.

To describe the dyadic action needed in \eqref{eq:orbit},
consider the geometric fundamental group
of the modular orbifold with the central sign removed,
or equivalently with the level cover and its deck group.
The tangent is the unit in the parameter $q$, with the lift
given by $q^{1/2}$ on the level cover. The profinite group
at the tangent is $\widehat\Gamma$ by Riemann existence
on the cover and descent. Its Galois action preserves the
Legendre quotient up to the action on the fibre and sends
$T$ to $T^{\chi_2}$ on pro-$2$ inertia, with $\chi_2$ the
cyclotomic character. In the relative completion this formula
uses the unipotent one-parameter group generated by $T$.
The pure elliptic system at the tangent splits into two Tate
lines. Indeed in the Tate uniformisation the division points
are represented by roots of unity and $q^{1/2^a}$, with the
latter fixed by the splitting at the unit tangent. Equivalently
one can use the coordinate $\lambda/16=q^{1/2}+O(q)$ of the
Legendre line. Finite sign characters have no effect here.

The action extends to $\mathcal G_{\Q_2}$. To see this directly,
any finite relative representation over $\Q_2$ has compact
image closure on $\Gamma$. On its diagonal blocks this follows
from integrality of the standard monodromy. For an extension
one rescales the lattices in the graded pieces to accommodate
the off-diagonal blocks of a finite set of generators and
their inverses. Thus such representations extend continuously
to the profinite group, and Galois transport gives relative
representations again. In \eqref{eq:abrel} this is the
usual arithmetic action on the tangent fibre and on cohomology.
For $H^1$ this follows also from the description by crossed
homomorphisms, first with finite coefficients on the level
cover and then by passage to the limit. The action on
\eqref{eq:abrel} is therefore semisimple. The tangent and
Eisenstein factors are Tate, and the cuspidal factors are the
pure Hecke planes of \eqref{eq:bigimage}.

Here and below one can work with finite quotients stable
under these actions. Choose a Levi subgroup lifting $R$
and equivariant generators lifting \eqref{eq:abrel}. Give
a generator in $V_m$ polynomial degree $m$. Define
$\mathcal G_{M,t}$ by retaining bracket words of length at
most $t$ and \emph{sum} of polynomial degrees at most $M$,
where the sum is taken before any contractions. The excluded
words generate an ideal. Every equivariant substitution
of a bracket for a generator in $V_m$ uses factors whose
degrees add to at least $m$, by Clebsch--Gordan. The same
is true for equivariance up to an automorphism of $R$.
Conjugation by the radical preserves the ideal. By
conjugacy of Levi subgroups the ideal is independent of
the lifts, and is stable under the arithmetic action.
The quotient is finite dimensional since each multiplicity
in \eqref{eq:abrel} is finite. These quotients suffice for
any finite alphabet and length by taking $M$ at least the
largest total polynomial degree of the required words.

Form the connected Zariski closure $\mathcal A$ over $\Q_2$
of the joint action on the following two sets of finite data.
\begin{enumerate}
\item the ambient systems in Lemma~\ref{lem:ordinary}, the
ordinary Legendre fibre, the Tate and mixed Tate systems,
the pure cohomology groups in \eqref{eq:abrel} used here,
and any additional comparison systems in the relation,
\item the action on a sufficiently large relative quotient
at the tangent together with the change to the ordinary
base point along the chosen topological path.
\end{enumerate}
The second action is on a group and a torsor. In the chosen path
frame we describe it algebraically by an automorphism
$\theta_\partial$ and a path cocycle. We need this description
only to compute the action. Projection
to the first list is onto $G_{\Q_2}$ by density. Over
characteristic zero this projection maps unipotent radicals
onto unipotent radicals, since the quotient by the image of
the radical is reductive. For computing the action extend
scalars to $\mathbb C$ by an abstract field embedding
$\Q_2\hookrightarrow\mathbb C$. Only algebraic identities
are extended in this way. The orbit theorem is applied to
the rational group of the first list.

For $u\in R_u\mathcal A$ the values of the modular coefficients
at $uP$ are obtained from
\begin{equation}\label{eq:precompose}
             \phi_\partial\circ\theta_\partial(u^{-1}).
\end{equation}
To pass from ordinary to tangential matrices we must check
equivariance. On an ordinary loop,
\eqref{eq:ordmat} inserts $u_W^{-1}\rho_{W,B}(\gamma)u_W$.
For a Galois element this conjugation on dyadic matrices
is the action on the loop by the inverse Galois element.
The assertion persists for the joint closure. More explicitly,
take the Zariski closure over $\Q$ of the joint geometric
image of the ordinary loops in the ambient matrices and the
finite relative quotient. Every equation of this closure
holds on profinite loops over $\Q_2$ by continuity. The
conjugated tuple, with the action on the relative quotient
transported to $o$, lies in that closure for every Galois
element, hence for $\mathcal A$. Over $\mathbb C$ the formula
of Lemma~\ref{lem:ordinary} giving $\phi_o$ agrees on the
whole geometric closure with evaluation on the relative
quotient, by density of topological loops. This argument
works also if the smaller open has extra punctures. The
pure comparison at $o$ is fixed by $u$, by semisimplicity of
the Tate and elliptic-curve representations.

At the tangent $u$ fixes the reductive component and inertia.
The path cocycle for $u$ has trivial reductive component as
both pure fibres are fixed. Thus transporting the ordinary
action back differs from \eqref{eq:precompose} only by a
conjugation in $U_E$. The latter representation already has
the prescribed inertia. Lemma~\ref{lem:inertia} and the full
group reconstruction prove \eqref{eq:precompose}, first on
the level subgroup and then on $\Gamma$.

\subsection{Taking the successive derivatives}
\begin{proof}[Proof of Theorem~\ref{thm:inj}]
Choose a Levi subgroup of $\mathcal A_{\mathbb C}$. For each
required $m$ take a lift $D_m\in\Lie R_u\mathcal A_{\mathbb C}$
of the translation dual to the odd letter of weight $m-1$.
The projection exists by the density input and the surjection
of radicals. Choose lifts invariant under the derived Levi
group, by complete reducibility, since that group acts trivially
on the mixed Tate quotient. Multiply by a nonzero scalar so
that the derivative of $\wtz(h-1)$ is $\one_{m=h}$ on the
chosen finite set. This normalisation is permissible after
\eqref{eq:orbit}. Indeed the unnormalised derivative is a
nonzero Tate period when $h=m$ and vanishes on the other
one-letter extensions.

We identify the leading term of this action with the operator of
\S\ref{sec:corad}. The automorphism
in \eqref{eq:precompose} acts trivially on $R$ and on
\eqref{eq:abrel}, by the semisimplicity just proved. Hence
it acts trivially on every $\gr_i^L$ and its infinitesimal
action raises bracket length by at least one. On the reductive
group the first variation is a crossed homomorphism into
$\gr^L_1$. Such an algebraic cocycle is inner by reductivity.
The same inner automorphism on the entire group, together
with a map $\gr^L_1\to\gr^L_2$ equivariant for $R$, gives
the full leading action. This follows by subtracting the
inner action and differentiating the conjugation law by $R$.
An ambiguity in the inner element would be an invariant of
$\gr^L_1$, which is zero since $H^1(\Gamma,\Q)=0$.

After projection to the Eisenstein letters the equivariant
map factors through the Eisenstein part of \eqref{eq:abrel}.
Indeed the leading maps on the graded pieces commute with the
derived Levi group. Changing a lift from one length to the next
does not affect these leading maps, since the infinitesimal
action raises length. The source coming from a cusp form is
a sum of nontrivial planes for \eqref{eq:bigimage}, whereas
the projected target is trivial under that group. Cuspidal
letters therefore contribute nothing to the highest derivative. The
argument applies before projection even if
the full higher action does not preserve the Eisenstein quotient.

On a modular edge the inner term now has the form
$(B|g)C_g-C_gB$. Its length-one part is determined by
differentiating \eqref{eq:single} and \eqref{eq:tangent}
using \eqref{eq:orbit}. Thus $B=B_m^*$, since $T$-invariance
leaves just $Y^{h-2}$ in each letter and $S$ fixes its
coefficient by the difference $X^{h-2}-Y^{h-2}$. The
equivariant term is determined by the length-two equation
at $T$. The calculation following \eqref{eq:symbol} gives
precisely \eqref{eq:delta}. Indeed the coinvariant of
$c_hX^{h-2}$ generates each input as an $R$-module, and
$c_h\ne0$.

Here a function of length $j$ on the relative group
here means a coefficient of tensor length at most $j$, using
bracket length on a set of lifts of \eqref{eq:abrel}. The
length filtration is independent of the chosen lifts. A
first-order inner term replaces a reductive input by one
letter, and a derivation replaces an input letter by at least
two. Dually each derivative lowers the length of a coefficient
by at least one. Terms raising length by two or more cannot
contribute after $r$ differentiations of an $r$-slot coefficient.
It follows from \eqref{eq:precompose} that taking
$D_{m_1}$ first, then $D_{m_2}$, and so on, gives exactly
\begin{equation*}
   \frac{[\kk;\ssv]\mathcal R_{m_1}\cdots\mathcal R_{m_r}(1)}
        {\lambda(\kk;\ssv)} .
\end{equation*}
One can equivalently expand a product of $r$ one-parameter
groups in \eqref{eq:precompose} and extract the coefficient
linear in each parameter. An extension of two semisimple
systems, as in \eqref{eq:cuspExt}, is killed by two such
actions. Applying these tests to \eqref{eq:orbit} proves
the assertion on relations.

In particular on the all-one words the tests give the
diagonal matrix in \eqref{eq:all1top} with no zero entry.
Removing the greatest length of a finite relation and
descending proves \eqref{eq:indall}.
\end{proof}

Define the numerical filtration on the span at a given cutoff
by the images of the intersections of the specified lift space
with $C_j$. The preceding theorem and Theorem~\ref{thm:corad}
show that the map from the highest graded piece of the lift
space to this numerical highest graded piece is an isomorphism.
For example, an equality to the period of a lift in $C_{r-1}$
inside this space gives a numerical relation to which the
derivative test applies. Thus we need injectivity only on the
indicated quotient.

\section{Dimensions and Hilbert polynomials at level one}\label{sec:hilbert}

\subsection{Attaining the analytic upper bound}
To prove that the bounds in \eqref{eq:upperdouble} are sharp,
we use the orbit and density results of \S\ref{sec:atg}.

\begin{proposition}\label{prop:doublebasis}
Over $\Q(i)$ a basis of $\M_{2n,2}\otimes_{\Q}\Q(i)$ consists of
\begin{enumerate}
\item $1$ and the $\wtz(k-1)$, $4\le k\le 2n$ even,
\item $P(k,l;1,1)$ for \emph{ordered} pairs $k+l\le 2n$,
\item both coordinates of the selected columns \eqref{eq:choose}
for $d+2j+2\le 2n$, expanded in rational Hecke bases.
\end{enumerate}
Dividing each imaginary entry by $i$ gives a rational basis of
the real space, independent even over $\overline{\Q}$.
\end{proposition}
\begin{proof}
All these numbers belong to the filtered space after the
indicated changes of scalars. In the last case use
\eqref{eq:corrected}. The correction terms are constants,
singles and products of singles of total weight at most $w$.
To prove independence, apply the two successive derivatives of
Theorem~\ref{thm:inj} to a relation. They extract the coefficient
of each ordered pair separately. Theorem~\ref{thm:modorbit} then
eliminates the columns, and \eqref{eq:single} and the one-letter
tests settle the remaining terms.

For spanning apply Theorem~\ref{thm:analyticdouble}.
The imaginary coordinates of the selected columns
may replace the modular values of \eqref{eq:oddspace}
by the change of basis in the proof of
\eqref{eq:oddexact}. This proves the assertion.
\end{proof}

\subsection{Hilbert functions through length two}
Use the half-weight variable $z=x^2$ and put
\begin{equation*}
 A(z)=\frac{z^2}{1-z},\qquad
 B(z)=\frac{z^7}{(1-z)(1-z^2)(1-z^3)},\qquad
 A_n^*=\sum_{i=0}^n a_{2i}.
\end{equation*}
Thus $B(z)=\sum_n a_{2n}z^n$ by the ring of modular forms.
The following formulae are for numerical values.

\begin{theorem}\label{thm:dimexact}
For $n\ge4$,
\begin{align}
 \dim_{\Q} M_{2n,2}
    &=2n-4+\left\lfloor\frac{n-3}{2}\right\rfloor+2a_{2n},
                      \label{eq:rawdouble}\\
 \dim_{\Q}\M_{2n,2}
    &=n+\binom{n-2}{2}+2A_n^*,\label{eq:cumdouble}\\
 \dim_{\Q} Q_{2n,2}
    &=n-3+2a_{2n},&
 \dim_{\Q} Q_{2n,2}^{\rm ind}
    &=\left\lfloor\frac{n-3}{2}\right\rfloor+2a_{2n}.
                      \label{eq:grdouble}
\end{align}
For $n\ge2$ one has $\dim M_{2n,1}=2$,
$\dim\M_{2n,1}=n$ and $\dim Q_{2n,1}=1$.
The Hilbert series through length two, with $t$ marking the
coradical degree on the basis lifts of Proposition~\ref{prop:doublebasis}, is
\begin{equation}\label{eq:hilbert2}
 1+ytA(z)+y^2\left(t^2 A(z)^2+2t B(z)\right).
\end{equation}
Here coradical degree zero consists of the rational constants
in the real convention.
\end{theorem}
\begin{proof}
The single values follow from \eqref{eq:single}.
Proposition~\ref{prop:doublebasis} gives \eqref{eq:cumdouble}
and the first formula of \eqref{eq:grdouble}, since its basis
is compatible with both cutoffs. By shuffle, the products in the
new quotient span precisely the symmetric pairs. Modulo products
there is one parameter for each unordered pair of distinct
weights, which gives the second formula. The columns are periods of extensions
of semisimple systems, hence have coradical degree at most one.
Their Hodge lifts in the comparison of \eqref{eq:diagpair}
have the same property. To see that they contribute fully in degree one on these
lifts, take the fibre product of the selected extensions and
the normalised one-letter zeta extensions over $\Q(0)$. Let
$H$ be the sum of the lower terms. Each has $F^0=0$,
since $H_d(d+j)$ has Hodge indices $-d-j,-1-j$.
The distinguished lift of $1$ is in $F^0$ by its construction
as a twisted exterior product, and the same holds for the
standard zeta extension. Let $H'\subset H$ be the image of
the Hodge unipotent radical acting by translations on a lift
of $1$. It is a rational subobject, since $H$ is semisimple.
The extension modulo $H'$ is semisimple and splits. Its
unique $F^0$ lift must therefore have rational Betti
coordinates. Any rational functional vanishing on $H'$ would
give a rational linear combination of the displayed columns
and letters equal to a rational number. The independence in
Proposition~\ref{prop:doublebasis} forces $H'=H$. Together
with \eqref{eq:all1top} this proves \eqref{eq:hilbert2} for the
chosen lifts. In particular, degree zero here consists of
rational constants. We do not take a quotient by the periods of
arbitrary pure Hodge structures.

For a single weight the upper bound is
\eqref{eq:upperdouble}. The dimension of the even part is at most
$1+n-3+a_{2n}+h_{2n}$, and the odd part has dimension
$n-2+a_{2n}$ by \eqref{eq:oddexact}.

To prove equality, apply the length-two tests of
Theorem~\ref{thm:inj}. On the all-one boundary
they have rank $n-3$. In the interior take ordered test words
$(m,h)$ with
\begin{equation*}
                2m-2+h=2n,\qquad m,h\ge4\ \text{even}.
\end{equation*}
There are $h_{2n}$ such words. By \eqref{eq:delta} the only
contribution at weight $2n$ is on the pair $(h+m-2,m)$
and its reverse. On this pair it is a nonzero multiple of
\begin{equation*}
          (\det Z)^{m-2}(X_1^{h-2}-Y_1^{h-2}).
\end{equation*}
The supports for different $m$ are disjoint. These tests
vanish on the boundary and hence add $h_{2n}$ to the rank.
The selected real columns belong to the even space already
at this exact weight. Their corrections in
\eqref{eq:corrected} use only constants and products of
singles of total weight $2n$, by parity. They and the
constant are killed by the double tests and are independent.
Finally the odd space is independent of these even generators
by Theorem~\ref{thm:modorbit} and the double tests.
Adding the dimensions proves \eqref{eq:rawdouble}.
\end{proof}

\subsection{A reduction for arbitrary lists of doubles}
\begin{corollary}\label{cor:completepairs}
For any list of MEVs of length at most two the four families of
relations give a complete system of linear relations. The
reduction uses only rational arithmetic. Independence follows
from the orbit and density results of \S\ref{sec:atg}.
\end{corollary}
\begin{proof}
Work through weight $2n$ and retain the unit and the single
values. By shuffle, each product $P(k;1)P(l;1)$ is the sum of the
two corresponding all-one values. In the even part take $\Re
C'_S[k,l]$ as the unknowns. To recover $\Re C_S[k,l]$, add
\begin{equation*}
 P(k;1)P(l;1)\left(\tfrac12 X_1^K X_2^L-X_1^K Y_2^L+
                                  \tfrac12 Y_1^K Y_2^L\right).
\end{equation*}
The equations at $S^2$ and $(TS)^3$ for the real part
have rational inhomogeneous terms since $z_k,z_l$ are
rational. Use shuffle, these two equations, the even
exchange and the Hecke averages. To compute a transported edge in
the average, proceed as follows. For $1\le a<p$ take
$\gamma=\left(\begin{smallmatrix}a&b\\p&d\end{smallmatrix}\right)$
with $ad-bp=1$. Compose the three paths for
$T^{d/p},\gamma^{-1},T^{a/p}$ by subdivision as in
\eqref{eq:cocycle} and
apply $|\operatorname{diag}(1,p)$. Here a fractional
$T$ denotes polynomial transport in a cusp chart.
Indeed
\begin{equation*}
 \gamma^{-1}\begin{pmatrix}1&a\\0&p\end{pmatrix}
   =\begin{pmatrix}d&1\\-p&0\end{pmatrix}
\end{equation*}
gives a shift of $-d/p$ at the initial cusp after applying
$S^{-1}$
in the source. The terminal shift is $a/p$. The two
diagonal representatives just act on the basic edge.
The cusp terms cancel as in Lemma~\ref{lem:heckediag}.

At weight $w=2i$ the homogeneous system on these
corrected coefficients has dimension at most
$2h_w+a_w$ by that lemma and the alternating corners.
The cubic dual cusp equations of
Theorem~\ref{thm:analyticdouble} remove $h_w$. Adding the
$i-3-h_w$ products and the $a_w$ new odd coordinates of
Theorem~\ref{thm:rz} to the remaining $h_w+a_w$ parameters gives
at most $i-3+2a_w$ generators.
Including the singles and unit gives \eqref{eq:cumdouble}.
The opposite inequality in Theorem~\ref{thm:dimexact}
forces equality, so the matrix expressing the values
in the remaining parameters has full row rank and its
column kernel is the entire relation space. Restricting
to any sublist gives the assertion. The parity change
to $\Lambda$ uses only rational signs within each block.
\end{proof}

\subsection{Explicit quasi-polynomials}
The coefficients of the Hilbert series are polynomial on each
residue class. For $n\ge7$ we obtain
\begin{align}
 a_{2n}
   &=\left\lfloor\frac{(n-4)^2+6}{12}\right\rfloor,
   \notag\\
 A_n^*&=\frac{(n-7)^3}{36}+\frac{7(n-7)^2}{24}
+\frac{11(n-7)}{12}+\frac{\eta_{(n-7)\bmod6}}{72},
 \label{eq:dimquasi}
\end{align}
where $(\eta_0,\ldots,\eta_5)=(72,55,56,63,64,47)$. Both counts
vanish for $n<7$. Indeed $a_{2n}$ counts pairs
$(b,c)\in\Z_{\ge0}^2$ with $2b+3c\le n-7$. Summing
$1+\lfloor(n-7-3c)/2\rfloor$ gives the first formula. The
second has first difference $a_{2n}$ in the six classes and
initial value one. These are the Hilbert quasi-polynomials in
\eqref{eq:rawdouble}--\eqref{eq:grdouble}.
For the highest coradical piece in every length the cumulative
Hilbert polynomial is $\binom{n-r}{r}$ for $n\ge 2r$,
and the corresponding series of increments is
\begin{equation*}
                    \frac{1}{1-yt A(z)}.
\end{equation*}

\subsection{An independent family with arbitrarily many cusp factors}
We extend the lower bound to arbitrary length without assuming
algebraic independence of the different twists of a given cusp
form.

\begin{theorem}\label{thm:lower}
Write
\begin{align*}
 J(z,y)&=\prod_{d\ge12,\ d\ {\rm even}}
                   (1-y^2z^{(d+2)/2})^{-2s_d},\\
 H_-(z,y)&=\frac{1}{1-yA(z)}
                \left(1+\frac{J(z,y)-1}{1-z}\right).
\end{align*}
For all $n,R$,
\begin{equation}\label{eq:lower}
         \dim_{\Q}\M_{2n,R}\ \ge\
       [z^ny^R]\frac{H_-(z,y)}{(1-z)(1-y)}.
\end{equation}
More precisely, the shuffle algebra on the all-one letters
maps injectively to numerical values even after extending the
coefficient field to the field generated over $\overline\Q$
by the entries of the selected columns.
\end{theorem}
\begin{proof}
The lifts $D_m$ in the proof of Theorem~\ref{thm:inj} act
trivially on every extension \eqref{eq:cuspExt}. On this
extension their action would be a vector of $H_d(d+j)$ fixed
by the derived Levi group, which is impossible by
\eqref{eq:bigimage}. Given a relation over the stated field,
clear denominators and include the columns in the joint system.
Since the derivatives annihilate the scalar coefficients, they
act only on the words. At the greatest length they extract the
individual coefficients multiplied by the nonzero constants in
\eqref{eq:all1top}. Descending
on the length proves injectivity.

It remains to count independent products of the columns.
Work over $\overline{\Q}$, splitting the Hecke fields.
For every eigenform including each conjugate fix a
multiplicity $b_f\ge0$, not all zero, and a single integer
$J_0\ge0$. Take $b_f$ copies of the corresponding plane,
choosing nonnegative twists $j$ with total $J_0$ over all
copies. One may put the entire shift on any one of the copies.
In each eigenplane symmetrise the tensor of the selected
columns after the translation by the rational origin in
\eqref{eq:levi}. Its orbit under the derived group spans the
irreducible $\operatorname{Sym}^{b_f}$ of dimension $b_f+1$.
Indeed the product of nonzero linear forms in the symmetric
algebra is nonzero. Taking the tensor over $f$ gives
$\prod_f(b_f+1)$ independent entries. Distinct multiplicity
lists give different highest weights, and for the same list
distinct total shifts give distinct central characters. Thus
these entries are independent simultaneously by
\eqref{eq:orbit}. The origins may be chosen in any finite
joint system used for this argument. Subtracting these rational
origins increases neither weight nor length.

These products have length at most $2\sum b_f$ and half-weight
at most $\sum b_f(d_f+2)/2+J_0$, by shuffle. Summing
$\sum_{b\ge0}(b+1)u^b=(1-u)^{-2}$ and allowing the shift
once per nonempty list gives the expression in parentheses.
The first part of the proof supplies the other factor.
Independence over $\overline{\Q}$ in the extended span gives
the asserted lower bound for the rational dimension.
\end{proof}

\subsection{Upper Hilbert quasi-polynomials in arbitrary length}
We complement \eqref{eq:lower} with an upper bound and compute
its coefficients at each fixed length. Let
\begin{equation}\label{eq:betas}
 \beta_{2n,2}=2a_{2n}+s_{2n-2},\qquad
 \beta_{2n,r}=b_{2n,r}\quad(r\ge3),
\end{equation}
where $b$ is given by \eqref{eq:closed}. Put
\begin{align}
 S_0(z)&=\sum_{n\ge 2}s_{2n-2}z^n
                 =\frac{z^7}{(1-z^2)(1-z^3)},\notag\\
 Z_*(z,y)&=\frac{1}{1-yA(z)}-y^2 S_0(z)+z y^3 S_0(z),\notag\\
 H_+(z,y)&=Z_*(z,y)
     \prod_{n\ge1,\ r\ge2}(1-z^n y^r)^{-\beta_{2n,r}} .
 \label{eq:hecseries}
\end{align}

\begin{theorem}\label{thm:poly}
For arbitrary $n,R$,
\begin{equation}\label{eq:upper}
         \dim_{\Q}\M_{2n,R}\ \le\
       [z^ny^R]\frac{H_+(z,y)}{(1-z)(1-y)}.
\end{equation}
The four families of relations give this upper bound.
Its coefficients through length two coincide with those of
\eqref{eq:hilbert2} at $t=1$. For $r\ge3$ one may use the
last row of Theorem~\ref{thm:sharp} in place of
\eqref{eq:closed}.
With the closed choice in \eqref{eq:betas}, the bounds
\eqref{eq:lower} and \eqref{eq:upper} at every fixed length
cut $R$ are eventually quasi-polynomials of period dividing
$6\operatorname{lcm}(1,\ldots,R)$.
\end{theorem}

\begin{proof}
In length two, Theorem~\ref{thm:analyticdouble} allows $2a_{2n}$
coordinates for the columns. The all-one part requires at most
$s_{2n-2}$ generators besides mixed Tate words and products, by
\eqref{eq:exactcorner} and \eqref{eq:pollack}. More
explicitly, project the comparison to the extremal degree
in weight $2n$ modulo longer terms as in
Lemma~\ref{lem:zbound}. Its new length-two contribution uses
only the all-one boundary. Singles are known, and the
homogeneous kernel on the alternating pairs has dimension
$s_{2n-2}$.

We explain the subtraction in \eqref{eq:hecseries}.
In length two choose a complement to
$\mathcal F_{\mathfrak e}$ in the odd-word algebra
$\mathcal F$ of Theorem~\ref{thm:visible}. Its dimension
at $2n$ is exactly $s_{2n-2}$ by \eqref{eq:pollack} and
Poincar\'e--Birkhoff--Witt. Count the complementary vectors in
bidegree $(2n+2,3)$ and leave the other bidegrees unchanged.
This is a multiplicative filtration. The only possible
obstruction would be a product of two singles with
nonzero projection to the complement, which is excluded
by shuffle. The new series is $Z_*$.

In length two we use only the all-one part of the mixed Tate
comparison. By \eqref{eq:all1top} its
length-two symbol has modular weight exactly $2n$, and
after passage to the derivations it belongs to
$\mathcal F_{\mathfrak e}$ by the boundary calculation
in Theorem~\ref{thm:visible}. Hence no complementary
vector is required in length two, including at smaller
weights. In each step of length at least three a
complementary vector of modular weight $2n$ can occur
only at weight at least $2n+2$ by that theorem. This
justifies both changes of degree. The inductive proof
of Theorem~\ref{thm:sharp} now applies in all higher
lengths. In degree two the coefficient is
\begin{equation*}
              A^2-S_0+2B+S_0=A^2+2B .
\end{equation*}
Thus the two missing contributions cancel at every weight.

For an explicit extraction set $B_s(z)=\sum_n\beta_{2n,s}z^n$
for $s\ge2$ and $B_1=0$. In particular
\begin{equation*}
 B_2(z)=2B(z)+\frac{z^7}{(1-z^2)(1-z^3)}.
\end{equation*}
For $s\ge3$ put
\begin{align*}
 F(z,u)&=z\left(\frac{1+z}{(1-zu)(1-z/u)}-1\right),\\
 L_s(z,u)&=\frac1s\sum_{d\mid s}\mu_{\rm ar}(d)
                                      F(z^d,u^d)^{s/d}.
\end{align*}
The exponent of $u$ records half the torus weight. The series for
$p(\lie_{2n,s})$ is
\begin{equation}\label{eq:charpoly}
 \frac{L_s(z,1)}6-\frac{L_s(z,-1)}2
     -\frac13\sum_{\substack{\xi^3=1\\\xi\ne1}}L_s(z,\xi)
     +([u^0]-[u^1])L_s(z,u) .
\end{equation}
Indeed apply \eqref{eq:witt} and average the traces over
the two cyclic groups. Subtract from \eqref{eq:charpoly}
\begin{equation*}
 z^{2s}p(V_{2s-2})+
       \sum_{n>2s}z^n(1+2s_{2n-2s+2})
\end{equation*}
to obtain $B_s$. The latter sum is rational with poles at
sixth roots of unity. To compute the Laurent coefficients
expand the power of $F$ by the binomial theorem. A denominator
$((1-Zu)(1-Z/u))^b$, $b>0$, contributes at index $a=0,1$
in its reciprocal the series
\begin{equation*}
  \sum_{q\ge0}\binom{q+b-1}{b-1}
     \binom{q+a+b-1}{b-1}Z^{2q+a}.
\end{equation*}
For $Z=z^d$ with $u$ replaced by $u^d$ omit index $1$
if $d>1$. This exhibits all poles and their orders.

To extract the polynomials, set $P_0=1$ and compute
\begin{equation}\label{eq:recurpoly}
 P_r(z)=\frac1r\sum_{s=1}^r
       \left(A(z)^s+\sum_{d\mid s}\frac{s}{d}B_{s/d}(z^d)\right)
                     P_{r-s}(z).
\end{equation}
Logarithmic differentiation gives
$P_r=[y^r]H_+/((1-yA)Z_*)$. To restore the last
factor take $P_j=0$ for $j<0$ and use
\begin{equation}\label{eq:restore}
 [y^r]H_+
   =P_r-S_0\big(P_{r-2}-(A+z)P_{r-3}+zA P_{r-4}\big).
\end{equation}
The recursion \eqref{eq:recurpoly} also gives the product
$J$ of the lower bound on dropping $A^s$, putting $B_2=2S_0$
and taking $B_s=0$ otherwise. For $R\ge1$ set
\begin{equation*}
 P(z)=\frac{\sum_{r=0}^R[y^r]H_\pm(z,y)}{1-z},
 \qquad p=6\operatorname{lcm}(1,\ldots,R).
\end{equation*}
The poles of $P$ lie at $p$-th roots of unity. Each pole has
order at most $2R+1$. In fact each $B_s$ has order at most $2s$
by \eqref{eq:charpoly}. Under the substitution $z^d$
the divisors determining the period still divide $6s$
at step $s$ of \eqref{eq:recurpoly}. The correction
\eqref{eq:restore} has the same pole bounds, since $S_0$
has poles of order at most two at sixth roots of unity.
The two extra factors
$1/(1-z)$ in the lower bound for a nonempty cusp product
fit the same estimate since its first nonzero length is two
and the unshifted cusp series has pole order two.
Write the polynomial $(1-z^p)^{2R+1}P(z)$ as $\sum_i N_i z^i$.
The Hilbert
polynomial on $n\equiv a\bmod p$ is
\begin{equation}\label{eq:respoly}
        \sum_{i\equiv a\bmod p} N_i
                 \binom{(n-i)/p+2R}{2R}.
\end{equation}
This formula holds once $n$ reaches the degree of the numerator.
Omitting $i>n$ gives the exact coefficient for every $n$. This
proves the assertions.
\end{proof}

\section{An exact dimension formula in every weight and length}\label{sec:exact}

Proposition~\ref{prop:four} and the mixed Hodge structures on the
relative cohomology of paths give the upper bound.
For the lower bound we use
\eqref{eq:orbit} and the qualitative comparison of groups
\cite[Theorem 15.3]{ZP}. The finite-precision theorem
\cite[Theorem 7.6]{ZP} enters the second matrix description and
the proof of termination. We use path-geometric systems (PG in
the terminology of \cite[Definition 6.7]{ZP}) only over a point.

\subsection{Affine cohomology and the algebraic input}
In this section we use systems that are
finite direct sums of Tate lines and top cohomologies $H^{\dim
Z}(Z)$ of smooth affine varieties $Z$ over $\overline{\Q}$. These are PG with
the unit anchor. We take the full cohomologies, using inverse
matrices for duals. Fix rational Betti and algebraic de Rham
bases. We denote the de Rham to Betti matrix by $P$ and the
Betti to de Rham matrix of \cite{ZP} by $c=P^{-1}$.

\begin{proposition}\label{prop:polynomial}
Given a finite list $\mathcal I$ of level-one words of arbitrary
length, there is an effective construction of such a system and
polynomials $F_I$ over $\overline{\Q}$ in the entries of a frame and its
inverse with
\begin{equation}\label{eq:polynomial}
          F_I(P,P^{-1})=\Lambda(I)\qquad(I\in\mathcal I).
\end{equation}
The system can include the diagonal columns in
\eqref{eq:cuspExt}.
\end{proposition}
\begin{proof}
We construct the path presentation directly, avoiding the search
for subconnections in Lemma~\ref{lem:ordinary}. Use the
Legendre coordinate $\lambda$ on $Y$ and two distinct ordinary
algebraic points $a,o$. Remove the origin from each Legendre
curve, writing $\mathcal E^\circ$ for the resulting affine
family. Its $H^1$ is unchanged by the residue sequence for
one puncture. For a word of length $s$ put $m_i=k_i-2$.
Over $Y^s$ take
\begin{equation*}
 X=\prod_{i=1}^s
      \underbrace{(\mathcal E^\circ\times_Y\cdots\times_Y
                        \mathcal E^\circ)}_{m_i\ \mathrm{factors}},
        \qquad D=\dim X=s+\sum_i m_i .
\end{equation*}
Use the $s+1$ divisors given by the consecutive differences
$f_j$ of $a,\lambda_1,\ldots,\lambda_s,o$. They have simple
normal crossings since any nonempty intersection corresponds
to disjoint chains of equalities each with at most one of the
fixed points $a,o$. Denote their union by $D_X$.

Take in degree $D$ the exterior product of the top forms
corresponding to $\LL^{k_i-1}\omega_{k_i}$, as in
Lemma~\ref{lem:diagcolumn}. The modular form is a section of the
$k_i$-th power of the Hodge bundle.
Kodaira--Spencer replaces two factors by a differential on
the base and the others are the invariant differentials on
the $m_i$ curves. Wedging with the base differential makes
the choice of lifts of relative differentials immaterial.
The form is algebraic over $\overline{\Q}$ and its restriction to
each face is zero. It therefore gives a relative de Rham
class with zero face components. The normalisation can be
checked at the Tate curve as in Lemma~\ref{lem:diagcolumn}.
All operations here are algebraic. In particular the
Eisenstein section can be computed in the polynomial ring
on the sections of weights four and six by matching their
Fourier coefficients through the valence bound.

For a path from $a$ to $o$ take the ordered simplex of $s$
points on the path with a product of flat one-cycles in
the elliptic fibres at these points. Its boundary lies over the
specified divisors, so it defines a relative $D$-cycle.
Fibre integration gives the ordered integral with exactly
the prescribed monomials in the flat periods. Varying the
cycles and taking rational linear combinations gives every
coefficient of the ordinary transport, multiplied by
$\LL^{\sum_i(k_i-1)}$. These constructions use finite
topological data. For example take piecewise semialgebraic
paths on the Legendre line, trivialise the family over the
interval and triangulate the lifted simplex and cycles. A
marking of the two cycles is obtained from the two adjacent
branch intervals of the double cover and continued along
the path, moving representatives off the origin. The sign
and order can equally be fixed by the standard oriented
marking and the monodromies about $0,1$. The two positive
loops give $T^2$ and $ST^2S^{-1}$ in the projective group.
Using a fixed path and its concatenations with these loops,
then inverting the fixed transport by path reversal, gives
the ordinary loop matrices. One includes the required subwords
in the list from the start.

To realise these relative periods as PG periods, impose $u_jv_j=f_j$
over $X$ for every $j$. The
resulting $Z$ is smooth affine of dimension $D+s+1$, by
independence of the differentials at a crossing. With $e_j$
the retraction $(u_j,v_j)\mapsto(1,f_j)$ one has
\begin{equation}\label{eq:susp}
 H^D(X,D_X)(-s-1)
   \simeq \prod_j(1-e_j^*)H^{D+s+1}(Z).
\end{equation}
This is the suspension in \cite[\S3.4]{Zeta}. On each
intersection of the inverse images of the divisors, contracting
the crossed axes gives a homotopy from one of the retractions to
the identity. The projector
therefore kills the cohomology of their union. On passing
to relative cohomology one may further restrict to all
$u_j\ne0$. Both relative direct images agree away from the
boundary and have zero stalks on it, by contracting the
normal coordinates in a polydisc. On this open the pair is
$(X,D_X)\times\mathbb G_m^{s+1}$ and the projector takes
the top torus degree. The maps are pullbacks, maps of
pairs and K\"unneth maps, hence compatible in all realisations.
The same argument with a single diagonal on the two-slot
space gives \eqref{eq:diagpair} on the projected fibre degree.
Thus the pure systems and extensions used for the selected
columns are PG subquotients.

For the tangential coefficients enlarge the initial alphabet
as in Lemma~\ref{lem:inertia}. The regular functions of the
ordinary matrices there can be found by polynomial elimination.
Introduce variables for a conjugating element and eliminate them
using the inertia equation. Each desired projected
coordinate is a regular function on the closed orbit. To
find a polynomial representing it one can increase the degree
and solve a linear identity after pullback to the unipotent
group in exponential coordinates. Termination follows from
the descent proved after Lemma~\ref{lem:inertia}. Use the
full group reconstruction there and divide out the indicated
Tate factors, the signed binomials and the powers of $i$.
This proves \eqref{eq:polynomial}.

Only algebraic and topological operations on fixed affine
presentations are required to write the polynomials. In
particular de Rham coordinates can be computed with a
logarithmic complex on a smooth compactification, with
resolutions of the boundary and the faces. One may equally
use the given forms as additional named classes and compute
their coordinates by solving for exact differences. The Betti
coordinates in \eqref{eq:susp} use triangulations of the
pairs, graphs of maps and exterior products.
\end{proof}

\subsection{The analytic upper bound}\label{sec:analyticrank}

We use the weight and Hodge filtrations on relative cohomology to
put the monomials of \eqref{eq:fourreduction} on a common
rational vector space. Write $M$ for the Mumford--Tate
group of a common ambient system, with the Tate line
adjoined.

\begin{lemma}\label{lem:ordinaryF}
Each ordinary simplex required in the computation of
the $Y_\alpha$ gives a rational mixed Hodge structure
$V'$ over $\Q(0)$, with kernel of weights at most $-2$
and Hodge indices strictly negative. The ordinary
normalised integrals are rational Betti functionals
on the unique $F^0$ lift of $1$. For a finite collection,
their tuple of lifts is a unipotent translate of a
rational tuple fixed by a Levi subgroup of $M$.
\end{lemma}
\begin{proof}
Consider a single ordinary simplex in
Proposition~\ref{prop:polynomial} together with its coefficient
system. In the notation there use the twist
\begin{equation*}
          V=H^D(X,D_X)(D),\qquad D=\sum_i(k_i-1).
\end{equation*}
In Betti coordinates the twisted exterior form gives the
unscaled integrals, since the twist divides the integrals
of the algebraic forms by $\LL^D$. Its image in $H^D(X)(D)$
is a rational vector $\xi$. Indeed in one slot the only
fibre summand is the symmetric degree-one part in every
elliptic factor, and the corresponding absolute class after
twisting is $[z_k]$ by \eqref{eq:gauge}. Restrict to the
level cover and take exterior products. The absolute class
belongs to $F^0$ and the weights are at most zero. A rational
such vector is a Hodge vector. This also follows directly
from the residue in each Eisenstein line.

Write $V'$ for the pullback to the line generated by
$\xi$, mapping to $\Q(0)$ by $\xi\mapsto 1$. Its kernel $K$
is a quotient of $H^{D-1}(D_X)(D)$. In particular
\begin{equation}\label{eq:noF}
                    F^0K=0,\qquad W_{-2}K=K.
\end{equation}
For the first assertion, every stratum of the divisor
has dimension at most $D-1$ and the Hodge indices before
twisting are at most $D-1$. The same bound on twice the
dimension gives the second assertion. These bounds also
follow from the closed cover spectral sequence for the
crossings. The exterior form with zero face components is
in $F^0$ after twisting. Indeed it is a product of the
highest filtered forms on the modular curve with coefficients,
and vanishes on each face by the base differentials. In the
filtered logarithmic cone on the base both the maps fixing the
first or last coordinate and the diagonals are maps of the
canonical extensions
with logarithmic connection. Along a repeated coordinate
the residues add on tensor factors. They are nilpotent on
a semistable level cover. Thus the same computation in this
cone is filtered, by logarithmic comparison
\cite[(3.10.9), Proposition 3.11(ii)]{SaitoMHM}. Equivalently,
the fibre projectors identify the filtered relative class
with the product of the modular forms with zero face terms.
It is consequently the \emph{unique} $F^0$ lift of $\xi$
by \eqref{eq:noF}.

Take a common PG system for all the needed ordinary paths,
including the extra letters in the inertia calculation.
Write $M=U_M\rtimes L_0$ with a rational Levi subgroup
$L_0$. In each pullback choose a rational $L_0$-fixed
lift $v^0$ of $\xi$ by complete reducibility. Write $v$
for the tuple of actual $F^0$ lifts and $v^0$ also for
the tuple of the rational lifts. There exists a single
$u_0\in U_M(\mathbb C)$ such that
\begin{equation}\label{eq:F0orbit}
                         v=u_0v^0 .
\end{equation}
Indeed Deligne's splitting gives a cocharacter of $M_\mathbb C$
splitting the Hodge filtration \cite[Lemma 6.1, proof]{ZP}.
Conjugate this cocharacter into $L_{0,\mathbb C}$ by a
unipotent element. The corresponding translate of $v^0$
is fixed by the original cocharacter and lies over the
same vector. Uniqueness of the filtered lift in each factor
proves the assertion.
\end{proof}

Expand the expressions at the end of
Proposition~\ref{prop:four} by the ordinary simplex
calculation in Proposition~\ref{prop:polynomial}.
All coefficients in this calculation for $P(I)$ are
rational in the Betti marking. The signs and factors of
$i$ are inserted only when returning to $\Lambda(I)$.
For every ordinary monomial take the tensor product of
the corresponding $V'$ and use $\Q(0)$ for the unit.
Form the fibre product of these objects over their
common quotient $\Q(0)$, and denote it by
\begin{equation}\label{eq:fourambient}
                     \pi:E\longrightarrow\Q(0).
\end{equation}
Every Hodge index is nonpositive. If a tensor has a factor
from a kernel in Lemma~\ref{lem:ordinaryF}, both indices are
strictly negative. Thus $F^0 E_{\mathbb C}$
is a line projecting isomorphically onto $\mathbb C$.
Write $e$ for its vector over $1$. This gives rational
linear forms $\ell_\alpha$ on $E$ such that
$\ell_\alpha(e)=Y_\alpha$.

Take the least rational sub-mixed Hodge structure
$D\subset E$ with $\pi(D)=\Q(0)$. It exists, since
strictness of the Hodge filtration implies that each
such subobject contains $e$ after complexification, and
the intersection again maps onto $\Q(0)$. Finite
dimensionality reduces the intersection to a finite one.
Equivalently, one takes the least rational subspace
compatible with Deligne's bigrading and mapping onto the
top line. Indeed subobjects respect the bigrading by
functoriality. Conversely a rational subspace split by it
inherits the two filtrations, with Hodge symmetry on
the associated weight gradeds, hence is a subobject.

For a rational basis $(b_i)$ of $D$ define
\begin{equation}\label{eq:matchedmatrix}
     A_{i I}=\sum_\alpha\ell_\alpha(b_i)R_{\alpha I},
         \qquad u(\mathcal I)=\rk_{\Q} A .
\end{equation}
The four reductions give the matrix on the right. The matrix on
the left restricts all the Betti functionals to the same rational
Hodge structure. Taking this common restriction accounts for
relations among the right sides of the analytic identities.

\begin{theorem}\label{thm:analyticupper}
For every weight, every length and every sublist
$\mathcal I$ one has
\begin{equation}\label{eq:analyticupper}
 \dim_F\langle\Lambda(I):I\in\mathcal I\rangle_F
                      \le u(\mathcal I)
          \qquad(F=\Q,\overline{\Q}).
\end{equation}
\end{theorem}
\begin{proof}
Write $e=\sum_i z_i b_i$. Then
\eqref{eq:fourreduction} gives
$P(I)=\sum_i z_i A_{i I}$. The rational column
relations of $A$ therefore hold for the signed coefficients.
Over $\Q(i)$ rescaling individual columns by powers of
$i$ preserves dimension. The $\Lambda(I)$ are real,
so their dimension over $\Q(i)$ equals their dimension
over $\Q$, by separating real and imaginary parts. The
dimension over $\overline{\Q}$ is at most this number.
\end{proof}

One may use any rational subobject mapping onto the top
line for an upper bound. Taking the least one in
\eqref{eq:matchedmatrix} specifies the bound to be
matched. Determining this subobject is a separate Hodge-theoretic
problem. We do not assume that the four families of equations
detect every Hodge subobject.

A proposed upper bound can also be checked without
identifying the minimal subobject. Put
$\ell_I^*=\sum_\alpha R_{\alpha I}\ell_\alpha$ and write
$\iota_\ell$ for contraction by a linear form on $E$.

\begin{proposition}\label{prop:exterior}
For an integer $h\ge0$, one has $u(\mathcal I)\le h$
if and only if for some $1\le b\le\dim E$ and some
integer $a$ there is a decomposable rational tensor
$0\ne t\in\bigwedge^b E$ such that
\begin{align}
 &t\in W_{2a}\bigwedge^b E,\qquad
     t_{\mathbb C}\in F^a\bigwedge^b E_{\mathbb C},\qquad
     \iota_\pi t\ne0,\notag\\
 &\iota_{\ell_{I_h}^*}\cdots\iota_{\ell_{I_0}^*}t=0
          \quad(I_0,\ldots,I_h\in\mathcal I).
 \label{eq:exterior}
\end{align}
It suffices to take $b\,a_{\min}\le a\le0$ where
$a_{\min}$ is the smallest Hodge index of $E$.
\end{proposition}
\begin{proof}
The two filtration conditions on the rational vector
mean that $1\mapsto t$ defines a morphism from $\Q(-a)$.
Thus $x\mapsto x\wedge t$ from $E$ to
$(\bigwedge^{b+1}E)(a)$ is a morphism. Its kernel is
the span of the factors of $t$, by decomposability.
The third condition says that this subobject maps
onto the top line. In a basis of the kernel the last
conditions express vanishing of the minors of size
$h+1$ of the restricted forms. This proves sufficiency.
Conversely take a rational volume element of $D$.
Its determinant line is a one-dimensional rational
Hodge structure, necessarily of type $(a,a)$ in the
stated range. The rank condition gives precisely
the last line of \eqref{eq:exterior}.
\end{proof}

In this criterion the contractions use rational
linear algebra. The remaining condition on $F$ uses
the filtered relative complex in Lemma~\ref{lem:ordinaryF}
and the comparison with the chosen chains. Computing the rational
minors alone does not test this filtration condition.

\subsection{The reverse inequality by arithmetic tensor geometry}
\label{sec:arithlower}

\begin{theorem}\label{thm:arithlower}
For every finite list $\mathcal I$ of words, the period orbit
theorem \cite[Theorem 7.3]{Orbit} and the comparison of groups
\cite[Theorem 15.3]{ZP} for the ambient affine cohomologies give
\begin{equation}\label{eq:arithlower}
   \dim_{\overline{\Q}}
        \langle\Lambda(I):I\in\mathcal I\rangle_{\overline{\Q}}
                       \ge u(\mathcal I).
\end{equation}
Hence equality holds in \eqref{eq:analyticupper} over
both fields. In the signed convention the full space
of algebraic relations of degree one is
$\overline{\Q}\otimes_{\Q}\ker_{\Q}A$.
\end{theorem}
\begin{proof}
The arithmetic argument concerns the ambient cohomologies
in Proposition~\ref{prop:polynomial}. Their direct sum is
PG. Enlarge the number field so that the dyadic lattices
are trivial modulo $4$. The geometric level condition
on a point is automatic. By \cite[Theorem 15.3]{ZP} the
connected dyadic group on this sum is $M_{\Q_2}$. Thus
the rational group in \eqref{eq:orbit} is $M$.

We now identify the linear span of the orbit.
By \eqref{eq:F0orbit} and its tensor products there is
a rational lift $e^0$ of $1$ in $E$, fixed by a rational
Levi subgroup, with $e=u_0e^0$. Consequently
\begin{equation}\label{eq:matchedorbit}
         \langle M(\mathbb C)e\rangle_{\mathbb C}
      =  \langle M(\mathbb C)e^0\rangle_{\mathbb C}
      = D_{\mathbb C}.
\end{equation}
The middle span is defined over $\Q$. It is the scalar extension
of the cyclic subrepresentation generated by $e^0$, or
equivalently the span of the coefficients of its rational group
coaction. By the
defining property of the Mumford--Tate group, this is a
sub-mixed Hodge structure. It projects onto $\Q(0)$.
Conversely $D_{\mathbb C}$ contains $e$ and is stable
under $M$. This proves \eqref{eq:matchedorbit} by
minimality.

Suppose $\sum_I a_I P(I)=0$ with $a_I\in\overline{\Q}$.
Use \eqref{eq:fourreduction} at the actual point. The
linear form
\begin{equation*}
              \sum_{I,\alpha} a_I R_{\alpha I}\ell_\alpha
\end{equation*}
vanishes on $e$. This is a polynomial relation in the
ambient comparison entries and inverses with algebraic
coefficients. Indeed the components of $e$ are tensor
products of the comparisons of the algebraic exterior
forms with zero faces and the stated Tate twists. Extend
the rational Betti forms to the ambient tensor spaces.
Since $M$ acts simultaneously on all these comparisons, the
ambient presentation suffices even without a separate arithmetic
presentation of $D$.

By \eqref{eq:orbit} the form vanishes on $M(\mathbb C)e$ and
hence, by \eqref{eq:matchedorbit}, on every $b_i$. Thus $Aa=0$.
This is the injectivity step of
\cite[\S5.1]{Zeta} on the modular system. It gives
\eqref{eq:arithlower} after the invertible rescaling
by the powers of $i$. Combining the two inequalities
proves all the assertions.
\end{proof}

In particular the rank in \eqref{eq:matchedmatrix} is
independent of all choices in the analytic reduction.
We give two ways to compute this rank
from finite arithmetic data. The first also requires
\cite[Theorem 7.6]{ZP}. The second uses the two operators of
\S\ref{sec:twoops}.

\subsection{Injectivity on the comparison torsor}
Let $M$ be the Mumford--Tate group of the direct sum just
constructed with the Tate line adjoined. By
\cite[Lemma 6.1]{ZP} a finite list of tensor constructions
detects $M$. Choose rational bases of their Hodge vectors and
let $v_\alpha$ run through this list of basis vectors. Put
$w_\alpha=c(v_\alpha)$ in the corresponding tensor frames.
We include the entries of the inverse matrices as coordinates in
the affine variety of isomorphisms
\begin{equation}\label{eq:torsor}
 \mathcal T=\{p\mid p(w_\alpha)=v_\alpha\text{ for all }\alpha\}.
\end{equation}
In this notation $p$ goes from de Rham to Betti.

\begin{lemma}\label{lem:torinj}
The $w_\alpha$ are algebraic, $\mathcal T$ is defined over
$\overline{\Q}$ and, for the given system, evaluation gives an injection
\begin{equation}\label{eq:injecttorsor}
                      \overline{\Q}[\mathcal T]\ \lhook\joinrel\longrightarrow\
                    \mathbb C,\qquad f\longmapsto f(P).
\end{equation}
\end{lemma}
\begin{proof}
At a point pass to arithmetic level by a finite field extension
trivialising the dyadic lattices modulo $4$. The Betti level
condition on the base is automatic. The fixed Hodge vectors
have algebraic de Rham images by small comparison
\cite[Theorem 7.6(i)]{ZP}. In the terminology of that theorem
the fixed image is low at every infinite scale, in particular
algebraic on returning to the standard field. Bounded tensor detection gives
$\mathcal T_{\mathbb C}=M_{\mathbb C}P$. The qualitative
comparison of groups \cite[Theorem 15.3]{ZP} identifies
$M_{\Q_2}$ with the dyadic algebraic group, also for this
direct sum. Hence the rational group in \eqref{eq:orbit} is
$M$. The proof of \cite[\S5.1]{Zeta} now applies to the full
modular system. If a polynomial in $p,p^{-1}$ vanishes at
$P$, clear determinants and use \eqref{eq:orbit}. It vanishes
on $M(\mathbb C)P$, hence on the torsor, which is reduced.
This proves \eqref{eq:injecttorsor}.
\end{proof}

\subsection{The dimension matrix}
Choose an algebraic point $p_0\in\mathcal T(\overline{\Q})$, which
exists by the Nullstellensatz. For a rational basis
$X_1,\ldots,X_b$ of $\Lie M$ define derivations
\begin{equation*}
   \partial_j p=X_j p,\qquad
   \partial_j p^{-1}=-p^{-1}X_j .
\end{equation*}
Let $h$ count the affine entries, including inverses, and let
$D_0$ bound the total degrees of the $F_I$. Form the matrix
\begin{equation}\label{eq:matrixexact}
 \mathcal J(\mathcal I)_{(j_1,\ldots,j_e),I}
    =(\partial_{j_e}\cdots\partial_{j_1}F_I)(p_0),
        \qquad 0\le e<\binom{h+D_0}{D_0} .
\end{equation}
The row with no derivatives is evaluation at $p_0$. Choose a number field
containing the entries and expand each row in a rational basis
of that field. Denote the resulting rational matrix by
$\mathcal J_{\Q}(\mathcal I)$. Define
\begin{equation*}
 \rho_{\overline{\Q}}(\mathcal I)
          =\rk_{\overline{\Q}}\mathcal J(\mathcal I),\qquad
 \rho_{\Q}(\mathcal I)=\rk_{\Q}\mathcal J_{\Q}(\mathcal I).
\end{equation*}
The first rank can be computed over the field of the matrix
entries. For the second, a rational column must satisfy every
rational component of each equation. As in the introduction,
$M_{k,r}(F)$ and $\M_{k,r}(F)$ are the $F$-spans of the values in
$\mathbb C$, and $Q_{k,r}(F)$ is formed from these spans. In
general the dimension can drop on passing from $\Q$ to
$\overline{\Q}$ because we take the enlarged span inside $\mathbb
C$.

In practice we stop adding derivative functionals once their span
on the polynomials of degree at most $D_0$ stabilises.

Let $\mathcal I_{k,r}$ be the list of words of
weight $k$ and length $r$, $\mathcal B_{k,r}$ the union of
the lists in the rectangle through $(k,r)$ including the empty
word, and
$\mathcal B^-_{k,r}=\mathcal B_{k-1,r}\cup\mathcal B_{k,r-1}$.

\begin{theorem}\label{thm:exactrank}
Subject to the cited comparison theorems, for every $k,r\ge0$
and for each $F=\Q,\overline{\Q}$ one has
\begin{align}
 \dim_F M_{k,r}(F)&=\rho_F(\mathcal I_{k,r}),&
 \dim_F \M_{k,r}(F)&=\rho_F(\mathcal B_{k,r}),\notag\\
 \dim_F Q_{k,r}(F)&=\rho_F(\mathcal B_{k,r})
                            -\rho_F(\mathcal B^-_{k,r}).
 \label{eq:exactdim}
\end{align}
For the indecomposable quotient adjoin to the subtracted list
the shuffle sums of two positive lengths with bidegrees adding
to $(k,r)$. More generally the complete $F$-linear relation space
on any list is the kernel of \eqref{eq:matrixexact} on
columns with entries in $F$. The matrices are finite and computable
from the indices,
as explained below. In particular the exact Hilbert polynomial
in the length variable at weight $k>0$ is
\begin{equation}\label{eq:exactpolynomial}
 \mathcal H_{k,F}(y)=\sum_{r=1}^{\lfloor k/4\rfloor}
       \big(\rho_F(\mathcal B_{k,r})-
                       \rho_F(\mathcal B^-_{k,r})\big)y^r .
\end{equation}
\end{theorem}
\begin{proof}
The space of polynomials of degree at most $D_0$ in the
ambient coordinates is stable under the indicated derivations.
Its dimension is $\binom{h+D_0}{D_0}$. In the dual space, start with evaluation at
$p_0$ and repeatedly add the translates by the infinitesimal
operators. Once the span stops growing it is stable under every
derivative. Thus it suffices to take derivatives of order
strictly less than the dimension. The resulting subspace is
the span of the evaluations at $g p_0$, $g\in M(\overline{\Q})$. Indeed
this latter span is Lie stable, and every Lie-stable subspace
in a rational representation of the connected group $M$ is
group stable. To see the last assertion, its stabiliser is a
closed subgroup with the full Lie algebra. In characteristic
zero it has the full dimension and so equals $M$.

Consequently an element of the kernel on $F$-columns is zero as a
function on $\mathcal T$, and gives a numerical relation by
\eqref{eq:polynomial}. The rank therefore bounds the dimension
from above. Conversely an $F$-linear numerical relation vanishes on
$\mathcal T$ by Lemma~\ref{lem:torinj} and hence annihilates
all rows. This proves the matching lower bound. Expansion
of the rows over $\Q$ is essential, since a linear dependence
with arbitrary algebraic coefficients need not be rational.
Taking the dimension of the indicated subspace before forming
each quotient gives the remaining formulae.
\end{proof}

This proves sharpness for the rank computed from the algebraic
data. It does not establish sharpness for the larger bounds of
\S\ref{sec:count}. In \S\ref{sec:twoops} we compare the two
constructions on the same modular cocycles.

\subsection{Exact coradical ranks}
To compute each coradical degree, filter the functions on $\mathcal T$ for the
action of the unipotent radical $U_M$ of $M$. Take a basis
of $\Lie U_M$ and let $\mathcal J^{>j}_{\Q}$ be the matrix
obtained by first applying every product of $j+1$ of the
corresponding derivatives to the columns and then applying
all the tests of \eqref{eq:matrixexact}, including rational
expansion. For $\mathcal J^{>j}_{\overline{\Q}}$ omit that
expansion. Use the original matrices for $j=-1$. Write
$\rho_F^{>j}$ for the resulting rank over $F$.
\begin{corollary}\label{cor:exactcorad}
On any list of generators $\mathcal I$ the dimension in
coradical degree $j$ equals
\begin{equation*}
            \rho_F^{>j-1}(\mathcal I)-\rho_F^{>j}(\mathcal I).
\end{equation*}
On a quotient by a sublist one subtracts the same expression
for the sublist, with its induced filtration.
\end{corollary}
\begin{proof}
The filtration on each finite representation is the annihilator
of the $(j+1)$-st power of the augmentation ideal of the
enveloping algebra of $\Lie U_M$. This follows by taking
successive invariants, since the reductive quotient acts
semisimply. Thus the test for membership in $C_j$ is precisely
the vanishing of those derivatives as functions. Apply
Theorem~\ref{thm:exactrank} to their columns. The definition
is independent of the common PG presentation. On taking a
direct sum the new group maps onto the old ones, as do the
unipotent radicals, and two expressions for the same number
agree on the common torsor by \eqref{eq:injecttorsor}.
\end{proof}

One may run the same test directly on the two factors
of \eqref{eq:matchedmatrix}. Starting with $D^{(0)}=D$,
let $D^{(j+1)}$ be the kernel of the largest semisimple
quotient of $D^{(j)}$ in rational mixed Hodge structures.
Write $u^{>j}(\mathcal I)$ for the rank in
\eqref{eq:matchedmatrix} using a basis of $D^{(j+1)}$, for $j\ge-1$.

\begin{corollary}\label{cor:fourfiltered}
The comparison in \S\ref{sec:arithlower} gives
$\rho_F^{>j}(\mathcal I)=u^{>j}(\mathcal I)$. In
particular, for $k>0$ put
\begin{equation*}
 q_j(\mathcal I)=u^{>j-1}(\mathcal I)-u^{>j}(\mathcal I).
\end{equation*}
The exact Hilbert polynomial with the two filtrations is
\begin{equation*}
 \sum_{r,j}\dim_F\gr_j^C Q_{k,r}(F)\,y^r t^j
 =\sum_{r=1}^{\lfloor k/4\rfloor}\sum_{j=0}^r
      \big(q_j(\mathcal B_{k,r})-q_j(\mathcal B^-_{k,r})\big)y^r t^j .
\end{equation*}
\end{corollary}
\begin{proof}
In a representation of $M$ the indicated kernel is the
span of the images of the Lie algebra of $U_M$, since a
quotient is semisimple exactly when the radical acts
trivially. By \eqref{eq:matchedorbit}, $D_{\mathbb C}$
is spanned by the translates of $e$. Thus the span
of their derivatives of order $j+1$ is
$D^{(j+1)}_{\mathbb C}$. Each relation
\eqref{eq:fourreduction} holds on the joint orbit by
\eqref{eq:orbit}. Differentiating on that orbit gives
precisely the restriction of its Betti functional
to this subspace. This proves the rank assertion over
$\overline{\Q}$. For $\Q$ use the parity splitting of
Theorem~\ref{thm:fields} below. Subtraction with the
induced filtration proves the polynomial identity.
\end{proof}

We verify that the highest graded piece for this filtration
agrees with that of \S\ref{sec:corad}. One can use the systems in
Lemma~\ref{lem:ordinary} as well. To make them PG, remove
the zero section from each Legendre factor and keep the full
ambient cohomology. The surviving degree is the affine
dimension initially, increases by two on taking the variable
curve and suspending its boundary, and adds under products.
One may shrink to principal opens of the affine line. Thus
Theorem~15.3 of \cite{ZP} applies to the ambient systems for
\eqref{eq:precompose}. Every unipotent derivative lowers
length by at least one. On the highest piece the leading term of
every such derivative is a linear combination of the $\mathcal
R_m$.

Choose the splitting in \eqref{eq:abrel} so the first term of
the inertia has just the Eisenstein components of $T_1$.
This is possible since the parabolic cocycles have representatives
zero at $T$, and changing a splitting adds a coboundary.
For an arbitrary derivative write the leading action as the
inner element $B$ and the equivariant derivation $\delta$ as
before. Then $B$ is fixed by $T$. At length two project
$\delta(T_1)=[T_1,B]$ in the coinvariants to the trivial
summands in the brackets of an Eisenstein and a parabolic
copy of $V_m$. These brackets are available independently
since the relative Lie algebra is free
\cite[\S10]{HM}, equivalently by cohomological dimension one.
The left side has zero projection as there is no $V_0$
in \eqref{eq:abrel}. On the right each parabolic coefficient
of $Y^m$ pairs with $c_{m+2}X^m$, forcing it to be zero.
So $B$ has only Eisenstein components. Projecting to the
other irreducibles now shows that $\delta$ sends each
Eisenstein generator to Eisenstein brackets by exactly
\eqref{eq:delta}, linearly in the coefficients of $B$.
After a first substitution in a test from length zero,
only these generators can occur. Thus all highest derivatives
are tested by \eqref{eq:symbol}, and every test there is
available by Theorem~\ref{thm:inj}. This also identifies the
filtration in \eqref{eq:hilbert2} using the PG torsor.

\subsection{Computing the equations of the comparison torsor}\label{sec:effective}
To compute \eqref{eq:matrixexact} we must find equations for
$\mathcal T$ without knowing the Hodge classes in advance.
Starting with a fixed, marked smooth affine presentation, we
apply finite-precision comparison and the proof search of
\cite[\S7, Lemma 7.1]{ZP}. For general period decision problems
see also \cite{Goel}.

\begin{lemma}\label{lem:decision}
For a marked finite sum of the smooth affine top cohomologies
and Tate lines above, equations over $\overline{\Q}$ defining
\eqref{eq:torsor} can be computed using both regimes of the
finite-precision comparison theorem \cite[Theorem 7.6]{ZP}.
\end{lemma}
\begin{proof}
We need two bounds for the search. We work in the finite theory
and the regime $\mathrm R$ of \cite[\S7]{ZP}. The input
record contains the ordinary finite algebraic presentations,
a smooth compactification with normal crossings boundary,
the frames and the semialgebraic Betti markings. These can be
given by finite diagrams, resolutions and triangulations over
algebraic numbers. The hypotheses on a realisation of this
record are those of \cite[\S7, fixed geometric data]{ZP}.
The anchor is the unit on a point. The base has no monodromy
and the dyadic congruence level is imposed over a field of
degree bounded in terms of the presentation and the order
of the general linear group modulo $4$. Thus for a standard
input the fixed-data conditions hold in every internal
realisation. In particular no standard value for a comparison
entry is assumed.

First there is a computable bound $B$ such that the torsor
is cut out by equations in the frame and inverse of degrees
at most $B$ and algebraic coefficients of absolute degrees
and logarithmic heights at most $B$. We use integer coefficient
bounds for primitive minimal polynomials in the search,
increasing $B$ if necessary. To see the required standardness,
take a countably saturated model as in that regime. Use the
standard finite tensor list of \cite[Lemma 6.1]{ZP} for the
given ranks and Hodge indices. The least integer bounding
the numerators and denominators of bases of its Hodge spaces
is standard. If it were infinite, take it as the scale $u$.
Theorem~7.6(i) of \cite{ZP} would give the strictly smaller
bound $u^{o(1)}$. Choose such standard rational bases.
Their comparison images are low at every infinite scale.
They are therefore algebraic of standard bounded degree and
logarithmic height. Indeed, if a degree or height were infinite,
taking it as $u$ would again contradict the subpower bound. The
equations \eqref{eq:torsor} now have standard
bounded data. The list of tensor spaces, and hence the bound on
tensor degrees, stays fixed throughout.

Second, given a standard integer $B$ there is a computable
integer $B'$ such that each polynomial of this bounded format
at $P,P^{-1}$ is zero or has modulus greater than $1/B'$.
The bound on minimal polynomials gives a standard finite list of
candidates. If one nonzero value had
infinitesimal modulus, take $u$ to be the logarithm of its
reciprocal and use precision exponent zero. The frame is
moderate by the fixed-data estimates in \cite[\S7]{ZP}.
The given polynomial is low and its value negligible, since
$u$ is not bounded by $u^{o(1)}$. Theorem~7.6(ii) there
gives a representative with gap on the comparison graph.
Over a point, with no auxiliary coordinates, the graph is
a singleton. The gap condition therefore says that the value
was exactly zero, a contradiction.

For both searches the assertion is increasing in the proposed
bound. Enumerate formal proofs in the fixed finite theory of
\cite[\S7]{ZP}, augmented by the fixed rules for the finite
calculations on these presentations. Seek a conclusion with
a specific integer bound, universally over valid realisations
of the input. If none occurs, compactness gives a model with
a single realisation violating all standard bounds. A countably
saturated elementary extension contradicts the corresponding
argument above. This is precisely the distinction between a
bound in a model and a computable bound in
\cite[Lemma 7.1]{ZP}.

Enumerate the resulting finite list of polynomials and test
them to error less than $1/(4B')$ using the threshold
$1/(2B')$. Ordinary comparison entries are computable to
arbitrary absolute precision. For example, integrate regular
top forms over compact piecewise smooth semialgebraic chains
in smooth charts, subdividing and bounding the pulled-back
forms, or use semialgebraic integration and increasing lower
and upper approximations. In the latter approach one can
partition into smooth cells, use the algebraic graph of
each integrand and compact piecewise smooth triangulations
to control the error. Matrix inversion terminates by
invertibility. Equivalently, for each member of the finite
list one can search the same theory for a proof of vanishing
or for a strict positive rational lower bound. The ordinary
finite approximations and the gap ensure agreement in all
realisations with the given marking.

Every retained equation holds on the torsor by
Lemma~\ref{lem:torinj}. Conversely, the first bound ensures that
the retained list contains a set of defining equations. Take the
radical and an algebraic sample point.
Right translation by the inverse of this point gives $M$,
and linearising the radical equations at the identity gives
its Lie algebra. For the filtration one can take the kernel
of the trace pairing on this Lie algebra in the given faithful
representation. Indeed the unipotent radical acts strictly
triangularly in a composition series, and the trace pairing
is nondegenerate on a reductive Levi algebra, as is seen on
a compact real form. These are finite algebraic operations.
\end{proof}

This proof of termination gives no practical bound on the running
time.
Lemma~\ref{lem:decision} gives finite algebraic data determined
by the weight and length. Wherever possible we use the much
smaller analytic matrices. Computing the coefficients one at a
time does not tell us whether the generating function for the
full numerical algebra is rational.

\subsection{Descent from the algebraic numbers to the rationals}\label{sec:descent}
The two ranks can differ for a general period matrix. For the
present normalisation they agree by descent. Write
$C(I)=i^{|\ssv|}\Lambda(I)$, so that $C(I)=P(\kk;\ssv)$
as in \S\ref{sec:intro}. Here the notation $C(I)$ avoids
confusion with the comparison matrix $P$.

\begin{theorem}\label{thm:fields}
For every finite list of level-one words one has
\begin{equation}\label{eq:descend}
 \ker_{\overline{\Q}}\big((a_I)\longmapsto\sum a_I\Lambda(I)\big)
   =\overline{\Q}\otimes_{\Q}
        \ker_{\Q}\big((a_I)\longmapsto\sum a_I\Lambda(I)\big).
\end{equation}
In particular $\rho_\Q=\rho_{\overline{\Q}}$ in
\eqref{eq:exactdim} for all weights and lengths. The same
descent holds for polynomial relations, for the indecomposable
quotients and for the coradical ranks in
Corollary~\ref{cor:exactcorad}.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:ordinaryF} to the common ambient system of
ordinary paths. As in that lemma, write $v$ for the
tuple of actual lifts, $v^0$ for rational Levi-fixed
lifts and $u_0$ for the element of \eqref{eq:F0orbit}.

All ordinary path coefficients are rational Betti functionals
on $v$. Reversal, concatenation, the inertia reconstruction
and the full group reconstruction use rational polynomials
on these coefficients. In particular there are polynomials
$P_I^0$ over $\Q$ with $C(I)=P_I^0(v)$. By
\eqref{eq:injecttorsor}, a polynomial relation over
$\overline{\Q}$ between these numbers holds identically
on $Mv=U_M v^0$, and conversely. Therefore its ideal is
the kernel, after scalar extension, of the rational map
\begin{equation}\label{eq:rationalmap}
 \Q[T_I:I\in\mathcal I]\longrightarrow\Q[U_M],
       \qquad T_I\longmapsto\big(u\mapsto P_I^0(u v^0)\big).
\end{equation}
Kernels commute with field extension. This proves descent
for the $C(I)$.

In a rational polynomial in the $C(I)$, group the monomials by
the parity of the total of all their indices, counted with
multiplicity. The two parts have real and purely
imaginary values, so every rational relation splits into
two relations. In either part replacing $C(I)$ by
$i^{|\ssv|}\Lambda(I)$ changes each monomial only by a
rational sign and a common power of $i$. Thus the relation
ideal for the $\Lambda(I)$ also descends, proving
\eqref{eq:descend}. The same argument for the coradical
filtration uses \eqref{eq:rationalmap} and the rational
infinitesimal operators on $U_M$. To justify the parity
splitting there, note that complex conjugation on the
underlying algebraic varieties defined over $\Q$ induces
the rational Betti involution at infinity. It normalises
$M$ since it interchanges the two Hodge filtrations and
preserves the weight filtration. It therefore normalises
$U_M$. Our ordinary points, curves, suspensions and forms
may all be chosen over $\Q$, using real ordinary base points
between $0$ and $1$. The induced action on the coefficient
functions sends their values at comparison to their complex
conjugates, hence sends $C(I)$ to $(-1)^{|\ssv|} C(I)$ by
injectivity. It preserves the coradical filtration.
This proves the filtered assertion. The product assertion
also follows directly by shuffle.
\end{proof}

We can now construct the dimension matrix over the rationals. Take a
rational Lie basis $N_1,\ldots,N_b$
of $\Lie U_M$ in its action on the finite sum of the $V$.
Expand
\begin{equation}\label{eq:unipmatrix}
       P_I^0\left(\exp\Big(\sum_a t_a N_a\Big)v^0\right)
                =\sum_i b_{i,I}t^i .
\end{equation}
The exponential terminates before the dimension of the
representation, by simultaneous strict triangularisation.
If $D'$ bounds the polynomial degrees of the $P_I^0$ and
the representation has dimension $N$, then $|i|\le
D'(N-1)$. Consequently in every bidegree
\begin{equation}\label{eq:uniprank}
   \dim_F\langle\Lambda(I):I\in\mathcal I\rangle_F
            =\rk_{\Q}(b_{i,I})_{|i|\le D'(N-1)},
         \qquad F=\Q,\overline{\Q}.
\end{equation}
Indeed the exponential parametrises the unipotent group
and \eqref{eq:rationalmap} is injective on the quotient
by all numerical relations. For the rank one may keep the
$C(I)$ columns unchanged, since their rational kernels
split by parity and the diagonal signs are invertible.
An equivalent matrix for rational relations on $\Lambda$
multiplies the columns by $(-1)^{\lfloor|\ssv|/2\rfloor}$
and separates the two parities into row blocks. One may
find the rational splitting by solving linear equations
on a Levi algebra, or by enumerating rational splittings
and checking the Lie identities.

\subsection{A stronger lower series}
The comparison theorem also strengthens the lower bound without
the proof search.

\begin{corollary}\label{cor:stronglower}
Under the inputs in this section all the coordinates of
the selected columns, for all twists, are algebraically
independent over $\overline{\Q}$. One may therefore replace
$H_-$ in \eqref{eq:lower} by
\begin{equation}\label{eq:stronglower}
        \frac1{1-y A(z)}\prod_{n\ge7}
                       (1-y^2 z^n)^{-2a_{2n}} .
\end{equation}
\end{corollary}
\begin{proof}
In the fibre product argument of Theorem~\ref{thm:dimexact}
we proved that the Hodge unipotent radical translates the
selected columns through the full sum of the lower terms.
The extensions have PG presentations by \eqref{eq:susp}.
The comparison group of the ambient system maps onto their
Mumford--Tate group. Thus the tuple of columns runs through
a full affine space on the comparison torsor. By
\eqref{eq:injecttorsor} it satisfies no nonzero polynomial
relation over $\overline{\Q}$. Adjoin now the all-one words
and apply Theorem~\ref{thm:lower}. Counting monomials with
additive weights and lengths gives \eqref{eq:stronglower}.
\end{proof}

\subsection{An exact product formula in arbitrary length}
\label{sec:subproduct}

For products of doubles, singles and all-one words, the four
families of relations give an upper bound in every length.
The comparison of \S\ref{sec:exact} gives equality. Let
$\mathcal P_{W,R}(F)$ be the span of products of
doubles, singles and arbitrary all-one words with
\emph{sum} of the modular weights at most $W$ and
\emph{sum} of the lengths at most $R$. Include the
empty product. Shuffle gives an inclusion in
$\M_{W,R}(F)$. Write $Q^{\mathcal P}_{w,r}(F)$ for
the associated quotient using the two filtrations on
$\mathcal P$. Thus the smaller spaces in its denominator
are also spaces of such products.

\begin{theorem}\label{thm:subproduct}
Put
\begin{equation}\label{eq:productH}
 H_{\mathcal P}(z,y,t)=
      \frac{1}{1-ytA(z)}
         \prod_{i\ge7}(1-y^2t z^i)^{-2a_{2i}}.
\end{equation}
For every $n,R$ and both fields,
\begin{equation}\label{eq:productbound}
 \dim_F\mathcal P_{2n,R}(F)\le
       [z^ny^R]\frac{H_{\mathcal P}(z,y,1)}{(1-z)(1-y)} .
\end{equation}
In fact equality holds, and
\begin{equation}\label{eq:productexact}
   \sum_{n,r,j\ge0}
        \dim_F\gr^C_j Q^{\mathcal P}_{2n,r}(F)\,z^ny^r t^j
                      =H_{\mathcal P}(z,y,t).
\end{equation}
In particular the coefficient at length $r$ and
coradical degree $j$ vanishes unless $j\le r\le2j$.
In the indicated range its weight series is
\begin{equation*}
   A(z)^{2j-r}\,[u^{r-j}]
                \prod_{i\ge7}(1-u z^i)^{-2a_{2i}} .
\end{equation*}
\end{theorem}
\begin{proof}
For the upper bound reduce each double by
Theorem~\ref{thm:analyticdouble} and the singles by
\eqref{eq:single}. Each factor can be replaced without
increasing either bound. The real coordinates of the
selected columns can be expressed by doubles and
products of singles by \eqref{eq:corrected}. The
modular values occur as linear combinations of
doubles by Theorem~\ref{thm:rz}. Shuffling the all-one factors
together gives a sum of products of one ordered all-one word,
possibly empty, and a commutative monomial in the $2a_{2i}$ modular
coordinates at each weight $2i$. These products
are all in the required space. Counting them gives
\eqref{eq:productbound}. This argument uses just the
four methods, including \eqref{eq:heckeRZ} and
\eqref{eq:dualcusp}.

For the lower bound use the selected real coordinates
and the imaginary ones divided by $i$ as the modular
coordinates. The change is invertible modulo singles
by \eqref{eq:oddexact}. It preserves both upper bounds.
By Corollary~\ref{cor:stronglower} and
Theorem~\ref{thm:lower} the displayed products are
independent. We check that their leading coradical
symbols are also independent. In a common finite system
the first derivatives on the selected columns and
singles are onto their direct sum by the translation
argument in Theorem~\ref{thm:dimexact}. On a finite
alphabet choose lifts dual to these coordinates.
The leading symbol of an ordered all-one word uses
only the single-letter directions, in the specified
order, by \eqref{eq:all1top}. A modular coordinate
uses one of the independent cuspidal directions.

Apply a string of derivatives of the full proposed
degree to a linear combination of products of that
degree. Take first a prescribed multiset of modular
directions in one fixed order and then a prescribed
ordered list of single directions. By the product rule
on symbols this extracts a single coefficient times
the factorials of the multiplicities and nonzero
normalisation factors. Indeed, each modular derivative must act
on a modular factor, and the remaining derivatives must follow
the letters of the given word in order. This proves independence on
each graded piece. Thus a word of length $b$ times
$c$ modular factors has total factor length $b+2c$ and
coradical degree $b+c$. The same basis works at every
cutoff and for the sum of the two smaller rectangles,
giving \eqref{eq:productexact}. Solving for $b,c$
gives the last assertion.
\end{proof}

We can extract the Hilbert quasi-polynomial in each coradical
degree. Put $c=r-j$, $b=2j-r$ and suppose $b,c\ge0$,
$b+c>0$. Write
\begin{equation}\label{eq:prodrec}
   D_0(z)=1,\qquad
   D_c(z)=\frac2c\sum_{e=1}^c B(z^e)D_{c-e}(z)
                                            \qquad(c\ge1).
\end{equation}
With $p=6\operatorname{lcm}(1,\ldots,c)$ for $c>0$
and $p=1$ otherwise, compute
\begin{equation*}
       \sum_i N_i z^i=(1-z^p)^{b+3c} A(z)^bD_c(z).
\end{equation*}
Then the coefficient in \eqref{eq:productexact} at
$(2n,r,j)$ is
\begin{equation}\label{eq:prodpoly}
          \sum_{\substack{i\le n\\i\equiv n\bmod p}}
               N_i\binom{(n-i)/p+b+3c-1}{b+3c-1}.
\end{equation}
Indeed logarithmic differentiation of the product in
\eqref{eq:productH} with respect to $y^2t$ gives
\eqref{eq:prodrec}, with $yt$ treated as a separate
variable. Every factor $B(z^e)$ has poles at $(6e)$-th
roots of unity of order at most three. This proves
polynomiality of the numerator. Expansion of the
denominator proves \eqref{eq:prodpoly} for every $n$.
The bound $i\le n$ may be dropped once $n$ reaches
the degree of the numerator.

Formula \eqref{eq:productexact} filters products by the sums of
the weights and lengths of their factors. A product may already
lie in a smaller filtered space if we allow arbitrary
words. The calculation after
Corollary~\ref{cor:PBWthree} compares the two questions.

\section{Ordered cuspidal derivatives}\label{sec:ordered}
The coradical matrix of \S\ref{sec:exact} also admits rows
obtained by differentiating between cuspidal summands. We compute
these derivatives in arbitrary length.

\subsection{Two kinds of translation}
Let $f$ be a normalised cuspidal eigenform of weight $d$ and
level one. Put $m=d-2$. We work with the
full rational parabolic space and project by the Hecke
idempotent after splitting its coefficient field. All the
embeddings are real. In addition to \eqref{eq:cuspExt}
we use one Eisenstein and one cuspidal slot. For
\begin{equation}\label{eq:Zrange}
        4\mid h,\qquad 4\le h\le 2m,\qquad e=h/2-1
\end{equation}
use $K=2e$, $L=m$ in \eqref{eq:diagpair}. Restrict on
the right to the tensor of the Eisenstein line with $H_f$,
contract $e$ times on the left, project to $H_f$ and twist
by $h-1$. This gives
\begin{equation}\label{eq:symextension}
         0\longrightarrow H_f(h/2)\longrightarrow D
                         \longrightarrow H_f\longrightarrow0 .
\end{equation}
Its translation space is a subspace of
$\operatorname{End}(H_f)(h/2)$. The trace-free part is
$\operatorname{Sym}^2 H_f(d-1+h/2)$ by $\det H_f=\Q(1-d)$
in the chosen embedding.

\begin{lemma}\label{lem:symextension}
The translation space of the unipotent radical on
\eqref{eq:symextension} contains the full trace-free summand.
These summands for distinct pairs $(f,h)$ occur independently.
\end{lemma}
\begin{proof}
We prove that the trace-free extension is nonsplit in the
category of real Hodge structures. Write $\omega=f(z)p^m\,\dd z$
and take $R_h$ as in the proof of Lemma~\ref{lem:RScol}. We
choose the rational Betti generator $[\omega_h]$ for the
Eisenstein line. We calculate before twisting, identifying
the real Betti lines by their indicated generators. The
upper Hodge lines are spanned by $\omega,\bar\omega$ with
first indices $h+d-2,h-1$ after tensoring with that line.

Use the lift $l_+=(\omega_h\boxtimes\omega,0)$ on the
first line. To obtain an $F^{h-1}$ lift on the second line
write $\theta=\bar\omega-\dd H_0$ with compact support, by
cutting off a primitive vanishing at the cusp. Use
$l_-=(\omega_h\boxtimes\theta,\alpha)$, where
$\dd\alpha=\omega_h\wedge\theta$ on the diagonal and
$\alpha$ belongs to $F^{h-1}$. For the filtration we use the
logarithmic complex of the canonical extension on a semistable
level cover and then take invariants
\cite[(3.10.9), Proposition 3.11(ii)]{SaitoMHM}. The
restriction to the diagonal is pullback of logarithmic
forms and the corresponding cone computes the filtered
relative cohomology.

Kodaira--Spencer also gives a direct construction of $\alpha$. In the decomposition
$\mathbb V_{2e}\otimes\mathbb V_m=
 \bigoplus_{j=0}^{\min(2e,m)}\mathbb V_{m+2e-2j}(-j)$
use smooth Dolbeault resolutions. The two-form lies in
$\Omega^1(\log)\otimes F^{2e}$ with Dolbeault degree one.
Starting at index $2e$, remove its components below the
highest index by differentials of $(0,1)$-forms in
$F^{2e+1}$. Indeed on each summand the Higgs map from
index $p+1$ to index $p$ tensored with $\Omega^1(\log)$
is an isomorphism between adjacent graded lines. Smooth lifts
of the successive components suffice. On the highest line the
remaining Dolbeault group in degree one vanishes by Serre
duality, since the line is a nonnegative power of the Hodge
bundle and $\Omega^1(\log)$ allows the cusp divisor.
This supplies the required primitive.

Compute the component of $l_--\overline{l_+}$ along
$\bar\omega$ in the lower term by pairing with $\omega$,
after the $e$-fold contraction. The form $\alpha$ gives zero,
since contraction lowers the filtration index by $e$ and the
pairing then has index at least $h/2+d-1>d$. The same
vanishing follows pointwise from the filtered pairing.
The correction involving $\omega_h H_0$ wedges to zero with
$\omega$. The remaining primitive on the product comes from
$\omega_h-\bar\omega_h=2i\,\dd R_h$. The desired component,
up to the sign of the cone map, is
\begin{equation}\label{eq:positive}
 2i\,
 \frac{\displaystyle\int_{\Gamma\backslash\mathfrak H}
              \langle\partial^e(R_h\bar\omega),\omega\rangle}
      {\displaystyle\int_{\Gamma\backslash\mathfrak H}
              \langle\bar\omega,\omega\rangle}.
\end{equation}
In this formula we take the exterior product of the differential
parts. To justify
the use of $\omega$ as the compactly supported dual class,
cut off its primitive at the cusp. The error tends to zero
by exponential decay, since all other terms have at most
polynomial growth in $\Im z$.

Only $p^e\bar p^e$ in $R_h$ contributes to the numerator.
Contraction against $\bar p^m$ followed by pairing with
$p^m$ multiplies the denominator integrand by
\begin{equation*}
 \frac{e!\,m!}{(m-e)!}(z-\bar z)^e
             \frac{(2e)!\,\zeta(h)}{\LL^h}\, E_{e,e}(z,1).
\end{equation*}
Here $E_{e,e}(z,1)=\frac12\sum_{(u,v)=1} y/|uz+v|^h>0$.
The denominator integrand is a constant of fixed phase
times $y^m|f|^2\dd x\dd y$. Since $e$ is odd, the number
\eqref{eq:positive} is real and nonzero.

In a real Betti splitting let $A$ be the difference between
the filtered and Betti splittings. The entry just computed is
$A_{--}-\overline{A_{++}}$. Changing the real splitting leaves
this difference unchanged. A change of filtered splitting has
zero diagonal because the two lower indices are smaller by $h/2$.
A scalar matrix contributes a purely imaginary number.
Thus the trace-free projection of the extension is nonsplit.
If the unipotent radical acted trivially in that projection,
the extension would be semisimple. The trace-free space of
endomorphisms has dimension three and is irreducible for
$\SL(H_f)$ by \eqref{eq:bigimage} and \cite[Theorem 15.3]{ZP}.
For different embeddings these are distinct factors, and
for a fixed embedding the different twists are distinguished
by the centre. Complete reducibility proves the simultaneous
assertion.
\end{proof}

\begin{lemma}\label{lem:cross}
Let $f,g$ be distinct eigenforms, including distinct
embeddings, of respective weights $d,d'$. For even $h\ge4$
put $K=h-2$, $m=d-2$, $m'=d'-2$ and suppose
\begin{equation}\label{eq:transition}
      e=(K+m-m')/2,\qquad 0\le e\le\min(K,m).
\end{equation}
In the same construction with $e$ contractions and projection
to $H_g$ the extension
\begin{equation*}
 0\longrightarrow H_g(h-1-e)\longrightarrow D
                         \longrightarrow H_f\longrightarrow0
\end{equation*}
has full translation space
$H_f\otimes H_g((d+d'+h)/2-1)$.
\end{lemma}
\begin{proof}
Use $l_\pm$ as before, replacing $2e$ by $K$ in the
construction of the primitive. Pair the diagonal component
with $\omega_g=g(z)p^{m'}\,\dd z$. The pairing is independent of
the choice of filtered lift since $h-1-e>0$. The gaps between the two
corresponding Hodge indices on the right and left before
twisting are $e+1$ and $h-1-e$. Thus a real splitting
requires the analogue of \eqref{eq:positive} to vanish.
Now only $p^e\bar p^{K-e}$ in $R_h$ contributes. Up to
nonzero factors the numerator is
\begin{equation*}
 \int_{\Gamma\backslash\mathfrak H}
       E_{e,K-e}(z,1)\overline{f(z)}g(z)y^{m'+e} \dd x \dd y .
\end{equation*}
Unfold first for large real $s$, as in
Lemma~\ref{lem:RScol}, and put $t=m'+e+s+1$. Fourier
integration gives
\begin{equation*}
  \frac{\Gamma(t)}{(4\pi)^t}
        \frac{L(f\otimes g,t)}{\zeta(2t-d-d'+2)} .
\end{equation*}
Indeed the diagonal Dirichlet series has coefficients
$a_n(f)a_n(g)$, giving this quotient by the two Hecke
recursions. At $s=1$ one has $t=(d+d'+h)/2-1$.
All four reciprocal roots at a prime have modulus
$p^{(d+d'-2)/2}$ by \cite{Deligne}. The Euler product
therefore converges absolutely to a nonzero value, with
denominator $\zeta(h)$. This proves nonsplitting.
The translation module is irreducible by
\eqref{eq:bigimage}. Its indicated twist follows from
$H_f^\vee=H_f(d-1)$. Hecke idempotents here and above
are applied to the end terms over the splitting field.
Nonsplitting in any real projection detects a nonzero
projection of the radical of the rational system.
\end{proof}

\subsection{The two infinitesimal actions}
In \eqref{eq:abrel} write $E_k$ for the Eisenstein module
$e_kV_{k-2}$ and $C_f$ for the cuspidal module $V_{d-2}\otimes
H_f^\vee$ attached to an eigenform of weight $d$.
Make a rational splitting through length one so that
the Eisenstein cocycles are $z_k$ and the parabolic cocycles
are fixed rational representatives with zero tangent. We
also impose, after invariant contraction,
\begin{equation}\label{eq:orthogonal}
                     \mathcal B(z_{m+2},z_C)=0
\end{equation}
on every parabolic representative with values in $V_m$.
Indeed one can add a unique multiple of $\partial Y^m$ to
achieve this by \eqref{eq:dualboundary} and the nonzero
constant term in \eqref{eq:tangent}. Write
$s_g=1+s_1(g)+s_2(g)+\cdots$ for the universal cocycle in
this splitting. Use the Lie coordinates of the free relative
group and the corresponding tensor series. Write $z_C$ for the
parabolic projection of $s_1$.

We interpret the diagonal extension in terms of the action in
\eqref{eq:precompose}. Denote by $D$ an
infinitesimal unipotent action which belongs to a nontrivial
irreducible type for the derived Levi group in
\eqref{eq:bigimage}. Allow the joint group of \S\ref{sec:inject}
to contain the diagonal systems used in each calculation.
Use a Levi-equivariant section on Lie radicals to lift a
specified type from a quotient. By the argument after
Corollary~\ref{cor:exactcorad}, the length-one inner term is
zero and the first derivation on every $E_k$ is zero.
Indeed the remaining possible coefficients there are Tate.
We have
\begin{equation}\label{eq:D2}
          D s_2(g)=b_D|g-b_D+\delta_D z_C(g)
\end{equation}
with $b_D$ of length two and $\delta_D$ an equivariant
map from the parabolic generators to length-two brackets.
This follows as in the proof of Theorem~\ref{thm:inj} by
subtracting the first inner action on $R$, now in length
two. We choose the inner element with zero invariant
projection. Since $z_C(T)=0$, $b_D$ is fixed by $T$.

\begin{lemma}\label{lem:deltaext}
Project $\delta_D z_C$ onto two slots, contract and pass
to parabolic cohomology. The resulting linear map on the
two slot classes is the infinitesimal translation of
\eqref{eq:diagpair} between these classes and its parabolic
subspace, up to the simultaneous sign convention for the
action. This applies also to an Eisenstein and a parabolic
slot.
\end{lemma}
\begin{proof}
In rational group cochains a lift of two classes $z_a,z_b$
in the diagonal sequence is the pair
\begin{equation*}
       (z_a\boxtimes z_b,\ s_2[a,b]),\qquad
       \delta^1s_2[a,b]=z_a\cup z_b .
\end{equation*}
Here we evaluate $s_2$ against the chosen functionals on the
multiplicity spaces.
This is the cone of restriction along the diagonal, as in
Lemma~\ref{lem:diagcolumn}. This description is functorial
for the arithmetic action on the completed fundamental
group. To check the assertion on the dyadic side, pass to
the finite level cover. It is a punctured line, hence
a $K(\pi,1)$ also for finite locally constant coefficients.
The comparison with continuous group cochains is natural
for products and the diagonal. One can see the comparison
by passing to finite covers. In degree one a finite torsor
is killed on a further cover, and higher degrees on the
affine curve vanish. For the product use K\"unneth after
trivialising the coefficients. Passing to the inverse limit
of finite coefficient systems and inverting $2$ gives the
same cone for the indicated lattices. The cochains of the
finite relative representations extend continuously by
the lattice argument in \S\ref{sec:inject}. Restriction and
normalised trace give the full group calculation.

The infinitesimal action fixes the first cochains, including
their multiplicities, because it has no length-one term.
Its change of the lift is therefore the class of
$D s_2[a,b]$. The inner term of \eqref{eq:D2} drops out.
The calculation is on finite-dimensional cohomology and
finite relative quotients, so the identity extends from
the arithmetic action to its algebraic closure. Equivalently,
one can choose splittings of the end terms in the cone,
write the change of first representatives as coboundaries
and subtract their cup corrections. The corrections have
zero derivative when the first representatives are fixed
to first order. This proves the claim.
\end{proof}

For later use apply the dual cusp equation to
the universal cocycle and its variation in the direction
$B$ of plane type. By Lemma~\ref{lem:dualaux} this is
the same fixed point calculation over the dual numbers.
The first change is $A=B s_2$ in \eqref{eq:D2} and
the arithmetic action fixes the tangent series. On
$(E_l,E_a,C_f)$, \eqref{eq:dualvariation} gives, after
any invariant contraction,
\begin{equation}\label{eq:dualplanediff}
 \mathcal B(z_l,\partial b_B[a,f])+
 \mathcal B((\delta_B z_C)[l,a],z_f)=0 .
\end{equation}
Indeed the $[E_a,C_f]$ component of $\delta_B z_C$
is zero by type, since a map between parabolic
multiplicities has type scalar, trace-free or a tensor
of two planes. In the second term the inner part pairs
to zero since $z_f(T)=0$. The first pairing selects
the lowest vector of degree $l-2$ by \eqref{eq:dualboundary}.
The second uses the nondegenerate alternating form
on the two parabolic multiplicities computed directly
at the elliptic points in Lemma~\ref{lem:dualperfect}.
For a derivative of tensor or trace-free type the
additional term $\mathcal B(z_l,(\delta_B z_C)[a,f])$
is zero by \eqref{eq:orthogonal}. The second term in
\eqref{eq:dualplanediff} then vanishes by type.

\subsection{Independent classes in arbitrary length}\label{sec:walk}
Contracting two polynomials at a time gives independent rows of
the dimension matrix without constructing the full group of
\S\ref{sec:exact}.

For integers $j\ge0$ put
\begin{equation*}
 b_j=\max(4,2+j+(j\bmod 2)),\qquad
 k_j=\max(6,b_j),\qquad v(d,j)=d+2j+2 .
\end{equation*}
Thus $b_j$ is the least allowed weight on one side of
a $j$-fold contraction with cuspidal output of weight $d$.
In the following counts all modular weights are even and
every $d$ used as a cusp weight has $s_d>0$.

\begin{definition}\label{def:walk}
Define two nonnegative integers $p_{w,r}^{\,*},q_{w,r}^{\,*}$,
zero for $r<2$, as follows.
\begin{enumerate}
\item Start with $d_0=d$ and $j\ge0$. Take a sequence
\begin{equation*}
 d_0\xrightarrow{h_1}d_1\xrightarrow{h_2}
       \cdots\xrightarrow{h_{r-2}}d_{r-2}.
\end{equation*}
Each $h_i$ satisfies $4\le h_i<v(d,j)-b_j$. The possible
next weights are
\begin{equation*}
      |d_{i-1}-h_i|+2\le d_i\le d_{i-1}+h_i-2 .
\end{equation*}
If $d_i=d_{i-1}$ require $4\mid h_i$ or $s_{d_i}\ge2$.
For each such sequence add $2s_{d_{r-2}}$ to $p_{w,r}^{\,*}$
at $w=v(d,j)+\sum_i h_i$. In particular
$p_{w,2}^{\,*}=2a_w$.
\item For $r\ge3$ take $d$ and integers $0\le j\le p$ with
\begin{equation*}
 b_p<v(d,j)-k_j,\qquad
          j+(b_p-2-p)+(r-3)>0 .
\end{equation*}
For each such triple add one to $q_{w,r}^{\,*}$ at
$w=v(d,j)+b_p+4(r-3)$. Here $d$ is counted just once,
regardless of $s_d$. Set $q_{w,2}^{\,*}=0$.
\end{enumerate}
\end{definition}

\begin{theorem}\label{thm:walk}
Let $F=\Q$ or $\overline{\Q}$ as in \S\ref{sec:exact}. Put
\begin{equation}\label{eq:walk}
 \mathcal L(z,y,t)=
   \frac{1}{1-yt A(z)}
   \prod_{\substack{w\ge 4r\\ r\ge2}}
  (1-z^{w/2}y^rt^{r-1})^{-p_{w,r}^{\,*}-q_{w,r}^{\,*}} .
\end{equation}
For all $n,R,c$,
\begin{equation}\label{eq:walkcum}
 \dim_F C_c\M_{2n,R}(F)\ \ge\
 [z^ny^Rt^c]\frac{\mathcal L(z,y,t)}{(1-z)(1-y)(1-t)} .
\end{equation}
In this formula the filtration is that of
Corollary~\ref{cor:exactcorad}. Each generator of the
product can be taken of exact coradical degree $r-1$.
They are algebraically independent together with the
Lyndon words in the all-one alphabet.
\end{theorem}

Here $f$ specifies both the plane and the embedding, so distinct
embeddings of a Hecke field count as different planes. We use the
following two kinds of infinitesimal action
in a common finite quotient, with cutoffs enlarged as needed.
\begin{enumerate}
\item $A_{f,j}$ has type $H_f(d+j)$. Its component from
$C_f$ into two Eisenstein letters has total modular weight
$v(d,j)$ and uses the $j$-th Clebsch--Gordan inclusion.
On an ordered pair $(a,v(d,j)-a)$ with $a=b_j$ or $k_j$
it runs through all linear functionals on $H_f^\vee$.
\item $Z_{f,g,h}$ has the type given by Lemma~\ref{lem:cross},
or the trace-free type of Lemma~\ref{lem:symextension}
if $f=g$. Its map from $C_g$ to $[E_h,C_f]$ acts on
multiplicities by arbitrary matrices, respectively trace-free
matrices in the latter case. In particular an invertible map
can be used.
\end{enumerate}

To verify these assertions, take Levi-equivariant lifts as in
\eqref{eq:D2}. The first
assertion for $A$ follows from Lemma~\ref{lem:deltaext}
and \eqref{eq:cuspExt}. For the two listed pairs the proof
of Lemma~\ref{lem:RScol} applies also when $j=a-2$.
Indeed the factorials in the contraction still have
nonnegative arguments and $1\le a-j-1\le5$. Thus
$d-(a-j-1)>(d+1)/2$ and the same nonvanishing holds.
To see that the \emph{same} lift of $A$ works on the two
pairs, use Theorem~\ref{thm:modorbit} on their coordinates
modulo constants and single values. Differentiating the
resulting rational linear relations identifies the
translation on each pair with a linear image of that on
the selected columns. The whole image in the extension
of the pair is nonzero in each eigenplane. Otherwise that
projection would split, and uniqueness of the $F^0$ lift
would give real algebraic Betti coordinates in the splitting
field, contradicting nonvanishing of the imaginary part.
By equivariance and multiplicity one the corresponding
linear map is a nonzero scalar on each of the indicated
planes. This proves the first assertion.
The second follows from the same diagonal interpretation.
A given $Z_{f,g,h}$ can also act in the reverse direction.
For a specified output plane its input plane and $h$ are
determined by its type, since the twist in
Lemma~\ref{lem:cross} determines $h$.

On a parabolic letter, $A$ can produce either two Eisenstein
letters or two parabolic letters. Each term produced by $Z$
contains exactly one parabolic letter.
Indeed the simultaneous central sign in the derived groups
of \eqref{eq:bigimage} distinguishes the two parities of
the number of parabolic factors. For $Z$ the map to two
Eisenstein letters is also excluded by irreducible type.
Both derivations vanish on every Eisenstein input. Finally
the $[E_a,C_f]$ term of $b_{A_{f,p}}$ is zero unless
\begin{equation}\label{eq:innerwalk}
 a\ge b_p,\qquad
        \text{its polynomial degree is }d+2p-a .
\end{equation}
For $a=b_p$ it is a full lowest-vector multiplicity of that
degree. Indeed apply \eqref{eq:dualplanediff} with the
complementary letter of weight $d+2p+2-a$.
The second pairing is zero unless the contraction to
$C_f$ has order $p$. The first isolates just the indicated
degree. The pairing at $a=b_p$ is perfect by the nonvanishing
just proved. This argument in every positive degree, with
the invariant projection chosen zero, also excludes all
other parabolic labels in the inner term with one Eisenstein
letter. On the multiplicities the identification from $A$
to this lowest vector is a scalar times the alternating
duality of the plane.

\begin{proof}[Proof of Theorem~\ref{thm:walk}]
By taking Lie brackets of the infinitesimal actions, we obtain
tests that are first differentials on the torsor.
A bracket of $r-1$ of the actions $A,Z$ vanishes on all
lengths less than $r$. Indeed the first change in
\eqref{eq:D2} has length at least two, and each later
change raises it by at least one. In length $r$ the
coefficient of an ordered product of the actions is
therefore
\begin{equation}\label{eq:actions}
 \pr_E\,\delta_{D_{r-1}}\cdots\delta_{D_2}
            \big(\partial b_{D_1}+\delta_{D_1}z_C\big)(S),
\end{equation}
where $\pr_E$ keeps only Eisenstein outputs and $D_1$
acts on the group element first. Indeed the first
variation is \eqref{eq:D2}. At each subsequent step
only a change raising length by one survives. There is
no length-one inner term, so this change substitutes the
first equivariant derivation in one slot at a time. In
the final projection the original transport on each
slot is just its degree-one projection to Eisenstein
letters. The bracket test is the signed sum
over its associative expansion. Reversing the convention
for infinitesimal actions changes only the overall sign.

\smallskip
\emph{Parabolic classes.}
For a sequence in Definition~\ref{def:walk}(1), choose
eigenplanes $f_i$ successively backwards from any $f_{r-2}$
of weight $d_{r-2}$. Equal successive weights can be
assigned distinct planes if necessary by the condition
on $s_{d_i}$. Write $Z_i=Z_{f_{i-1},f_i,h_i}$ and $A=A_{f_0,j}$.
Take the bracket
\begin{equation*}
             [\cdots[[A,Z_1],Z_2],\ldots,Z_{r-2}] .
\end{equation*}
For $r=2$ use the selected columns, already independent in
Corollary~\ref{cor:stronglower}. For $r>2$ only the order
$D_1=Z_{r-2},\ldots,D_{r-2}=Z_1,D_{r-1}=A$
can contribute. Indeed the last substitution must remove
a parabolic letter, and any $Z$ leaves such a letter or
gives zero. This leaves the unique term with $A$ at the
left of the associative word. The initial term
$\partial b_{Z_{r-2}}$ with one parabolic factor vanishes
by \eqref{eq:orthogonal} applied to the first cut
in \eqref{eq:dualplanediff}. The second cut is zero by
type since $Z$ cannot produce two Eisenstein letters. With two parabolic factors it
cannot end with only Eisenstein letters. Hence the surviving
term is a parabolic cocycle with zero value at $T$.
It has weight exactly $w$ of the definition.

Consider its coefficient with ordered letters
\begin{equation}\label{eq:walkword}
       (h_{r-2},\ldots,h_1,b_j,v(d,j)-b_j) .
\end{equation}
Since the last letter is larger than each preceding letter, this
word can occur in the bracket expansion only if we insert every
prefix letter on the left.
The final ordered pair carries the nonzero map of $A$.
The polynomial map on $V_{d_{r-2}-2}$ is a composition
of Clebsch--Gordan inclusions along the right-associated
tensor product. All these maps are injective. On
multiplicities the full functional for $A$ follows a
composition of invertible matrices for the $Z_i$. It gives
the two independent parabolic classes for the chosen
terminal eigenplane.

For independence at fixed $(w,r)$ order the prefix tuples
$(h_{r-2},\ldots,h_1)$ lexicographically, starting with
the greatest. A different tuple contributing to the
columns \eqref{eq:walkword} would have to take the last
letter of the displayed word at the first divergence,
so would be greater. For equal tuples the successive
Clebsch--Gordan decompositions separate all lists of
intermediate degrees, including $d_0-2$. The remaining
$j$ is then fixed by the weight. In a terminal degree
the classes for different embeddings form the independent
parabolic subspaces. This proves independence of all
$p_{w,r}^{\,*}$ tests modulo coboundaries. The argument
uses the fact that on cocycles with zero value at $T$,
evaluation at $S$ records the whole cocycle.

\smallskip
\emph{Coboundaries.}
For Definition~\ref{def:walk}(2) choose one $f$ of
weight $d$. Put $u=r-3$, $A=A_{f,j}$,
$B=A_{f,p}$, $Z=Z_{f,f,4}$. In case $j=p$ the vectors
$A,B$ can be chosen independently in the same copy of
the plane. Consider
\begin{equation}\label{eq:innerbr}
                     [A,(\ad Z)^u B] .
\end{equation}
We claim that its first possible weight in length $r$
is $w=v(d,j)+b_p+4u$.

To see this, in \eqref{eq:actions} the last substitution
is $A$ or $B$. If $B$ acts first, only the inner term with
exactly one parabolic factor can contribute. Its first possible
Eisenstein weight is $b_p$ by
\eqref{eq:innerwalk}. This gives the order $AZ^uB$ in the
operator product. The reverse order $BZ^uA$ has minimum
weight $v(d,p)+b_j+4u\ge w$, since successive differences
of $b_j$ are at most two. If a $Z$ acts first, its only
possible contribution has two initial parabolic factors,
from $b_Z$. Both must be replaced by Eisenstein pairs.
Thus for $u>0$ its weight is
$v(d,j)+v(d,p)+4(u-1)>w$, since $v(d,p)-b_p>4$.
This accounts for all terms of the bracket.

At weight $w$ project to the ordered letters
\begin{equation}\label{eq:innerword}
             (b_p,\underbrace{4,\ldots,4}_{u},k_j,v(d,j)-k_j) .
\end{equation}
The forward term places all the initial letters on the
left. It gives the coboundary of the lowest vector of
degree $d+2p-b_p$ embedded by the indicated contractions.
The first inclusion uses $b_p-2-p$ determinants, the next
$u$ use one each, and the last uses $j$. Thus the total
number is positive by the restriction in the definition.
The multiplicity factor, up to nonzero constants, is the
functional of $A$ on $Z^u$ applied to the alternating dual
of $B$. It can be chosen nonzero. If $p>j$ the reverse
term can have the same weight only if $b_j<b_p$, and then
neither end of \eqref{eq:innerword} is $b_j$. If $j=p$,
interchanging $A,B$ multiplies the factor by
$(-1)^{u+1}$, since a trace-free matrix on a plane is
skew adjoint for the alternating pairing. The reverse
operator word also has sign $(-1)^{u+1}$ in
\eqref{eq:innerbr}. The terms therefore add.

At this first weight the same argument separates
different triples $(d,j,p)$. Order them by decreasing $b_p$.
No smaller first letter can occur as the outer bracket
in the indicated tensor, whose last letter is greater
than $b_p$. For equal $b_p$ the last pair fixes $d$ by its
Clebsch--Gordan component and then $j$ by its weight.
The final degree $d+2p-b_p$ fixes $p$. These are
$q_{w,r}^{\,*}$ independent coboundaries. The calculation
for the parabolic classes was modulo all coboundaries, so
the two ranks add.

\smallskip
\emph{The all-one coordinates and products.}
Order the even integers $\ge4$ in the usual way and associate to
each Lyndon word the corresponding all-one value. For each such word of length
$r$ take the same Lyndon bracketing of the $D_m$ in the
proof of Theorem~\ref{thm:inj}. At length $r$ the matrix
on the all-one coordinates is invertible by
\eqref{eq:all1top}. Indeed in the associative expansion of
a standard Lyndon bracket the least word is its Lyndon
word with coefficient one, by induction using the standard
factorisation. The remaining diagonal factors are products
of nonzero $\gamma_m$.

For each other column of length $r$ subtract the linear
combination of all-one words given by its highest symbol
\eqref{eq:symbol} and \eqref{eq:all1top}. Use the $P$
normalisation here. These corrected columns have coradical
degree at most $r-1$ by Corollary~\ref{cor:exactcorad} and
the verification following it. The correction uses only
weights at most that of the column. We check its effect
at the first weight of a mixed row. In that weight a
highest test on the correcting words can use no
$\delta_m$ in \eqref{eq:delta}, since such a substitution
increases modular weight by $2m-2>m$. The operator for
a letter is therefore just left multiplication by
$B_m^*|S$ minus right multiplication by $B_m^*$.
On a Lie word the same assertion holds with the bracket
of the $B_m^*$, by taking commutators.

Evaluating \eqref{eq:actions} at $S$ gives a Lie element, so its
projection to the all-one coefficients
is also a Lie element in the letters indexed by $m$.
The highest correction on this row therefore changes
only a coboundary in the highest polynomial degree
$w-2r$. Explicitly it subtracts the same Lie combination
of the differences $\prod_i X_i^{k_i-2}-\prod_i Y_i^{k_i-2}$
in the ordered components. Hence the parabolic tests are
unchanged modulo coboundaries and the lower-degree inner
tests are unchanged. This explains the strict inequality
in Definition~\ref{def:walk}(2). At length two one simply
uses the selected columns of coradical degree one.

Choose a nonsingular minor of the stated size on the corrected
columns in each bidegree for these mixed rows. The whole
differential matrix now has full rank. Indeed tests at
a larger length vanish in smaller lengths, and within a
fixed length mixed tests vanish at smaller weights. The
length-$r$ Tate brackets kill the corrected columns of
that length, and give the invertible matrix just computed
on Lyndon words. These facts give triangular elimination
by length, and by weight in the mixed part. Nonzero
mixed tests show that each selected corrected column
has coradical degree exactly $r-1$.

For any finite selection these differentials are taken
on one joint orbit at comparison. Full rank implies
dominance onto the affine space of the selected functions
by the submersion criterion in characteristic zero. A
polynomial relation at comparison would hold on that
orbit by \eqref{eq:orbit}, and hence on the affine space.
This proves algebraic independence. Products of the
selected columns respect the three upper cutoffs by
shuffle and multiplicativity of $C$. The monomials of
Lyndon words have series $(1-yt A(z))^{-1}$ by unique
nonincreasing Lyndon factorisation of a word. Counting
the other monomials gives \eqref{eq:walk}. The counting
is over $\overline{\Q}$ and descent in
Theorem~\ref{thm:fields} proves \eqref{eq:walkcum} for
both fields.
\end{proof}

\section{The first coradical step in every length}\label{sec:dyad}

The first coradical step stabilises at length two. We use
the comparison of \S\ref{sec:exact}. Write
$F=\Q$ or $\overline{\Q}$. For $n\ge2$ let
$S(n)$ be the span of $1$ and the single values through
weight $2n$. Write $D(n)$ for the span of the selected
cuspidal columns through the same weight, using the real
coordinates of Proposition~\ref{prop:doublebasis}.

\begin{theorem}\label{thm:c1}
For every $n\ge2$ and every $r\ge2$ one has
\begin{align}
 C_0\M_{2n,r}(F)&=F,\notag\\
 C_1\M_{2n,r}(F)&=S(n)\oplus D(n),&
 \dim_F C_1\M_{2n,r}(F)&=n+2A_n^* .
 \label{eq:stable}
\end{align}
Thus passing from length two to arbitrary length adds no classes
in coradical degrees zero and one. In the associated bigrading by
weight and length, the series for degree one is $yA(z)+2y^2B(z)$.
\end{theorem}

The dyadic action on the relative completion factors through a
pro-$2$ group on two generators. To use this fact at a fixed
weight cutoff, we choose an origin on the comparison orbit at
which the modular coefficients are equivariant for the pure
group.

\subsection{The two arithmetic generators}
Use a sufficiently large finite relative quotient as in
\S\ref{sec:inject}. Let $\Theta$ denote the full algebraic
closure over $\Q_2$ of the arithmetic action at the tangent
on this quotient, adjoining the cyclotomic character and the
parabolic factors used in its abelianisation. We use the
absolute Galois group of $\Q$ for this closure. Put
$\mathfrak n=\Lie R_u\Theta$. Write $L$ for a Levi subgroup.

\begin{lemma}\label{lem:dyad}
The group $\Theta$ is connected. For every nontrivial
irreducible representation $V$ of $L$ over a splitting
field, with $c_\infty$ the image of complex conjugation
in the reductive quotient, one has
\begin{equation}\label{eq:twoelements}
 \dim\operatorname{Hom}_L(\mathfrak n^{\rm ab},V)
                         \le \dim V^{c_\infty=-1}.
\end{equation}
In particular the right side is one for every $H_f(s)$,
and for $\Q_2(s)$ with $s\ne0$ it is one for odd $s$ and
zero for even $s$.
\end{lemma}
\begin{proof}
The pure image is connected. Indeed on the planes it
contains the product of special linear groups by
\eqref{eq:bigimage}. The determinants are fixed powers
of the cyclotomic character, whose algebraic image is
$\mathbb G_m$. The action on the tangent fibre is also
determined by that character. The kernel acts trivially
on $R$ and on \eqref{eq:abrel}, hence is unipotent by
the length filtration. This proves connectedness.

On the level-two subgroup the relative representations
factor through the geometric pro-$2$ group of
$Y=\mathbb P^1-\{0,1,\infty\}$. Indeed its integral
elliptic monodromy is the identity modulo two. Choose
lattices on the diagonal blocks by tensor constructions
and rescale the extension blocks as in \S\ref{sec:inject}.
The image on the lattice modulo two is contained in a
unipotent group and the congruence kernel is pro-$2$.
The level subgroup is Zariski dense in the connected
relative group, so the action on its pro-$2$ image
determines the entire automorphism. Its induced action
on the pure factors gives the same representations by
\eqref{eq:abrel}.

The arithmetic action is unramified outside $2$ and infinity even
with the base point fixed. For the outer action this is Ihara's
theorem
\cite{Ihara,HMweighted}. At the tangent an element of
inertia at an odd prime fixes the generator $x$ about zero,
since its dyadic cyclotomic character is one. If it acts
by conjugation, the conjugator lies in $\langle x\rangle$
with closure understood. In fact in the completed group
algebra over $\mathbb F_2$ of the free pro-$2$ group on
$x,y$ one may use the two noncommuting variables $x-1,y-1$.
This is the formal power series algebra, by the inverse
substitutions $x\mapsto1+X$, $y\mapsto1+Y$ on finite
augmentation quotients. These quotients detect group
elements since the augmentation ideal in each finite
$2$-group algebra is nilpotent. A series commuting with
$X$ has only powers of $X$, by comparison of coefficients.
Retracting to the first generator proves the assertion.

Transport the generator about one to the base point by
a path between the two tangents. Inertia conjugates this
generator by the change of path. The conjugating element has zero
abelianisation, as is seen using the two Kummer covers
of $\lambda$ and $1-\lambda$. In the tangential evaluations
the leading units at the cusps are units away from
two, with $16$ at zero for our chosen parameter. Hence
the conjugator about zero differs from one of zero
abelianisation by a power of the generator about one.
Abelianising forces both powers to be zero. This proves
the based assertion.

The arithmetic action on the free pro-$2$ group is trivial on the
abelianisation modulo two. It is therefore pro-$2$,
since the kernel on the Frattini quotient of a finite
$2$-group is a $2$-group. One can also see this by acting
on the successive powers of the augmentation ideal.
Consequently the arithmetic action factors through the
maximal pro-$2$ quotient $\Pi$ unramified outside
$\{2,\infty\}$. The quadratic characters are generated by
$-1$ and $2$ by Kummer theory. Thus $\Pi$ is topologically
generated by complex conjugation and one more element.
Indeed their images can be chosen to span the Frattini
quotient, and a proper closed subgroup would be contained
in an open subgroup of index two.

Every equivariant map from $\mathfrak n^{\rm ab}$ to $V$
gives an algebraic crossed homomorphism by using the
unipotent abelianisation and the splitting by $L$.
Restriction to $\Pi$ gives an injection into
$H^1_{\rm cts}(\Pi,V)$. A coboundary on $\Pi$ would be
one on the closure by density and hence zero on the
radical. This calculation can be made over a finite
extension of $\Q_2$ and then extended to the splitting
field. A continuous cocycle on the two generators is
specified by one vector in $V^{c_\infty=-1}$ and one in
$V$. Coboundaries have dimension $\dim V$ since $V$ has
no fixed vectors. Subtraction gives \eqref{eq:twoelements}.
Complex conjugation has eigenvalues $1,-1$ on each
parabolic plane, proving the last assertion.
\end{proof}

\subsection{An equivariant origin}
For the next two arguments work over $\mathbb C$ using
the scalar extension of \S\ref{sec:inject}. Ranks of
functions defined over $\overline{\Q}$ on the torsor
do not change under this scalar extension. Let $\phi(P)$
denote the tangential homomorphism of \S\ref{sec:inject}
at comparison. We use it as a function of the frame on
the common PG presentation of \S\ref{sec:descent} and
Lemma~\ref{lem:ordinary}. Choose a finite quotient large enough
to retain all the required coordinates.

The action $\alpha$ of the reductive group on the target is given
on the tangent polynomial variables and the Eisenstein summands
by
\begin{equation}\label{eq:alphaLevi}
 X\longmapsto\chi^{-1}X,\quad Y\longmapsto Y,\qquad
 e_k\longmapsto\chi^{k-1}e_k .
\end{equation}
Here $\chi$ is the character on $\Q_2(1)$ and the action
on $R$ is conjugation by the action on the two variables.
Thus $Y\partial_X$ and $e_kX^{k-2}$ have character $\chi$.
The cusp factors act trivially on this target.

\begin{lemma}\label{lem:origin}
For computing dimensions and the coradical filtration
one can use the functions of $u\in R_u\Theta$ obtained
from the homomorphisms
\begin{equation}\label{eq:origin}
                         \phi_0\circ\theta_\partial(u),
 \qquad \phi_0\circ\theta_\partial(l)=\alpha(l)\circ\phi_0
                                      \quad(l\in L).
\end{equation}
In suitable $R$- and $L$-equivariant coordinates $\phi_0$
is the identity on $R$ and projection onto the Eisenstein
generators on the free radical.
\end{lemma}
\begin{proof}
Use the joint group $\mathcal A$ of \S\ref{sec:inject}.
It maps onto $\Theta$ since $\Theta$ is connected.
We first prove equivariance for every $g\in\mathcal A$. At the
chosen truncation we have
\begin{equation}\label{eq:full}
  \phi(gP)=\alpha(g)\circ\phi(P)\circ\theta_\partial(g^{-1}).
\end{equation}
In \eqref{eq:precompose} the pure fibres were fixed.
For general $g$, the same ordinary-loop argument with
\eqref{eq:ordmat} inserts the inverse action on the loop.
The additional change from the algebraic fibre to the flat
Betti frame multiplies the output of a weight-$k$ slot
by the symmetric power of the elliptic action at the
ordinary point. Division by the Tate factor
$\LL^{k-1}$ contributes $\chi(g)^{k-1}$. These two changes
give the natural action on
$\operatorname{Sym}^{k-2}H^1(\mathcal E_o)(k-1)$,
with conjugation on the reductive part. They commute with
tensor multiplication. This proves the ordinary assertion
by the same geometric closure used for \eqref{eq:precompose},
since the de Rham subquotient maps are held fixed.

Under change of base point the reductive part of the
arithmetic path cocycle is exactly the change between
the two pure fibre actions. Indeed for the parallel
transport $p$ on the elliptic fibres, its transform is
$g_o p g_\partial^{-1}$. Thus after the change of base
point the additional pure action is that at the tangent,
which gives \eqref{eq:alphaLevi} by Tate uniformisation.
The only residual conjugation is unipotent. Now
$\theta_\partial(g^{-1})$ takes $T$ to $T^{\chi(g)^{-1}}$
and $\alpha(g)$ scales the logarithm of its target by
$\chi(g)$, by \eqref{eq:tangent}. The indicated expression
already has the prescribed inertia. The uniqueness in
Lemma~\ref{lem:inertia} and the reconstruction of $S$
give \eqref{eq:full}. All identities extend to the joint
closure since the group, the path cocycle and the
coefficient functions at the chosen finite stages are
algebraic. This argument uses no assertion that a chosen
de Rham subquotient map in Lemma~\ref{lem:ordinary}
is a map of Galois modules.

Choose a Levi subgroup of $\mathcal A$ and its images
in the comparison group and $\Theta$. Use these Levi
subgroups in the argument of \eqref{eq:F0orbit}, now over
$\mathbb C$. A lift of the inverse unipotent translation
there gives a frame $P^0$ at which all the ordinary
normalised coefficients used for the tangential calculations
are fixed under the chosen Levi subgroup. This includes
the extra letters and loops. The descriptions in the
two PG presentations agree on the common orbit by
\eqref{eq:orbit}. Put $\phi_0=\phi(P^0)$.
Equation \eqref{eq:full} is compatible with multiplication
in the joint group, so also holds with $P^0$ as origin.
This proves the equivariance in \eqref{eq:origin}.
The radical maps onto $R_u\Theta$. Replacing its variable
by its inverse gives \eqref{eq:origin}. Inversion preserves
the powers of the augmentation ideal. The full comparison
orbit gives the same tests, since the ordinary normalised
columns run through the unipotent orbit by
\eqref{eq:F0orbit}. In particular the coradical filtration
is unchanged, as also follows by surjectivity on radicals.

Choose an $L$-stable Levi lift of $R$ in the relative group.
For instance take a Levi subgroup containing $L$ in the
semidirect product by $L$ and restrict to $R$. Its image
under $\phi_0$ is an $\alpha(L)$-stable lift of $R$ in
the target. It must be the standard lift. The conjugators
to that lift form a torsor under the invariant unipotent
subgroup, with an $L$-fixed point by reductivity, using
successive vector quotients. But there is no invariant
vector of $L$ in the target radical, since every letter
has strictly positive cyclotomic exponent. Finally the
map on abelianisations is the Eisenstein projection by
\eqref{eq:abrel}. One can lift the generators equivariantly
to give exactly this map on generators. Indeed the map on
commutator algebras is onto the target commutator algebra
by generation, and one can subtract equivariant lifts of
the higher terms. The group acting on the graded modules
is reductive, being an extension of $L$ by $R$. This
proves the last assertion.
\end{proof}

\subsection{Weights of a first derivative}
Write $E^s_w$ for the length-$s$, weight-$w$ part of
the target free Lie algebra. Consider a differential of
\eqref{eq:origin} at the identity. Its restriction to $R$
is inner. Choose its inner element equivariantly, with
zero $R$-invariant projection. After subtracting this
inner action it is given on \eqref{eq:abrel} by
$R$-equivariant maps to the target. The calculation of the
leading terms in \S\ref{sec:ordered} still applies in these
coordinates.
Indeed the length-one parabolic representatives vanish at
$T$, since $\log T$ has character $\chi$ and a single
parabolic factor has no invariant under the derived group.
The first substitutions on the associated graded are
independent of all higher lifts.

A summand $V_m$ of $E^s_w$ has Tate twist
\begin{equation}\label{eq:twist}
 t=w-s-\frac{w-2s-m}{2}=\frac{w+m}{2}.
\end{equation}
Indeed the lost pairs of polynomial indices are determinants
of character $\chi^{-1}$. Thus the possible coefficient
representations for the differential are as follows.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Part of the differential & Representation of $L$\\
\midrule
Inner element in $E^s_w$ & $\Q_2(q)$, $s\le q\le w-s$\\
Map $E_{m+2}\to E^s_w$ & $\Q_2((w-m-2)/2)$\\
Map $C_f\to E^s_w$, $d_f=m+2$ & $H_f((w+m)/2)$\\
\bottomrule
\end{tabular}
\end{center}
The last two rows require $s\ge2$ since the action on the
abelianisation is trivial. For the inner term at $s=1$
the vector is $T$-invariant, hence $q=w-1$. The possibility
$q=1$ in the second row, necessarily at $s=2$, makes no
contribution. Its length-one inner element is zero and the
coinvariant equation at $T$ then makes its equivariant
map zero by the proof of \eqref{eq:delta}. In the last row
one has
\begin{equation}\label{eq:charged}
        \frac{w+m}{2}=d_f+j,\qquad j\ge s-2,\qquad
                                  v(d_f,j)=w .
\end{equation}
Thus this plane already occurs at the same weight in length two.

\begin{proof}[Proof of Theorem~\ref{thm:c1}]
A function invariant under the radical is constant on the
orbit of \eqref{eq:origin}. Modulo constants a function
in $C_1$ is determined by its differential at the identity
on $\mathfrak n^{\rm ab}$. Indeed in exponential coordinates
its restriction to every one-parameter subgroup is affine
linear. In the three rows above one can take an
$L$-equivariant section of $\mathfrak n^{\rm ab}$ to compute
this differential. Evaluation on a fixed edge only takes
linear combinations of the resulting coordinates,
multiplying by fixed entries of the edge. Every target
word used in the evaluation has weight at most the
given bound, since weights add under concatenation.

Lemma~\ref{lem:dyad} now allows at most one coordinate per
odd Tate exponent from $3$ to $2n-1$ and two per eigenplane
and twist in \eqref{eq:charged}. This gives $1+(n-1)+2A_n^*$
including the constants. All are attained by
Proposition~\ref{prop:doublebasis} and \eqref{eq:hilbert2}.
Use Theorem~\ref{thm:fields} for the two fields.
\end{proof}

\subsection{Which modular values occur}\label{sec:Lall}

The power of $2\pi$ in the normalisation determines which modular
values can occur. We find their least weight and length and
separate the critical periods from the algebra generated by
\eqref{eq:mev}. Put
\begin{equation*}
  \mathcal P=\bigcup_{W,r}\M_{W,r}(\overline{\Q}),\qquad
  K_{\rm E}=\operatorname{Frac}(\mathcal P).
\end{equation*}
By shuffle, $\mathcal P$ is an algebra with fraction field
$K_{\rm E}$.
Fix a rational Fourier basis $\mathcal F_d$ of $S_d(\Q)$
for each $d$.

\begin{lemma}\label{lem:disjoint}
Let $K_{\rm pure}$ be the field over $\overline{\Q}$
generated by the comparison entries of pure PG systems
over a point, including Tate twists. Multiplication gives
an injection
\begin{equation*}
 K_{\rm E}\otimes_{\overline{\Q}}K_{\rm pure}
                           \longrightarrow\mathbb C .
\end{equation*}
In particular $2\pi$ is transcendental over $K_{\rm E}$.
\end{lemma}
\begin{proof}
Clear denominators and choose a common PG presentation for the
finitely many entries in the relation. Choose
$M=U_M\rtimes L_0$ as in Theorem~\ref{thm:fields}.
Use the point $u_0^{-1}P$ in \eqref{eq:F0orbit} as origin
of the complex torsor. A frame then has the form
$u l u_0^{-1}P$ with $u\in U_M$ and $l\in L_0$. Its
ordinary normalised columns are $u v^0$, since $L_0$
fixes $v^0$. Thus every multiple Eisenstein function
depends only on $u$. Pure coordinates depend only on
$l$, since the radical acts trivially on semisimple
objects. These assertions apply to regular functions
before clearing the remaining denominators of field
elements.

By \eqref{eq:injecttorsor} a linearly independent list
of numbers over $\overline{\Q}$ from either ring gives
independent functions, still independent after scalar
extension to $\mathbb C$. Products of two such lists are
independent in
$\mathbb C[U_M]\otimes_{\mathbb C}\mathbb C[L_0]$.
Apply \eqref{eq:injecttorsor} again and pass to fraction
fields. The Tate coordinate varies through $\mathbb G_m$,
which gives the last assertion.
\end{proof}

For $f\in\mathcal F_d$ and $j\ge0$ put
\begin{equation}\label{eq:normL}
  \xi_f(j)
      =\frac{\Lambda(f;d+j)}{(2\pi)^{j+1}}
      =\frac{(d+j-1)!\,L(f,d+j)}{(2\pi)^{d+2j+1}},
       \qquad v(d,j)=d+2j+2 .
\end{equation}
Write $\mathcal L_{\rm mod}(F)$ for their full $F$-linear span.
For the next result keep the arithmetic inputs of
\S\ref{sec:exact}.

\begin{theorem}\label{thm:whichL}
The following assertions hold at level one.
\begin{enumerate}
\item For $F=\Q,\overline{\Q}$ and $W,r\ge0$,
\begin{equation}\label{eq:Lintersection}
 \mathcal L_{\rm mod}(F)\cap\M_{W,r}(F)=
 \begin{cases}
  \displaystyle\bigoplus_{\substack{v(d,j)\le W\\f\in\mathcal F_d}}
                     F\xi_f(j),&r\ge2,\\
  0,&r<2 .
 \end{cases}
\end{equation}
The dimension for $r\ge2$ is $A_{\lfloor W/2\rfloor}^*$.
At exact weight $w$ one has
\begin{equation*}
 \mathcal L_{\rm mod}(F)\cap M_{w,2}(F)=
    \bigoplus_{\substack{v(d,j)=w\\f\in\mathcal F_d}}
                 F\xi_f(j).
\end{equation*}
The family \eqref{eq:normL} is algebraically independent
together with the all-one values indexed by Lyndon words,
even over $K_{\rm pure}$.
\item The numbers
\begin{equation}\label{eq:critbases}
       \Lambda(f;1),\quad\Lambda(f;2),
                        \qquad f\in\mathcal F_d,\quad d\ge12 ,
\end{equation}
are algebraically independent over $K_{\rm E}(\pi)$.
At each $d$ they span all critical completed values of
$S_d(\Q)$ over $\Q$. Thus the critical dimension is $2s_d$
over either field. One may equally take all normalised
eigenforms including all embeddings for the independence
assertion.
\item Let $f$ be a nonzero cusp form with algebraic Fourier
coefficients. A nonzero critical value remains transcendental
over $K_{\rm E}$ after division by any integral power of
$2\pi$. For $j\ge0$ and $b\in\Z$ one has
\begin{equation*}
 \frac{\Lambda(f;d+j)}{(2\pi)^b}\in\mathcal P
            \quad\Longleftrightarrow\quad b=j+1 .
\end{equation*}
The same equivalence holds for $\Lambda(f;-j)$. For
$L(f,d+j)$ and $L'(f,-j)$ the corresponding exponents
are $d+2j+1$ and $1$.
\end{enumerate}
\end{theorem}
\begin{proof}
At weight $w$ the change from the values in
\eqref{eq:normL} to the selected $y_\alpha/i$ is an
invertible rational matrix modulo the normalised singles,
by Theorems~\ref{thm:rz} and~\ref{thm:modorbit}. The
latter singles all have modular weight at most $w-2$.
Hence \eqref{eq:normL} lies in $C_1$ and gives precisely
the indicated part of the basis in \eqref{eq:stable}.
Independence simultaneously with the other coordinates
and the singles proves \eqref{eq:Lintersection}, by using
a common larger cutoff for a proposed equality. For
$r<2$ there are only constants and singles.

For the exact weight assertion, the elements of
$i\mathcal L_{\rm mod}(F)$ have odd parity in the $P$ convention.
The rational relation space splits by that parity,
and so does its scalar extension by Theorem~\ref{thm:fields}.
Thus for a combination of these elements in the span of
the $P$ at weight $w$ and length two one may keep only
odd entries. Over $\Q$ one may first extend to $\Q(i)$.
Now use \eqref{eq:oddspace} and independence across
weights. For the reverse inclusion use the converse in
Theorem~\ref{thm:rz}. Algebraic independence follows
from Corollary~\ref{cor:stronglower} and the injectivity
over the field of selected coordinates in
Theorem~\ref{thm:lower}. The change of coordinates is
invertible over the field of the all-one letters, which
include the singles. Lemma~\ref{lem:disjoint} gives the
extension to $K_{\rm pure}$.

To prove the assertion on critical values take first
a normalised eigenform $f$, and put $m=d-2$. Its holomorphic
period cocycle $p_f$ has zero tangent. Its value at $S$ is
\begin{equation}\label{eq:critcocycle}
 p_f(S)=\sum_{h=1}^{d-1}
     (-1)^{h-1}\binom{m}{h-1}i^h\Lambda(f;h)
                     X^{d-1-h}Y^{h-1}.
\end{equation}
All coefficients in \eqref{eq:critcocycle} are pure comparison entries up to
algebraic coefficients and a power of $\LL$. To see this for the
two end coefficients we must fix the coboundary. In parabolic cohomology the class
of $\LL^{d-1}p_f$ is the image of the algebraic de Rham
class of $f$ by the normalisation in
Lemma~\ref{lem:diagcolumn}. The pure parabolic summand
has a PG presentation by the same fibre projectors and
Hecke projection as in \eqref{eq:diagpair}. The condition
$p_f(T)=0$ leaves just the freedom to add a multiple of
$\partial Y^m$. Use the two dual differentials
$\dd V_d$ and \eqref{eq:dualaux} for $f$ with $n=0$.
The coefficient of the word $(d,f)$ in $L_T$ vanishes,
since the polynomial part of the second differential
at the cusp is zero. Thus the length-two cusp
equation of Proposition~\ref{prop:dualpair} gives
$\mathcal B(C_d,p_f)=0$ after invariant contraction.
By \eqref{eq:dualboundary} one can replace $C_d$
by $z_d$, since $p_f(T)=0$. The same formula shows
that the coefficient of $\partial Y^m$ in this
equation is nonzero since $z_d(T)$ has nonzero
highest coefficient. This gives a
rational section of parabolic cohomology, compatible
with the involution $J$ since both defining conditions
are preserved.

For one eigenplane the coefficients at $h=1,2$ therefore
give functionals on its two different involution lines.
Both are nonzero by the functional equation and the
absolutely convergent Euler products at $d-1,d-2$.
Thus they are coordinates on the plane after extending
scalars and multiplying by the stated common Tate factor.
All other coefficients of each parity are algebraic
multiples of its coordinate, over the Hecke field for
the completed values since the powers of $i$ of that
parity have rational ratios. The multipliers commute
with conjugation of Hecke data, by the rational section.
Returning to rational Fourier bases consequently gives
rational matrices for the two sets of linear combinations.
More explicitly, multiply each eigencomponent by the
corresponding ratio and recombine. This operator is
fixed by all automorphisms of a normal splitting field.

On the pure group \eqref{eq:bigimage} every nonzero
column runs through the punctured plane under its own
special linear group. The group acts independently on
all embeddings and fixes the Tate coordinate. Therefore
the pairs of coordinates have Zariski dense joint image
for every fixed nonzero Tate coordinate. The Tate
character is surjective, so \eqref{eq:injecttorsor}
gives algebraic independence of \eqref{eq:critbases}
over $\overline{\Q}(\pi)$, also after the invertible
change to any rational Fourier bases. Apply
Lemma~\ref{lem:disjoint} to obtain independence over
$K_{\rm E}(\pi)$.

Finally a nonzero critical value for an algebraic form
is a nonzero algebraic linear combination of these pure
coordinates. In the noncritical range \eqref{eq:normL}
is nonzero for any nonzero algebraic form by part (1).
Every other normalisation differs by a nontrivial power
of $2\pi$, which is transcendental over $K_{\rm E}$.
The functional equation and Corollary~\ref{cor:modular}
give the remaining assertions.
\end{proof}

\subsection{The two Tate normalisations}\label{sec:Tategrades}

Restoring the de Rham weight of the polynomial cocycle separates
a list of values into blocks whose ranks add. For a list $\mathcal I$ and any
integer $a(I)$ assigned to each word put
$\mathcal I[b]=\{I\in\mathcal I:a(I)=b\}$.
\begin{corollary}\label{cor:gradetate}
For $F=\Q,\overline{\Q}$,
\begin{equation*}
 \dim_F\langle (2\pi)^{a(I)}\Lambda(I):I\in\mathcal I\rangle_F
     =\sum_b \rho_F(\mathcal I[b]).
\end{equation*}
The analogous formula holds with $\LL^{a(I)}P(I)$,
and degree by degree in the coradical filtration. In
particular for the canonical polynomial coefficients take
$a(I)=w-\ell(I)$, and for the scalar de Rham integrals of
Saad take $a(I)=|\ssv|$. For the former convention let
\begin{equation*}
   \mathcal I(n,r)=\bigcup_{0\le s\le r}
                               \mathcal I_{n+s,s}.
\end{equation*}
The Hilbert polynomial in length for the homogeneous
weight $n>0$ is
\begin{equation*}
     \sum_{1\le r\le\lfloor n/3\rfloor}
        \big(\rho_F(\mathcal I(n,r))-
                 \rho_F(\mathcal I(n,r-1))\big)y^r.
\end{equation*}
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:disjoint} a relation between the
displayed values splits according to the power of $2\pi$.
In each block remove the common factor and apply
Theorem~\ref{thm:fields}, including the parity argument
for $P$. For the filtered version the Lie derivatives
act on the first factor of the decomposition in the
proof of Lemma~\ref{lem:disjoint}. The powers on the
second factor remain independent in each test. Finally a
letter has weight $k-1\ge3$ in the canonical convention.
Successive differences in the length bound give the
polynomial.
\end{proof}

\section{Two operators for the exact Hilbert polynomial}\label{sec:twoops}

Complex conjugation and a single dyadic Frobenius determine
the rank in \S\ref{sec:exact} on a finite space of modular
coefficients. The calculation
requires neither the defining equations of a Mumford--Tate group
nor a completeness conjecture for a list of quadratic or higher
Lie relations.

\subsection{The finite space}
Fix a weight bound $W$ and a length bound $R_0$, reserving $R$
for $\operatorname{PSL}_2$.
Use the tensor algebra in the $E_k=e_k V_{k-2}$, killing
all words with weight greater than $W$ or length greater
than $R_0$. Denote the resulting group of group-like series
by $U_E^{\rm tr}$. Equivalently it is the exponential of the
correspondingly truncated free Lie algebra. All shuffle
conditions are imposed only where the resulting bidegree is
retained.

Let $\mathcal X$ be the affine variety over $\Q$ parametrising
the homomorphisms
\begin{equation}\label{eq:trial}
       \varphi\colon\Gamma\longrightarrow R\ltimes U_E^{\rm tr},
         \qquad g\longmapsto(g,C_g),
\end{equation}
with $C_T$ prescribed by \eqref{eq:tangent}. Concretely use
one unknown scalar $x_I$ for each nonempty word
in $\mathcal B_{W,R_0}$ and put $x_\varnothing=1$.
Insert $\lambda(I)x_I$ in the corresponding monomial of
$C_S$. Require shuffle and the two torsion equations for
$S,U=TS$ in \eqref{eq:cocycle}, using $C_U=C_T|S\,C_S$.
These are all the equations for \eqref{eq:trial}, by the
presentation of $\Gamma$. The variety is nonempty by
the analytic cocycle. Take the reduced structure.

Set
\begin{equation}\label{eq:functionspace}
  \mathcal V=\langle x_I:I\in\mathcal B_{W,R_0}\rangle_{\Q}
                 \subset \Q[\mathcal X],\qquad D=\dim\mathcal V .
\end{equation}
These are linear combinations of the displayed coordinate
functions, including $1$. One can obtain a basis by reduction
modulo the radical ideal. A point of $\mathcal X$ gives a
vector in $\mathcal V^\vee$ by evaluation, and that vector
determines the point. We write $x_I(v)$ for the pairing
with a vector in the dual. In particular at the analytic
point $x_I=P(I)$.

\begin{lemma}\label{lem:finiteaction}
For an arithmetic element $\sigma$ the operation
\begin{equation}\label{eq:twoaction}
      \varphi\longmapsto
      \alpha(\sigma)\circ\varphi\circ\theta_\partial(\sigma^{-1})
\end{equation}
is an algebraic automorphism of $\mathcal X_{\Q_2}$. On
evaluation vectors it is given by a linear operator $A_\sigma$
on $\mathcal V^\vee_{\Q_2}$. The resulting representation
factors algebraically through a finite $\Theta$ as in
Lemma~\ref{lem:dyad}.
\end{lemma}

\begin{proof}
Each homomorphism in \eqref{eq:trial} extends to the relative
completion. On $R$ the two pure actions cancel, and
\eqref{eq:alphaLevi} compensates precisely for the
cyclotomic power on $T$. Thus \eqref{eq:twoaction} preserves
the defining conditions. A single finite relative quotient
suffices for all these homomorphisms. Indeed the target
has bounded nilpotence class and its irreducible $R$-degrees
are at most $W$. An equivariant map after aligning the Levi
subgroups kills all generator degrees above this bound.
Thus the stable truncation in \S\ref{sec:inject} suffices.

For any topological word in $S,T$ each of its coefficients
is a sum of products of coefficients of the two matrices,
by the cocycle law.
The factors from $T$ are rational. Shuffle expresses the products
of coefficients of $S$ as linear combinations in
\eqref{eq:functionspace} without increasing weight or length.
Path reversal gives the same conclusion for inverses. Thus the
action on evaluation vectors is linear.

To prove algebraicity, choose $D$ algebraic
points of $\mathcal X$ with independent evaluation vectors.
They exist since the variety is reduced and algebraic
points are dense. One can find them by testing successive
tuples of algebraic points. On each of these points,
evaluation of \eqref{eq:trial} on the finite relative group
is a morphism. This gives the entries of the candidate
operator by linear interpolation. For every additional
algebraic point the interpolating formula agrees on
topological words and hence, by Zariski density, on the
whole relative group. It therefore acts as claimed on the
variety. The construction is unique and descends to $\Q_2$.
Composition gives the representation law and passage to
$\Theta$ follows by density. Equivalently one can extend
the homomorphisms first on profinite loops using the
lattices of Lemma~\ref{lem:dyad}.
\end{proof}

Take $c_\infty$ at the real tangential marking and let
$\sigma_5$ be any arithmetic Frobenius at $5$. In the
monomial coordinates the first matrix is
\begin{equation}\label{eq:signmatrix}
           x_I(A_{c_\infty}v)=(-1)^{|\ssv|}x_I(v).
\end{equation}
Indeed the involution sends $T$ to its inverse and fixes
$S$ projectively. The exponent in \eqref{eq:alphaLevi}
on the monomial of index $s$ in weight $k$ is
$k-1-(k-1-s)=s$.

We can compute the Frobenius matrix directly on the Legendre
line. At the chosen tangents the lift of
$S$ is the path interchanging $0,1$ by the deck map
$\lambda\mapsto1-\lambda$. Composing the transformed path with
the inverse of the original path gives a loop on the level-two
cover. Set
\begin{equation}\label{eq:frobpath}
     f_5=\theta_\partial(\sigma_5^{-1})(S)\,S^{-1}
              \ \in\ \widehat{\Gamma(2)}^{(2)} .
\end{equation}
The notation on the right denotes the geometric pro-$2$
group with the central sign removed. Thus one computes
$A_{\sigma_5}$ by evaluating $f_5 S$ using
$T^2,ST^2S^{-1}$ for the two loop generators of the cover,
and then applying \eqref{eq:alphaLevi} with $\chi=5$.
All choices of Frobenius will give the same ranks.

\subsection{The Frobenius-fixed vector}

\begin{lemma}\label{lem:fixedvector}
In $\mathcal V^\vee_{\Q_2}$ the system
\begin{equation}\label{eq:fixedvector}
       A_{\sigma_5}v_5=v_5,\qquad x_\varnothing(v_5)=1
\end{equation}
has a unique solution. It is an evaluation vector of
$\mathcal X$. After extension to $\mathbb C$ it belongs
to the arithmetic orbit of the analytic point.
\end{lemma}

\begin{proof}
Embed the dyadic coefficient field in $\mathbb C$ for
the proof. We show that iteration of $A_{\sigma_5}^{-1}$
on any evaluation vector converges, in the ordinary
complex topology, to the same vector. The proof uses the complex
absolute values of the eigenvalues and requires no compatibility
between the dyadic and complex topologies.

Order the coordinates by length. On a fixed length $s$,
two lifts of the same shorter data differ by a Lie-valued
cocycle with zero value at $T$. On a weight-$w$ component
this homogeneous vector space is
\begin{equation*}
              \W(E^s_w)=\ker(1+S)\cap\ker(1+U+U^2)
                     \ \subset E^s_w
\end{equation*}
by evaluation at $S$. Its subspace of coboundaries consists
of $\partial B$ with $T$-fixed $B$, modulo invariant
vectors. The quotient is parabolic cohomology. Indeed
vanishing on the cusp in cohomology is exactly the
condition that a representative may be made zero on $T$.
In a summand of polynomial degree $m>0$ these two pieces
have, by \eqref{eq:twist}, the respective types
\begin{equation}\label{eq:fixedtypes}
            \Q_2((w+m)/2),\qquad H_{m+2}((w+m)/2).
\end{equation}
For $m=0$ both are zero. These formulae include length
one. They use the fixed inertia, which excludes the
Eisenstein cohomology class. On the first piece arithmetic
Frobenius has eigenvalue $5^{(w+m)/2}$. On the second
the absolute values are
\begin{equation*}
       5^{(w+m)/2-(m+1)/2}=5^{(w-1)/2}
\end{equation*}
by purity of parabolic cohomology \cite{Deligne}. All these
absolute values exceed one for every embedding.

We argue by induction on length. At each stage we solve
the inhomogeneous linear equations for the length-$s$
coordinates using a fixed rational right inverse on the
image. The inhomogeneous terms are polynomials in shorter
coordinates. The remaining free vector $z_s$ belongs to
the homogeneous space just described. The action on $z_s$
has constant linear part given by the action on cocycles,
since terms using a coefficient of length $s$ cannot use
any other positive length at this stage. For a profinite
word this follows by the interpolation argument of
Lemma~\ref{lem:finiteaction}, or by continuity on the
finite relative quotient. Thus the inverse iteration is
\begin{equation*}
          z_s^{(n+1)}=M_s z_s^{(n)}
                       +P_s(z_1^{(n)},\ldots,z_{s-1}^{(n)})
\end{equation*}
with all eigenvalues of $M_s$ strictly inside the unit
circle. One may use polynomial coordinates on the
projection of $\mathcal X$ to each truncated stage. The
linear solutions just described are also valid on that
projection, even if not every solution lifts further.
Inductively the last term converges to a common limit $b$.
The vector then converges to $(1-M_s)^{-1}b$, as follows
by summing the geometric series for $M_s$. This proves
the assertion in every length. The limit is an evaluation
vector since $\mathcal X$ is closed in its affine coordinate
space. It is fixed by $A_{\sigma_5}$.

The evaluation vectors span the full dual. Hence the
limit of the inverse powers on an arbitrary vector $v$
is $x_\varnothing(v)$ times this same fixed vector.
This proves uniqueness in the full linear system
\eqref{eq:fixedvector} and gives the solution over $\Q_2$.

It remains to check membership in the orbit. By
Lemma~\ref{lem:origin} the orbit of the analytic point
under $\Theta_{\mathbb C}$ is the orbit of $\phi_0$ under
its unipotent radical. Such an orbit is closed in an
affine variety. It contains the inverse iterates and
therefore contains the limit. This proves the lemma.
\end{proof}

\subsection{Equality of the analytic and arithmetic ranks}
Starting from \eqref{eq:fixedvector}, define subspaces of
$\mathcal V^\vee_{\Q_2}$ by
\begin{equation}\label{eq:iteration}
 B_0=\Q_2 v_5,\qquad
 B_{j+1}=B_j+A_{c_\infty}B_j+A_{\sigma_5}B_j .
\end{equation}
For any sublist $\mathcal I$ of $\mathcal B_{W,R_0}$ write
\begin{equation}\label{eq:twoD}
        d(\mathcal I)=
        \rk_{\Q_2}\big(x_I(v)\big)_{v\in\mathcal E,\ I\in\mathcal I},
       \qquad \mathcal E\ \text{any basis of }B_{D-1}.
\end{equation}
The two operators on modular cochains and the linear system
\eqref{eq:fixedvector} determine the initial vector and every row
of the matrix without evaluating any multiple Eisenstein value.

\begin{theorem}\label{thm:twoops}
For $F=\Q$ and $F=\overline{\Q}$, for every $W,R_0\ge0$
and every such list, one has
\begin{equation}\label{eq:twoeq}
 \dim_F\langle\Lambda(I):I\in\mathcal I\rangle_F
         =u(\mathcal I)=d(\mathcal I)=\rho_F(\mathcal I).
\end{equation}
The common answer is independent of the larger rectangle.
In particular, for every weight $k>0$, set
$W=k$, $R_0=\lfloor k/4\rfloor$ and compute just one
space $B_{D-1}$. Then
\begin{align}
 \dim_F M_{k,r}(F)&=d(\mathcal I_{k,r}),&
 \dim_F \M_{k,r}(F)&=d(\mathcal B_{k,r}),\notag\\
 \mathcal H_{k,F}(y)
   &=\sum_{r=1}^{R_0}
          \big(d(\mathcal B_{k,r})-
                 d(\mathcal B^-_{k,r})\big)y^r .
 \label{eq:twohil}
\end{align}
In the first line one takes the effective cut $r\le R_0$
for the rectangle, with a zero exact span for $r>R_0$.
At $k=0$ the polynomial is $1$ and at odd $k$ it is zero.
\end{theorem}

\begin{proof}
On the two quadratic characters $-1,2$ of
Lemma~\ref{lem:dyad}, complex conjugation has signs $-,+$
and arithmetic Frobenius at $5$ has signs $+,-$.
Consequently the two chosen elements generate $\Pi$
topologically. Their images generate a Zariski dense subgroup of
$\Theta$. Moreover
\eqref{eq:iteration} stabilises by $D-1$, since each
strict step increases dimension and the initial dimension
is one. The stationary space is invariant under the two
inverses as well, by finite dimensionality. It is
$\Theta$-stable by Zariski density. It follows that
\begin{equation}\label{eq:spanorbit}
       B_{D-1}\otimes_{\Q_2}\mathbb C
          =\langle \Theta(\mathbb C)v_5\rangle_{\mathbb C}
          =\langle \Theta(\mathbb C)\phi(P)\rangle_{\mathbb C},
\end{equation}
where the last equality is Lemma~\ref{lem:fixedvector}.

To compare this rank with the bounds in
\S\S\ref{sec:analyticrank}--\ref{sec:arithlower}, take a common
ambient system for the cocycles and the reduction
\eqref{eq:fourreduction}. By \eqref{eq:orbit} the analytic
identities, including the polynomial expressions for the residual
periods, hold on the entire orbit. By \eqref{eq:full} and
surjectivity on the comparison and relative groups, the tuple of
coefficients indexed by $\mathcal I$ runs through the projection
of the orbit in \eqref{eq:spanorbit}.

By \eqref{eq:matchedorbit}, the span of this projection is the
image of $D_{\mathbb C}$ under the forms $\sum_\alpha R_{\alpha
I}\ell_\alpha$, where $D$ is the subobject of
\eqref{eq:matchedmatrix}. The matrix of these forms is rational,
so the image has dimension $u(\mathcal I)$. Hence $d(\mathcal
I)=u(\mathcal I)$. It is this identification with a rational rank
that gives an upper bound over $\overline{\Q}$.

Theorem~\ref{thm:analyticupper} gives the upper bound
and Theorem~\ref{thm:arithlower} gives the reverse
inequality for this integer. The equality with
$\rho_F(\mathcal I)$ is Theorem~\ref{thm:exactrank}.
Restricting the columns
of the one matrix to each of the lists in
\eqref{eq:exactdim} proves \eqref{eq:twohil}.
\end{proof}

\subsection{Completing a system of analytic relations}\label{sec:closure}

Dually, we can decide when a given system of relations among the
modular coefficients gives a sharp upper bound. In $\mathcal V_{\Q_2}$ put
\begin{equation*}
 K=\{f:1\notin
   \langle A_{i_s}^*\cdots A_{i_1}^*f:
               i_1,\ldots,i_s\in\{c_\infty,\sigma_5\},\ 0\le s<D\rangle\}.
\end{equation*}
Here $1=x_\varnothing$ and $A_i^*$ acts on linear functions.
The condition includes $f=0$.

\begin{corollary}\label{cor:closure}
The set $K$ is a linear space. It is the largest common
invariant subspace which does not contain $1$. It is
obtained by extension to $\Q_2$ of the rational relations
among the $P(I)$ in $\mathcal V$. In particular the sharp
upper bound on any coordinate list is
\begin{equation*}
 \dim_{\Q_2}\langle x_I:I\in\mathcal I\rangle
 -\dim_{\Q_2}\big(K\cap\langle x_I:I\in\mathcal I\rangle\big).
\end{equation*}
This is also a lower bound on the numerical dimension
over $\overline{\Q}$.
\end{corollary}
\begin{proof}
Every common invariant subspace $U$ is stable under the
inverse operators. By the proof of Lemma~\ref{lem:fixedvector}
the limit of the inverse Frobenius powers on its complex
extension sends $f$ to $f(v_5)1$. If $U$ omits $1$, it
therefore annihilates $v_5$, hence $B$ by invariance.
The converse holds since $x_\varnothing(v_5)=1$. Apply this
to the subspace generated by $f$, which stabilises within
the indicated number of steps. We obtain $K=B^\perp$.
Rational relations among the $P(I)$ annihilate $B$ by
\eqref{eq:orbit} and \eqref{eq:spanorbit}. They span this
annihilator by the descent proof of Theorem~\ref{thm:fields}
and \eqref{eq:twoeq}. The same equations prove the lower
bound.
\end{proof}

For example, form the rational rows from shuffle,
functional equations and cocycle relations, both Rogers--Zudilin exchanges and
dual Brunault--Zudilin. Rewrite products by shuffle. Eliminate
auxiliary periods on the right or first enlarge the list to
include their expressions. Only equations entirely in the
coordinates, with the constant kept, are rows on
$\mathcal V$. Their common invariant span on the dual side
is contained in $K$. One may insert these rows before
computing the remaining ones by the corollary. An upper
bound from a given system is attained on the chosen list
precisely when it misses no vector of $K$ supported there,
modulo the relations already imposed in $\mathcal V$.

The Hecke calculation in \S\ref{sec:heckeupper} gives
an instance in every weight where the analytic equations
suffice. On a rectangle through length two the upper
rank is \eqref{eq:upperdouble} and agrees with the orbit
rank by Theorem~\ref{thm:dimexact}. In particular
\eqref{eq:hecseries} counts each of the two cusp
coordinates just once. If the correction in
\eqref{eq:restore} were omitted, the cumulative
coefficient at length two would be larger by $a_{2n}$
at weight $2n$. For general rectangles the argument in
\S\ref{sec:analyticrank} restricts to the common Hodge
subobject before making the comparison of ranks.

\subsection{Filtration and products on the same matrices}
We can compute all coradical quotients from the same two
matrices. Put $B=B_{D-1}$, let $\mathcal A_B$ be the linear span
in $\operatorname{End}(B)$ of the words in the two
operators, including the empty word, and put
\begin{equation}\label{eq:jac}
 J_B=\{a\in\mathcal A_B:\tr(ab)=0\text{ for all }
                 b\in\mathcal A_B\}.
\end{equation}
The span defining $\mathcal A_B$ stabilises in at most
$(\dim B)^2$ steps. For $j\ge-1$ define
$d^{>j}(\mathcal I)$ by \eqref{eq:twoD} with $B$
replaced by $J_B^{j+1}B$, using $J_B^0B=B$.

\begin{corollary}\label{cor:twoC}
For any list $\mathcal I$ the exact dimension in coradical
degree $j$ is $d^{>j-1}(\mathcal I)-d^{>j}(\mathcal I)$.
For the quotient by another list contained in the span
one subtracts its corresponding dimension. In particular
the coefficient of $y^rt^j$ in the Hilbert polynomial
with both length and coradical degree marked at $k$ is
\begin{align*}
 &d^{>j-1}(\mathcal B_{k,r})-d^{>j}(\mathcal B_{k,r})\\
 &\hspace{18mm}
 -d^{>j-1}(\mathcal B^-_{k,r})+d^{>j}(\mathcal B^-_{k,r}).
\end{align*}
For indecomposables adjoin the shuffle columns to the
subtracted list as in Theorem~\ref{thm:exactrank}.
\end{corollary}
\begin{proof}
After scalar extension $\mathcal A_B$ is the linear span
of $\Theta$ on $B$ by density. The ideal generated by
$u-1$ for $u\in R_u\Theta$ is nilpotent, since these
operators strictly lower a composition filtration.
The quotient is semisimple since it is a quotient of
the algebra spanned by a Levi subgroup in a completely
reducible representation. Hence the ideal is the
Jacobson radical. In a composition series the trace
form is the sum of the trace forms on the simple
constituents with their positive multiplicities. Every
simple factor of the algebra modulo its radical occurs
since the original action is faithful. Thus its trace
kernel is precisely \eqref{eq:jac}. On the dual module
the consecutive unipotent invariants are the annihilators
of $J_B^{j+1}B$. Indeed the ideal powers are spanned by
products of $j+1$ differences followed by elements of
the group algebra, by normality. Restricting to the
columns under consideration proves the formula by
\eqref{eq:spanorbit}. Use the filtered part of
Theorem~\ref{thm:fields} for descent. At a shuffle product
all terms have the same index sum and hence the same
power of $i$.
\end{proof}

\subsection{Shorter matrices for the coradical filtration}\label{sec:short}

For a list $\mathcal I$ of length at most $r$ put
\begin{equation*}
         M=\max_{I\in\mathcal I}(|\kk|-2\ell(I)),
\end{equation*}
where $\ell(I)$ is its length. Take $\mathcal G_{M,t}$ as in
\S\ref{sec:inject}, and write $\mathfrak n_t$ for the Lie
algebra of the unipotent radical of the arithmetic image
closure acting on this group. We describe a smaller
calculation of $d^{>j-1}$ when $j$ is close to $r$.

At each truncation we first construct the two universal group
elements over the rationals. Form the free radical
on the retained terms of \eqref{eq:abrel}, with the two
cutoffs imposed. At length one take a rational cocycle $z$
representing the identity on cohomology in these terms.
Use the degree-one terms of the cocycle relations
\eqref{eq:cocycle}, allowing the value at $T$
to vary, and reduce modulo coboundaries. For $g=S,U$ separately solve
$z(g)=b_g|g-b_g$ by averaging over its cyclic group.
Use the lifts
\begin{equation}\label{eq:universalSU}
     g\longmapsto
       \big(g,\exp(b_g|g)\exp(-b_g)\big),\qquad g=S,U .
\end{equation}
Each has the required order by conjugation. These choices
present the relative quotient. Indeed they give a map from
the relative completion inducing the prescribed isomorphism
on the retained abelianisation. It factors through the two
cutoffs by equivariance after aligning Levi subgroups. By
freeness \cite[\S10]{HM}, the associated graded on the
retained words is an isomorphism and so is the map.

In the resulting finite group the two elements $T^2$ and
$ST^2S^{-1}$ are unipotent. Their logarithms generate the Lie
algebra. In fact the level subgroup they generate is Zariski
dense by connectedness, and the one-parameter subgroups of
the two logarithms generate a dense subgroup as well.
A finite product of these subgroups is dominant. To see
this, keep adjoining factors until neither increases the
dimension of the irreducible closure of the product. It
is then stable under both groups and is the whole group.
On differentiating the dominant map, translated back to
the identity, one obtains conjugates of the two logarithms
spanning the Lie algebra. All lie in the Lie algebra
generated by them since their adjoint exponentials are
finite sums. Consequently arithmetic matrices in a bracket
basis are obtained by evaluating the two transformed loops
and using the same brackets. For inverse Frobenius these
loops use $T\mapsto T^{1/5}$ and $S\mapsto f_5 S$.
The same calculation gives the map on Lie algebras of any
trial homomorphism once its $S$-coefficients are known.

The algebra spanned by the two matrices is generally larger than
the Lie algebra needed for substitutions. We recover $\mathfrak
n_t$ by linear algebra as follows. On
$V=\Lie\mathcal G_{M,t}$ use the filtration by radical
length, with $\Lie R$ in degree zero. Denote the two
arithmetic matrices on $V$ by $G_c,G_5$. In the entries of
two square matrices $(X,Y)$ of this size take the vector
$m(X,Y)$ of monomials of total degree at most $2t$.
Starting at $m(1,1)$ close the span under the two linear
operators
\begin{equation*}
            m(X,Y)\longmapsto m(GX,YG^{-1}),
                    \qquad G=G_c,G_5.
\end{equation*}
Write $D_t$ for the stationary span. It takes at most
$\binom{2(\dim V)^2+2t}{2t}-1$ additions, as in
\eqref{eq:iteration}.

\begin{lemma}\label{lem:shortLie}
The space $\mathfrak n_t$ is exactly the space of
endomorphisms $A$ raising the filtration index by at least
one and satisfying
\begin{equation*}
      \left.\frac{\dd}{\dd z}m(1+zA,1-zA)\right|_{z=0}
                                                   \in D_t .
\end{equation*}
\end{lemma}
\begin{proof}
Let $H$ be the arithmetic image closure on $V$. The
action on this Lie algebra is faithful for automorphisms
of the connected group. The action on the graded is
reductive by \eqref{eq:abrel} and generation by brackets,
and its kernel is unipotent, hence equals $R_uH$. By
density, $D_t$ is spanned after scalar extension by
$m(g,g^{-1})$ for $g\in H$. This proves necessity.

For sufficiency split the filtration by a Levi subgroup
of $H$, and let $d(Y)$ mean the block diagonal of $Y$.
Then $d(g^{-1})$ is the Levi factor of $g^{-1}$ and
$g\,d(g^{-1})\in R_uH$. Every linear form $\lambda$
annihilating $\mathfrak n_t$ gives a polynomial
\begin{equation*}
   \lambda\left(\sum_{i=1}^{t}
       \frac{(-1)^{i+1}}{i}(X d(Y)-1)^i\right)
\end{equation*}
of degree at most $2t$. On $(g,g^{-1})$ it vanishes by
the logarithm formula, since there are at most $t+1$
graded pieces. Its differential at $(1,1)$ on $(A,-A)$
is $\lambda(A)$ because $d(A)=0$. The span condition
therefore gives $\lambda(A)=0$ for every such form.
This proves sufficiency. The splitting is only used in
the proof.
\end{proof}

For a derivative $A$ of the arithmetic action write $\diff_A$
for its action by substitution on the relative group. Use
the convention $\theta_\partial(u)$ of \eqref{eq:origin}.
In tensor coordinates this is a derivation. On a radical
letter it uses the indicated Lie action on that generator.
On a chosen lift of $R$ it is obtained from the restriction
to $\Lie R$ by solving for the infinitesimal inner action,
as in the proof of Theorem~\ref{thm:inj}. Such a solution
exists by reductivity and the action on $R$ is unique.
Extend by the product rule to series written as a reductive
factor followed by a tensor series. Equivalently these
rules differentiate the images of group elements and
of Lie generators under the automorphism.

\begin{theorem}\label{thm:short}
For $1\le j\le r$ put $t=\min(r,r-j+2)$. The number
$d^{>j-1}(\mathcal I)$ of Corollary~\ref{cor:twoC} is the
rank of the matrix with columns $I\in\mathcal I$ and entries
\begin{equation}\label{eq:shortrows}
 \frac1{\lambda(I)}
   [I]\ \varphi_5\left(\diff_{A_1}\cdots\diff_{A_p}
                     (S_{\rm rel})\right),
       \qquad j\le p\le r,\quad A_i\in\mathcal E_t .
\end{equation}
Here $S_{\rm rel}$ is the universal element in
\eqref{eq:universalSU}, $\mathcal E_t$ is any basis of
$\mathfrak n_t$, $\varphi_5$ is the homomorphism determined
by $v_5$, and $[I]$ extracts the unipotent tensor coefficient
after removing the common reductive factor $S$. The
homomorphism acts by linear substitution on the differentiated
expressions. Only its values through length $r-j+1$ are
needed. In particular the two highest coradical ranks in
arbitrary length $r\ge2$ use at most the action through
Lie length three and the fixed homomorphism through length
two.
\end{theorem}
\begin{proof}
First work in the quotient of length $r$. By
\eqref{eq:spanorbit} and Lemma~\ref{lem:origin}, $B$ is
spanned by the unipotent orbit of $v_5$, after extension
of scalars. It follows that $J_B^jB$ is spanned by products
of at least $j$ Lie derivatives on that one vector. Indeed
the radical ideal is generated by unipotent differences.
Each difference is a polynomial without constant term
in a Lie action, and conversely the logarithm gives a
polynomial without constant term in the difference. One
can replace the orbit in this argument by the span of
all derivatives at $v_5$, including order zero. In
\eqref{eq:twoaction} the pure action of a unipotent
element is trivial. Inversion only reverses order and
signs of the corresponding products. Thus these rows are
exactly \eqref{eq:shortrows} with the full unipotent Lie
algebra. Products of more than $r$ derivatives vanish.

To justify the smaller cutoff, assign length zero to a reductive
factor. A substitution of increase $a$ sends such
a factor to one with $a$ radical letters, or replaces a
radical generator by $a+1$ letters. Always $a\ge1$.
If $p$ substitutions produce a term of length at most $r$, each
increases the length by at most $r-p+1$. It suffices to know the
action on generators
through length $r-p+2$, and on the reductive factor
through length $r-p+1$. If $r-p+2>r$ the last excess
term can simply be dropped. The initial universal element
is needed only through length $r-p$. After differentiation
there are at least $p$ radical factors. Their images under
$\varphi_5$ have positive length, so a single image needs
to be known at most through length $r-p+1$. The image of
the reductive lift needs only length $r-p$. These rules
also show that the computation can be done before forming
the larger group, by retaining the dictated bracket
substitutions and using the product rule up to length $r$.

Throughout the calculation the sum of polynomial degrees
cannot decrease, including under $\varphi_5$ after
aligning Levi subgroups. The cutoff $M$ therefore
suffices. Finally the map from the larger arithmetic
closure to the one defining $\mathfrak n_t$ is onto,
and so is the map on unipotent Lie algebras. Every entry
in \eqref{eq:shortrows} is independent of the lifts of the
$A_i$ by the length calculation. Thus restricting to
$\mathcal E_t$ gives both inequalities for the rank.
\end{proof}

\subsection{Computing on the given words alone}\label{sec:raw}
The weights in the given words suffice to restrict the Frobenius
calculation to a finite list of coordinates. We need no equations
for the ideal of $\mathcal X$. Let $\mathcal S(\mathcal I)$
consist of the empty word and all words whose multiset
of weights is contained, with multiplicity, in that of some word
in $\mathcal I$. All orderings and all indices $1\le s<k$ for these
weights are allowed. For one multiset with multiplicities $m_k$,
the number of coordinates is
\begin{equation}\label{eq:smallD}
 \sum_{0\le a_k\le m_k}
       \frac{(\sum a_k)!}{\prod a_k!}\prod_k(k-1)^{a_k}.
\end{equation}
For a union, count each term of \eqref{eq:smallD} only once to
obtain $|\mathcal S(\mathcal I)|$.

\begin{proposition}\label{prop:raw}
Compute the two operators on the formal coordinates indexed by
$\mathcal S(\mathcal I)$ as follows.
\begin{enumerate}
\item For a variable tensor $C_S$ with empty entry one
form the two images of $T^2,ST^2S^{-1}$. Evaluate
\eqref{eq:frobpath}, multiply by $(S,C_S)$ and apply
\eqref{eq:alphaLevi}. Keep the resulting polynomial map
$\Phi_5$ before linearising any products.
\item Find the initial column by increasing length. Use
shuffle, the cocycle relations \eqref{eq:cocycle} and
$\Phi_5(C_S)=C_S$, with empty entry one. At each length
solve the resulting linear system with the previous
entries inserted.
\item Use \eqref{eq:signmatrix} and the matrix obtained
from $\Phi_5$ by replacing each product of coordinates
by its shuffle sum. Starting with the initial column,
apply \eqref{eq:iteration} through step $|\mathcal S(\mathcal
I)|-1$ or until the span is stationary.
\end{enumerate}
The rank in the original columns $\mathcal I$ is exactly
\eqref{eq:twoeq}. The same reduction applies to
Corollary~\ref{cor:twoC}.
\end{proposition}
\begin{proof}
Matrix multiplication cuts a word into consecutive blocks,
inversion uses all cuts with alternating signs, and the
polynomial slash changes only indices within their fixed
weights. Taking a constant from the $T$-series discards the
corresponding slots. Shuffle then permutes the remaining
ones. Thus no new weight multiset is introduced. One can
equivalently work in the truncated tensor algebra in
which all excluded words are set to zero, since exclusion
is preserved by concatenation. In that algebra the two
level generators define a continuous representation of the
free geometric pro-$2$ group even before imposing the
relations on $C_S$. For each finite choice of dyadic
entries the same integral lattice argument applies, now
to the triangular action on the tensor algebra. Each
coefficient is a polynomial of degree at most its length
in the input entries. For the limit of words this follows
by interpolation on a finite rational grid, since the
degrees have this uniform bound. It also gives a way to
evaluate the coefficients of $\Phi_5$ to finite precision.

In the second step the homogeneous difference between
two solutions at a given length has zero tangent, is a
Lie cocycle, and is fixed by the arithmetic Frobenius.
By the proof of Lemma~\ref{lem:fixedvector}, this difference
vanishes on each multiset separately. Existence follows by restricting
$v_5$. In the third step the linearised operators need
only agree with the polynomial rule on evaluation vectors.
The subspace generated from the initial column is spanned
by such vectors, so that arbitrary extensions of the
linear operators off that span have no effect. It is
the projection of $B$ to these entries. The calculation
of the radical on the projected representation is valid
by the same proof as \eqref{eq:jac}.
\end{proof}

\subsection{A terminating calculation using finite covers}
A calculation over $\Q_2$ leaves open how much precision suffices
to certify the rank. We use \S\ref{sec:effective} to give a
stopping criterion based on integer calculations.

First the entries of $A_{\sigma_5}$ are computable to
arbitrary dyadic precision. For the interpolation points
of Lemma~\ref{lem:finiteaction} take one finite extension
of $\Q_2$ containing their entries. Use the faithful
truncated tensor representation, adjoining the reductive
representation if necessary. Choose stable lattices for
the two level generators as in Lemma~\ref{lem:dyad}.
Reduction modulo increasing powers of a uniformiser gives
finite $2$-group images. A cofinal system of characteristic
covers of $Y$ is given by iteration of the Frattini subgroup
of its geometric pro-$2$ group. These subgroups have finite
index since each is finitely generated. The series reaches
the identity in every finite $2$-group quotient. Thus a
sufficient cover for each finite calculation is found by
finite group operations.

To find the marked cover, enumerate finite \'etale covers of
$Y$ over algebraic numbers of the given degree. Check the
permutations about zero and one by lifting semialgebraic
loops. Matching this transitive permutation representation
is a finite test, and existence follows by Riemann existence
and invariance of geometric finite \'etale covers under
extension of algebraically closed fields of characteristic
zero. Alternatively each step is the simultaneous double
cover for the mod-two homology of the preceding open curve.
The tangent fibres are the branches in the two local
parameters. Puiseux expansions to the first separating
coefficients mark the branches by algebraic numbers.
Continuation along the open interval between small cusp
neighbourhoods records the bijection for $S$. This can
be computed by triangulation, with the branches at the
ends identified in disjoint neighbourhoods of the
normalisation, using the tangent parameters to distinguish
the roots.

Apply a lift of arithmetic Frobenius at a prime above $5$
in a common normal number field to the coefficients and
branches, using the conjugate covers as well. For a path
bijection its transform is obtained by applying the inverse
on the initial fibre, using the bijection on the conjugate
cover and applying the element on the final fibre. This
is exactly the Galois action on isomorphisms of fibre
functors. Composing with inverse transport gives
\eqref{eq:frobpath} on the finite quotient. Primes and
lifts may be chosen compatibly by extending the field at
each stage. The representation in question is unramified
at $5$, so the choice within an inertia coset is immaterial.
Use the inverse element for the convention of
\eqref{eq:frobpath}. This computes the required matrix
entries after interpolation, allowing for the known
denominators of the basis change.

Next solve \eqref{eq:fixedvector} to increasing precision.
A nonsingular set of equations is found by testing the
minors in parallel. It exists by Lemma~\ref{lem:fixedvector}.
List the vectors obtained by all positive words of length
at most $D-1$ in the two operators on $v_5$, including
the empty word. They span $B$. Nonzero minors of their
restrictions to $\mathcal I$ give certified lower bounds
on $d(\mathcal I)$.

For upper bounds take the rows of the four reductions
in Proposition~\ref{prop:four}. In parallel with the
minor calculation, enumerate linearly independent tuples
of integral vectors in a rational basis of $E$, allowing
each tuple length from $1$ to $\dim E$. For a tuple with
span $D'$ first test $\pi(D')\ne0$ and compute
\begin{equation*}
          h(D')=\rk_\Q
               \left(\sum_\alpha\ell_\alpha(b) R_{\alpha I}
                  \right)_{b\ {\rm in\ the\ tuple},\, I\in\mathcal I}.
\end{equation*}
Use $h(D')$ as an upper bound whenever $D'$ is a
sub-mixed Hodge structure, equivalently when its exterior
tensor passes the first line of \eqref{eq:exterior}.
A geometric verification of that line suffices. For the
general termination assertion apply Lemma~\ref{lem:decision}
to the ambient system. One can then test stability of
$D'$ by the finitely many matrices of $\Lie M$ on $E$,
since $M$ is connected. These matrices are induced on
the rational tensor subquotients of the ambient Betti
spaces. This checks the subobject condition without
knowing any linear relations among the requested values.

Stop when the least verified upper bound equals a
certified lower bound. Indeed a rational basis of $D$
in \eqref{eq:matchedmatrix} can be cleared of denominators.
It gives an upper bound equal to $u(\mathcal I)$.
A nonzero minor of that size is eventually detected
by \eqref{eq:twoeq}, with the empty minor allowed for
rank zero. This proves termination. Thus the certificate
consists of a subspace for the analytic matrix and a
minor for the arithmetic action. Alternatively one
can compute \eqref{eq:unipmatrix} from the outset.
The general stopping argument uses finite-precision comparison. A
rank that stays constant over several successive dyadic
precisions may still increase.

\section{Polynomial generators and filtered ranks}\label{sec:PBW}

For a rectangle of MEVs we consider both the linear
span $\M_{W,r}(F)$ and the algebra
\begin{equation*}
       \mathcal A_{W,r}(F)=F[\Lambda(I):I\in\mathcal B_{W,r}].
\end{equation*}
Products in this algebra are unrestricted. The same infinitesimal
actions determine the dimensions of the filtered pieces in both
cases.
We use the comparison of \S\ref{sec:exact} and take
$F=\Q,\overline{\Q}$.

\subsection{Coordinates on the unipotent orbit}

Use the finite representation on $B$ in
Theorem~\ref{thm:twoops} for this rectangle. Let $N$ be
the image of $R_u\Theta$ on $B$ and $H$ the stabiliser
in $N$ of $v_5$. Put
\begin{equation*}
 \mathfrak n=\Lie N,\qquad \mathfrak h=\Lie H,\qquad
 \mathfrak n_1=\mathfrak n,\quad
 \mathfrak n_{j+1}=[\mathfrak n,\mathfrak n_j].
\end{equation*}
One can equivalently work with the larger group on a
relative quotient, putting the unused kernel in the
stabiliser. Define
\begin{equation}\label{eq:PBWnumbers}
 b_j'=\rk_{\Q_2}\big(\mathfrak n_j\longrightarrow B,
                            \ A\longmapsto A v_5\big),
          \qquad m_j=b_j'-b_{j+1}' .
\end{equation}
Here $A$ acts by the differential of the representation.
Choose $A_1,\ldots,A_b$ lifting a filtered basis of
$\mathfrak n/\mathfrak h$ for the images of the
$\mathfrak n_j$. Take each $A_i\in\mathfrak n_{d_i}$ with
$d_i$ the largest index for its basis class. Thus $b=b_1'$
and $m_j$ of the integers $d_i$ equal $j$.

\begin{theorem}\label{thm:PBW}
The transcendence degree of $\mathcal A_{W,r}(F)$ over
$F$ is $b_1'$. Its coradical Hilbert series is
\begin{equation}\label{eq:PBWHilbert}
   \sum_{j\ge0}\dim_F\gr_j^C\mathcal A_{W,r}(F)\,t^j
                       =\prod_{j=1}^{r}(1-t^j)^{-m_j}.
\end{equation}
For the finite span in the same rectangle put
\begin{equation}\label{eq:PBWmatrix}
  T_{\boldsymbol a,I}=
        x_I\big(A_1^{a_1}\cdots A_b^{a_b}v_5\big),
      \qquad a_i\ge0,\qquad
      |\boldsymbol a|_d=\sum_i d_i a_i\le r .
\end{equation}
For any sublist $\mathcal I$ one has
\begin{align*}
  \dim_F\langle\Lambda(I):I\in\mathcal I\rangle_F
    &=\rk_{\Q_2} T_{\boldsymbol a,I}\big|_{I\in\mathcal I},\\
  d^{>j}(\mathcal I)
    &=\rk_{\Q_2} T_{\boldsymbol a,I}
                \big|_{I\in\mathcal I,\ |\boldsymbol a|_d>j}.
\end{align*}
In the column of a word of length $s$, every entry of
degree greater than $s$ is zero.
\end{theorem}
\begin{proof}
The orbit $N v_5$ is closed in $B$. Give it its reduced
structure. After scalar extension to $\mathbb C$
the algebra in the theorem is its coordinate ring. To see this,
send a generator $\Lambda(I)$ to
$i^{-|\ssv|}x_I$. All relations on the generators are
exactly the relations on the comparison torsor by
\eqref{eq:injecttorsor} and descent. Extension of scalars
preserves this kernel, and the image of the torsor in
these coordinates is the orbit by Lemma~\ref{lem:origin}
and Lemma~\ref{lem:fixedvector}. The coordinates generate
the ring since the orbit is closed. The two filtrations
agree by the proof of Corollary~\ref{cor:twoC}, applied
also to polynomial functions. Alternatively use shuffle
for any finite collection of products and project from
the common larger rectangle.

The polynomial map to $N v_5$ given below has a polynomial inverse
\begin{equation}\label{eq:secondkind}
  (t_1,\ldots,t_b)\longmapsto
                \exp(t_1 A_1)\cdots\exp(t_b A_b)v_5 .
\end{equation}
Indeed append to the $A_i$ a basis of $\mathfrak h$
adapted to $\mathfrak h\cap\mathfrak n_j$, and use the
product of exponentials in this order on $N$ itself.
In the logarithm the component of index $j$ is the sum
of the linear terms of that index and a polynomial in
terms of strictly smaller index, since
$[\mathfrak n_a,\mathfrak n_b]\subset\mathfrak n_{a+b}$.
This triangular calculation constructs the inverse
on $N$. The last factors parametrise $H$, which is
connected since it is a subgroup of a unipotent group
in characteristic zero. The first coordinates are
constant on right cosets of $H$ and descend to the
orbit $N/H$. This proves \eqref{eq:secondkind} and the
assertion on transcendence degree.

Let $J$ be the augmentation ideal in the enveloping
algebra of $\mathfrak n$. A basis of $J^s$ consists of
the ordered Poincar\'e--Birkhoff--Witt monomials of total
index at least $s$, using the extended basis above.
In one direction $\mathfrak n_j\subset J^j$ by iterated
bracketing. In the other, reordering a product preserves
or increases the sum of the indices, including in the
commutator terms. To decide whether a function belongs to $C_j$,
it suffices to evaluate the action of $J^{j+1}$ at $v_5$. Indeed to evaluate such a
derivative elsewhere, translate the evaluation vector
by group elements. On any finite module these act by
exponentials and $J^{j+1}$ is a two-sided ideal.
Monomials with an $\mathfrak h$ factor on the right
kill the evaluation at $v_5$. The remaining monomials
extract, up to factorials, precisely the polynomial
coefficients in \eqref{eq:secondkind}. Consequently
$C_j$ is exactly weighted degree at most $j$ in these
coordinates.

A Lie commutator of index $j$ is a sum of products of
$j$ derivatives. Hence $b_{r+1}'=0$ by the length
filtration, and polynomial counting proves
\eqref{eq:PBWHilbert}. For the linear functions $x_I$
the coefficients multiplied by $\prod_i a_i!$ are
\eqref{eq:PBWmatrix}. Keeping all rows, or the rows
above the prescribed degree, proves the rank assertions
by Theorem~\ref{thm:twoops} and Corollary~\ref{cor:twoC}.
\end{proof}

\subsection{Choosing generators among the values}

The dyadic parametrisation also lets us choose polynomial
generators among the MEVs over either coefficient
field.

\begin{theorem}\label{thm:polygens}
The algebra $\mathcal A_{W,r}(F)$ is a polynomial algebra
on a subset of the given multiple Eisenstein values.
Order the nonempty blocks $(w,s)$ of the rectangle by
increasing $w$ and then increasing $s$. In each block select
columns that extend the previously chosen columns to a basis of
the column span through that block in the matrix
\begin{equation}\label{eq:generatorJac}
      \big(x_I(A v_5)\big)_{A,\ I},
          \qquad A\ \text{running through a basis of }\mathfrak n .
\end{equation}
Any such choice works. The full level-one algebra is
polynomial on a subset of the MEVs, chosen
successively by modular weight. This choice may include every
all-one value indexed by a Lyndon word. If one allows
linear combinations and products of earlier values,
one may also take the normalised modular values
\eqref{eq:normL} and the selected real coordinates
$x_\alpha$ of \S\ref{sec:atg} in the double blocks.
\end{theorem}
\begin{proof}
We work first on the complex orbit in $P$ coordinates.
Project to successive initial lists of blocks. Each
projection is a transitive unipotent orbit, since the
action is defined on the projection by the subword
property of Proposition~\ref{prop:raw}. It is closed in
the ambient affine space. The action preserves differences
between points in the same fibre of the map forgetting the last
block. Indeed, if $x,x'$ agree in all earlier blocks, then for
each group element $u$ the last blocks of $u x-u x'$ and $x-x'$
agree.

Write $\varphi,\varphi'$ for the two homomorphisms.
By the cocycle law \eqref{eq:cocycle} the difference in
that block is additive on successive transformed
edges and is zero at $T$. Denote it by $z$. All terms of a proper
cut cancel because both
weights are smaller. This crossed homomorphism extends to the relative
group. Its restriction to the radical is an equivariant
linear map on \eqref{eq:abrel}. It kills all Eisenstein
generators, since the class is parabolic. An arithmetic
unipotent automorphism acts trivially on the reductive
quotient and on \eqref{eq:abrel}. Its change on a lift
of $R$, modulo the commutator of the radical, is inner
by an element in the Eisenstein copies only. This last
fact was proved after Corollary~\ref{cor:exactcorad}
using the trivial summands in the inertia equation.
The calculation for infinitesimal elements integrates
by exponentiation. We may enlarge the finite quotient
to include the required pairs in that argument.
Precomposition thus fixes $z$ on the radical and on
the reductive lift. The pure output action is trivial,
proving the claim.

At the point $v_5$ the stabiliser of the earlier blocks
therefore acts on the last block by a homomorphism to
the additive group of that block. Its image is a vector
space $T$ and is the full space of differences in the
fibre, by transitivity. Transport to any other fibre
gives the same $T$ by the claim. Moreover $T$ is the
image of the Lie algebra of the stabiliser, so its
dimension is the increment of rank in
\eqref{eq:generatorJac}. The new columns selected there
restrict to coordinates on $T$.

These columns give a product with an affine space over
the preceding orbit. To check the inverse, subtract
from each remaining new coordinate a linear combination
of the selected ones which agrees on $T$. The difference
is a regular function constant on each fibre. Pull it
back to $N$. It is invariant under right multiplication
by the stabiliser of the previous point, hence descends
regularly to the preceding orbit by the same factorisation
as in \eqref{eq:secondkind}. All values of the selected
coordinates occur on every fibre. This proves both
generation and algebraic independence by induction.

Replacing $P(I)$ with $\Lambda(I)$ multiplies individual
columns by nonzero constants over $\mathbb C$. The
result descends to $F$, since extension to $\mathbb C$
preserves the kernel and cokernel of the map from the
polynomial ring in the selected numbers to
$\mathcal A_{W,r}(F)$. When there is no length cutoff,
each weight still involves only finitely many blocks.
Projections from larger orbits are surjective with
surjective differential, so previous choices of columns
remain valid. This proves the assertion on the union.

For the specified choices of generators use the
equivariant origin of Lemma~\ref{lem:origin}. The tangent
ranks and the spaces of fibre differences are unchanged.
For an all-one Lyndon word of length $s$ and weight $w$
take its Lyndon bracket of the Tate actions as in
Theorem~\ref{thm:walk}. It kills lengths less than $s$.
It has Tate exponent $w-s$, so also kills every earlier
weight in lengths at least $s$. Indeed on a term of
weight $v$ and length $l$ the first two rows following
\eqref{eq:twist} give exponent at most $v-l$ and a
Tate action cannot use the third row. Evaluation only
adjoins further factors of nonnegative weight minus
length. In its own block the Lyndon triangular matrix
from \eqref{eq:all1top} has nonzero diagonal. Thus the
indicated columns can be taken first.

Finally a differential of plane type $H_f(d+j)$ kills
every weight smaller than $v(d,j)$ by \eqref{eq:charged},
and kills the singles. Such differentials have full rank
on the two selected coordinates by the translation
calculation in Corollary~\ref{cor:stronglower}, lifting
the plane directions through the joint group. The
length-two Lyndon brackets kill these coordinates since
they lie in $C_1$. The selected coordinates are linear
combinations of the current block up to polynomials in
earlier blocks, by \eqref{eq:corrected}. The change from
the imaginary coordinates divided by $i$ to the values
\eqref{eq:normL} is invertible over the singles. This
proves the last assertion.
\end{proof}

The polynomial generators describe the algebra with
unrestricted products. The additive bounds on weight
and length in a \emph{span} require the submatrix
\eqref{eq:PBWmatrix}. In particular the difference of
its two ranks for $\mathcal B_{k,r}$ and
$\mathcal B^-_{k,r}$ computes the coefficient of $y^r$
in \eqref{eq:exactpolynomial} without assigning a
weight to a polynomial inverse of \eqref{eq:secondkind}.

\subsection{The two extreme exponents}

For $s\ge1$ put
\begin{equation}\label{eq:lyndonsum}
 L_s(n)=\frac1s\sum_{a\mid s}\mu_{\rm ar}(a)
           \binom{\lfloor n/a\rfloor-s/a}{s/a}.
\end{equation}
Formula \eqref{eq:lyndonsum} counts the Lyndon words of length $s$ on even
letters $\ge4$ and total weight at most $2n$. In fact
the number of all words is $\binom{n-s}s$, and M\"obius
inversion removes repetitions before division by $s$.

\begin{corollary}\label{cor:PBWends}
For $W=2n$, $n\ge2$ and $r\ge2$ the two extreme
exponents in \eqref{eq:PBWHilbert} are
\begin{equation*}
        m_1=n-1+2A_n^*,\qquad m_r=L_r(n).
\end{equation*}
In fact $C_1\mathcal A_{W,r}(F)=C_1\M_{W,r}(F)$
even though products in the algebra are unrestricted.
For $r=1$ the only exponent is $m_1=n-1$.
\end{corollary}
\begin{proof}
In degree one take differentials at the equivariant
origin. The differential of a polynomial in the given
columns is a linear combination of their differentials.
On a Levi-equivariant lift of the abelianisation the
three rows following \eqref{eq:twist} therefore give
exactly the same upper bound as in
Theorem~\ref{thm:c1}. The lower bound already occurs
on the linear span.

In degree $r$, a bracket of $r$ actions kills all
shorter columns. The highest action on the remaining
columns is the one in \eqref{eq:symbol}. Since each substitution
by $\mathcal R_m$ increases modular weight by at least $m$, a
bracket can contribute only if the sum of its letter weights is
at most $2n$. Thus the rank is at most the
dimension of the corresponding part of the free Lie
algebra, namely $L_r(n)$. The Lyndon tests on the
all-one columns attain it. This proves the formula by
\eqref{eq:PBWnumbers}. The single case follows in the
same way.
\end{proof}

\section{The length-three coefficient in every weight}\label{sec:three}

In length three we can compute the coefficient in every weight
from period polynomials, their contractions and the scalar part
of the diagonal extension with one Eisenstein and one cuspidal
factor. The order of the two cuspidal derivatives matters.
Reversing them can give a row of the dimension matrix that is not
proportional to the original row.

Truncate all tensors at the even weight $W=2n$. Work in the equivariant
coordinates of Lemma~\ref{lem:origin}. The degree-one
parabolic cochains there satisfy \eqref{eq:orthogonal}.
Indeed there is no term with one parabolic and one
Eisenstein factor in the tangent series in those
coordinates. It would have to be fixed by the derived
Levi group. Hence the mixed coefficient of $L_T$
is zero as well. The two quadratic brackets of
\eqref{eq:dualcusp} now give \eqref{eq:orthogonal}
by Proposition~\ref{prop:dualpair}. The value is
unchanged by adding the coboundary of a lowest
vector to the Eisenstein representative, by
\eqref{eq:dualboundary}.

\subsection{The two-slot maps}
Count each embedding of an eigenform separately. For $f$ of
weight $d$ put $m=d-2$. Write $I_{K,L}^j$ for the inclusion
$V_{K+L-2j}\to V_K\otimes V_L$ sending the highest monomial
to
\begin{equation*}
        (X_1Y_2-Y_1X_2)^jX_1^{K-j}X_2^{L-j}.
\end{equation*}
Its composition with $\partial^j$ is multiplication by
\begin{equation}\label{eq:kappacg}
       \kappa_{m,j}=j!\,(m+2)(m+3)\cdots(m+j+1),
                   \qquad m=K+L-2j ,
\end{equation}
by differentiating the determinant or using its commutator
with $\partial$.

Let $r_f^\epsilon$ be the part of the period polynomial
$\int_0^{i\infty} f(z)(X-zY)^m \dd z$ with $Y$-exponent
of parity $\epsilon=0,1$, scaled so that the coefficient at
$Y$-exponent $\epsilon$ is one. These two coefficients are
nonzero by the functional equation and absolute convergence
at $d-1,d-2$. The normalised polynomials are algebraic over
the Hecke field. Indeed the cusp eigenlines in the two
parts of the rational modular symbols are one-dimensional
over the Hecke field by Eichler--Shimura, and the boundary
line has a different Hecke eigenvalue. The Hecke matrices
on the polynomials can be computed directly by subdividing
paths between rational cusps into unimodular edges.

For $j\ge0$ define an equivariant two-slot map
$\mathcal P_{f,j}$ on $V_m$ by its ordered components
\begin{align}
 \mathcal P_{f,j}[k,l]&=\tau_{f,j}(k,l) I_{K,L}^j,\notag\\
 \tau_{f,j}(k,l)&=K!L!\,[X^{L-j}Y^{K-j}]r_f^{j\bmod2},
 \qquad K=k-2,\quad L=l-2,\quad k+l=v(d,j).
 \label{eq:ptwo}
\end{align}
All unlisted components and inadmissible contractions
are zero. The map has values in Lie brackets, since
interchanging the letters contributes the sign $-1$
from the period relation together with the determinant.

\begin{lemma}\label{lem:taus}
The two-Eisenstein part of $\delta_{A_{f,j}}$ is
$\mathcal P_{f,j}$ times a common arbitrary functional on
the multiplicity of $C_f$. For $p\ge0$ the inner component
$b_{A_{f,p}}[E_a,C_f]$ in the order indicated is, up to
one common nonzero scalar on the multiplicity,
\begin{equation}\label{eq:betathree}
 \beta_{f,p}(a) I^{a-2-p}_{a-2,m}(Y^{l-2}),\qquad
 \beta_{f,p}(a)=
    \frac{\kappa_{m,p}\tau_{f,p}(l,a)}{c_l\,i(l,a,p)},
        \quad l=v(d,p)-a .
\end{equation}
Here $a,l\ge b_p$ and
\begin{equation*}
 i(l,a,p)=\frac{(l-2)!}{(l-2-p)!}
\sum_{t=0}^{a-2-p}\binom{a-2-p}{t}\frac{(p+t)!}{t!\binom mt}.
\end{equation*}
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:deltaext} and~\ref{lem:dyad} the
translations for a fixed plane and twist are proportional
in all the pairs. The constants of proportionality lie in the
real coefficient field because the translation maps in the common
PG group are rational before projection and the Hecke projectors
are defined over that field.
A combination with zero translation splits as a Hodge
extension. Its unique $F^0$ lift of $1$ has real Betti
coordinates in that field. Thus the same proportionalities
are obtained from the imaginary parts of the columns in
Lemma~\ref{lem:diagcolumn}.

We repeat the pairing in Lemma~\ref{lem:RScol}, retaining the
factors that depend on $k,l$. After contraction the pairing is
proportional to
\begin{equation*}
     (-1)^{k/2}\frac{K!L!}{(K-j)!(L-j)!}\Lambda(f,k-j-1).
\end{equation*}
Indeed the factor $K!$ comes from the primitive, the
factor $j!L!/(L-j)!$ from the contraction and
$\LL^{-k}L(f,k-j-1)$ from unfolding. The second integral
gives the same term, including when the common critical
value vanishes. This also applies for $j=K$ or $L$.
Expansion of the period polynomial gives
\eqref{eq:ptwo}, since $\partial^j I^j_{K,L}$ is the
same scalar for all these pairs.

Apply \eqref{eq:dualplanediff} with the invariant
$\langle\partial^p(-\otimes-),-\rangle_m$ where
$\langle X^{m-t}Y^t,X^tY^{m-t}\rangle_m=
(-1)^t/\binom mt$. Its value on
$X^{l-2}\otimes I^{a-2-p}_{a-2,m}(Y^{l-2})$ is $i(l,a,p)$.
In fact the term with $X$-exponent $t$ in the last slot
uses $p+t$ copies of $Y$ in the middle slot. The two
signs $(-1)^t$ cancel. The first cut now contributes
the factor $c_l\,i(l,a,p)$ by \eqref{eq:dualboundary}.
The other cut gives $\kappa_{m,p}\tau_{f,p}(l,a)$
times the pairing of Lemma~\ref{lem:dualperfect}. This proves \eqref{eq:betathree}
with an overall scalar independent of $a$. More
precisely identify the plane of derivatives with the
functionals by \eqref{eq:ptwo} at each twist. Then
\eqref{eq:dualplanediff} identifies the inner multiplicity
with the alternating dual via $-\mathcal B$ on the same parabolic
space, independently of $p$. All the dependence on
$p$ in the two invariant contractions has been included
in $\kappa_{m,p}$ and $i(l,a,p)$. Thus the remaining
scalar can be chosen the same at all twists of $f$.
\end{proof}

\subsection{A Tate action on a parabolic letter}
For odd $q\ge3$ choose a lift of the Tate derivative whose
length-one inner element is
$e_{q+1}Y^{q-1}$. Thus its equivariant action on the
Eisenstein generators is
$\mathcal D_q=\delta_{q+1}/\gamma_{q+1}$.
On $C_f$ the part of the equivariant action having one
Eisenstein and one parabolic output is of the form
\begin{equation}\label{eq:scalartau}
 \sigma_{f,q}\,[e_{2q},C_f] I^{q-1}_{2q-2,m}.
\end{equation}
The bracket acts on the two polynomial factors and leaves the
parabolic multiplicity unchanged. We take this term to be zero if
$q-1>m$.

\begin{lemma}\label{lem:scalartau}
The scalar in \eqref{eq:scalartau} is algebraic and can
be computed on the two-slot diagonal system. The other
actions on $C_g$ with output $[E_h,C_f]$ are exactly the
matrix spaces in Lemmas~\ref{lem:symextension} and
\ref{lem:cross}.
\end{lemma}
\begin{proof}
For different eigenplanes the assertion follows from
Lemma~\ref{lem:cross} in the range \eqref{eq:transition}. For a
single plane the contraction
must have order $e=h/2-1$. For the non-Tate part write $M$
for its action on multiplicities. Evaluate the first
variation \eqref{eq:dualvariation} of the dual cusp equation
on $(C_f,E_h,C_f)$ with the two parabolic multiplicities
arbitrary. The tangent is fixed. The inner terms pair
to zero with the outer parabolic cocycles by
\eqref{eq:dualboundary}. Reversing the two outer factors of
the invariant of degrees $(m,2e,m)$ gives $(-1)^{m-e}=
(-1)^e$. The middle bracket changes sign on exchanging
its two entries. Hence for the alternating parabolic
pairing $\Omega$ one obtains, on the dual multiplicities,
\begin{equation*}
                 \Omega(x,My)=(-1)^e\Omega(Mx,y).
\end{equation*}
Indeed the two cuts use respectively the insertion in
the last two and the first two slots, so they use the
same pairing with just these two changes of sign.
For even $e$ such an endomorphism is scalar on a plane.
For odd $e$ it has trace zero. In the latter case
Lemma~\ref{lem:symextension} supplies the full space
in the range \eqref{eq:Zrange}.
A scalar has type $\Q_2(h/2)$, by the twist of the
diagonal. The first equivariant derivation factors through
the abelianisation since commutators raise length by two.
Lemma~\ref{lem:dyad} therefore supplies at most the
indicated one Tate direction for odd $h/2$, and none
for even $h/2$. This proves the classification.

To compute $\sigma_{f,q}$ with its normalisation, take the
diagonal with factors
$(E_{2q},C_f)$, contracting $q-1$ times as in
\eqref{eq:symextension} but with $h=2q$. Its bottom
term after twisting is $H_f(q)$. Tensor the extension
with $H_f^\vee$, pull back by the identity and push out
by half the trace. Identify the diagonal subspace in
the cone by the inclusion $z\mapsto(0,z)$ in the
cochain convention of Lemma~\ref{lem:deltaext}.
Compute the infinitesimal translation on this extension
of $\Q(0)$ by $\Q(q)$ in a common PG group with the
weight-$q+1$ single. Take the derivative in the direction
where the coefficient of $X^{q-1}$ in the single
$S$-cocycle has derivative one, using its Tate type.
Divide the resulting translation by $\kappa_{m,q-1}$.

To check the rule, in \eqref{eq:precompose} use the
inverse action on the argument of each group cochain,
as in the action on the cone. The first representatives
in the two indicated slots are fixed to first order.
In fact $2q\ne q+1$ and the other slot is parabolic.
Thus the cone computation in Lemma~\ref{lem:deltaext}
applies directly. The length-one inner commutator has
no term in these slots. Half the trace of the contracted
map gives exactly $\kappa_{m,q-1}\sigma_{f,q}$.
By Lemma~\ref{lem:dyad} and the nonzero single derivative
the rule is independent of the lift. These are Lie
calculations over algebraic numbers by
Lemma~\ref{lem:decision}. The extension can be constructed
over the full rational parabolic system before applying
the Hecke projection. This proves the lemma.
\end{proof}

\subsection{Two ranks of polynomial maps}
Since $Y^b$ generates $V_b$ as an $R$-module, a single row giving
its image determines any equivariant map out of $V_b$. Write
\begin{equation}\label{eq:matrixJ}
 J_{a;f,j}^{e}=[e_a,\mathcal P_{f,j}] I^e_{a-2,d_f-2}.
\end{equation}
The domain in \eqref{eq:matrixJ} is $V_{a+d_f-4-2e}$. The bracket means
application of the two maps on the indicated factors
and then the Lie bracket. An inadmissible $J$ means zero.

For weight $w$ and a source eigenform $g$ of weight $d_g$
let $R_{w,g}$ be the rank of the following rows, all with
domain $V_{d_g-2}$.
\begin{enumerate}
\item Take $J_{a;f,j}^e$ for $a+v(d_f,j)=w$,
$e=(a+d_f-2-d_g)/2$, when $f\ne g$ or $4\mid a$.
\item For $2q+v(d_g,j)=w$ with $q\ge3$ odd take
\begin{equation}\label{eq:ta}
       \mathcal D_q\mathcal P_{g,j}
                     -\sigma_{g,q}J_{2q;g,j}^{q-1}.
\end{equation}
Here $\mathcal D_q$ acts by derivation on the two outputs.
\end{enumerate}
Since $a\ge4$ and $j\ge0$, only finitely many rows occur. In some
cases their rank is independent of the scalars.
For example, if the first summands in \eqref{eq:ta}
are independent modulo the first list and \emph{all}
the second summands, then each such row increases the
rank by one irrespective of the scalars.

For the second matrix let $\mathcal T_3$ act on an
array $x$ of $C_S$ coefficients in length three and
weights at most $W$. In tensor coordinates put
\begin{equation}\label{eq:correct3}
 \mathcal T_3 x=x-\sum_{\sum k_i\le W}
 \frac{[\,\kk;1,1,1\,]x}{\prod_i\gamma_{k_i}}\,
                \mathcal R_{k_1}\mathcal R_{k_2}
                         \mathcal R_{k_3}(1).
\end{equation}
The terms on the right are truncated at $W$. This
is the correction by the all-one values in the proof
of Theorem~\ref{thm:walk}, applied to a row of tests.
For each $f$ and each \emph{ordered} pair $j,p\ge0$
form the Lie element
\begin{equation}\label{eq:innerthird}
 B_{f;j,p}=
 \sum_{\substack{a+l=v(d_f,p),\ a,l\ge b_p\\
                        a+v(d_f,j)\le W}}
       \beta_{f,p}(a)\,J_{a;f,j}^{a-2-p}(Y^{l-2}).
\end{equation}
Let $K_W$ be the rank of the rows
\begin{equation}\label{eq:AArank}
              \mathcal T_3(B_{f;j,p}|S-B_{f;j,p}).
\end{equation}
One may omit a row if $b_p+v(d_f,j)>W$, so there
are only finitely many rows.

\begin{theorem}\label{thm:three}
For $W=2n$, $n\ge2$, set
\begin{equation*}
       P_W^*=2\sum_{w\le W}\sum_g R_{w,g},\qquad
       L_W=2\sum_{\substack{a+v\le W\\ a\ge4\ {\rm even}}}a_v ,
\end{equation*}
where $v$ runs through even modular weights and the inner
sum in $P_W^*$ includes all embeddings. Then over both
coefficient fields of \S\ref{sec:exact},
\begin{equation}\label{eq:dim3}
 \dim_F\M_{W,3}(F)=
       n+2A_n^*+\binom{n-2}{2}+L_W+K_W+P_W^*
                              +\binom{n-3}{3}.
\end{equation}
The first two terms are in $C_1$. The next four give the
dimension in coradical degree two and the last gives the
dimension in degree three. For the associated bigrading
the coefficient of $y^3$ at $W$ with $t$ marking
coradical degree is
\begin{equation}\label{eq:H3}
 t^3\binom{n-4}{2}
     +t^2\big(L_W+K_W+P_W^*-L_{W-2}-K_{W-2}-P_{W-2}^*\big)
\end{equation}
for $n\ge6$, and is zero for $n<6$.
\end{theorem}

\begin{proof}
Take derivatives at the equivariant origin of
Lemma~\ref{lem:origin}. For a function in $C_2$ the ordered
second derivatives are constants. They factor in each
argument through $\mathfrak n^{\rm ab}$, since a commutator
in either place would require three derivatives. The
kernel of all these tests is exactly $C_1$ by definition.
The dimension in degree two is therefore the rank of a single
matrix of second derivatives, computed using a Levi-equivariant
linear section of the abelianisation.

By Theorem~\ref{thm:inj} and \eqref{eq:symbol} one first
sets aside the all-one triples. They give the last
term of \eqref{eq:dim3}. Correct all the other triples
by subtracting their top symbols in this basis. This
is exactly \eqref{eq:correct3} on an array of tests,
since the $\lambda$ factors occur on both sides of
the symbol calculation. We now have columns in $C_2$.
The first two terms of \eqref{eq:dim3} are known by
Theorem~\ref{thm:c1}. To count the remaining columns
we examine the ordered second derivatives in turn.

\smallskip
\emph{Two Tate directions.}
The ordered pairs of odd exponents $q,q'\ge3$ with
$q+q'+2\le W$ are all detected independently on the
all-one doubles by \eqref{eq:all1top}. They give
$\binom{n-2}{2}$ rows. To see why this list suffices, decompose the
differential of the group
action as in the proof of Theorem~\ref{thm:c1}.
A term obtained from the reductive input in a word of
length $s$ and weight $w$ has Tate exponent at most $w-s$
by \eqref{eq:alphaLevi}. An input Eisenstein generator
of the radical already has exponent at least one, so the
exponent of the change is at most $w-s$ as well. Products
preserve this bound. With a single parabolic input one
cannot have a pure Tate operator taking it to Eisenstein
outputs. Two parabolic inputs would each need a change
to at least two slots. Thus $q+q'\le w-s$ here. For
two derivatives we have $s\ge2$, which proves the cutoff.
An exponent one cannot act in this calculation. There is
no such inner term in the first two lengths, no such
leading map on an Eisenstein generator by inertia, and
no such map into three Eisenstein letters by the
second row after \eqref{eq:twist}. A scalar insertion
on $C_f$ would require $E_2$, which is absent.

\smallskip
\emph{One Tate and one other direction.}
Only a plane $A_{f,j}$ can contribute alongside the Tate
direction. Indeed the degree-one inner term of the Tate action is
$e_{q+1}Y^{q-1}$. A first equivariant change of an
Eisenstein input gives two Eisenstein letters. For a
parabolic input a Tate substitution into two slots must
give $[E_{2q},C_f]$ as in \eqref{eq:scalartau}. To get
three Eisenstein letters the other action must therefore
replace a parabolic generator by two Eisenstein ones.
A change raising the length by two on the single
Eisenstein inner term of the Tate action cannot give a
pure Eisenstein output by a non-Tate action, by
equivariance. A length-two inner term of the non-Tate
action cannot lose its remaining parabolic factor by a
Tate action. These statements also follow by expanding
the two automorphisms, keeping just the terms bilinear
in their parameters. Thus the only possible total
weights are $v(d_f,j)+q+1$ for an inner insertion and
$v(d_f,j)+2q$ for an equivariant substitution. In both
cases the product of the corresponding single with the
selected column is allowed in the rectangle. The same
argument excludes $q=1$.

These products account for the symmetric tests. Their second
derivatives are the symmetric products
of the corresponding independent first derivatives and
give $L_W$ independent columns. Modulo their rows it remains
to take the commutator. In that commutator the inner
insertion cancels. In derivation notation its commutator
with the other equivariant map is inner with element
the image of $e_{q+1}Y^{q-1}$, which vanishes in the
first substitution. A higher inner element of the
commutator in three Eisenstein slots is impossible by
the nontrivial plane type. What remains on the parabolic
input is precisely
$\mathcal D_q\mathcal P_{f,j}
-\sigma_{f,q}J_{2q;f,j}^{q-1}$, up to simultaneous sign.
This gives the second list of the parabolic matrix.

\smallskip
\emph{Two non-Tate directions.}
Now use \eqref{eq:actions} with $r=3$. The last action
must replace one parabolic letter by an Eisenstein pair.
Only terms with exactly one parabolic letter in the
first variation can contribute. For the equivariant term
these are the insertions classified in
Lemma~\ref{lem:scalartau}. With the final functional of
$A_{f,j}$ they give exactly the first list of $R_{w,g}$.
For a given action one may also have the reversed pair
of eigenplanes, but the last functional fixes the
intermediate plane $f$. All functionals on the source
plane are obtained, including in the trace-free case
since a trace-free matrix may be invertible. For the
inner term \eqref{eq:dualplanediff} requires a plane with
the same label $f$. Substitution in \eqref{eq:betathree}
gives \eqref{eq:innerthird} times the alternating pairing
of the two variable multiplicities. When the twists differ the
two orders of differentiation can give nonproportional rows. The
correction gives exactly
\eqref{eq:AArank}, including all its contributions to
higher weights within the same rectangle.

\smallskip
\emph{Addition of the ranks.}
The parabolic rows before correction are equivariant
maps applied to fixed representatives of the parabolic
cocycles. In cohomology they have rank
$2\sum_{w,g} R_{w,g}$. To compute the rank, decompose
the target into irreducible polynomial modules. In each
multiplicity space a linear combination is zero in
cohomology precisely when its coefficients on each
independent input class are zero. These are also precisely
the combinations giving the zero cochain before correction.
Evaluation at $S$ is injective since the tangent is zero.
The correction in \eqref{eq:correct3} changes a Lie-valued
row only by a coboundary, including at larger weights.
In fact every Lie combination of the $\mathcal R_k$
has the form
\begin{equation*}
             x\longmapsto (B|S)x-xB+\delta(x)
\end{equation*}
with $B$ a lowest vector and $\delta$ equivariant.
The formula is closed under commutators, with inner
element $[B,B']+\delta B'-\delta'B$. Apply it to $1$
and use that projection of a Lie row to its all-one
coordinates is again Lie. Thus correction keeps the
parabolic rank exactly and its span is disjoint from
the corrected coboundaries, whose rank is $K_W$.
The Tate-pair pivots and product pivots used earlier
are independent of these tests since all the latter
kill those pivot columns. This proves \eqref{eq:dim3}
in both directions.

Finally the intersection
$\M_{W-2,3}\cap\M_{W,2}$ equals $\M_{W-2,2}$.
Indeed the top triple tests vanish on the intersection.
The surviving double tests with two Tate derivatives have total
letter weight at most $W-2$ by the cutoff just proved.
Subtract the corresponding all-one doubles. The
difference lies in $C_1\M_{W-2,3}$, already contained
in $\M_{W-2,2}$ by Theorem~\ref{thm:c1}. This proves
the intersection assertion, and then \eqref{eq:H3}
by subtraction with the induced filtrations.
\end{proof}

\subsection{The algebra generated through length three}

Write $K_W^+$ for the rank in \eqref{eq:AArank} with
$B_{f;j,p}$ replaced by
\begin{equation*}
                     B_{f;j,p}+B_{f;p,j}\qquad(j\le p),
\end{equation*}
using zero for an absent row. The relative normalisation
is that of \eqref{eq:ptwo} and \eqref{eq:betathree}.

\begin{corollary}\label{cor:PBWthree}
For $W=2n$, $n\ge2$, the three exponents of
\eqref{eq:PBWHilbert} for $\mathcal A_{W,3}(F)$ are
\begin{equation*}
    m_1=n-1+2A_n^*,\qquad
    m_2=L_2(n)+P_W^*+K_W^+,\qquad
    m_3=L_3(n).
\end{equation*}
Their sum is the number of polynomial generators.
\end{corollary}
\begin{proof}
Corollary~\ref{cor:PBWends} determines the two extreme exponents,
leaving $m_2$ to compute.
On the columns through length two and the corrected
triples used in Theorem~\ref{thm:three}, the action of
$\mathfrak n_2$ at the origin is given by antisymmetrising
the ordered derivative rows, and $\mathfrak n_3$ acts
by zero. This computes the rank modulo $\mathfrak n_3$
on \emph{all} columns. Indeed if a variation vanishes
on these columns, its remaining values on the all-one
triples are Lie coefficients by shuffle, since it kills
all shorter columns. All Lie variations of these
coordinates are attained by $\mathfrak n_3$ by the
Lyndon tests. Subtract one such variation and the
result is zero also on the uncorrected triples.

The two Tate actions therefore give the $L_2(n)$
alternating pairs. Products contribute no commutator,
and the parabolic rows in the proof of
Theorem~\ref{thm:three} are already commutator rows.
For two plane derivatives the order giving $B_{f;j,p}$
carries the alternating pairing of their multiplicities.
Reversing the order reverses this pairing. The minus
sign of the commutator thus gives the sum used in
$K_W^+$. When $j=p$ choose the two multiplicities with
nonzero pairing. The independence of the three parts
follows from the same double pivots and separation of
parabolic classes from coboundaries as before.
\end{proof}

\subsection{Which products are already in the linear span?}
\label{sec:saturate}

Theorem~\ref{thm:subproduct} bounds the sums of the weights and
lengths of the factors. For comparison, let
$\mathcal P^\infty(F)$ be the algebra generated by
all the all-one words and all doubles, with unrestricted
weights and products. It also contains the singles by
\eqref{eq:single}. Put
\begin{equation*}
       D_{W,r}(F)=\M_{W,r}(F)\cap\mathcal P^\infty(F).
\end{equation*}
We compute the second coradical step of this intersection in
every length. Let $\kappa(W,r)$ be the rank of
the differentials at $v_5$ in the directions
$\mathfrak n_2=[\mathfrak n,\mathfrak n]$ on $C_2\M_{W,r}$.
Compute this subspace by the kernel of the rows
$|\boldsymbol a|_d>2$ of \eqref{eq:PBWmatrix}. Then the
rank uses just the rows $x_I(A v_5)$ for a basis $A$ of
$\mathfrak n_2$ on this kernel. As usual the rank can be
computed in signed coordinates.

\begin{proposition}\label{prop:saturate}
For every $W=2n$, $n\ge2$ and $r\ge2$, one has
\begin{equation}\label{eq:saturate}
 \dim_F C_2D_{W,r}(F)
    =\dim_F C_2\M_{W,r}(F)-\kappa(W,r)+L_2(n).
\end{equation}
In particular, with the notation of
Theorem~\ref{thm:three} and Corollary~\ref{cor:PBWthree},
\begin{align}
 \dim_F D_{W,3}(F)-\dim_F\mathcal P_{W,3}(F)
                              &=K_W-K_W^+,\notag\\
 \dim_F\M_{W,3}(F)-\dim_F D_{W,3}(F)&=P_W^*+K_W^+ .
 \label{eq:threeproducts}
\end{align}
Thus the two differences measure respectively the products
admitted by the larger filtration and the extra directions
outside the entire product algebra.
\end{proposition}
\begin{proof}
By the symbol independence in Theorem~\ref{thm:subproduct},
$C_2\mathcal P^\infty$ consists of products of two
elements of $C_1\mathcal P^\infty$ and linear combinations
of all-one doubles. This includes shorter terms by using
the unit. A commutator of two infinitesimal actions
annihilates the products, since it annihilates $C_1$
and acts by a derivation. On all-one doubles the
commutator tests consist of the alternating pairs of
Tate directions. Only pairs of total weight at most
$W$ can contribute on $C_2\M_{W,r}$. Indeed the first
two rows following \eqref{eq:twist} bound a pure Tate
exponent by $w-s$ in a block of weight $w$ and length
$s$, as in the proof of Corollary~\ref{cor:PBWends}.
The commutator kills the single block. A pair with
letter weights $k,l$ has exponent $k+l-2$, hence
$k+l\le W$. The tests are independent on the Lyndon
doubles with that cutoff, giving $L_2(n)$ directions.

Conversely every element in $C_2\M_{W,r}$ killed by
these commutator rows for the entire $\mathfrak n_2$
belongs to $C_2\mathcal P^\infty$. In the coordinates of
\eqref{eq:secondkind}, a polynomial of weighted degree at most
two splits into a polynomial of ordinary degree at most two in
the degree-one variables and a linear combination of the
degree-two variables. The commutator rows at
the origin detect precisely this last combination.
The degree-one variables belong to the span of the
singles, the selected coordinates and $1$ by
Corollary~\ref{cor:PBWends}. These arguments may be
made on a common larger rectangle over $\mathbb C$
and descended by Theorem~\ref{thm:fields}. In particular
a test on a larger rectangle restricts to the smaller
one by surjectivity on the radicals and their
commutator algebras. Subtraction of the Lyndon doubles
now proves \eqref{eq:saturate} by rank and nullity.

In length three the top piece is already supplied by
all-one triples. On the corrected lower pieces the
commutator rank is $L_2(n)+P_W^*+K_W^+$ by the proof
of Corollary~\ref{cor:PBWthree}. This gives the second
difference in \eqref{eq:threeproducts}. The coefficient
through length three in \eqref{eq:productH} at $t=1$
counts the terms of \eqref{eq:dim3} except $K_W+P_W^*$.
Subtraction gives the first difference.
\end{proof}

\subsection{A basis of individual Eisenstein values}\label{sec:wordbasis}

As in Theorem~\ref{thm:mainexact}, let
$F=\Q$ or $\overline{\Q}$. The same indices give a basis over
either field. Order the letters $(k,s)$
lexicographically. In a word $I$ write the unique factorisation
$I=L_1\cdots L_b$ into nonincreasing Lyndon words. Retain
$I$ as a candidate if every factor $L$ satisfies
\begin{equation}\label{eq:wordfilter}
       2\sum_{(k,s)\in L}s\le\sum_{(k,s)\in L}k,
       \qquad s=1\quad\text{if }L=((k,s)).
\end{equation}
Here and below the sums count occurrences. For the space
$M_{w,r}$ alone allow $s=1,2$ in the second condition.

Use one matrix \eqref{eq:matchedmatrix} for the entire
rectangle, and write $a_I$ for its column at $I$. For a
list $D$ of columns and an ordered list $I_1,\ldots,I_N$
of candidates put
\begin{equation}\label{eq:wordpivots}
 d_0=\rk D,\qquad
 d_j=\rk[\,D,a_{I_1},\ldots,a_{I_j}\,],\qquad
 \mathcal E(D)=\{\Lambda(I_j):d_j=d_{j-1}+1\}.
\end{equation}
An empty $D$ has rank zero. Order the candidates by
increasing length, then increasing weight. In each bidegree
take the all-one arguments first, then the other words,
each list in lexicographic order. The additional words of
Theorem~\ref{thm:fouredges} may be placed immediately after
the all-one arguments, omitting duplicates. For the
indecomposable quotient one can use instead the extra
Lyndon words in Corollary~\ref{cor:edgeind}.

\begin{proposition}\label{prop:wordbasis}
The following choices in \eqref{eq:wordpivots} give bases,
taking the images of the selected values for the quotients.
\begin{enumerate}
\item For $\M_{W,R}(F)$ use the whole rectangle starting
with the empty word. For $M_{w,r}(F)$ use just the indicated
bidegree with the modified singleton condition. In both
cases start with $D$ empty.
\item For $Q_{w,r}(F)$ take as $D$ the columns of
$\mathcal B^-_{w,r}$ and use candidates of bidegree $(w,r)$.
For $Q^{\rm ind}_{w,r}(F)$ in positive length adjoin to
$D$ the shuffle sums of two nonempty words of total
bidegree $(w,r)$ and use just Lyndon candidates.
\end{enumerate}
In each case one may stop at the dimension in
Theorem~\ref{thm:exactrank}. In positive length every
all-one candidate is selected.
\end{proposition}

\begin{proof}
To prove spanning we need only identities among the values.
In the shuffle of $L_1,\ldots,L_b$ the lexicographically
greatest word is $I$, with coefficient the product of the
factorials of the multiplicities of equal factors. This is
the triangularity of the Lyndon shuffle basis. Solve for
$I$ by Lemma~\ref{lem:shuffle}. If a factor violates the
inequality in \eqref{eq:wordfilter}, reflect it by
\eqref{eq:reflection} before expanding the product. Every
resulting word has smaller sum of arguments. For a singleton
use \eqref{eq:single}. The last argument $k-1$ reduces to
$1$, the interior odd arguments give zero, and an even
argument gives a rational factor. Dropping this factor
shortens the word. To preserve the exact bidegree write it
instead as a rational multiple of $\Lambda(k;2)\ne0$.
Induction on length, sum of arguments and lexicographic
order proves spanning, since the other terms of the original
shuffle are lexicographically smaller. Modulo products the
same triangularity eliminates every word with $b>1$.

The columns therefore span modulo $D$ by
Theorem~\ref{thm:exactrank}. Equivalently one can use the
relations on $P$ throughout, since the terms in a shuffle
have the same phase and passage to the real values preserves
all the ranks by Theorem~\ref{thm:fields}. Each omitted column
lies in the span of its predecessors. We retain
$d_N-d_0$, exactly the dimension of the space in question
by \eqref{eq:exactdim}. This proves the basis assertion.

Finally, \eqref{eq:symbol} and \eqref{eq:all1top} separate
each ordered all-one word from every shorter word, from
all lighter words of the same length and from the other
all-one words of its weight. Modulo products use the
Lyndon brackets of the same tests as in the proof of
Theorem~\ref{thm:walk}. Their matrix on these Lyndon
words is triangular with nonzero diagonal.
\end{proof}

\subsection{The first four weights in every length}\label{sec:fouredges}

Write $a^b$ in an index for $b$ consecutive copies of $a$,
omitting the block when $b=0$. For integers $r\ge1$ and $t\ge0$ put
\begin{equation}\label{eq:edgeones}
 \mathcal U_{r,t}=
 \{\Lambda(4+2a_1,\ldots,4+2a_r;1^r):
              a_i\in\Z_{\ge0},\ a_1+\cdots+a_r=t\}.
\end{equation}
In particular $\mathcal U_{r,0}$ consists of
$\Lambda(4;1)^r/r!$ by shuffle. In $\mathcal U_{r,1}$ the
single $6$ occupies each of the $r$ positions.

For $2\le l\le r$ define a list $\mathcal D_{r,l}$ of
weight $4r+6$. For $l=2$ take the two values
\begin{equation*}
       \Lambda(4^{r-2},6,8;1^{r-1},c),\qquad c=2,3 .
\end{equation*}
For $l\ge3$ take
\begin{equation}\label{eq:edgeDelta}
 \Lambda(4^{r-l},6,8,4^{l-2};1^{r-l},1,c,2^{l-3},a)
\end{equation}
with $(a,c)=(1,2),(1,3),(2,2),(1,4)$, adding $(1,1)$
if $l\ge4$. Put $\mathcal D_r=\bigcup_{l=2}^r\mathcal D_{r,l}$
and
\begin{equation*}
 b_r=|\mathcal D_r|=
 \begin{cases}
 0&r=1,\\
 2&r=2,\\
 5r-9&r\ge3 .
 \end{cases}
\end{equation*}

\begin{theorem}\label{thm:fouredges}
For $F=\Q$ or $\overline{\Q}$ the following lists give bases of $Q_{w,r}(F)/C_{r-2}Q_{w,r}(F)$
for every $r\ge1$, with $C_j=0$ for $j<0$. The last two
columns give the dimensions of the indicated graded pieces.
\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule
$w$ & Representatives & $\gr^C_r$ & $\gr^C_{r-1}$\\
\midrule
$4r$   & $\mathcal U_{r,0}$ & $1$ & $0$\\
$4r+2$ & $\mathcal U_{r,1}$ & $r$ & $0$\\
$4r+4$ & $\mathcal U_{r,2}$ & $\binom{r+1}{2}$ & $0$\\
$4r+6$ & $\mathcal U_{r,3}\cup\mathcal D_r$ &
                                     $\binom{r+2}{3}$ & $b_r$\\
\bottomrule
\end{tabular}
\end{center}
At $4r$ and $4r+2$ the piece $\gr^C_{r-2}$ also vanishes
for $r\ge2$. Thus the lists give bases of $Q_{w,r}(F)$
through length three in all four rows, and through length
four in the first two. In general the number of further
values to take by Proposition~\ref{prop:wordbasis} is
\begin{equation}\label{eq:edgerest}
 u(\mathcal B_{w,r})-u(\mathcal B^-_{w,r})
       -\binom{r+t-1}{t}-\mathbf1_{t=3}b_r,
       \qquad w=4r+2t,\quad 0\le t\le3 .
\end{equation}
\end{theorem}

\begin{proof}
In degree $r$, \eqref{eq:all1top} is diagonal on the
ordered tuples in \eqref{eq:edgeones}. By \eqref{eq:symbol}
all lighter symbols already occur at smaller weight. The
dimension is therefore the number $\binom{r+t-1}{t}$ of weak
compositions of $t$ into $r$ parts. In the last two rows the increments
over $(4,\ldots,4)$ are respectively $4$ or $2+2$, and
$6$, $4+2$ or $2+2+2$, in all distinct orders. For $r=1$
the assertion follows from \eqref{eq:single}.

\smallskip
\emph{The weight required by a parabolic letter.}
Use the origin of Lemma~\ref{lem:origin}. Subtract the
all-one symbols as in the proof of Theorem~\ref{thm:walk},
using all weights up to $w$. On the resulting columns in
$C_{r-1}$ we apply $r-1$ successive derivatives in a prescribed
order, using a Levi-equivariant lift of $\mathfrak n^{\rm ab}$.
As in the proof of Theorem~\ref{thm:three}, these tests
detect the symbol and factor through the abelianisation.

For a tensor of $s$ Eisenstein letters of total weight $v$
call $v-4s$ its excess. In a term of a derivative of
order $h$ giving length $r$, the original number of slots
plus the sum of the length increases beyond one is $r-h$,
by the proof of Theorem~\ref{thm:short}. A parabolic letter
can first occur in the original tensor, an inner insertion
of length at least two, or a substitution on an Eisenstein
letter increasing length by at least two. Indeed the leading
inner term and the leading change on an Eisenstein generator
are purely Eisenstein by the inertia calculation following
Corollary~\ref{cor:exactcorad}. Each of the three possibilities
therefore uses at least one unit of $r-h$.

For $h=r-1$ all subsequent changes increase length by one.
To remove the last parabolic letter requires a substitution
$C_f\to [E_k,E_{k'}]$ with $k+k'\ge14$ by \eqref{eq:charged}.
The pair alone contributes an excess of at least six. Later leading
Eisenstein substitutions increase excess by $2m-6>0$
by \eqref{eq:delta}. Cusp insertions cannot decrease it.
This excludes every term involving a parabolic letter in
the first three rows.

In a term using only Eisenstein letters, every direction
has Tate type. The table after \eqref{eq:twist} and
Lemma~\ref{lem:dyad} allow only odd exponents $q\ge3$.
On an insertion of $s$ slots of weight $v$ one has
$q\le v-s$. On a substitution of these slots for $E_k$
one has $v-k=2q$ and $q\ge s-1$ by polynomial degree.
Thus each action increases weight minus length by at
least $q$. In particular $\sum_i q_i\le w-r$ on our
length-$r$ columns. All such tests can be cleared by
subtracting the all-one words on $q_i+1$ of length $h$,
by \eqref{eq:all1top}. They are shorter and have weight
at most $w-r+h$. This proves the vanishing in degree
$r-1$ for the first three weights.

For the first two weights repeat with $h=r-2$ if $r\ge3$.
The words just subtracted have weight at most $w-2$ by
parity, hence excess at most four at length $r-1$.
The preceding argument applies to them. On the original
length-$r$ words at most one unit of $r-h$ remains after
the first parabolic letter occurs. If its last removal
gives three Eisenstein slots, their total polynomial degree
is at least ten, hence their excess is at least four.
If it gives two slots, their excess is at least six.
At most one later substitution can replace $E_k$ by three
slots, reducing the excess by at most two since
$2q-8\ge-2$. In either case the excess exceeds two.
The remaining Tate tests are again cleared by shorter
all-one words of weight at most $w$. For $r=2$ the
constant is already in the denominator of $Q$.

\smallskip
\emph{Equality at excess six.}
Return to $h=r-1$. The final pair now has weight $14$,
so $f=\Delta$ and $j=0$ in \eqref{eq:charged}. Every
other output is $E_4$. There can only have been one
parabolic letter at a time, since each must eventually
give a separate pair of excess at least six. Going
backwards, a step $C_g\to[E_4,C_\Delta]$ requires
$10\le d_g\le14$ by Clebsch--Gordan. Thus $g=\Delta$
again, and the inclusion is $I^1_{2,10}$. The scalar
action would have Tate exponent two and is excluded
by Lemma~\ref{lem:dyad}. All other leading actions are
cusp insertions of $E_4$.

To exclude the possibility that the first parabolic letter arises
from a substitution $E_k\to E_4 E_4 C_\Delta$ in any order,
consider its coefficient. It would have type
$H_\Delta(10-k/2)$. Indeed $H_\Delta^\vee=H_\Delta(11)$
and the projection of $V_2\otimes V_2\otimes V_{10}$
onto $V_{k-2}$ uses $(16-k)/2$ determinants, giving
twist $11+6-(16-k)/2-(k-1)$. For a derivative of this
type the length-one inner term is zero. Its length-two
inner component in $[E_4,C_\Delta]$ is also zero, since
the $T$-fixed vectors there have types $H_\Delta(14-e)$
with $0\le e\le2$. Apply the fixed inertia equation in
length three, projected to these three output letters
and taken modulo $T-1$. The inner bracket with the
length-one tangent vanishes by the preceding observation.
The leading derivation on the length-two tangent gives
zero as well. It kills Eisenstein generators, cannot
carry a parabolic letter to $[E_4,C_\Delta]$ by plane
type, and cannot give $[E_4,E_4]$ by degree. Hence the
proposed equivariant substitution kills the length-one
tangent in the coinvariants. This forces it to vanish,
since the tangent has nonzero projection $c_k X^{k-2}$
in each $V_{k-2}$ and these modules are pairwise
nonisomorphic.

There remain just two sources, the original $C_\Delta$
and the length-two inner term in $[E_4,C_\Delta]$.
Omit the cusp insertions for the moment and let $l$
be the length left. The original letter gives the two
parabolic rows of \eqref{eq:actions}. The inner term,
for $l\ge3$, gives the three possible coboundaries in
\eqref{eq:innerwalk}, with $p=0,1,2$. For $l=3$ the
last one has highest polynomial degree and is removed
by the all-one correction. For $l>3$ all three survive
the degree restriction in Definition~\ref{def:walk}.
The remaining $r-l$ insertions act by the same operator
\begin{equation*}
             x\longmapsto (e_4 X^2)x-x(e_4Y^2)
\end{equation*}
up to scalar, independently of their positions, since
only the parabolic slot is changed by the other steps.
The discarded coboundary for $l=3$ is still removed
after these insertions. Indeed at the first weight the
all-one correction uses only cusp operators, as in
the proof of Theorem~\ref{thm:walk}. Applying one more
such operator preserves their span. We have bounded the
rank in degree $r-1$ modulo shorter words by two rows
for $l=2$, four for $l=3$ and five for each $l\ge4$.

\smallskip
\emph{A minor of the required size.}
Use the bracket tests of Theorem~\ref{thm:walk} with
$d=12$, $j=0$, all $h_i=4$, and the indicated $p$.
Apply the $r-l$ cusp actions last. These tests kill
shorter columns and lighter columns of length $r$.
Every word of $\mathcal D_r$ has an interior argument.
Its all-one correction uses only lighter words, since
at equal weight \eqref{eq:symbol} uses only cusp
insertions. Thus the tests have the same entries on
these words before and after correction.
On $\mathcal D_{r,l'}$ no insertion can be on the right
since the last letter never has argument $k-1$. On the
left there are exactly $r-l'$ consecutive $(4,1)$.
The matrix is therefore block triangular, with zero
entries for $l<l'$. On each diagonal block the insertions remove
precisely this prefix. The pair $(6,8)$ then comes
first, so every outer bracket has put its $4$ on the
right. This reverses the order of the $4$'s in
\eqref{eq:innerword} and contributes just the common
sign $(-1)^{l-2}$.

We compute the diagonal determinants in tensor coordinates,
suppressing the common nonzero factor in each row.
For $l=2$ the two parabolic polynomials have independent
coefficients at $Y$-exponents $1,2$ after the all-one
correction, by \eqref{eq:ptwo} and the nonvanishing of
the corresponding critical values of $\Delta$. The
inclusion $I^0_{4,6}$ multiplies these coefficients by
$3/5,1/3$. For $l\ge3$ order the rows by the source degrees
$8,10,10,10,12$, taking in degree
ten the coboundary, the odd period and the even period
in that order. Subtract the leading coboundary from
the even period and normalise the first nonzero
coefficients to one. For source degree $m$ the first inclusion is
$I^{(12-m)/2}_{2,10}$. The next $l-3$
inclusions are $I^1_{2,10}$ and the last is $I^0_{4,6}$.
In the order of \eqref{eq:edgeDelta} the block is
\begin{equation}\label{eq:edgeminor}
 \begin{pmatrix}
 0&1/3&-6/5&0&0\\
 3/5&0&0&0&0\\
 0&3/10&-12/25&0&0\\
 0&0&0&2/15&0\\
 0&0&0&0&1
 \end{pmatrix}
 \operatorname{diag}(-4/5,-3/5,-4/5,-2/5,-1)^{l-3} ,
\end{equation}
omitting the last row and column if $l=3$. Indeed for
$h=c-1$ each middle inclusion takes the coefficient
with $Y$-exponent $h$ to exponents $(1,h)$ with factor
$(h-5)/5$, by expanding the determinant in $I^1_{2,10}$.
The last inclusion contributes $\binom6h/\binom{10}h$.
The first reads exponent $a-1+h-(12-m)/2$ at exponents $(a-1,h)$,
which gives the displayed constant matrix.
The determinant is
\begin{equation*}
                  -\frac{2}{125}\left(-\frac{96}{625}\right)^{l-3} .
\end{equation*}
Thus the upper count $b_r$ is attained. The nonzero
column factors in \eqref{eq:coordinate} do not affect
the rank. Undoing the all-one subtractions gives the
stated representatives. Finally $C_1$ is already present
in length two by Theorem~\ref{thm:c1}, and constants
occur in length zero. This proves the assertions in
small lengths. Subtracting the two ranks just found
from \eqref{eq:exactdim} gives \eqref{eq:edgerest}.
\end{proof}

\begin{corollary}\label{cor:edgeind}
For $w=4r+2t$, $0\le t\le3$, a basis of
$Q^{\rm ind}_{w,r}(F)$ modulo $C_{r-2}$ is given by the
Lyndon words of $\mathcal U_{r,t}$ with the following
additions only at $t=3$. For $r=2$ add
$\Lambda(6,8;1,c)$, $c=2,3$. For $r\ge3$ add
\begin{equation*}
       \Lambda(4^{r-2},6,8;a,2^{r-3},1,c)
\end{equation*}
for the same $(a,c)$ as in \eqref{eq:edgeDelta} with $l=r$.
Thus the numbers added in lengths $2,3,4,5,\ldots$ are
$2,4,5,5,\ldots$.
\end{corollary}
\begin{proof}
In degree $r$ shuffle gives the upper bound by the number
of Lyndon words, attained by the bracket tests in
Proposition~\ref{prop:wordbasis}. It remains to consider
$t=3$ and $r\ge2$. Use the rows with $l=r$ in the preceding
proof. They are Lie derivatives killing shorter words, so
they kill every product of total length $r$ by the product
rule. Their all-one corrections are combinations of
length-$r$ Lie derivatives, as in the proof of
Theorem~\ref{thm:walk}. Placing all the $4$'s on the
left of $(6,8)$ now gives the same diagonal block up to
sign. Thus $b_r-b_{r-1}$ independent classes remain.

For the opposite bound multiply the $b_{r-1}$ corrected
values of $\mathcal D_{r-1}$ by $P(4;1)$, working in $P$
coordinates. Test with the rows for $2\le l\le r-1$.
The bracket kills the single, and precisely one of the
$r-l$ cusp derivatives must act on it. Indeed two
derivatives kill the single, and all $r-1$ derivatives
on the other factor kill it since it is in $C_{r-2}$.
The resulting matrix is the preceding one in length
$r-1$ with its rows multiplied by $r-l$ times the nonzero
single derivative. These products therefore account for
$b_{r-1}$ independent classes in degree $r-1$. Subtraction
from $b_r$ proves the assertion.
\end{proof}

\begin{example}
In length three the four dimensions of $Q_{w,3}$ at
$w=12,14,16,18$ are $1,3,6,16$, respectively. At weight
$18$ take the ten all-one values on the permutations of
$(4,4,10)$, $(4,6,8)$ and $(6,6,6)$, together with
\begin{align*}
 &\Lambda(4,6,8;1,1,2),\qquad \Lambda(4,6,8;1,1,3),\\
 &\Lambda(6,8,4;1,2,1),\qquad \Lambda(6,8,4;1,3,1),\\
 &\Lambda(6,8,4;1,2,2),\qquad \Lambda(6,8,4;1,4,1).
\end{align*}
These give the $10t^3+6t^2$ in \eqref{eq:H3}. Modulo
products one has three Lyndon all-one words and the
four additional words of Corollary~\ref{cor:edgeind}.
\end{example}

\section{Multiple zeta values and single modular \texorpdfstring{$L$}{L}-values}
\label{sec:explicit}

We use the level-one normalisation, the comparison of
\S\ref{sec:exact} and $F=\Q$ or $\overline{\Q}$. Write
$\xi(\vv)=\zeta(\vv)/(2\pi)^{|\vv|}$ for a convergent index
and $\xi(\varnothing)=1$. The single modular values are
\begin{equation*}
 \xi_f(j)=\frac{\Lambda(f;d+j)}{(2\pi)^{j+1}},
 \qquad f\in\mathcal F_d,\quad j\ge0,\quad v(d,j)=d+2j+2,
\end{equation*}
as in \eqref{eq:normL}. In particular only one of the two
coordinates per eigenplane and twist in \eqref{eq:stable}
is used.

\begin{definition}
Let $Z_\infty(F)$ be the $F$-algebra generated by the $\xi(\vv)$
and the $\xi_f(j)$. Let $L_\infty(F)$ be the subalgebra
generated by the $\xi(q)$ for odd $q\ge3$ and the same
$\xi_f(j)$. Even single zeta values in this normalisation
are rational. Put
\begin{equation*}
 Z_{w,r}(F)=\M_{w,r}(F)\cap Z_\infty(F),\qquad
 L_{w,r}(F)=\M_{w,r}(F)\cap L_\infty(F).
\end{equation*}
Thus $F\subset L_{w,r}(F)\subset Z_{w,r}(F)\subset\M_{w,r}(F)$
for $w,r\ge0$. Both spaces include products. For instance,
$\xi(3)\xi(5)$ belongs to $L_{10,2}(F)$ and
$\xi(3)\xi_\Delta(0)$ belongs to $L_{18,3}(F)$.
\end{definition}

For $X=L,Z$ use the induced filtrations and write
\begin{equation*}
 Q^X_{w,r}=\frac{X_{w,r}}{X_{w-1,r}+X_{w,r-1}},\qquad
 H^X_w(y,t)=\sum_{r=0}^{\lfloor w/4\rfloor}
        \sum_{h=0}^r \dim_F\gr_h^C Q^X_{w,r}\,y^rt^h .
\end{equation*}
We omit $F$ when the dimensions agree over the two fields.
The polynomial in length is $H^X_w(y,1)$. Both polynomials
are $1$ at weight zero and vanish at odd weights. In either
space the dimension at an odd weight cutoff equals that at
the preceding even cutoff.

\subsection{The weight and length of a product}

For an ordered word $\boldsymbol q=(q_1,\ldots,q_b)$ of odd
integers at least three, put
$\xi_{\boldsymbol q}=\zeta_{q_1,\ldots,q_b}/(2\pi)^{\sum q_i}$
using the representatives of \cite[Definition 3.4]{BrownDI}.
Take $\xi_\varnothing=1$. The subscripts specify the leading
$f$-word. For example $\xi_{3,9}$ uses the representative in
\S\ref{sec:brown}. Given multiplicities $m_{f,j}$ of finite
support, put $c=\sum m_{f,j}$ and
\begin{equation}\label{eq:explicitcost}
 u=\sum_{i=1}^b(q_i+1)+\sum_{f,j}m_{f,j}v(d_f,j),\qquad
 l=b+2c,\qquad h=b+c .
\end{equation}

\begin{lemma}\label{lem:explicitcost}
The products
\begin{equation}\label{eq:explicitbasis}
        \xi_{\boldsymbol q}\prod_{f,j}\xi_f(j)^{m_{f,j}}
\end{equation}
form a basis of $Z_\infty(F)$ compatible with the coradical
filtration, with degree $h$. In the expansion of an element of
$Z_{w,r}(F)$ only terms with $u\le w$ and $l\le r$ occur.
For $L_{w,r}(F)$ a basis is obtained by taking all products
satisfying these bounds with $\xi_{\boldsymbol q}$ replaced by
$\prod_i\xi(q_i)$ and $q_1\le\cdots\le q_b$.
\end{lemma}

\begin{proof}
Work on a common orbit as in Lemma~\ref{lem:origin}, adjoining
the mixed Tate paths required for the given finite list.
Use the eigenplanes over a splitting field. In each weight
we can replace the modular values by the selected imaginary
coordinates divided by $i$, by Theorems~\ref{thm:modorbit}
and~\ref{thm:whichL}. The change is invertible modulo singles
of smaller modular weight in both directions. Subtracting a
constant at the origin also respects both bounds.

Take an ordered list of Tate directions of exponents $q_i$,
and $m_{f,j}$ directions in each plane $H_f(d_f+j)$.
Use Levi-equivariant lifts as in \S\ref{sec:walk}. The Tate
directions project to the generators dual to the odd letters
by the density input of \S\ref{sec:atg}. For each $f$ choose a
vector in $H_f$ outside the finitely many kernels of the selected
coordinate functionals. Identify the underlying planes and use
this same vector in every twist.
This is possible by the translation calculation in
\S\ref{sec:walk}.

On a product of degree $h$, the $h$ derivatives at the origin
determine the ordered Tate word and the multiplicity of each
plane. Indeed the plane directions kill the mixed Tate
functions, and the centred plane coordinates are linear on
the abelianisation. The product rule gives a nonzero factor
$\prod m_{f,j}!$ times the chosen coordinate factors, with
the order on the Tate derivatives fixed by deconcatenation.
This proves independence in each highest degree. Spanning
follows from the $f$-alphabet by induction on the coradical
degree, since the normalised even generator is rational.
For ordinary products of singles the same argument uses
the symmetrised words, with disjoint supports for distinct
multisets.

We check the two bounds on these ordered derivatives of an
arbitrary Eisenstein coefficient. In the splitting of
Lemma~\ref{lem:origin}, write each infinitesimal automorphism
of the relative group as an inner action and a derivation
commuting with $R$. The inner element can be chosen
Levi-equivariantly by giving it zero $R$-invariant projection.
The derivation increases bracket length by at least one
since the unipotent radical acts trivially on \eqref{eq:abrel}.
The inner element has length at least one. Expand the
successive actions on the universal element over $S$, then
project to the Eisenstein letters. By the derivation rule
each term is a product of factors obtained from one original
generator or from one inserted inner element by successive
equivariant substitutions. Indeed an inner action inserts
its element on either side, with the cusp action on one
side. Subsequent equivariant substitutions commute with that
cusp action.

The derived group in \eqref{eq:bigimage} acts trivially on
the output. If a factor involves $a$ plane directions for the
same $f$, their tensor lies in $\operatorname{Sym}^a H_f$ because
we chose the same vector in every twist. Consequently a factor
starting with an Eisenstein generator or an inner insertion
can use no plane input. A factor starting with $C_f$ must
use exactly one plane input of type $f$ and no others.
Indeed its source multiplicity is $H_f^\vee$, and the
symmetric powers of the standard plane are irreducible.
In particular the $c$ plane inputs require $c$ separate
original parabolic generators. The $b+c$ actions add at
least $b+c$ slots, giving the bound $l\le r$.

For the modular weight, let $Q$ be the sum of the Tate
exponents assigned to one factor, and $a$ their number.
On an inner insertion the resulting vector, before the
cusp action, has character $\chi^Q$. In $s$ Eisenstein
slots of weight $v$ its exponent is at most $v-s$ by
\eqref{eq:alphaLevi}. Thus $v\ge Q+a$. For substitutions
on an original $E_k$ the second row after \eqref{eq:twist}
gives $v=k+2Q$. On an original $C_f$ with plane input
$H_f(d_f+j)$ the last row gives $v=v(d_f,j)+2Q$.
These rows apply to the composite map since every
substitution commutes with $R$ and the Tate twists add.
As $Q\ge a$, summing gives $u\le w$ for any nonzero test.

Now expand in the centred coordinates and argue by descending
coradical degree. If a term satisfies both bounds, so do all the
specified derivatives of that term. On a zeta factor of weight $N$ in $C_b$ there
are at most $b$ Tate derivatives and their exponents sum
to at most $N$, by the weight grading of the mixed Tate
coaction. Each plane factor allows just its own first
derivative. Hence terms of higher degree cannot contribute
to a test outside the bounds. Descending proves the
assertion for every coefficient. The change back to
rational Fourier bases preserves the bounds. Conversely,
all the indicated products of singles belong to the
rectangle by \eqref{eq:single}, Theorem~\ref{thm:rz} and
shuffle. Descent follows from Theorem~\ref{thm:fields}
using Theorem~\ref{thm:saad} on any finite list.
\end{proof}

\subsection{The Hilbert polynomials in arbitrary length}

\begin{theorem}\label{thm:singleproducts}
With $z=x^2$ as in \S\ref{sec:hilbert}, put
\begin{equation}\label{eq:HLsingle}
 H_L(z,y,t)=
 \prod_{i\ge2}(1-ytz^i)^{-1}
 \prod_{i\ge7}(1-y^2tz^i)^{-a_{2i}} .
\end{equation}
Then
\begin{equation*}
 \dim_F L_{2n,r}=[z^ny^r]\frac{H_L(z,y,1)}{(1-z)(1-y)},
 \qquad H^L_{2n}(y,t)=[z^n]H_L(z,y,t).
\end{equation*}
More explicitly, for $b=2h-r$ and $c=r-h$ the coefficient of
$y^rt^h$ is zero if $b<0$ or $c<0$. Otherwise it is
\begin{equation}\label{eq:Scoeff}
 [z^n]\frac{z^{2b}D_c^{(1)}(z)}{\prod_{i=1}^b(1-z^i)},
 \qquad
 D_0^{(1)}=1,\quad
 D_c^{(1)}(z)=\frac1c\sum_{e=1}^c B(z^e)D_{c-e}^{(1)}(z)
 \quad(c>0).
\end{equation}
\end{theorem}

\begin{proof}
Lemma~\ref{lem:explicitcost} gives a simultaneous basis
for all rectangles. Each zeta generator of modular weight
$2i$ has length and coradical degree one. Each of the
$a_{2i}$ modular generators has length two and coradical
degree one. Counting multiplicities gives \eqref{eq:HLsingle}.
The $b$ single zeta factors give partitions into $b$ parts
at least two in half-weight. Logarithmic differentiation
of the second product in $y^2t$ gives the recursion.
\end{proof}

For $b+c>0$ take $p=6\operatorname{lcm}(1,\ldots,\max(b,c))$.
The quasi-polynomial in $n$ is given by \eqref{eq:prodpoly}
with $h$ there replaced by $b+3c$ and with numerator
\begin{equation*}
 \sum_i N_i z^i=(1-z^p)^{b+3c}
       \frac{z^{2b}D_c^{(1)}(z)}{\prod_{i=1}^b(1-z^i)} .
\end{equation*}
Indeed all the poles in \eqref{eq:Scoeff} have order at most
$b+3c$ and are $p$-th roots of unity.

For $Z_{w,r}$ the ordered words of Lemma~\ref{lem:explicitcost}
give the bound
\begin{equation}\label{eq:Zwordbound}
 \dim_F Z_{2n,r}\le [z^ny^r]\,
 \frac{1}{(1-z)(1-y)(1-yA(z))}
 \prod_{i\ge7}(1-y^2z^i)^{-a_{2i}} .
\end{equation}
A finite matrix tests whether a linear combination of these
products belongs to $\M_{2n,r}$. Using ordinary convergent
indices gives explicit expressions for the basis elements as
well.

Fix $W$ and take the common list $\mathcal B_{2W,\lfloor W/2\rfloor}$.
Use the matrix $\mathcal J_F$ of \eqref{eq:matrixexact}
on this list, with rational expansion for $F=\Q$. Form a
matrix $V$ whose columns express the following products on
the list, including the unit,
\begin{equation}\label{eq:Zcandidates}
 \xi(\vv)\prod_{f,j}\xi_f(j)^{m_{f,j}},
 \qquad |\vv|+\sum_{f,j}m_{f,j}v(d_f,j)\le W .
\end{equation}
Use Theorems~\ref{thm:saad} and~\ref{thm:rz}, then shuffle.
For $w\le W$ let $U_{w,r}$ select the sublist
$\mathcal B_{w,r}$. For a basis of pairs $(a,b)$ satisfying
$\mathcal J_F U_{w,r}a=\mathcal J_F Vb$, let $N_{w,r}$ have columns $U_{w,r}a$.
Use no columns for a negative bound.

\begin{theorem}\label{thm:Zrank}
In all weights and lengths one has
\begin{equation}\label{eq:Zdimension}
 \dim_F Z_{w,r}
 =\rk \mathcal J_F U_{w,r}+\rk \mathcal J_F V-\rk[\mathcal J_F
U_{w,r}\ \ \mathcal J_F V]=\rk \mathcal J_F N_{w,r}.
\end{equation}
For a matrix $D$ of columns on the common list put
\begin{equation*}
 e_h(D)=\rk(\mathcal J_F^{>h-1}D)-\rk(\mathcal J_F^{>h}D)
\end{equation*}
as in Corollary~\ref{cor:exactcorad}. The Hilbert polynomial is
\begin{equation}\label{eq:Zpolynomial}
 H^Z_w(y,t)=\sum_{r=0}^{\lfloor w/4\rfloor}\sum_{h=0}^r
 \left(e_h(N_{w,r})-
       e_h([N_{w-1,r}\ \ N_{w,r-1}])\right)y^rt^h .
\end{equation}
\end{theorem}

\begin{proof}
Every $\xi_{\boldsymbol q}$ is a rational combination of
normalised multiple zeta values of weight $\sum q_i$.
Thus Lemma~\ref{lem:explicitcost} puts $Z_{w,r}$ in the span
of \eqref{eq:Zcandidates}. Conversely this whole list lies in
$Z_\infty$. If $\vv$ has depth $d'$, its expansion by
\eqref{eq:saad} uses weight at most $|\vv|+d'\le2|\vv|$.
After adjoining the modular factors the weight is at most
$2W$, and each letter has weight at least four. This proves
that the chosen common list suffices.

By Theorem~\ref{thm:exactrank}, a pair of columns $(a,b)$
in the kernel means equality of the actual values represented
by $U_{w,r}a$ and $Vb$. Their common images therefore span
exactly $Z_{w,r}$. The dimension formula for an intersection gives
\eqref{eq:Zdimension}. Selecting independent columns of $\mathcal
J_F N_{w,r}$
and retaining the corresponding second blocks gives their
expressions in \eqref{eq:Zcandidates}. Corollary~\ref{cor:exactcorad}
computes the induced filtration on the numerator and on
the sum of the two preceding spaces. Subtracting gives
\eqref{eq:Zpolynomial}. All the expansions are rational
in the real convention, so Theorem~\ref{thm:fields} applies.
\end{proof}

\subsection{The first three lengths}

Let $K_W^0$ be the rank in \eqref{eq:AArank} before applying
$\mathcal T_3$, using all the ordered pairs in \eqref{eq:innerthird}.
Put
\begin{equation*}
 \delta_W=K_W^0-K_W,\qquad D(z)=\sum_{n\ge0}\delta_{2n}z^n .
\end{equation*}
Empty matrices have rank zero. These ranks involve only
period polynomials and rational contractions.

\begin{theorem}\label{thm:explicitthree}
For $W=2n$, $n\ge2$, one has
\begin{align*}
 \dim_F L_{W,2}&=n+\left\lfloor\frac{(n-2)^2}{4}\right\rfloor+A_n^*,\\
 \dim_F Z_{W,2}&=n+\binom{n-2}{2}+A_n^*,\\
 \dim_F Z_{W,3}&=\dim_F Z_{W,2}+\frac{L_W}{2}
                          +\binom{n-3}{3}-\delta_W ,
\end{align*}
where $L_W$ is defined in Theorem~\ref{thm:three}. Write
$H_X=\sum_{n\ge0}H^X_{2n}(y,t)z^n$. Modulo $y^4$ one has
\begin{align*}
 H_L&\equiv1+ytA+y^2\left(tB+
           \frac{t^2z^4}{(1-z)(1-z^2)}\right)
       +y^3\left(t^2AB+\frac{t^3z^6}{(1-z)(1-z^2)(1-z^3)}\right),\\
 H_Z&\equiv1+ytA+y^2(tB+t^2A^2)
       +y^3\left(t^2AB+t^3\big(A^3-(1-z)D(z)\big)\right).
\end{align*}
\end{theorem}

\begin{proof}
For $L$ expand \eqref{eq:HLsingle}. At length two the number
of unordered pairs through weight $2n$ is
$\sum_{m=4}^n\lfloor(m-2)/2\rfloor$.

For $Z$ we first show that every $\xi_{q_1,q_2}$ with
$q_1+q_2+2\le W$ lies in $\M_{W,2}$. Match its two Tate
derivatives by the corresponding all-one double using
\eqref{eq:all1top}. All other second derivatives vanish
on both terms by the highest symbol calculation following
Corollary~\ref{cor:fourfiltered}. The difference belongs to
$C_1$ in a common larger rectangle by Theorem~\ref{thm:saad}.
It is in $C_1\M_{W,2}$ already. Indeed the first derivatives
on planes with $v(d,j)>W$ and on Tate directions with
$q+1>W$ vanish on both terms by \eqref{eq:charged} and the
weight calculation in Lemma~\ref{lem:explicitcost}.
Now apply \eqref{eq:stable}, which supplies both coordinates
of every required plane. Counting the ordered pairs and just
the modular values \eqref{eq:normL} proves the second formula.

Through length three this accounts for every term of
\eqref{eq:explicitbasis} of degree at most two allowed by
\eqref{eq:explicitcost}. The only additions to $Z_{W,2}$ in
these degrees are the $L_W/2$ products of one odd zeta
value and one modular value, by shuffle. It remains to find
the possible ordered triple symbols.

On $\M_{W,3}$ let $T$ be the matrix of the third derivatives
and let $E$ consist of the ordered second derivatives
with at least one non-Tate direction. Use a fixed
Levi-equivariant section of the abelianisation at the
origin, as in the proof of Theorem~\ref{thm:three}.
Then
\begin{equation}\label{eq:Ztripleimage}
             T(Z_{W,3})=T(\ker E).
\end{equation}
Indeed a triple symbol in $Z_{W,3}$ comes only from the
$\xi_{\boldsymbol q}$ with three letters. The remaining
terms separately belong to $\M_{W,3}$ and can be
subtracted. Conversely, for $x\in\ker E$ subtract the
combination of these $\xi_{\boldsymbol q}$ with symbol
$Tx$. The difference belongs to $C_2$ in a larger
rectangle. Its second derivatives factor through the
abelianisation and only Tate pairs remain. Their weights
satisfy $q_1+q_2+2\le W$ by the Tate calculation in
Theorem~\ref{thm:three} and the zeta weight bound.
Subtract the matching $\xi_{q_1,q_2}$ and apply the
preceding $C_1$ argument. Hence the subtracted combination
of triple representatives itself belongs to $\M_{W,3}$.
This proves \eqref{eq:Ztripleimage}.

The row calculation in Theorem~\ref{thm:three} gives
\begin{equation*}
 \rk E=L_W+P_W^*+K_W^0,\qquad
 \rk(E|_{\ker T})=L_W+P_W^*+K_W .
\end{equation*}
For the first equality, the products of a single with either
plane coordinate give the same $L_W$ independent tests.
Modulo these rows the parabolic cocycles have rank $P_W^*$
by projection to cohomology. The remaining rows are exactly
the coboundaries $B_{f;j,p}|S-B_{f;j,p}$ of
\eqref{eq:innerthird}. They are disjoint from the parabolic
rows by the fixed choice of representatives. Restricting
to $\ker T$ is precisely subtraction of the all-one triple
columns in \eqref{eq:correct3}, giving the second equality.
It follows that
\begin{equation*}
 \dim T(\ker E)=\rk T-\rk E+\rk(E|_{\ker T})
                  =\binom{n-3}{3}-\delta_W .
\end{equation*}
Finally $\M_{W-2,3}\cap\M_{W,2}=\M_{W-2,2}$ by the last
step of Theorem~\ref{thm:three}. Intersecting with $Z_\infty$
and taking the difference at consecutive even weights gives
the stated polynomial, including the factor $1-z$.
\end{proof}

The two spaces first differ at $(10,2)$. By
\cite[Example 3.5]{BrownDI} one can take
$\xi_{5,3}=-\xi(3,5)/5$. Its leading word is $f_5f_3$,
whereas $\xi(3)\xi(5)$ gives $f_3f_5+f_5f_3$ in the
same normalisation. Hence
$Z_{10,2}=L_{10,2}\oplus F\xi(3,5)$.

\subsection{The first missing triple}

\begin{proposition}\label{prop:missingtriple}
For $W=2n\ge18$ one has $\delta_W\ge a_{W-4}$.
For every $r\ge3$ one can subtract $a_{W-4}$ from the
right side of \eqref{eq:Zwordbound}.
\end{proposition}

\begin{proof}
Take the rows \eqref{eq:innerthird} with $j=0$,
$p=a-2$ and $a+d+2=W$, for even $a\ge4$ and each
eigenform of weight $d$. Only the summand indexed by $a$
occurs. Both contractions have order zero, so the inner element
is a nonzero multiple of
\begin{equation*}
  [e_aY^{a-2},\mathcal P_{f,0}(Y^{d-2})] .
\end{equation*}
Indeed $\beta_{f,p}(a)$ uses an extreme coefficient of
$r_f^0$. Its coboundary has only the two extreme monomials.
At weight $W$ the subtraction in \eqref{eq:correct3}
removes this entire row. A derivation term in
\eqref{eq:symbol} would require strictly higher weight.

These brackets are independent. After rescaling the
letters by $(k-2)!$, formula \eqref{eq:ptwo} identifies
the two-slot tensors with the even period polynomials
with the two extreme terms removed. In each weight they
form a basis of the restricted even period polynomials
by Eichler--Shimura, since the removed boundary line is
Eisenstein. Denote the letter space by $V$ and this
quadratic subspace by $P\subset V^{\otimes2}$. The kernel
of bracketing on $V\otimes P$ lies in
$(V\otimes P)\cap(P\otimes V)$, which is zero by
\cite[Proposition 6.4]{EL}. The boundary map is injective
on these all-$Y$ tensors. There are
$\sum_{a\ge4,\ a\ {\rm even}}s_{W-a-2}=a_{W-4}$ such
rows, proving the first assertion.

The same relations between the plane-pair tests and the
Tate triple tests hold on all of $\M_{W,r}$. To see this,
their common Tate exponent is $d+p+1=W-3$, from the
alternating pairing on the two planes. Three Tate actions
of this total exponent require weight at least $W-3+s$
in $s$ output slots, by the factor calculation in
Lemma~\ref{lem:explicitcost}. For the pair of plane directions,
two distinct original parabolic inputs would require weight at
least
$v(d,0)+v(d,p)>W$. In one factor the two plane inputs
can contribute only by their alternating pairing, since
the output has trivial derived action and the tensor
square of a plane contains no copy of that plane.
An equivariant substitution on $E_k$ would have weight
$k+2(W-3)>W$. An inner insertion of exponent $W-3$
in $s'$ slots requires weight at least $W-3+s'$,
and any further unaltered slots cost at least four each.
Thus both tests vanish in lengths greater than three.

On the candidate space of \eqref{eq:Zwordbound} these
relations are independent, as is seen by restricting to
the $\xi_{\boldsymbol q}$ of length three and weight
$\sum q_i=W-3$. The plane tests vanish there, while
the Tate tests read the independent brackets just found.
This proves the second assertion.
\end{proof}

To compute $K_W^0$ we adjoin to each corrected row its deleted
all-one entries. The pair determines the original row by
\eqref{eq:correct3}. Direct evaluation of the uncorrected
coboundaries gives the same ranks through weight $26$.
In \verb|triple_ranks(W)| the entries \verb|K_raw|, \verb|K|
and \verb|delta| give the first three columns after $W$.
For the last four columns import the constructors with
\verb|from mev import S as L_space, Z|. For $r=2,3$ use
\verb|L_space(W,r).dimension()| and \verb|Z(W,r).dimension()|.
\begin{center}
\begin{tabular}{@{}r rrr rrrr@{}}
\toprule
$W$ & $K_W^0$ & $K_W$ & $\delta_W$ &
$\dim L_{W,2}$ & $\dim Z_{W,2}$ & $\dim L_{W,3}$ & $\dim Z_{W,3}$\\
\midrule
10 & 0 & 0 & 0 &  7 &  8 &  7 &   8\\
12 & 0 & 0 & 0 & 10 & 12 & 11 &  13\\
14 & 0 & 0 & 0 & 14 & 18 & 16 &  22\\
16 & 0 & 0 & 0 & 19 & 25 & 23 &  35\\
18 & 3 & 2 & 1 & 25 & 34 & 33 &  54\\
20 & 8 & 7 & 1 & 33 & 45 & 47 &  82\\
22 &18 &16 & 2 & 42 & 58 & 65 & 119\\
24 &35 &32 & 3 & 53 & 73 & 90 & 168\\
\bottomrule
\end{tabular}
\end{center}
The computation gives $\delta_W=a_{W-4}$ through weight $40$. The
general rank formula uses $\delta_W$ and does not assume that
this equality persists.

\begin{example}
At $W=18$ the row in Proposition~\ref{prop:missingtriple}
has $f=\Delta$, $a=4$.
Thus $Z_{18,3}$ has dimension $34+1+20-1=54$.
The complete polynomials in this weight are
\begin{align*}
 H^L_{18}(y,t)&=yt+y^2(2t+3t^2)+y^3(t^2+3t^3)+y^4t^4,\\
 H^Z_{18}(y,t)&=yt+y^2(2t+6t^2)+y^3(t^2+9t^3)+4y^4t^4 .
\end{align*}
For the last coefficient take the four $\xi(\vv)$ with
$\vv$ a permutation of $(5,3,3,3)$. They belong to
$Z_{18,4}$ by Theorem~\ref{thm:saad}.
Order both the indices and the derivative words by the
position of the $5$. In the $f$-alphabet their top
coefficient matrix is
\begin{equation*}
 \begin{pmatrix}
 6&6&6&1\\
 0&0&-5&0\\
 0&-5&0&0\\
 -5&0&0&0
 \end{pmatrix}.
\end{equation*}
Indeed in the four successive cuts of \cite[\S4]{BrownDec}
each cut must remove one $1$. For a block $0^i10^{q-1-i}$
between $0$ and $1$ the coefficient, including the depth
sign, is $(-1)^i\binom{q-1}{i}$ by shuffle regularisation.
Reverse and negate for $1,0$, and omit blocks flanked by equal
symbols. The displayed matrix has determinant $-125$.
The only word of length four at smaller weight is represented
by $\xi(3)^4$. These five independent classes over
$Z_{18,3}$ attain the bound of Proposition~\ref{prop:missingtriple}.
The class of $\xi(3)^4$ occurs at weight $16$, so four remain
in the quotient. In particular $\dim L_{18,4}=35$ and
$\dim Z_{18,4}=59$.
\end{example}

\section{Explicit Hilbert series in arbitrary length}\label{sec:fullseries}

We compute the Hilbert series
\begin{equation}\label{eq:Hfull}
 H_1(z,y,t)=\sum_{n,r,j\ge0}\dim_F\gr_j^C Q_{2n,r}(F)\,z^n y^r t^j,
 \qquad F=\Q,\ \overline{\Q}.
\end{equation}
The filtration on $Q$ is the quotient filtration. We use the
comparison of \S\ref{sec:exact}. The stopping rule also uses
the finite-precision theorem of \S\ref{sec:effective}.

The product in \eqref{eq:productH} counts all-one words and
independent doubles with the filtration by the weights and
lengths of their factors. In lengths at least three, the
character of $S$ on a free Lie algebra tells us which further
coefficients of $\log C_S$ to adjoin. To find the first coradical
degree in which a product survives modulo the two smaller
rectangles, we use a decreasing sequence of monomial ideals. We
determine these ideals by congruences on a polynomial space of
cocycles satisfying both torsion relations.

\subsection{The product and the numerator}

Use $a$ for half the modular weight and $b$ for the length.
Let $\mu_{\rm ar}$ be the M\"obius function. Set
\begin{align*}
 A(z)&=\frac{z^2}{1-z},&
 D(z)&=\frac{z(1+z)}{(1-z)^2}-z,&
 D_-(z)&=-\frac{z^2}{1+z} .
\end{align*}
For $i$ odd let $D_i=D_-$ and for $i$ even let $D_i=D$.
Define
\begin{align}
 l_{a,b}&=[z^a]\frac1b\sum_{i\mid b}\mu_{\rm ar}(i)
                               A(z^i)^{b/i},\notag\\
 g_{a,b}&=[z^a]\frac1{2b}\sum_{i\mid b}\mu_{\rm ar}(i)
          \left(D(z^i)^{b/i}-D_i(z^i)^{b/i}\right).
                                             \label{eq:frickeWitt}
\end{align}
Here $l_{a,b}$ counts Lyndon words on the letters $(2a,1)$,
$a\ge2$. The integer $g_{a,b}$ is the dimension of the
$(-1)$-eigenspace of $S$ on the free Lie algebra of the
polynomial letters $e_{2a}V_{2a-2}$ in this bidegree.
Indeed $\dim V_{2a-2}=2a-1$ and the trace of $S$ on it is
$(-1)^{a-1}$. Only the middle monomial contributes to this
trace. The trace series for $1$ and $S$ are therefore $D$ and
$D_-$, respectively. Applying the Witt character formula gives
\eqref{eq:frickeWitt}. Equivalently, take logarithms in the
Poincar\'e--Birkhoff--Witt identity for the tensor algebra and
invert the divisor sum.

Let $R_1^{\rm pol}$ be the polynomial ring with the variables and
degrees $(a,b,c)$ listed below. The third index bounds the
coradical degree from above.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Variable & Range & Number & $(a,b,c)$\\
\midrule
$X$ & $b\ge1$ & $l_{a,b}$ & $(a,b,b)$\\
$Z$ & $a\ge7$ & $e_{1,a}$ & $(a,2,1)$\\
$Y$ & $b\ge3$ & $g_{a,b}-l_{a,b}$ & $(a,b,b-1)$\\
\bottomrule
\end{tabular}
\end{center}
By Theorem~\ref{thm:dimexact} the number of new corrected
doubles at half-weight $a$ is $e_{1,a}=2a_{2a}$, so
\begin{equation*}
 \sum_{a\ge7}e_{1,a}z^a=2B(z)=\frac{2z^7}{(1-z)(1-z^2)(1-z^3)} .
\end{equation*}
The series of this ring is
\begin{equation}\label{eq:frickeproduct}
 G_1(z,y,t)=
 \frac{\displaystyle\prod_{a\ge7}(1-z^a y^2t)^{-e_{1,a}}}
      {1-yt A(z)}
 \prod_{\substack{b\ge3\\a\ge 2b}}
       (1-z^a y^b t^{b-1})^{-(g_{a,b}-l_{a,b})}.
\end{equation}
The factor for $X$ in \eqref{eq:frickeproduct} follows from the
unique factorisation of a word into a nonincreasing sequence of
Lyndon words.

We specify the polynomials represented by the variables in
\S\ref{sec:genfull}. In each bidegree fix an order on monomials
compatible with multiplication. For instance
number the variables by increasing $a$, breaking ties once
and for all, and compare exponents at the last place of
disagreement. For a monomial $M$ write $a(M),b(M),c(M)$
for the three sums of indices. If $(a,b)=(a(M),b(M))$, let
$\mathcal I_M$ consist of
\begin{enumerate}
\item all monomials of indices $(a',b')$ with $a'\le a$,
$b'\le b$ and at least one strict inequality,
\item the monomials before $M$ at $(a,b)$.
\end{enumerate}
The constant has indices $(0,0,0)$. In \S\ref{sec:finiteminors}
we give integers $\rho_j(\mathcal I)$, $j\ge0$, by congruences
on finite groups. For each $d\ge0$ form the set $I_d$ by the rule
\begin{equation}\label{eq:idealtest}
 M\in I_d\quad\Longleftrightarrow\quad
 \rho_j(\mathcal I_M\cup\{M\})=\rho_j(\mathcal I_M),
 \qquad j=\max(0,c(M)-d+1).
\end{equation}
Let $\mathcal F_d$ consist of the monomials in $I_d$ minimal
under divisibility.
For a finite subset $S$ of $\mathcal F_d$ put $M_S=\operatorname{lcm}_{M\in S}M$,
with $M_\varnothing=1$. Set
\begin{equation}\label{eq:fullnumerator}
 K_d(z,y,t)=
 \sum_{\substack{S\subset\mathcal F_d\\ |S|<\infty}}
   (-1)^{|S|} z^{a(M_S)} y^{b(M_S)} t^{c(M_S)} .
\end{equation}
To compute \eqref{eq:fullnumerator} through $z^n$, we need only
monomials of half-weight at most $n$.

\begin{theorem}\label{thm:fullseries}
The sets $I_d$ span decreasing monomial ideals, with $I_0$ the
unit ideal and $I_d I_e\subset I_{d+e}$. In every weight one has
\begin{equation}\label{eq:fullanswer}
 \boxed{\displaystyle
 H_1(z,y,t)=G_1(z,y,t)\sum_{d\ge0}t^{-d}
                   \big(K_{d+1}(z,y,t)-K_d(z,y,t)\big).}
\end{equation}
In the coefficient of $z^n$ one may stop at $d=\lfloor n/2\rfloor$. The right
side has no negative exponents of $t$. At $t=1$ it reduces to
$G_1(z,y,1)K_\infty(z,y,1)$, where $K_\infty$ uses the intersection
of the ideals. For a positive sum without least common multiples,
put
\begin{equation}\label{eq:fullpositive}
 \delta(M)=\max\{d\ge0:M\in I_d\},\qquad
 H_1=\sum_{\delta(M)<\infty} z^{a(M)}y^{b(M)}t^{c(M)-\delta(M)} ,
\end{equation}
using $\delta(M)=\infty$ on the intersection.
The weight cutoff determines the arithmetic data. With the
stopping rule, each coefficient requires only finitely many
tests. The sums and products are understood coefficientwise. We
make no assertion about the rationality of $H_1$.
\end{theorem}

\subsection{Generators from reflection under \texorpdfstring{$S$}{S}}\label{sec:genfull}

All the operations below are rational in the signed coordinates
\eqref{eq:coordinate}.
One may work over $\overline{\Q}$, since the dimensions of
the indicated steps and quotients descend by
Theorem~\ref{thm:fields}.

\begin{lemma}\label{lem:fullgen}
The variables can be taken to be polynomials in the coefficients
of $C_S$. Over $\overline{\Q}$ the monomials with $a\le n$ and $b\le r$ span
$\M_{2n,r}$ and each belongs to $C_c$ with its indicated
index $c$.
\end{lemma}
\begin{proof}
By shuffle and $C_S|S\, C_S=1$, the logarithm of
$C_S$ is a Lie element in the $(-1)$-eigenspace. Choose
linear coordinates on this eigenspace. Logarithm and exponential
express the two sets of entries in terms of each other,
preserving sums of weights and lengths. In length one use the
single formula to keep just one all-one coordinate per weight
and the unit.

In each length $b\ge2$ one can replace $l_{a,b}$ of the logarithm
coordinates by the all-one coefficients indexed by Lyndon words.
Project the polynomial letters onto the all-one alphabet
by keeping the coefficient of $X^{k-2}$. Lift a Lie word on
that alphabet by replacing its letters by $e_kX^{k-2}$.
If $L$ is this lift, $L-L|S$ projects to the original
word, since every slot has positive polynomial degree.
Thus the map from the $(-1)$-eigenspace is surjective.
The Lyndon coefficients on the Lie algebra of the
projected letters are independent by triangularity of the
Lyndon brackets. Exponentiating changes them by polynomials
in shorter blocks. This gives the variables $X$.

For every remaining logarithm coordinate subtract its degree-$b$
symbol using the diagonal all-one tests of
\eqref{eq:all1top} and Theorem~\ref{thm:inj}. The subtractions use all-one words
of length $b$ and half-weight at most $a$. By the Lyndon
factorisation for shuffle, these are polynomials in $X$ of the
same weight and length. The corrected entries belong to $C_{b-1}$.
For $b\ge3$ take these entries as $Y$. In length two keep
successive complements modulo the singles, constants and
earlier corrected doubles, as in Theorem~\ref{thm:subproduct}.
These are $Z$. One can take the first $e_{1,a}$ independent
entries modulo the earlier space using $\rho_0$ below.
The deleted entries then use only variables of half-weight
at most $a$ and length at most two. We can compute $\rho_0$ for
any list of polynomials before choosing the variables $Z$.

The changes of coordinates and their inverses respect both
bounds. Conversely every such monomial expands by shuffle
within the bounds. The coradical estimate follows by
multiplicativity.
\end{proof}

\subsection{A polynomial space of cocycles}\label{sec:trialfull}

Fix $n$ and keep all tensors of half-weight at most $n$.
Thus the length is at most $\lfloor n/2\rfloor$. Use
\eqref{eq:trial} with the following conditions in place of
the full prescription at $T$.
\begin{enumerate}
\item At length one take $z_k(g)+B'_k|g-B'_k$ from
\eqref{eq:gauge} with one free scalar in place of
$\wtz(k-1)$ for every even $k\ge4$ retained.
\item In higher lengths write $\tau_0$ for the logarithm of
the full image of $T$ prescribed by \eqref{eq:tangent}.
Require
\begin{equation}\label{eq:trialcusp}
 \log\varphi(T)-\tau_0\ \in\
        \left(\Lie U_E^{\rm tr}\right)^{R},\qquad
        R=\operatorname{PSL}_2 .
\end{equation}
The logarithms include the common unipotent reductive
component $T$. Their difference lies in the Lie radical.
\end{enumerate}
Denote the resulting space by $\mathcal X_n^*$.
The second condition leaves out the copies of $V_0$.
This permits polynomial coordinates even though the
comparison orbit has the prescribed tangent in every
component. As before, $\lie_{2a,b}$ denotes the free Lie
component of the polynomial letters. In the sums below we count
each embedding of a normalised eigenform separately.

\begin{lemma}\label{lem:trialspace}
The variety $\mathcal X_n^*$ is a rational affine space with
coordinates of positive half-weights. The coefficient
polynomials of half-weight at most $n$, including products
on different generators of total half-weight at most $n$,
span exactly the polynomials of weighted degree at most $n$
in these coordinates. Denote the dual of this last space by
$V$ and put $D_*=\dim V$.

The operators $A_\sigma$ of \eqref{eq:twoaction} act on $V$.
The semisimplification is obtained by taking symmetric monomials
of total half-weight at most $n$ in the following list.
\begin{enumerate}
\item At $(a,1)$, $a\ge2$, take $\Q_2(2a-1)$ once.
\item At $(a,b)$, $b\ge2$, take for each summand
$V_m$ of $\lie_{2a,b}$ the representation
\begin{equation}\label{eq:trialpieces}
 \mathbf1_{m>0}\,\Q_2(a+m/2)
       \ \oplus\
    \bigoplus_f H_f(a+m/2).
\end{equation}
Here $f$ runs over the normalised eigenforms in $S_{m+2}$. Omit
the first summand when $m=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the presentation $S^2=U^3=1$ in \eqref{eq:cocycle}.
Before imposing \eqref{eq:trialcusp}, a lift by one length
exists because $H^2(\Gamma,\lie_{2a,b})=0$, by restriction to
a free subgroup of finite index. Its ambiguity is
$Z^1(\Gamma,\lie_{2a,b})$. On each nontrivial summand the evaluation
map at $T$ is surjective. Coboundaries give the image
of $T-1$ and the Eisenstein class has nonzero residue in the
one-dimensional quotient. In taking the full logarithm at $T$ the
linear change on this ambiguity is an invertible power series
in the nilpotent action of $\log T$ with constant term one.
Hence the prescribed components can always be obtained.
On $V_0$ all cocycles already vanish at $T$ since there is
only one cusp. Thus the remaining translation space in every
type is the space of cocycles zero at $T$.

Concretely, write the images of the group generators in Lie
coordinates. At a new length the presentation relations and
the additional equations have constant rational linear part
and right sides polynomial in earlier lengths. A rational
section of the linear part on its image gives a particular
solution for every earlier point. Add free coordinates in
its kernel. By the group law, the total half-weight of each
product on the right is at most the half-weight of the entry
being determined. Conversely the new coordinates are linear combinations
of generator entries after subtracting these particular
solutions. Induction proves both polynomial assertions.

The length-one condition is stable. In fact the actual
cocycle and its transforms satisfy the rational single
identities by \eqref{eq:full} and Lemma~\ref{lem:origin}.
Differences along each of the specified lines are
coboundaries, transformed by the single scalar $\chi^{2a-1}$
by \eqref{eq:alphaLevi}. This proves stability of the whole
line. In \eqref{eq:trialcusp} the transformed logarithm is
$\chi^{-1}\alpha(\sigma)\log\varphi(T)$. It fixes $\tau_0$
and preserves the invariant summands since $\alpha$ normalises
the $R$-action. Substitution on all coefficient polynomials
therefore gives an action on evaluation vectors as in
Lemma~\ref{lem:finiteaction}.

On the free coordinates at a new length the linear part acts
on the homogeneous ambiguity just computed. The coboundary
space is the line of lowest vectors except on $V_0$, where
it is zero. Its quotient in the ambiguity space is the
parabolic cohomology of $\Gamma$. Formula \eqref{eq:twist}
gives \eqref{eq:trialpieces}. The remaining terms use only
shorter lengths. Ordering monomials lexicographically by
their numbers of factors of each length, starting with the
longest, gives the stated symmetric powers on the diagonal.
The empty monomial occurs once.
\end{proof}

\subsection{The size of the trace matrix}

Put $\mathcal A_*=\langle A_\sigma:\sigma\in G_\Q\rangle_{\Q_2}
\subset\operatorname{End}(V)$, where $G_\Q$ is the absolute
Galois group. Write $s_1(n)$ for the rank of the bilinear
form $(A,B)\mapsto\tr(AB)$ on $\mathcal A_*$. Each distinct
simple constituent contributes the square of its dimension to
this rank, regardless of its multiplicity in the space of
dimension $D_*$.

\begin{proposition}\label{prop:tracesize}
With $s_{2i}=\dim S_{2i}$ one has
\begin{equation}\label{eq:tracesizeone}
 \sum_{n\ge0}s_1(n)z^n=
 \left(1+\frac{2z}{(1-z)^2}\right)
       \prod_{i\ge6}
       \left(\frac{1+z^{i+1}}{(1-z^{i+1})^3}\right)^{s_{2i}}
                 -\frac{z+z^2+z^3}{1-z}.
\end{equation}
\end{proposition}
\begin{proof}
For $f\in S_{2i}$ the least half-weight at which its plane
occurs in \eqref{eq:trialpieces} is $c_f=i+1$. Indeed
$2i-2\le 2a-2b$ and $b\ge2$. Equality in both conditions
is attained by bracketing the letters of weights $4$ and
$2i-2$ and projecting to the highest summand. These
letters are distinct since $i\ge6$.

Over an algebraic closure use the product of special linear
groups in \eqref{eq:bigimage}, with a central parameter
$v$ such that $\chi=v^2$. This amounts to passing to a finite
central cover. On a plane of weight $m+2$ the determinant
of $H_f$ is $\chi^{-(m+1)}$. Thus its twist in
\eqref{eq:trialpieces} has character
$v^{2a-1}(x_f+x_f^{-1})$ on the torus of the cover.
Write $d_f$ for the highest weight at its special linear
factor and $c=\sum_f c_fd_f$. For each vector
$\boldsymbol d$ with $c\le n$ all central exponents have the form
\begin{equation}\label{eq:exponentrange}
    2c-\sum_f d_f+2q,\qquad
              0\le q\le\max(0,2(n-c)-1).
\end{equation}
The first occurs by taking $d_f$ copies of each first
plane and the highest constituent in its symmetric power.
Every constituent requires at least $d_f$ plane factors
for $f$, with an even number of extra ones. Increasing the total
half-weight of the required planes by $k$ adds $k$ to $q$. An
extra pair of half-weights $a,a'$ adds $a+a'-1$, and a Tate
factor of half-weight $a$ adds at most $2a-1$. This proves the
upper bound and the parity.

The singles supply all the allowed $q$ except $1,2,4$.
For odd $q\ge3$ take the single of half-weight $(q+1)/2$.
For even $q\ge6$ use the two singles of exponents $3,q-3$,
of total half-weight $(q+2)/2$. For $\boldsymbol d=0$
the three gaps persist. A higher coboundary has
$a+m/2\ge5$, since $a\ge4$ and $m\ge2$, and an extra pair of
planes has half-weight at least fourteen.

For $\boldsymbol d\ne0$ choose a required plane. It also occurs
at half-weights $c_f+1,c_f+2$ by bracketing a
weight-four letter with a letter of weight $2i$ or
$2i+2$, using one or two contractions. Replacing one
copy and taking the highest constituent therefore gives
$q=1,2$ as soon as the interval allows. For $q=4$
use the first replacement together with the single of
exponent three, increasing the half-weight by three. Hence all
exponents in \eqref{eq:exponentrange}
occur, with precisely the three exceptions for $\boldsymbol d=0$.

As in the proof of Corollary~\ref{cor:twoC}, the trace kernel
is the Jacobson radical. Over an algebraic closure the
semisimple image is a product of full matrix algebras, one
for each distinct simple constituent. Its dimension is
unchanged by extension of scalars. Hence each exponent in
\eqref{eq:exponentrange} contributes
$\prod_f(d_f+1)^2$ to $s_1(n)$. For a fixed $\boldsymbol d$ the
numbers of exponents before omissions are $1,2,4,6,\ldots$
as $n-c=0,1,2,3,\ldots$. Their series is $1+2z/(1-z)^2$.
Now use $\sum_{d\ge0}(d+1)^2x^d=(1+x)/(1-x)^3$
for each plane and subtract the gaps beginning at $n=1,2,3$,
respectively. This gives \eqref{eq:tracesizeone}.
\end{proof}

\subsection{Computing the coefficients by finite congruences}\label{sec:finiteminors}

At a fixed cutoff $n$, one set of finite matrices computes
$\rho_j$ for every list of polynomials. The construction requires
no choice of comparison point, basis of Hodge classes or
generators of a dyadic Galois group. Include all
group generators in constructing $V$, even though the final
polynomials are evaluated only at $S$.

Use the monomial basis in Lemma~\ref{lem:trialspace}, starting
with $1$, and let $e$ be the first vector in the dual basis.
Write $P_{\mathcal I}$ for the rows on $V$ of the polynomials
of the list, clearing denominators. Take a common power of two
$h$ such that the matrices $T_\sigma=hA_\sigma$ are integral at
two. We construct the reductions at each precision below. For now
work over $\Z/2^m\Z$. Let
$\mathcal T_m$ be the finite set of reductions of the
$T_\sigma$. We use the dimension $s_1(n)$ from
\eqref{eq:tracesizeone}.

For each tuple $T_1,\ldots,T_{s_1(n)}$ in $\mathcal T_m$ compute
\begin{equation*}
  H=(\tr(T_iT_k))_{i,k},\qquad
  L(b)=\sum_{i=1}^{s_1(n)}(\operatorname{adj}(H)b)_i T_i .
\end{equation*}
Use only tuples for which $\det H\ne0\bmod 2^m$. We never divide
by this determinant. With $\one$ the column
of $s_1(n)$ ones put
\begin{equation}\label{eq:trialadj}
  w=L(h\one)^{D_*}e,\qquad
  N(T)=(\det H)T-L\big((\tr(T_iT))_i\big).
\end{equation}
For this tuple form the following columns as the $T,T'_i$
vary independently over $\mathcal T_m$.
\begin{equation}\label{eq:trialcolumns}
 \begin{cases}
 P_{\mathcal I}T w & j=0,\\
 P_{\mathcal I}N(T'_1)\cdots N(T'_j)w & j\ge1 .
 \end{cases}
\end{equation}
Let $u_{j,m}(\mathcal I)$ be the largest size of a minor nonzero
modulo $2^m$ obtained for any one tuple. Use zero if there is
no such positive size, and put $u_{j,0}=0$. Define
\begin{equation}\label{eq:fullrho}
 \rho_j(\mathcal I)=\sum_{m\ge1}
       \big(u_{j,m}(\mathcal I)-u_{j,m-1}(\mathcal I)\big).
\end{equation}
Every summand is a nonnegative integer since the matrices lift.
Only finitely many are nonzero since $u_{j,m}\le|\mathcal I|$.
Once the determinant is nonzero, we can keep the same tuple and
choose compatible lifts at higher precisions. The proof below
shows that this gives the same sum.

\begin{proposition}\label{prop:fullrho}
For the functions represented by the list $\mathcal I$,
$\rho_j(\mathcal I)$ is their rank modulo $C_{j-1}$, with
$C_{-1}=0$. In particular, if the list consists of all
words of weight $2n$ and length $r$, the coefficient of
$z^ny^rt^j$ for the exact spans is
\begin{equation}\label{eq:rawfull}
                    \rho_j(\mathcal I)-\rho_{j+1}(\mathcal I).
\end{equation}
The same rule on $\mathcal B_{2n,r}$ gives the cumulative
spans. For $Q$ subtract the result on the union
$\mathcal B^-_{2n,r}$.
\end{proposition}
\begin{proof}
First use the lifted matrices in characteristic zero.
Let $J$ be the radical of $\mathcal A_*$ and let $B$ be the
span in $V$ of the comparison orbit after scalar extension.
This orbit lies in $\mathcal X_n^*$ by \eqref{eq:full}. It
has all the prescribed tangent coefficients. By
Lemma~\ref{lem:origin}, $B$ is
generated by the evaluation at the Levi-fixed origin.
The unit occurs once in Lemma~\ref{lem:trialspace}. In fact
the nonconstant Tate factors have positive exponent and
the plane factors have positive central exponent $2a-1$.
Thus the kernel of evaluation on the constant polynomial
has no trivial constituent. It follows also that $B$ is the
least invariant subspace mapping onto the unit. Indeed every
such space contains a Levi-fixed lift by complete reducibility,
and this lift is unique.

The trace kernel on $\mathcal A_*$ is $J$. A nonsingular
tuple exists by \eqref{eq:tracesizeone} since the matrices span
the algebra. For every such tuple its images are a basis
modulo $J$. Cramer's rule shows that the $N(T)$ span $J$.
In the semisimple quotient $L(h\one)$ is $\det H$ times
the projector onto the unit. Indeed the trace of that
projector times $T_i$ is $h$, as the unit occurs once.
Consequently $L(h\one)^{D_*}$ kills the kernel of the
constant coordinate, by a composition series. In computing
$w$ one may replace $e$ by the normalised Levi-fixed vector
in $B$. Thus $w\in B$ and its constant coordinate is
$(\det H)^{D_*}$. Minimality gives $\mathcal A_* w=B$.
For $j\ge1$ one has $J^jB=J^jw$ since $J^j$ is a right
ideal. These equalities give the two cases in
\eqref{eq:trialcolumns}.

The ideal $J$ is generated by the differences $u-1$ for
$u$ in the unipotent radical of the arithmetic group, by
the argument for \eqref{eq:jac}. The induced ideal on $B$
has the same description. The annihilator of $J^jB$ is
therefore $C_{j-1}$ on its dual when $j>0$, with the
same equality for $j=0$ by the convention on $C_{-1}$. Applying \eqref{eq:origin}
and the comparison and descent of
Theorem~\ref{thm:fields} and Corollary~\ref{cor:twoC} identifies the rank of
$P_{\mathcal I}J^jB$ with the asserted numerical rank.
Products in a list can first be expanded by shuffle.
For rational polynomials in signed coordinates one uses
the common rational Betti presentation, or extends scalars
before computing the ranks.

Every nonzero minor in the congruence test lifts to a
nonzero minor in characteristic zero. Conversely choose
one nonsingular lifted tuple and a nonzero minor of the
required size in \eqref{eq:trialcolumns}. Both determinants
are detected at some finite precision. This proves
\eqref{eq:fullrho} and \eqref{eq:rawfull}. The subtraction
for a subspace uses its intersection filtration. The
denominator for $Q$ is the span of the union, so that
the intersection of the two smaller rectangles is counted
with its actual dimension.
\end{proof}

\subsection{Constructing the finite sets and stopping the sum}\label{sec:stopfull}

By Lemma~\ref{lem:trialspace}, we can construct the matrices in
\eqref{eq:trialadj} by interpolating at rational points of
$\mathcal X_n^*$. Take an
independent set of $D_*$ evaluation vectors from the
grid $0,\ldots,n$ in every affine coordinate. The grid
suffices by the one-variable root bound in succession.
At these points the trial homomorphisms are rational
matrices in a faithful truncated tensor realisation,
including the reductive factor. A stable
dyadic lattice for each is obtained by starting with a
basis lattice and adding its translates by the generators
and their inverses up to equality. This stops by compactness,
as in \S\ref{sec:inject}.

In these lattices all loop matrices are integral. The
remaining operations in \eqref{eq:twoaction} are fixed
polynomials with rational coefficients in the loop entries
and in $\chi,\chi^{-1}$, followed by the fixed inverse
interpolation matrix. In particular one may use the
tensor representation by multiplication on truncated
tensors, reading off the group-like element from the
image of the empty tensor. The character is a dyadic unit.
Clearing the denominators at two in these polynomials
gives $h$ and a sufficient precision for the loop matrices
and the character. This calculation is uniform in $\sigma$.

At each precision we can use a finite characteristic quotient of
the full geometric fundamental group.
Take the intersection of the kernels of all homomorphisms of
$\Gamma$ to groups of order at most $M$. Choose $M$ at
least the orders of the finite target groups of the lattice
reductions and of the permutation group on the cosets of a
torsion-free congruence cover normal in $\Gamma$. The
quotient is found by finite multiplication tables and the
presentation. It has characteristic kernel in the profinite
group by the same description. Its regular cover factors
through the indicated congruence cover.

One computes the action on this quotient by the finite-cover
procedure of \S\ref{sec:raw}. Indeed on the coarse modular line
remove also the two elliptic points. Impose on their
small loops the relations of orders two and three. These
are precisely the orbifold relations, since the local
coarse map is $u\mapsto u^d$ at a point of order $d$.
Find the regular cover by enumerating finite covers of
the punctured line over algebraic numbers and checking
the permutations of the marked loops. Existence follows
by Riemann existence and algebraic base change. The
marking can be calculated by lifting paths for $S,T$ on
a common refinement with the Legendre cover, using the
unit tangent at infinity for the branches.

Take a common normal number field for the equations,
the separating Puiseux coefficients, the conjugate covers
and the required roots of unity. For each automorphism of
this field, transport a loop permutation by the inverse
on the initial branches, the loop permutation on the
conjugate cover, and the automorphism on the final branches.
The regular action identifies this permutation with an element
of the finite quotient. This gives the required based action
on every generator. Use the inverse automorphism for the
argument of \eqref{eq:twoaction}. Its companion cyclotomic
factor is computed on the roots of unity with the convention
of that equation. All automorphisms lift to $G_\Q$, and the
construction records both actions in the same field.
Evaluation and interpolation now give exactly $\mathcal T_m$.

To decide when the dyadic precision suffices, compute upper
bounds in parallel with the congruences. Form $E$ and $\ell_I^*$ as
in \eqref{eq:fourambient} and
Proposition~\ref{prop:exterior}, using shuffle, functional
equations and cocycle relations, Rogers--Zudilin and dual
Brunault--Zudilin. Enumerate rational flags of subobjects
\begin{equation}\label{eq:upperflag}
 E\supset D_0\supset D_1\supset\cdots\supset D_j,\qquad
 \pi(D_0)=\Q(0),\qquad D_i/D_{i+1}\ \text{semisimple}.
\end{equation}
Equalities and zero subobjects are allowed. Each flag gives
the upper bound
\begin{equation*}
       \rho_j(\mathcal I)\le
               \rk_\Q\big(\ell_I^*|_{D_j}\big)_{I\in\mathcal I}.
\end{equation*}
Indeed $D_0$ contains the least subobject $D$ and each
successive quotient is killed by the Lie radical. Hence
$D_j$ contains $D^{(j)}$ of Corollary~\ref{cor:fourfiltered}.
Conversely the flag of the $D^{(i)}$ attains the bound.
One can check \eqref{eq:upperflag} by Lemma~\ref{lem:decision},
testing stability and the action of the Lie radical.
Equivalently, to certify a flag one may give a decomposition
of each quotient into pure subobjects. Rational preimages
of the summands are checked by the exterior test
\eqref{eq:exterior} without the requirement on $\pi$, and
purity on the quotient is read on $W$. This uses only the
vanishing tests for fixed comparison minors in
\S\ref{sec:effective}.

Stop as soon as a minor and an upper flag give the same
integer, allowing the empty minor. Proposition~\ref{prop:fullrho}
and the flag attaining the bound ensure that the two searches
eventually give the same rank. Simultaneous searches suffice
for all lists in a coefficient of \eqref{eq:fullanswer}.
Constancy of $u_{j,m}$ over a finite range of precisions does not
certify the rank.

\subsection{Proof of the Hilbert series}

\begin{proof}[Proof of Theorem~\ref{thm:fullseries}]
For $M$ of indices $(a,b,c)$ write $U_M$ for the span of
$\mathcal I_M$. Put $h(M)=-\infty$ if $M\in U_M$, where
membership refers to its value. Otherwise put
\begin{equation*}
 h(M)=\min\{j:M\in U_M+C_j\M_{2a,b}\}.
\end{equation*}
Then $0\le h(M)\le c$ in the second case by
Lemma~\ref{lem:fullgen}. For $j\ge0$ the addition of the
column of $M$ raises $\rho_j$ by one precisely when
$h(M)\ge j$. This follows by taking the image modulo
$C_{j-1}$ in Proposition~\ref{prop:fullrho}. Thus
\eqref{eq:idealtest} says exactly that $h(M)\le c-d$.

For any two monomials $M,N$, multiplication of a term
earlier than $M$ by $N$ gives a term earlier than $MN$,
and likewise with the factors interchanged. This holds for
both parts of the definition of $\mathcal I_M$. Multiplying
representatives of the two minimum degrees and using shuffle
therefore gives
\begin{equation*}
                      h(MN)\le h(M)+h(N),
\end{equation*}
with the usual convention for $-\infty$. In particular
$I_d I_e\subset I_{d+e}$ and $I_0$ consists of all monomials.
This proves the ideal assertions.

At each $(a,b)$ start with the smaller rectangles and add
one monomial at a time. By Lemma~\ref{lem:fullgen} this ends
at the full rectangle. The successive quotients carry the
induced filtration and contribute $t^{h(M)}$ for each finite
$h(M)$ and zero otherwise. This proves \eqref{eq:fullpositive}.
By inclusion and exclusion on divisibility the series of
monomials outside $I_d$, counted with their original degrees $c$, is
$G_1 K_d$. Subtracting two consecutive such series counts
$I_d\setminus I_{d+1}$. Here $h(M)=c(M)-d$, giving
\eqref{eq:fullanswer}. Since $c(M)\le b(M)\le a(M)/2$, for
$d>n/2$ only the intersection ideal remains through $z^n$.
This proves the truncation and the assertion at $t=1$.
\end{proof}

\begin{corollary}\label{cor:seriescuts}
Three parts of the series require no congruence tests.
\begin{align*}
 H_1(z,y,t)&\equiv1+yt A(z)+y^2\big(t^2A(z)^2+2t B(z)\big)
                                      \pmod{y^3},\\
 \sum_{n,r}\dim_F\gr_r^C Q_{2n,r}\,z^ny^rt^r
      &=\frac1{1-yt A(z)},\\
 [t]H_1(z,y,t)&=y A(z)+2y^2 B(z).
\end{align*}
\end{corollary}
\begin{proof}
In length two the all-one words and the corrected doubles
give the two terms by Theorem~\ref{thm:dimexact}. At every
length the ordered all-one words give the entire top symbol
by \eqref{eq:all1top} and Theorem~\ref{thm:inj}. The last
equality follows from Theorem~\ref{thm:c1}.
\end{proof}

\subsection{Holding the differences of indices fixed}
\label{sec:fixedgap}

For fixed differences of indices we can use a single comparison
calculation in bounded length and then iterate rational
substitutions. Put
\begin{equation*}
 e=n-r,\qquad h=r-j,\qquad M=2(e+h),\qquad t_0=h+1 .
\end{equation*}
Here $t_0$ is a length cutoff. The variable $t$ continues to
mark coradical degree. A nonzero coefficient requires
$2r\le n$ and hence $r\le e$. We shall compute all the
coefficients with given $e,h$ in one arithmetic system.

Use the finite relative group $\mathcal G_{M,t_0}$ retaining
total polynomial degree at most $M$ and radical length at
most $t_0$. Use all the generators of \eqref{eq:abrel},
including parabolic generators. A rational model is obtained
by taking rational representatives in degree one, then
solving the presentation equations one length at a time in
the free Lie algebra, without a cusp constraint. Existence
follows from $H^2=0$ as in Lemma~\ref{lem:trialspace}.
In degree one choose the Eisenstein representatives with
the prescribed tangent and the parabolic cochains zero at
$T$. This gives a dense homomorphism $q$ from $\Gamma$.
Indeed it induces the prescribed isomorphism on the
abelianisation of the radical, hence on successive Lie
quotients by freeness. The two cutoffs are intrinsic.
After aligning the reductive lifts, an equivariant
substitution for $V_m$ has total polynomial
degree at least $m$. An inner conjugation can only add
letters. In particular the arithmetic action preserves
these quotients.

\begin{lemma}\label{lem:shortarithmetic}
By the method of \S\ref{sec:effective}, the following
finite data can be computed over the algebraic numbers.
Both the infinitesimal action and the homomorphism can be
chosen over $\Q$.
\begin{enumerate}
\item The image of the Lie algebra of the arithmetic
unipotent radical on $\mathcal G_{M,t_0}$, in the form of
a list of substitutions
\begin{equation}\label{eq:shortDA}
     \diff(g,A)=(g,(B|g)A-AB+\delta A).
\end{equation}
Here the second component denotes the infinitesimal
change in a series with reductive part $g$. The Lie
element $B$ has positive length. The $R$-equivariant
derivation $\delta$ replaces each radical generator by
terms of length at least two.
\item A homomorphism $\psi$ in the projection of the
comparison orbit to total polynomial degree at most $M$
and length at most $t_0$, given on the group generators.
It is enough also to use an algebraic point of this orbit.
\end{enumerate}
Neither computation depends on $r$ once $e,h$ are fixed.
\end{lemma}
\begin{proof}
For the first assertion we reconstruct the action by linear
algebra. Let $\Lambda$ be the image of $\Gamma(2)$ in $\Gamma$,
so that $T^2\in\Lambda$. Work first on
a larger free relative quotient, in a faithful rational
tensor representation. One can project this model to the
smaller one. For a desired length $l$ and total degree $m$
one enlargement in Lemma~\ref{lem:inertia} can be taken
of length $l+1$ and total degree $(l+1)D_l$, with
$D_0=m$ and $D_{i+1}$ even and greater than $lD_i$.
Use two successive enlargements. That lemma applies to the
free radical here with all multiplicities, since one can
append a single Eisenstein letter of the required large
degree with nonzero highest coefficient in $\log q(T^2)$.
Take projections first to the individual degrees in that
lemma. Its ordered tensor argument then applies to each
chosen set of multiplicities.

On the level cover transport the base point to an ordinary
algebraic point $o$. On this subgroup the rational local
system of $q$ is a succession of extensions of summands
of tensor constructions on the elliptic system. Apply the
Betti construction in the proof of Lemma~\ref{lem:ordinary}. Thus
in the topological path frame we have fixed maps $i,\pi$
and ordinary monodromy matrices $R_\gamma$ of an ambient
geometric system with
\begin{equation*}
                     q(\gamma)=\pi R_\gamma i .
\end{equation*}
The maps are rational Betti lifts and projections. Indeed
the relative cohomology construction of that lemma can
be made on rational local systems, lifting the successive
rational extension classes and taking the indicated
subquotients. The matrices can also be found by enumerating
such finite constructions and rational subquotient data
and testing the equalities of representations on generators.
Use the joint ambient systems, including the elliptic
fibre and the Tate character. If the open has been shrunk,
choose lifts of the loops to this open.

Compute the Lie radical of the common ordinary group by
Lemma~\ref{lem:decision}. For a member $X$ of this radical
the ordinary variation of $q(\gamma)$ is
\begin{equation*}
                       V_\gamma=\pi[X,R_\gamma]i .
\end{equation*}
To justify the calculation, for an arithmetic element the
conjugation on the ambient Betti matrices is evaluation
on the transformed profinite loop. The subquotient
identity on loops holds also on profinite loops by
continuity. Hence the identity holds on the joint
algebraic closure of the actions on the ambient systems,
the finite relative quotient and the change of base point,
as in \eqref{eq:precompose}. Its projection to the
ordinary system is the common comparison group by the
qualitative comparison used in Theorem~\ref{thm:arithlower}.
Its projection to the arithmetic action on the relative
quotient is onto after passing to identity components.
Both projections are onto on Lie radicals. In particular
no Galois equivariance of $i,\pi$ is needed.

Returning to the tangent gives a variation
$V_\gamma+[b_0,q(\gamma)]$ on $\Lambda$, for one unknown
$b_0$ in the relative Lie radical. The reductive change is
zero since both pure fibres are fixed. Solve the linear
equation
\begin{equation*}
                 V_{T^2}+[b_0,q(T^2)]=0 .
\end{equation*}
A solution exists by the joint action, and the difference
of any two centralises the logarithm of inertia. The first
enlargement therefore removes the ambiguity on the
intermediate quotient. For each remaining generator $g$
of $\Gamma$ differentiate
\begin{equation*}
             q(g)^{-1}q(T^2)q(g)=q(g^{-1}T^2 g).
\end{equation*}
The right side is now known. The unknown left logarithmic
variation of $q(g)$ is in the radical, and its ambiguity
again centralises inertia. The second enlargement determines
it on $\mathcal G_{M,t_0}$. This step is needed even when
$g$ has finite order.

Finally an infinitesimal change on a reductive lift is
inner by reductivity. On
subtracting this change the action is equivariant and
is trivial on the abelianisation by purity and the
Eisenstein splitting. Thus one obtains \eqref{eq:shortDA}
by linear equations on $q(g)$ for the finite presentation.
Existence was just shown, and the action is unique by
density. Different invariant choices of $B$ in a
decomposition give the same infinitesimal operator.
Varying $X$ over a rational basis gives exactly the
required image by the two surjections on radicals.

For $\psi$ use all required generator coefficients in
the ordinary presentation of \S\ref{sec:analyticrank}.
In \eqref{eq:fourambient} take a rational Levi-fixed lift
of the unit for this common system, as in
\eqref{eq:matchedorbit}. Its evaluation gives the required
point by \eqref{eq:F0orbit} and \eqref{eq:full}.
Alternatively take an algebraic sample of
\eqref{eq:torsor}. The homomorphism on the relative group
is determined by the generator values by density.
It can be recovered by solving for a conjugator on the
reductive lift and for the equivariant images of the
free generators after this conjugation. These are finite
polynomial equations. For a rational choice of values the
resulting map is rational by uniqueness. The chosen
projection lifts to the full comparison orbit in every
larger truncation by surjectivity of the joint action.
\end{proof}

Inertia determines the remaining substitution on the Eisenstein
generators without a calculation of the action at the next
length. Write $N=Y\partial_X$ and put $t_0=h+1$.
In the logarithm of $q(T)$ write
\begin{equation*}
     \log q(T)=(N,\tau_1+\tau_2+\cdots),\qquad
     \tau_1=\sum_k c_ke_kX^{k-2}.
\end{equation*}
The sum is over the retained weights. Write $B_s$ for the length-$s$ part of $B$
and $\delta_s$ for the substitution increasing length by $s$.
The action through length $t_0$ gives $B_s$ for $s\le t_0$
and $\delta_s$ for $s<t_0$. Recover $\delta_{t_0}$ on the
Eisenstein generators by the congruence
\begin{equation}\label{eq:recoverfinal}
 \delta_{t_0}\tau_1\equiv
      -\sum_{s=1}^{t_0}[B_s,\tau_{t_0+1-s}]
      -\sum_{s=1}^{t_0-1}\delta_s\tau_{t_0+1-s}
             \pmod{\im N}.
\end{equation}
All terms are in the free Lie component of length $t_0+1$
through polynomial degree $M$.

Indeed the Lie radical fixes inertia. The variation of
its logarithm is $N B+[B,\tau]+\delta\tau$. In length
$t_0+1$ the only unknown inner contribution is $N B_{t_0+1}$,
which disappears in the congruence. In each irreducible
$V_m$ the quotient by $\im N$ retains the
highest monomial. There is at most one Eisenstein source
of this type and its coefficient in $\tau_1$ is nonzero.
An equivariant map on this source is determined by the
highest coefficients in all target copies. This proves
the reconstruction. One may choose
$B$ with zero invariant component throughout. A change
by an invariant $B_{t_0}$ is compensated in
\eqref{eq:recoverfinal} by the opposite inner derivation.
In particular $t_0=1$ recovers the leading substitution
of \eqref{eq:delta}.

We can also compute this projection without decomposing the
representation into irreducibles.
Set $E=X\partial_Y$, acting by the sum over the slots, as
does $N$. Let $v$ be the component of the right side of
\eqref{eq:recoverfinal} of torus weight $m=k-2\ge2$. Then
\begin{equation*}
 \Pi_m v=\sum_{a\ge0}
       \frac{(-1)^a(m+1)!}{a!(m+a+1)!}N^a E^a v,\qquad
 \delta_{t_0}(e_kX^{m-j}Y^j)
       =\frac{(m-j)!\,N^j\Pi_m v}{m!\,c_k}
                   \quad(0\le j\le m).
\end{equation*}
The first sum terminates by nilpotence. It is congruent to
$v$ modulo $\im N$ and is killed by $E$, since
\begin{equation*}
 E N^a E^a v=N^a E^{a+1}v+a(m+a+1)N^{a-1}E^a v
                  \qquad(a\ge1).
\end{equation*}
Thus it is the unique highest vector in this congruence
class. Applying $N^j$ gives the formula in every slot.

Let $\mathcal E$ be the list of
operators of Lemma~\ref{lem:shortarithmetic}. For a
coordinate list $\mathcal I$ in the rectangle
$(2(r+e),r)$ define $L_i(\mathcal I)$ by the rows
\begin{equation}\label{eq:diagsub}
 \left(\frac{1}{\lambda(I)}
       [I]\,\psi\big(\diff_1\cdots\diff_b(q(S))\big)
                                                \right)_{I\in\mathcal I},
 \qquad i\le b\le r,\qquad \diff_1,\ldots,\diff_b\in\mathcal E .
\end{equation}
Keep the empty product when $i=0$. The brackets extract
coefficients after removing the common reductive factor.
The substitutions are made on words through output length
$r$ in the free tensor algebra, using the short formulas
on each letter and \eqref{eq:recoverfinal}. The uncomputed
$\delta_{t_0}$ on parabolic generators can be set to zero.
Products of many short substitutions are retained.

\begin{theorem}\label{thm:diagsub}
For fixed $e,h\ge0$ and every $h\le r\le e$ put $j=r-h$.
In \eqref{eq:rawfull} and in its cumulative and quotient
versions one may use
\begin{equation*}
               \rho_i(\mathcal I)=\rk L_i(\mathcal I)
                        \qquad(i=j,j+1).
\end{equation*}
Thus all the coefficients $[z^{r+e}y^rt^{r-h}]H_1$
use one finite set of arithmetic data through length $h+1$.
The intervening word calculations have no further arithmetic input.
\end{theorem}
\begin{proof}
In the full system the assertion follows from the
augmentation ideal argument of Theorem~\ref{thm:short},
using \eqref{eq:origin} and \eqref{eq:full}. A lift of
$\psi$ gives an evaluation point on the same transitive
unipotent orbit, hence generates the same cyclic module.
Products of at least $i$ derivatives on that point span
$J^iB$ in the notation of Proposition~\ref{prop:fullrho}.

Only columns of length at least $j$ can contribute, so
their total polynomial degree is at most
$2(r+e)-2j=M$. Each differentiation raises the radical
length by at least one. In a row with $b$ derivatives the
initial series is needed through length $r-b\le h$,
and each single increase is at most $r-b+1\le h+1$
when $b>0$. An increase of $h+1$ requires $b=j$, an initial term
of length zero and every other increase equal to one.
Starting with a reductive input, the leading operations
use only Eisenstein letters, by Theorem~\ref{thm:corad}
and the argument of Theorem~\ref{thm:inj}. Thus this increase requires
only $B_{h+1}$ and \eqref{eq:recoverfinal} on Eisenstein
generators. All smaller increases are given directly.
After these operations there are at least $b$
radical factors. Hence each individual image under $\psi$
is needed at most through length $r-b+1\le h+1$.
A term of greater polynomial degree cannot contribute at
any stage. These inequalities also show that the answer
is independent of the extensions of the short operators
to greater lengths. Every required short operator lifts,
by surjectivity on Lie radicals. This proves both rank
equalities.
\end{proof}

\subsection{Removing the shorter words before computing the ranks}
\label{sec:shorterfirst}

For $Q$, the common shorter words can be eliminated before
computing either rank.
For $P_i$ below use \eqref{eq:diagsub} with $h=r-i$.
In this common system choose the basis
$\mathcal E$ as follows. First choose lifts $D_m$ dual to
the retained singles $x_m$, with $D_m x_k=\one_{m=k}$.
Complete by a basis of the kernel of the action on all
these singles. This is possible by the independent single directions
in the proof of Theorem~\ref{thm:inj}.
Use one common basis for the two cutoffs in the next formula.

For $0\le i<r$ and $k=n,n-1$ form $P_i(k)$ by the following
deletions in \eqref{eq:diagsub}.
\begin{enumerate}
\item At lengths $i+1,\ldots,r-1$ keep all columns through
half-weight $n$. At length $r$ keep the columns through
half-weight $k$.
\item Among the rows of order $i$ delete just the tuples
$(D_{m_1},\ldots,D_{m_i})$ with $m_1+\cdots+m_i\le 2n$.
This deletes the order-zero row if $i=0$. Keep all rows
of greater order.
\end{enumerate}
In particular the row bound uses $n$ also for $P_i(n-1)$.
Set
\begin{equation*}
 b_i(n,r)=\rk P_i(n)-\rk P_i(n-1)\qquad(0\le i<r).
\end{equation*}
Put $b_r(n,r)=\binom{n-r-1}{r-1}$ and $b_{r+1}(n,r)=0$.
Take $r\ge1$ and $n\ge2r$.

\begin{corollary}\label{cor:shorterfirst}
The full polynomial in coradical degree is
\begin{equation}\label{eq:coradP}
 [z^ny^r]H_1(z,y,t)
        =\sum_{i=0}^r\big(b_i(n,r)-b_{i+1}(n,r)\big)t^i .
\end{equation}
For $P_i$ the homomorphism $\psi$ is needed only through
length $r-i$. In particular the coefficient at $t^{r-1}$
uses the arithmetic Lie action through length two and
requires no choice of a comparison point.
\end{corollary}
\begin{proof}
Both the numerator list and its denominator sublist contain
all words through length $i$ and half-weight $n$. On these words the deleted
rows give the full rank of the order-$i$ tests. They have
a diagonal invertible minor on all-one columns. Every other
row vanishes there. For the kernel derivatives this follows
because the leading operators on Eisenstein inputs, including
the empty input, depend only on the singles. For a tuple of
excessive total weight it follows from the weight increases
in the symbol formula. This gives a common invertible block
and a zero block below it. Removing the common block leaves
precisely the two matrices in the difference defining $b_i$.
The largest order is the highest symbol already computed.
Thus $b_i$ counts the quotient modulo $C_{i-1}$, proving
\eqref{eq:coradP}.

In fact for each retained row the output before $\psi$
starts in length at least $i+1$ through polynomial degree
$2(n-i)$. For the order-$i$ rows the only possible shorter
output is obtained from the empty input by leading
operators. It is purely Eisenstein and vanishes within
the polynomial cutoff by the preceding argument. Thus
only images through length $r-i$ under $\psi$ are needed.
Its map on the radical in length one is the fixed projection
$\pr_E$ by \eqref{eq:origin}. This proves the last assertion.
\end{proof}

Suppose $i=r-1$ and $r\ge2$. Let $z_*$ be the length-one
component of the universal cochain at $S$, including all
parabolic components.
Write $R_X^{[s]}$ for the part of \eqref{eq:shortDA}
increasing length by $s$, including both cusp terms.
Take the following tensors as rows and read the indicated
length-$r$ columns, dividing by their $\lambda(I)$.
\begin{align}
 &\pr_E R_{X_1}^{[1]}\cdots R_{X_r}^{[1]}(1),
                                                    \notag\\
 &\pr_E\left(
 R_{X_1}^{[1]}\cdots R_{X_{r-1}}^{[1]}(z_*)
 +\sum_{a=1}^{r-1}
 R_{X_1}^{[1]}\cdots R_{X_{a-1}}^{[1]} R_{X_a}^{[2]}
 R_{X_{a+1}}^{[1]}\cdots R_{X_{r-1}}^{[1]}(1)
 \right).                                       \label{eq:tworows}
\end{align}
In the first row of \eqref{eq:tworows} it suffices to take
$X_i=D_{m_i}$. In the second row use the retained tuples. With
$r-1$ derivatives there are only two ways to reach length $r$.
Either we start with $z_*$ and increase the length by one at each
step, or we start with the unit and increase it by two at exactly
one step. The latter increase acts on an Eisenstein tensor and
uses $B_2$ and \eqref{eq:recoverfinal}. Thus we need no action on
universal cochains of length three.

We can compute these rows without listing all ordered tuples.
At step $b\le i$ keep the span of the current tensors separately
for each total $m_1+\cdots+m_b\le2n$ of the singles already used.
Keep one further span for all larger totals and for tuples
containing a kernel operator. Apply every operator to a basis
in each span and distribute the images by the new total. At
step $i$ only the further span is used for the order-$i$ rows,
but all spans are merged for continuing to the higher orders.
At any step $b$ terms of length greater than
$r-\max(0,i-b)$ can be discarded. A term of modular weight
greater than $2n-2\max(0,i-b)$ can be discarded as well,
since each operation increases length by at least one without
decreasing total polynomial degree. Projection by $\psi$
does not decrease either index. These operations give exactly
the same row spans by linearity and induction on $b$.

\subsection{A finite numerator for a whole weight interval}
\label{sec:reesfull}

Given the rational infinitesimal action, we can compute all
coefficients of \eqref{eq:Hfull} through $z^N$ from one
homogeneous ideal. The construction also applies to the quotient
by products.

Use one common system through weight $2N$ and length $N$.
Let $X_1,\ldots,X_m$ be an ordered basis of the Lie algebra
of its unipotent radical adapted to the lower central series.
Put $d_i=\max\{j:X_i\in\mathfrak n_j\}$ with the convention of
\S\ref{sec:PBW}. Use a Levi-fixed point $w$ of the orbit.
For each nonempty signed word $I$ of half-weight $a_I\le N$
and length $b_I$, let $f_I$ be the polynomial
\begin{equation}\label{eq:reeval}
 f_I(q)=\ell_I^*
   \big(\exp(q_1X_1)\cdots\exp(q_mX_m)w\big),
            \qquad \deg q_i=d_i .
\end{equation}
Here the functional includes the factor $1/\lambda(I)$.
These polynomials can be obtained from the finite system of
\S\ref{sec:effective}, or by Lemma~\ref{lem:shortarithmetic}
with $e=0,h=N$. In the latter case evaluate the substitution
on $q(S)$ before applying $\psi$ as in \eqref{eq:diagsub}. Scalar
extension to an algebraically
closed field $K$ of characteristic zero containing the
coefficients is harmless.

For a polynomial $f$ of weighted degree at most $j$ put
\begin{equation*}
       [f]_j=T^j f(q_1/T^{d_1},\ldots,q_m/T^{d_m}).
\end{equation*}
Use independent variables $A,B,T$ of degrees
$(1,0,0),(0,1,0),(0,0,1)$, respectively. The $q_i$ have
degrees $(0,0,d_i)$. Here $T$ is a homogenising variable.
In $P=K[A,B,T,q_1,\ldots,q_m]$ form the algebras
\begin{align}
 \mathcal R_0&=K[A,B,T,F_I:I],&
 F_I&=A^{a_I}B^{b_I}[f_I]_{b_I},\notag\\
 \mathcal R_{i+1}&=K\big[\mathcal R_i,\
              g/T:\ g\in\mathcal R_i\cap TP\big].
                                                     \label{eq:resaturate}
\end{align}
Only $N$ steps are used. For an ideal $L$ write
$(L:T^\infty)=\{f:T^k f\in L\text{ for some }k\ge0\}$.

\begin{theorem}\label{thm:reesfull}
In $\mathcal R_N$ put
\begin{equation}\label{eq:respecial}
       J=\big((A,B):T^\infty\big),\qquad
       \mathcal H_N=\mathcal R_N/(J+(T)).
\end{equation}
Through half-weight $N$ and length $N$ its graded pieces
are canonically the coradical graded pieces of $Q$ after
scalar extension. To obtain the corresponding pieces of
$Q^{\rm ind}$ in positive degrees replace $(A,B)$ inside
the saturation by $(A,B)+(F_I:I)^2$.

More explicitly, present $\mathcal H_N$ by homogeneous
generators of nonzero multidegrees $\boldsymbol a_i$ and
take the minimal monomial generators $\mathcal D_N$ of the
initial ideal of the relations, for any term order. With
$\boldsymbol z=(z,y,t)$ one has
\begin{equation}\label{eq:refinite}
 H_1(z,y,t)\equiv
 \frac{\displaystyle\sum_{U\subseteq\mathcal D_N}
     (-1)^{|U|}\boldsymbol z^{\deg\operatorname{lcm}(U)}}
      {\displaystyle\prod_i(1-\boldsymbol z^{\boldsymbol a_i})}
                               \pmod{(z^{N+1},y^{N+1})}.
\end{equation}
One may discard terms with $2r>n$ on the right. No tests on
an increasing sequence of weight cutoffs are needed for
this truncation.
\end{theorem}

\begin{proof}
The map sending a value to \eqref{eq:reeval} is injective
on the common span by the arithmetic comparison. It respects
products within the cutoffs, since each evaluation point
satisfies shuffle. It identifies $C_j$ with weighted degree
at most $j$. Indeed the coefficient of a monomial in $q$ is
the corresponding ordered derivative divided by the product
of factorials. By the Poincar\'e--Birkhoff--Witt argument of
Theorem~\ref{thm:PBW} the ordered products of weight at least
$j+1$ span the $(j+1)$st power of the augmentation ideal.
Using the whole Lie algebra in \eqref{eq:reeval} allows
redundant variables and entails no choice of a basis of
the quotient by the stabiliser.

In bidegree $(a,b)$ with $a,b\le N$ the coefficients of
$\mathcal R_0[T^{-1}]$ at $T=1$ are exactly the span
$\M_{2a,b}$ in polynomial coordinates. In fact the powers
of $A,B$ allow the two bounds independently, and products
are sums of words by shuffle. It follows by homogeneity that
\begin{equation}\label{eq:repart}
 \big(\mathcal R_0[T^{-1}]\cap P\big)_{a,b,j}
       =\{A^aB^b[f]_j:\ f\in C_j\M_{2a,b}\}.
\end{equation}
Every $\mathcal R_i$ is contained in this intersection.
Conversely multiply the right side of \eqref{eq:repart}
by $T^{\max(0,b-j)}$. The result belongs to $\mathcal R_0$
since each word used for $f$ has length at most $b$.
At most $b$ divisions in \eqref{eq:resaturate} recover
the required element. This proves \eqref{eq:repart} for
$\mathcal R_N$ in the whole range.

After inverting $T$ the ideal $(A,B)$ in bidegree $(a,b)$
represents the sum of the two smaller rectangles.
Contracting it before setting $T=0$ therefore gives the
intersection of this sum with $C_j\M_{2a,b}$. This step
allows a cancellation between the two smaller rectangles
to lower the degree. The subspace $T\mathcal R_N$ in degree
$j$ represents $C_{j-1}$. Quotienting by their sum gives
exactly $\gr_j^C Q_{2a,b}$, including the unit at $(0,0,0)$.
Inverting $T$ likewise identifies products of two positive
bidegrees, up to the smaller rectangles, with $(F_I:I)^2$.
This proves the assertion about indecomposables. Without
the ideal $J$, quotient by $T$ alone gives the cumulative
series. For the exact spans omit $A,B$ as algebra generators
in \eqref{eq:resaturate}, retaining them in $F_I$, and
again quotient only by $T$.

To prove that the calculation terminates, suppose a list of
homogeneous generators for
$\mathcal R_i$ is given. In the polynomial ring on that list
compute the kernel of substitution into $P/(T)$. For a
finite homogeneous generating set of this kernel, lift the
substitutions to $P$ and divide their images by $T$. These
finitely many elements suffice in \eqref{eq:resaturate} by
the ideal property. Scalar generators may be dropped.
Kernels of polynomial substitutions are computed by
eliminating the target variables from the equations equating
each source variable to its image. For the contraction in
\eqref{eq:respecial} adjoin $1-\lambda T$ to the preimage
ideal in a presentation and eliminate $\lambda$. Add the
relation $T=0$ last. The standard monomials are a basis in
each multidegree. Inclusion and exclusion on their forbidden
divisors proves \eqref{eq:refinite}.
\end{proof}

In particular \eqref{eq:refinite} gives a finite rational
expression with ordinary nonnegative exponents for every
requested interval. Its presentations need not be minimal.
Formula \eqref{eq:fullanswer} instead fixes the same
denominator for all intervals and computes the corrections
by arithmetic congruences.

\subsection{The first cuspidal contribution in every length}
\label{sec:firstcorrection}

To isolate the first correction to \eqref{eq:productH}, set
\begin{equation*}
 \widetilde H_1(v,x,s)=H_1(v,xs/v^2,s^{-1}),\qquad
 \widetilde H_{\mathcal P}(v,x,s)=H_{\mathcal P}(v,xs/v^2,s^{-1}).
\end{equation*}
The indices are now $n-2r,r,r-j$, all nonnegative. Let
$\mathcal D_l^{\rm ind}$ denote just the additional words
listed in Corollary~\ref{cor:edgeind} for length $l$.

\begin{corollary}\label{cor:firsttwoH}
For $r\ge2$ a basis of $\gr^C_{r-1}Q_{4r+6,r}(F)$ is
\begin{equation}\label{eq:edgeproductbasis}
 \bigcup_{l=2}^{r}
   \big\{\Lambda(4;1)^{r-l}D:D\in\mathcal D_l^{\rm ind}\big\}.
\end{equation}
Writing $B_1^{\rm ind}(x)=2x^2+4x^3+5x^4/(1-x)$, we have
\begin{align}
 \widetilde H_1(v,x,s)
 &\equiv\frac{1+s v^3B_1^{\rm ind}(x)}{1-x/(1-v)}
                       \pmod{(s^2,s v^4)},\label{eq:firsttwoH}\\
 \frac{\widetilde H_1}{\widetilde H_{\mathcal P}}
 &\equiv 1+s v^3\left(4x^3+\frac{5x^4}{1-x}\right)
                       \pmod{(s^2,s v^4)}.\label{eq:prodcorrection}
\end{align}
In all coradical degrees one has
\begin{equation*}
 H_1\equiv H_{\mathcal P}+4z^9y^3t^2\pmod {z^{10}}.
\end{equation*}
\end{corollary}
\begin{proof}
Each $D\in\mathcal D_l^{\rm ind}$ belongs to $C_{l-1}$.
Indeed in \eqref{eq:delta} a merge of distinct adjacent weights
requires that the sum of the two arguments be at least the
smaller weight. The pairs $(4,6)$ and $(6,8)$ in these
words have sums at most $3$ and $5$, respectively. Two
equal weights cannot merge since their source would have
weight two. The last letter $(8,c)$ cannot be deleted on the
right. On the left only argument one can be deleted. For
$l\ge4$ this leaves at least one $(4,2)$ before $(6,1)$.
For $l=2,3$ the final argument is at least two. Thus no
sequence of leading operations reaches the empty word,
which proves the assertion by \eqref{eq:symbol}.

The proof of Corollary~\ref{cor:edgeind} shows that
multiplication by $\Lambda(4;1)$ gives an injection from
$\gr^C_{r-2}Q_{4(r-1)+6,r-1}$ to
$\gr^C_{r-1}Q_{4r+6,r}$. Its image has dimension $b_{r-1}$.
The $b_r-b_{r-1}$ additional words of length $r$ are
independent modulo all products in this degree. Induction
starting at $r=2$ proves \eqref{eq:edgeproductbasis}.

The highest symbol gives $1/(1-x/(1-v))$ by
Corollary~\ref{cor:seriescuts}. By Theorem~\ref{thm:fouredges}
the first possible coefficient of $s$ occurs at $v^3$.
Summing \eqref{eq:edgeproductbasis} gives
$B_1^{\rm ind}(x)/(1-x)$ there. In this term one can replace
$1-x$ by $1-x/(1-v)$ modulo $sv^4$. This proves
\eqref{eq:firsttwoH}. In \eqref{eq:productH} the two
corrected doubles give $2x^2$ in place of $B_1^{\rm ind}$.
Division gives \eqref{eq:prodcorrection}.

Through half-weight nine, only lengths three and four remain to
be considered. At length three the two highest
degrees suffice by Theorem~\ref{thm:c1}. At length four
the weight is $16$ or $18$, so the two degrees below the top
vanish by Theorem~\ref{thm:fouredges} and the remaining
lower degrees by Theorem~\ref{thm:c1}. This gives the
last congruence.
\end{proof}

\clearpage
\section{Examples}\label{sec:examples}

\subsection{Modular weight, length and coradical degree}

In $\Lambda(6,8;1,1)$ the two Eisenstein series give modular
weight $6+8=14$, and the two integrations give length two.
Changing the last argument to $2$ preserves both indices
but lowers the coradical degree from two to one.

We work over $F=\Q$ or $\overline{\Q}$ as in
Theorem~\ref{thm:mainexact}. The span $M_{w,r}$ uses
exact weight $w$ and length $r$. The two filtrations give
\begin{equation*}
 \M_{w,r}=\sum_{a\le w,\ b\le r} M_{a,b},
 \qquad Q_{w,r}=\frac{\M_{w,r}}{\M_{w-1,r}+\M_{w,r-1}}.
\end{equation*}
For example, $\Lambda(4;2)=-1/288$ by \eqref{eq:single}.
This value lies in the span of the empty word, so only the
class of $\Lambda(4;1)=-\xi(3)$ is needed in $Q_{4,1}$.
For $Q^{\rm ind}_{w,r}$ we further divide out products of
two positive-length classes.

A period lies in $C_j$ if every sequence of $j+1$ infinitesimal
unipotent actions kills its lift on the comparison torsor
(Corollary~\ref{cor:exactcorad}). For a nonzero period the least such $j$
is its coradical degree. For multiple zeta values, take the maximum
number of odd letters among the $f$-words with nonzero coefficient. On a quotient we take the image of $C_j$.
We put $C_{-1}=0$ and $\gr_j^C=C_j/C_{j-1}$.

By \eqref{eq:all1top} the symbol of $\Lambda(6,8;1,1)$ is a
nonzero multiple of $\widehat f_5\widehat f_7$ of zeta weight
$5+7=12$. For $\Lambda(6,8;1,2)$ the degree-two symbol vanishes
by parity in \eqref{eq:symbol}. In the normalisation of
\eqref{eq:normL}, the odd exchange \eqref{eq:odd} gives
\begin{equation*}
 \Lambda(6,8;1,2)=-\frac{\xi_\Delta(0)}{350}
                 -\frac{\xi(5)}{504}+132\xi(11).
\end{equation*}
The two zeta values occur at length one. The modular value
first occurs at weight $12+2=14$ and length two by
Theorem~\ref{thm:whichL}. It belongs to $C_1$ by \eqref{eq:stable}.
The class of the second double in $\gr_1^C Q_{14,2}$ is
nonzero by Theorem~\ref{thm:fouredges}.

\subsection{Dimensions through weight twenty}

For each pair $(w,r)$ the third column gives the dimensions of
$\gr_j^C\M_{w,r}$ in order from $j=0$ to $j=r$. Adding the
entries gives the dimension of the filtered space in the next column.
\begin{center}
\begin{tabular}{@{}rr l rrr@{}}
\toprule
$w$ & $r$ & Coradical dimensions & $\dim\M_{w,r}$ &
$\dim Q_{w,r}$ & $\dim Q^{\rm ind}_{w,r}$\\
\midrule
 8&2&$(1,3,1)$          &  5& 1& 0\\
10&2&$(1,4,3)$          &  8& 2& 1\\
12&2&$(1,5,6)$          & 12& 3& 1\\
12&3&$(1,5,6,1)$        & 13& 1& 0\\
\addlinespace
14&2&$(1,8,10)$         & 19& 6& 4\\
14&3&$(1,8,10,4)$       & 23& 3& 1\\
16&2&$(1,11,15)$        & 27& 7& 4\\
16&3&$(1,11,15,10)$     & 37& 6& 2\\
16&4&$(1,11,15,10,1)$   & 38& 1& 0\\
\addlinespace
18&2&$(1,16,21)$        & 38&10& 7\\
18&3&$(1,16,27,20)$     & 64&16& 7\\
18&4&$(1,16,27,20,5)$   & 69& 4& 1\\
20&2&$(1,23,28)$        & 52&13& 9\\
20&3&$(1,23,49,35)$     &108&30&16\\
20&4&$(1,23,49,35,15)$  &123&10& 2\\
20&5&$(1,23,49,35,15,1)$&124& 1& 0\\
\bottomrule
\end{tabular}
\end{center}

Consider first the upper bound at $(14,2)$. Keep the four
ordered doubles $\Lambda(k,14-k;1,1)$ for $k=4,6,8,10$.
Shuffle expresses each product $\Lambda(k;1)\Lambda(14-k;1)$
as the sum of the two orders. Fix the lower weights and these
four doubles. The cocycle relations at $S^2$ and $(TS)^3$ give
linear equations for the remaining doubles. Since
$a_{14}=\dim S_{12}=1$, the Rogers--Zudilin exchanges and their Hecke averages leave
at most one cuspidal coordinate in each parity and two
coboundary coefficients in the even part. The dual
Brunault--Zudilin cusp equations determine the latter two
from the prescribed data. The two indices $i=2,4$ in
\eqref{eq:remainingcob} correspond to the triples $(10,4,8)$
and $(8,6,4)$ in the proof of Theorem~\ref{thm:analyticdouble}.
Thus $\dim Q_{14,2}\le4+1+1=6$. Through weight $12$ we have
at most $12$ dimensions by \eqref{eq:upperdouble}. Adding
$\Lambda(14;1)$ and the six classes gives
$\dim\M_{14,2}\le12+1+6=19$. Proposition~\ref{prop:doublebasis}
gives the matching lower bound.

At weight $18$ the dimensions of
$C_0,C_1,C_2,C_3$ on $\M_{18,3}$ are $1,17,44,64$.
Indeed $A_9^*=1+1+2=4$, so \eqref{eq:stable} gives
$9+2\cdot4=17$ for $C_1$. This dimension stays fixed as
the length bound increases. The ranks $L_{18},K_{18},P_{18}^*$
in Theorem~\ref{thm:three} are all $2$. Hence degree two
contributes $\binom72+2+2+2=27$, and degree three contributes
$\binom63=20$.

At length bound three, raising the weight bound from $16$ to
$18$ adds $64-37=27$ dimensions. At weight bound $18$, raising
the length bound from two to three adds $64-38=26$ dimensions.
Of these last $26$, precisely $37-27=10$ already occur through
weight $16$. The ten ordered all-one triples of weight at most $16$
give these classes, since their degree-three symbols are
independent modulo doubles by Theorem~\ref{thm:inj}. The remaining $16$ give $Q_{18,3}$.
In \eqref{eq:H3} they contribute $10t^3+6t^2$. This also
explains the term $4z^9y^3t^2$ in Corollary~\ref{cor:firsttwoH}.
Of the six degree-two classes, two come from multiplying
the two cuspidal classes of $Q_{14,2}$ by $\Lambda(4;1)$.
The other four survive modulo products. Three of the ten
all-one triples are Lyndon words, giving $4+3=7$
indecomposables.

At weight $20$ the ranks $(L_{20},K_{20},P_{20}^*)=(6,7,8)$
give $28+6+7+8=49$ in degree two and $\binom73=35$ in
degree three. In $Q_{20,3}$ the degree-two contribution is
$21-6=15$. In this degree a product pairs a single with a cuspidal
class of a double. The weights are $(4,16)$ or $(6,14)$,
with two choices of cuspidal class in either case. The mixed
derivatives in the proof of Theorem~\ref{thm:three} separate
these four products, in agreement with $L_{20}-L_{18}=4$.
The fifteen all-one
triples of weight $20$ form five orbits under cyclic permutation,
each of size three. Taking the Lyndon representative of each
orbit gives $15-4+5=16$ indecomposables in all.

For the last two rows we use \path{tools/check_presentation.py}
in the SageMath package. Through weight $20$ the rational
reductions in a common set of coordinates have ranks $114$,
$129$ and $130$ for length bounds $3$, $4$ and $5$. Evaluation
can introduce further relations. It maps each successive
quotient of row spaces onto the corresponding quotient of
period spaces, so the increases in dimension are at most
$129-114=15$ and $130-129=1$. The all-one symbols attain both
bounds by Theorem~\ref{thm:mainexact}, since
$\binom64=15$ and $\binom55=1$. Hence the dimensions are
$108+15=123$ and $123+1=124$. Five of the fifteen length-four
symbols already occur through weight $18$.

\subsection{Subspaces generated by zeta values and modular values}

The space $L_{w,r}$ allows products of single zeta values and
the modular values \eqref{eq:normL}. In $Z_{w,r}$ we also allow
multiple zeta values. Both are intersections with $\M_{w,r}$.
For comparison, $\mathcal P_{w,r}$ is spanned by products of
singles, doubles and all-one words whose total weight and total
length satisfy the two bounds. Its dimension follows from
\eqref{eq:productbound} with equality.
\begin{center}
\begin{tabular}{@{}rr rrrr@{}}
\toprule
$w$ & $r$ & $\dim L_{w,r}$ & $\dim Z_{w,r}$ &
$\dim\mathcal P_{w,r}$ & $\dim\M_{w,r}$\\
\midrule
10&2& 7& 8&  8&  8\\
14&2&14&18& 19& 19\\
14&3&16&22& 23& 23\\
16&4&24&36& 38& 38\\
\addlinespace
18&2&25&34& 38& 38\\
18&3&33&54& 60& 64\\
18&4&35&59& 65& 69\\
\addlinespace
20&2&33&45& 52& 52\\
20&3&47&82& 93&108\\
20&4&51&97&108&123\\
20&5&52&98&109&124\\
\bottomrule
\end{tabular}
\end{center}

By Lemma~\ref{lem:explicitcost} a basis of $L_{10,2}$ is
\begin{equation*}
 1,\quad \xi(3),\quad \xi(5),\quad \xi(7),\quad \xi(9),\quad
 \xi(3)^2,\quad \xi(3)\xi(5).
\end{equation*}
Adjoining $\xi(3,5)$ gives a basis of $Z_{10,2}=\M_{10,2}$.
The product $\xi(3)\xi(5)$ gives the shuffle sum of the
letters $3$ and $5$, and $\xi(3,5)$ separates the two orders.

At weight $14$ the first cuspidal
plane contributes two coordinates to $\M_{14,2}$, of which
$Z_{14,2}$ contains only one. This accounts for the difference
$19-18=1$ in Theorem~\ref{thm:explicitthree}.

At weight $20$, Theorem~\ref{thm:explicitthree} gives
$\dim Z_{20,3}=45+3+35-1=82$. The last subtraction is
$\delta_{20}=K^0_{20}-K_{20}=8-7$. To pass to length four,
Theorem~\ref{thm:singleproducts} adds to $L_{20,3}$ precisely
\begin{equation*}
 \xi(3)^4,\quad \xi(3)^3\xi(5),\quad
 \xi(3)^3\xi(7),\quad \xi(3)^2\xi(5)^2.
\end{equation*}
Indeed a modular factor and two odd zeta factors would already
require weight $14+4+4=22$. In $Z_{20,4}$ take instead the
fifteen $\xi(\vv)$ with $\vv$ a distinct permutation of one of
\begin{equation*}
 (3,3,3,3),\quad (5,3,3,3),\quad (7,3,3,3),\quad (5,5,3,3).
\end{equation*}
They belong to the space by Theorem~\ref{thm:saad}. Group the indices by
modular weight $16$, $18$ and $20$. Applying the cuts of
\S\ref{sec:explicit} gives square matrices of sizes $1$, $4$
and $10$. Their determinants are $1$, $-125$ and $-1071875000$,
respectively.
The fifteen classes are therefore independent modulo
$Z_{20,3}$. The bound \eqref{eq:Zwordbound} with the subtraction
$a_{16}=1$ of Proposition~\ref{prop:missingtriple} gives
$97$, so they form a basis of $Z_{20,4}/Z_{20,3}$.
At length five both spaces gain just $\xi(3)^5$.

\subsection{Bases at the smallest weights}\label{sec:smallbases}

At weight $4r$ every letter has weight four. For $2\le r\le5$
a basis of the exact span $M_{4r,r}$ is
\begin{equation*}
 \{\Lambda(4^r;s_1,\ldots,s_r):s_i\in\{1,2\}\}.
\end{equation*}
Here $4^r$ denotes $r$ copies of $4$ as in \S\ref{sec:fouredges}.
The tuple now gives the coradical dimensions of the exact span.
\begin{center}
\begin{tabular}{@{}rr r r l rr@{}}
\toprule
$r$ & $4r$ & Indices & $\dim M_{4r,r}$ & Coradical dimensions &
$\dim\M_{4r,r}$ & $\dim Q_{4r,r}$\\
\midrule
2 & 8 &   9 & 4 & $(1,2,1)$        &  5 & 1\\
3 &12 &  27 & 8 & $(1,3,3,1)$      & 13 & 1\\
4 &16 &  81 &16 & $(1,4,6,4,1)$    & 38 & 1\\
5 &20 & 243 &32 & $(1,5,10,10,5,1)$&124 & 1\\
\bottomrule
\end{tabular}
\end{center}

For $r=2$ the odd exchange \eqref{eq:odd} and shuffle give
\begin{align*}
 \Lambda(4,4;1,2)&=\frac{\xi(3)}{180}-\frac{5\xi(5)}{24},&
 \Lambda(4,4;2,1)&=-\frac{\xi(3)}{480}+\frac{5\xi(5)}{24},\\
 \Lambda(4,4;1,1)&=\frac{\xi(3)^2}{2},&
 \Lambda(4,4;2,2)&=\frac{1}{2\cdot288^2}.
\end{align*}
Thus the four values span $1,\xi(3),\xi(5),\xi(3)^2$.
The first three already occur in $\M_{8,1}$. Passing to
$Q_{8,2}$ leaves only the class of $\xi(3)^2/2$, which in turn
vanishes modulo products.

For the four rows we reduce all $3^r$ indices and write the
results in the normalised $f$-alphabet. Only odd words and the
empty word occur. By Lemma~\ref{lem:explicitcost} their
coefficients give independent coordinates. The matrix of
these coefficients has rank $2^r$, unchanged on retaining
only the rows with $s_i\le2$. To compute $\dim C_j M_{4r,r}$
subtract from the full rank the rank of the columns indexed
by words longer than $j$. The calculation in
\S\ref{sec:computations} gives the displayed tuples by
successive differences. In each of these four cases the
coradical polynomial is $(1+t)^r$.

For the last column, Theorem~\ref{thm:fouredges} gives the
all-one class through length four. The weight-twenty calculation
above gives the same result in length five. Shuffle gives
$\Lambda(4^r;1^r)=\Lambda(4;1)^r/r!$, so all four
indecomposable quotients at this smallest weight vanish.
At $(20,4)$ the ten distinct permutations of $(8,4,4,4)$
and $(6,6,4,4)$, with all arguments one, give a basis of
$Q_{20,4}$. Modulo products the two Lyndon representatives
are $(4,4,4,8)$ and $(4,4,6,6)$.

\subsection{The first cuspidal classes}

At $w=4r+6$ the first two columns of dimensions below count
$\mathcal U_{r,3}$ and $\mathcal D_r$ from
Theorem~\ref{thm:fouredges}. Their union gives a basis modulo
$C_{r-2}$. The last column also removes products.
\begin{center}
\begin{tabular}{@{}rr rrrr@{}}
\toprule
$r$ & $w$ & $\dim\gr_r^C Q_{w,r}$ & $\dim\gr_{r-1}^C Q_{w,r}$ &
$\dim(Q_{w,r}/C_{r-2})$ & $\dim(Q^{\rm ind}_{w,r}/C_{r-2})$\\
\midrule
2 &14& 4& 2& 6& 4\\
3 &18&10& 6&16& 7\\
4 &22&20&11&31&10\\
5 &26&35&16&51&12\\
\bottomrule
\end{tabular}
\end{center}

For instance, a basis of $Q_{14,2}$ consists of the four
$\Lambda(k,14-k;1,1)$ for $k=4,6,8,10$, together with
$\Lambda(6,8;1,2)$ and $\Lambda(6,8;1,3)$. At $(18,3)$
take the ten all-one triples and the six values
\begin{align*}
 &\Lambda(4,6,8;1,1,2),\quad \Lambda(4,6,8;1,1,3),\\
 &\Lambda(6,8,4;1,2,1),\quad \Lambda(6,8,4;1,3,1),\\
 &\Lambda(6,8,4;1,2,2),\quad \Lambda(6,8,4;1,4,1).
\end{align*}
For $r=2,3$ these lists give full bases since
$C_{r-2}Q_{w,r}=0$ by Theorem~\ref{thm:c1}.

In length five, distributing three increments of two among
the five weights gives $\binom73=35$ all-one values.
The four lists $\mathcal D_{5,l}$ for $l=2,3,4,5$ have
$2,4,5,5$ elements. By \eqref{eq:edgeproductbasis} multiplication
by $\Lambda(4;1)$ from length four accounts for $b_4=11$
dimensions in degree four. The five
remaining classes have the representatives
$\Lambda(4,4,4,6,8;a,2,2,1,c)$ of
Corollary~\ref{cor:edgeind}. The seven Lyndon all-one words
give the other seven indecomposables in these degrees.
To obtain the full dimensions of $Q_{22,4}$ and $Q_{26,5}$,
one must still add $\dim C_2Q_{22,4}$ to $31$ and
$\dim C_3Q_{26,5}$ to $51$, respectively.

\subsection{Computations with MultiEisenstein}\label{sec:computations}
The package computes with the real level-one values of \eqref{eq:mev}.
The input \verb|MEV(4,8,1,1)| denotes $\Lambda(4,8;1,1)$.
Its reduction involves \verb|xi(3,7)|, the normalised double
zeta value $(2\pi)^{-10}\zeta(3,7)$.
Theorem~\ref{thm:exactrank} identifies the dimensions of the
period spaces with ranks computed over $\Q$.

To compute the four dimensions in
\eqref{eq:rawdouble}--\eqref{eq:grdouble} and the dimension in
\eqref{eq:dim3} for each even weight from $8$ to $24$, start
SageMath in the \texttt{sage/} directory of the accompanying
repository and enter
\begin{verbatim}
from mev import *
for w in range(8, 26, 2):
    d = [V(w, 2).dimension() for V in (M, calM, Q, Qind)]
    print(w, *d, calM(w, 3).dimension())
\end{verbatim}
The last row is $24,34,89,19,14,295$.
The call \verb|hilbert_polynomial("calM", 14)| gives
$yt+y^2(2t+4t^2)+3y^3t^3$. For fixed $r$,
\verb|hilbert_bound_series(r)| returns two rational functions
of $z$. The coefficients of $z^n$ give the dimension of the
product subspace $\mathcal P_{2n,r}$ from
Theorem~\ref{thm:subproduct} and the upper bound \eqref{eq:upper}
for $\M_{2n,r}$, respectively. The two functions returned by
\verb|hilbert_quasipolynomial_bounds(r)| take $n$ as argument
and include the corrections for small $n$ as in \eqref{eq:respoly}.

\begin{samepage}
The call \verb|MEV(6,8,1,2).simplify()| gives the reduction
at the start of \S\ref{sec:examples}. Here \verb|L(12,0)| represents
$\xi_\Delta(0)$. To obtain the dimensions at weight
$20$ and the three filtrations at $(18,3)$, use
\begin{verbatim}
from mev import S as L_space
spaces = (L_space, Z, P, calM, Q, Qind)
for r in range(2, 6):
    print(r, [V(20, r).dimension() for V in spaces])
U = calM(18, 3)
U.filtration("weight"), U.filtration("length"), U.filtration()
\end{verbatim}
\end{samepage}
The first tuple holds the length bound fixed at three. The
second fixes the weight bound at $18$ and gives $(1,9,38,64)$.
The third gives $(1,17,44,64)$. Thus
\verb|U.graded_dimensions()| gives the successive differences
$1,16,27,20$, whereas \verb|Q(18,3).graded_dimensions()| gives
only the entries $6$ and $10$ in degrees two and three.
The call \verb|Q(18,3).word_basis()| returns all sixteen
representatives. The determinants used for $Z_{20,4}$ are
obtained from \verb|depth_matrix(w,4).det()| for $w=16,18,20$.

\begin{samepage}
For the exact spans in \S\ref{sec:smallbases} the following
calculation checks the basis and prints the dimensions of the
successive $C_j$. The empty column index denotes the constant.
The assertion on the other indices checks that all coefficients
are in the $f$-alphabet before we use the lengths of the words.
\begin{verbatim}
from itertools import product
from mev.reduction import presentation
for r in range(2, 6):
    V = list(product((1, 2, 3), repeat=r))
    rows = [presentation(MEV([(4, s) for s in v])) for v in V]
    cols = sorted(set().union(*rows))
    assert all(not m or (len(m) == 1 and m[0][0] == "F")
               for m in cols)
    B = matrix(QQ, [[x.get(m, 0) for m in cols] for x in rows])
    I = [i for i, v in enumerate(V) if 3 not in v]
    assert B.matrix_from_rows(I).rank() == B.rank() == 2**r
    d = [len(m[0][1]) if m else 0 for m in cols]
    for j in range(r + 1):
        J = [i for i, h in enumerate(d) if h > j]
        print(r, j, B.rank() - B.matrix_from_columns(J).rank())
\end{verbatim}
\end{samepage}

\begin{samepage}
For an arbitrary sublist of the singles and doubles through
weight $26$, one can use the rational coordinates of the full
rectangle, including the unit and the lower-weight terms in the
dual cusp calculation.
\begin{verbatim}
V = calM(26, 2)
xs = [MEV(u) for u in words(26, 2, filtered=True)]
B = V.matrix(xs)
B.dimensions(), B.rank()
\end{verbatim}
\end{samepage}
This gives a $3964$ by $114$ matrix of rank $114$.
Each value occupies one row, so the rank of a sublist is
the rank of the corresponding rows. The call
\verb|V.word_basis()| selects individual values as in
Proposition~\ref{prop:wordbasis}. For $w=4r,4r+2,4r+4,4r+6$,
\verb|edge_basis(w,r)| and \verb|edge_basis(w,r,indecomposable=True)|
give the lists of Theorem~\ref{thm:fouredges} and
Corollary~\ref{cor:edgeind} modulo $C_{r-2}$.

For the low-weight reductions we use \eqref{eq:coordinate} for
the polynomial coefficients and \eqref{eq:even} and
\eqref{eq:odd}--\eqref{eq:term} for the two Mellin exchanges.
To obtain the length-three equations, split each ordered triple
of weights into three consecutive blocks in all ten ways,
allowing empty blocks. In $(C_U|U^2)(C_U|U)C_U$ substitute
$C_U=(C_T|S)C_S$ with the full tangent \eqref{eq:tangent}.
Only the three splits with two empty blocks involve the
length-three part of $C_S$. Their sum contributes
$[C_S]_3|(1+U+U^2)$, and all other terms involve only the
tangent, singles and doubles.

With the singles and doubles fixed, these coefficient equations,
shuffle and reflection have rank $25$ on the $27$ triples of
weight $12$ and rank $127$ on the $135$ triples of weight $14$.
In increasing order of weight, the coefficients of binary words
of length $w+1$ in $\U\psi=\chi$ (Theorem~\ref{thm:comparison})
determine the remaining two and eight parameters, respectively,
by the elimination in \S\ref{sec:brown}.

For the cubic calculation in \S\ref{sec:brown},
\verb|dual_endpoint((10,4,12))| returns the real and imaginary
parts of the cusp equation. Applying \verb|.simplify()| to
each part gives zero. For a numerical check of a value $x$,
\verb|x.n(digits=20, algorithm="check")| compares two Fourier
integrations.

For a given list of values and rational matrices of complex
conjugation and Frobenius, respectively,
\verb|Comparison.from_operators(labels, C, F)| performs
\eqref{eq:iteration} and \eqref{eq:jac}. The first entry of
\texttt{labels} is the unit. One can test this in arbitrary weight
using the subalgebra generated by the singles $x_k=P(k;1)$.
In the cyclic space of Theorem~\ref{thm:twoops} these
change by
\begin{equation*}
        x_k\longmapsto-x_k,\qquad
        x_k\longmapsto 5^{k-1}x_k+(1-5^{k-1})x_k(v_5)
\end{equation*}
under the two generators, respectively. Indeed their
length-one cohomology classes are fixed Eisenstein
classes and the variation is the coboundary in
\eqref{eq:fixedtypes}. None of the $x_k(v_5)$ vanish,
since otherwise the entire orbit has that coordinate
zero, contradicting \eqref{eq:single}. Divide each
variable by its fixed coordinate. On all monomials
within a rectangle the matrices now have integer entries
given by the binomial theorem. The ranks can be checked
independently since the monomials are independent by
Theorem~\ref{thm:lower}, and each has coradical degree
its number of factors, by the independent translation
directions of Theorem~\ref{thm:inj}. This tests the
linear calculations without requiring a presentation of
the full arithmetic action on the finite covers.

For \eqref{eq:dim3}, the entries \verb|mixed|, \verb|K| and
\verb|parabolic| of \verb|triple_ranks(W)| give $L_W$, $K_W$
and $P_W^*$, respectively. We compute all Hecke embeddings
together over $\Q$. When $T_2$
has simple spectrum on $S_d$, represent a normalised period
polynomial by a polynomial in its eigenvalue $\lambda$ of
degree less than $s_d$. To obtain it, impose the $s_d$
equations that the normalising coefficient of $T_2^i r$
is $\lambda^i$, $0\le i<s_d$, on the cuspidal space of
the given parity. The matrix is invertible by the
nonvanishing used in \eqref{eq:ptwo} and the Vandermonde
determinant. For \eqref{eq:innerthird} multiply in the
algebra modulo the characteristic polynomial before
taking coefficient rows, so the two factors use the
same embedding. The function checks the independence criterion
following \eqref{eq:ta} before counting the rows. It stops if
either test is inconclusive. Neither test is an assumption in
the theorem.

\subsubsection*{Independent checks}
Using the forward action of the derivations, we checked
\eqref{eq:hex} and \eqref{eq:compare} before taking logarithms
on all $16382$ non-empty binary words through degree $13$.
We checked the local factor of \eqref{eq:heckeFE} symbolically
and \eqref{eq:diaghecke} by rational linear algebra on the two
parity spaces. The proof uses the Hecke algebra independently
of whether $T_2$ has simple spectrum. We compared the action of $T_2$
with Fourier expansions and checked \eqref{eq:kappacg},
\eqref{eq:betathree} and \eqref{eq:correct3} by direct contraction
and the transpose of \eqref{eq:symbol}. We also checked the
determinants in \eqref{eq:edgeminor} through length $34$ and
the recursions \eqref{eq:recurpoly}--\eqref{eq:restore} against
the product expansion. We also checked the residue class
polynomials in \eqref{eq:respoly} against the coefficients of the series.

Split Fourier integrals give numerical checks of
\eqref{eq:cocycle} and \eqref{eq:heckeRZ}
at the relevant cusps. We evaluated the primitive at the elliptic
point by its complex Fourier series. For the $3964$ reductions
above the largest absolute discrepancy divided by the larger
of $1$ and the absolute value of the integral was below
$4\cdot10^{-100}$.

Expanding the symmetric powers of Lemma~\ref{lem:trialspace}
gives an independent check of \eqref{eq:tracesizeone} through
weight $20$. We tested the trace and congruence calculations
on products of single values and on a module with a plane and
an additional Tate line. We computed the product and checked
both formulas for the numerator on a filtered example.
The general calculation takes the matrices as input. The
construction of arbitrary characteristic covers and the search
for comparison equations are not implemented.

We checked the highest vector projection following
\eqref{eq:recoverfinal} on $3297$ columns using the leading
operators, their iterated commutators and a change of free
generators. For \eqref{eq:diagsub} and \eqref{eq:coradP} we
compared the full and shortened rows on test systems with a
prescribed infinitesimal action.

In the homogeneous divisions and elimination of
Theorem~\ref{thm:reesfull} we used a variable of degree one
for each corrected double in the basis and the Lyndon
coordinates in degree two. This calculation recovered the
highest symbol of every double through weight $26$ and gave
the series for $M$, $\M$, $Q$ and the quotient of $Q$ by products.
Independent polynomial elimination checked the two quotient
series through weight $14$. We also tested a cancellation
between the two smaller rectangles in \eqref{eq:respecial}.

\end{document}